\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=154mm,textheight=236mm,headheight=14pt,headsep=6mm,footskip=11mm,centering]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Cyclic algebras and tensor descent for Kottwitz isocrystals over number fields},pdfauthor={Jiadong Han (research direction)},pdfsubject={Arithmetic geometry and representation theory}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfcompresslevel\pdfcompresslevel=9\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\allowdisplaybreaks[2]
\hypersetup{bookmarksdepth=2}
\newcommand{\contentslineitem}[2]{%
  \noindent\makebox[2.4em][r]{\ref{#1}.\hspace{.6em}}%
  \hyperref[#1]{#2}\nobreak\hspace{.5em}\dotfill\nobreak\hspace{.5em}%
  \makebox[1.4em][r]{\pageref{#1}}\par}
\newcommand{\contentsgroup}[1]{\medskip\noindent\textit{#1}\par\nobreak}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qalg}{\overline{\Q}}
\newcommand{\Lalg}{\overline{L}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\I}{\operatorname{Isoc}_{\Q}}
\newcommand{\Kt}{\mathrm{Kt}_{\Q}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\unr}{\breve{\Q}_p}
\newcommand{\e}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\colim}{\varinjlim}
\newcommand{\vphi}{\varphi}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Mat}{Mat}
\newcommand{\smat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\cM}{\mathrm{Cyc}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cX}{\mathcal X}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathrm{Tab}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\opp}{\mathrm{op}}
\newcommand{\VB}{\operatorname{VB}}
\newcommand{\Lwt}{\delta_p}
\newcommand{\Lp}{L_p}
\title[Cyclic algebras and tensor descent]{Cyclic algebras and tensor descent\\ for Kottwitz isocrystals over number fields}
\author[J. Han]{Jiadong Han}
\thanks{Research directed by Jiadong Han. A statement on the preparation of the manuscript appears before the references.}
\begin{document}
\begin{abstract}
We describe Kottwitz isocrystals over a number field by simultaneous cyclic presentations. At each finite stage one semilinear operator per object gives tensor products and explicit descent over the cyclotomic extension. For every fibre functor over this extension, the Galois elements admitting semilinear tensor lifts form a subgroup of Haar measure zero. Over \(\Q\) it can be dense with multiplicative lifts, or trivial.

Over \(\Q\) a positivity criterion identifies a full subcategory additively anti-equivalent to abelian varieties over \(\overline{\F}_p\) up to isogeny. We realize all global isocrystals over \(\Q\) by finite projective modules with two commuting normalized shifts. In a specialization at a prime, slope bounds on objects with quaternionic endomorphisms characterize the standard weight map. The construction uses the Kottwitz gerbe. Realization by absolute shtukas remains open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

In his ICM article \cite[p.~24]{Sch} Scholze writes, \textquotedblleft It is an important problem to find a linear-algebraic description of \(\Kt\).\textquotedblright\ The category in question is that of Kottwitz isocrystals over \(\Q\). We follow the notation \(\I\) of his lectures \cite[p.~62]{JT}.

Let \(L\) be a number field. Kottwitz constructs a gerbe over \(L\) with localizations at all places \cite[\S\S6--10]{Kot}. Iakovenko describes its representations by graded spaces with twisted Galois descent \cite[\S5.3, Proposition~5.2]{Iak}. The category \(\operatorname{Isoc}_L\) is semisimple. A Galois orbit of weights determines a simple object and the local invariants of its endomorphism algebra (\S\S\ref{sec:cyclic}--\ref{sec:identify}).

The classical cyclicity theorem \cite[VIII, Theorem~2.6]{Mil} gives a semilinear description of each simple object over a cyclic extension of its centre. The difficulty is to tensor two such descriptions. The centres can differ, and even over one centre a compositum of cyclic extensions need not be cyclic.

For the base field \(\Q\), Iakovenko proves neutrality over the cyclotomic extension \(\Q^{\mathrm{cycl}}\) and finds prime cyclotomic splitting fields for certain algebraic quotients \cite[Theorems~9.1 and~13.1]{Iak}. A splitting field alone gives no rule for transporting maps between tensor products.

We give a linear-algebraic answer to Scholze's question. For each finite family we take one cyclic field over \(L\) and one semilinear operator per object. Eigenvalues of a common power distinguish the weights and multiply under tensor product (Theorem~\ref{th:matrices}). Powers of the same operators give explicit descent on objects and maps (Theorem~\ref{th:cycl}). The comparison with the gerbe uses Tate's class.

Over \(\Q\) this control of maps gives a criterion for positive pairings (Theorem~\ref{th:abelian}). The action of endomorphisms constrains the slopes of a local tensor functor (Theorem~\ref{th:detect}). We use this constraint to recognize the prescribed slopes in a realization by projective modules.

\subsection{A simultaneous cyclic presentation}
Choose a cyclic extension \(K/L\) of degree \(n\) and a generator \(\sigma\) of its Galois group. An object of rank \(r\) is represented by
\[
             V=K^r,\qquad F(v)=B\,\sigma(v),\qquad B\in\GL_r(K).
\]
Here \(\sigma\) acts on each coordinate. A map to \((V',B'\sigma)\) is a \(K\)-linear map \(f\) with \(fB=B'\sigma(f)\). For two objects in the same presentation the matrix of the tensor product is \(B\otimes B'\).

The arithmetic lies in the spectrum of the linear operator \(F^n\). Its eigenvalues must distinguish the weights and represent the required Brauer classes.

Fix an algebraic closure \(\Lalg\) of \(L\). A \emph{weight} is a character of the band of the gerbe over \(\Lalg\). We view it as a rational-valued function on the places of \(\Lalg\), subject to the degree and integrality conditions of \S\ref{sec:cyclic} and \S\ref{sec:numberfields}. Write \(X_L\) for the group of weights. The value above a finite place gives the slope. At a real place twice the value gives the grade, and at a complex place the value itself is the grade.

Take a subgroup \(P\subset X_L\) with a finite \(\Z\)-basis permuted by Galois. Such a \(P\) is called a \emph{permutation lattice}. Write \(\operatorname{Isoc}_L(P)\) for the full subcategory of objects with weights in \(P\).

Let \(H/L\) be a finite Galois extension through which the action on the basis factors. We require \(K\) and \(H\) to be linearly disjoint over \(L\). For a basis vector \(b\), let \(E_b\subset H\) be the fixed field of its stabilizer. Then \(\sigma\) extends to \(E_bK\) by fixing \(E_b\).

The eigenvalues are specified by an injective Galois-equivariant homomorphism
\[
                 u:P\longrightarrow \Lalg^\times,\qquad \lambda\longmapsto u_\lambda .
\]
For each \(b\) the cyclic algebra \((E_bK/E_b,\sigma,u_b)\) must have the local invariants in \eqref{eq:baseinv}. Write \(\cM_P\) for the category of the above pairs \((V,F)\) with \(F^n\) diagonalizable over \(\Lalg\) and spectrum in \(u(P)\).

\begin{mainthm}[Tensoring cyclic presentations]\label{th:matrices}
For every permutation lattice \(P\) one can choose \(K,\sigma,u\) so as to obtain a symmetric tensor equivalence over \(L\)
\[
                     \cM_P\simeq\operatorname{Isoc}_L(P)
\]
compatible with localization at every place up to tensor isomorphism. The space of weight \(\lambda\) is the \(u_\lambda\)-eigenspace of \(F^n\) over \(\Lalg\).
\end{mainthm}

Every finite family of weights is contained in a permutation lattice. Choose an increasing sequence \(P_j\) with union \(X_L\). For an inclusion \(P_j\subset P_{j+1}\) one can change the cyclic presentation by solving a finite system of descent equations. The resulting functors give a symmetric tensor equivalence
\begin{equation}\label{eq:overview}
         \colim_j\cM_{P_j}\ \simeq\ \operatorname{Isoc}_L .
\end{equation}
Thus two matrices can be tensored after transport to a common stage, even when their fields have no common cyclic overfield. The choices enter in the transport. Within a stage one tensors over \(K\).

To prove Theorem~\ref{th:matrices} we find a single \(K=L(\zeta_\ell)\), for a prime \(\ell\), splitting the required classes over all centres \(E_b\). For each basis orbit the class specifies a parameter modulo norms. We use this freedom to separate the weights. Sections~\ref{sec:cyclic} and~\ref{sec:identify} give the construction and comparison with the gerbe, first over \(\Q\) and then over \(L\).

The multiplicities of the eigenvalues give the simple summands of a tensor product. To transport a map we use the actions of the simple endomorphism algebras, symmetries and duality (\S\S\ref{sec:four}--\ref{sec:tables}). This gives a second way to change the cyclic field and, for the parameters constructed here with separating valuations, a finite algorithm for localization over \(\Q\) (\S\ref{sec:algorithm}).

\subsection{Descent by powers of the operator}
We can take all the fields \(K_j\) in the cyclotomic extension \(\Omega=L(\mu_\infty)\). This puts Iakovenko's descent problem \cite[pp.~4--5]{Thesis} over a single field of scalars. At each stage we retain both the weights and the descent operators.

Let \(D_j\) be the torus over \(L\) with character group \(P_j\). Write \(n_j=[K_j:L]\) and let \(\sigma_j\) be the chosen generator. For \(g\in\Gal(\Omega/L)\) write \(g|_{K_j}=\sigma_j^{i_j(g)}\) with \(0\le i_j(g)<n_j\).

\begin{mainthm}[Cyclotomic descent at a finite stage]\label{th:cycl}
Suppose \(K_j\subset\Omega\). For \((V,F)\) in \(\cM_{P_j}\) put
\begin{equation}\label{eq:cyclact}
 W=\Omega\otimes_{K_j}V,\qquad
 A_g(a\otimes v)=g(a)\otimes F^{i_j(g)}v .
\end{equation}
With the grading over \(\Lalg\) given by \(F^{n_j}\), this defines a symmetric tensor equivalence with the representations of \(D_{j,\Omega}\) carrying the continuous twisted descent of \S\ref{sec:finitecycl}.
\end{mainthm}

If the exponents in \(A_gA_h\) add to \(n_j\) or more, the extra factor \(F^{n_j}\) acts by the eigenvalue of the final weight. These factors cancel on weight-preserving maps. Proposition~\ref{prop:cycltransition} compares consecutive stages over \(K_jK_{j+1}\).

A lift on the whole category must respect all these comparisons. For a fibre functor \(\omega\) over \(\Omega\), let \(S(\omega)\) consist of those \(g\in\Gal(\Omega/L)\) admitting a \(g\)-semilinear tensor lift. Every \(g\) lifts at every finite stage. On the whole category \(S(\omega)\) is a Borel measurable subgroup of Haar measure zero (Theorem~\ref{th:arrowbound}).

Over \(\Q\) we can arrange that \(S(\omega)\) consists precisely of the elements fixing all sufficiently late \(K_j\). It is dense, hence maps onto every finite cyclotomic quotient. The lifts can be chosen multiplicatively. Their action near the identity recovers the weights, so all intertwiners are morphisms. Nonzero weights force discontinuity on the discrete space (Theorem~\ref{th:germ} and Proposition~\ref{prop:exactlocus}). Another fibre functor \(\omega'\), isomorphic at every finite stage to \(\omega\), has \(S(\omega')=\{1\}\) (Corollary~\ref{cor:trivial}).

\subsection{Positive pairings and abelian varieties}
For the rest of the introduction take \(L=\Q\). A prescribed Frobenius can restrict the choice of cyclic field (\S\ref{sec:elliptic}). To recognize the objects corresponding to abelian varieties up to isogeny, we test for a positive pairing.

Fix a prime \(p\). Write \(1_v\) for the indicator of the places above \(v\), and \(\Lp\) for the line of weight \(\Lwt=1_p-1_\infty\). Let \(W\in\I\) have real grade \(-1\), slopes in \([0,1]\) at \(p\) and slope zero at every other finite prime. A perfect alternating pairing \(W\otimes W\to\Lp\) is \emph{positive} if its adjoint satisfies \(\Tr(aa^*)>0\) for every nonzero \(a\in\End(W)\), with the categorical trace.

In a common presentation as in Theorem~\ref{th:matrices} let \(B\sigma\) and \(t\sigma\) act on \(W\) and \(\Lp\). A form with matrix \(H\) descends precisely when \(B^{\mathsf t}HB=t\sigma(H)\), as in \eqref{eq:skew}. Under Theorem~\ref{th:cycl} the form intertwines the descent operators and can pair \(\lambda\) only with \(\Lwt-\lambda\).

\begin{mainthm}[Positive pairings]\label{th:abelian}
Such a \(W\) admits a positive pairing if and only if
\begin{equation}\label{eq:weilrelation}
                 \lambda+c\lambda=\Lwt
\end{equation}
for every weight \(\lambda\) of \(W\) and every complex conjugation \(c\).
\end{mainthm}

Milne shows that the adjoint of a Weil form acts by complex conjugation on the algebra generated by Frobenius \cite[Proposition~2.48(c)]{Mot}. Here positivity forces the same action on the full centre. The adjoint therefore exchanges complementary weight projectors. For the converse we approximate a form at infinity respecting the weights by rational descended forms.

By Honda--Tate theory \cite{Hon,HTate} the full subcategory of such \(W\) admitting a positive pairing is noncanonically anti-equivalent, as a \(\Q\)-linear additive category, to abelian varieties over \(\overline{\F}_p\) up to isogeny (Corollary~\ref{cor:abelian}). Section~\ref{sec:reconstructav} recovers the simple factors and multiplicities from \(F^n\). The comparison gives neither a polarization nor a cohomology functor.

\subsection{The values of a local tensor functor}
Theorem~\ref{th:abelian} uses the individual labels of the eigenspaces of \(F^n\). Localization in Theorem~\ref{th:matrices} adds their multiplicities whenever the local values coincide. Even the local isomorphism classes at all places together can fail to determine a global object (\S\ref{sec:localobjects}).

There is more information in the localization of a tensor diagram. In particular, the endomorphism algebra of each simple object acts on its image. The cyclic presentation gives the Brauer invariants of this algebra over its centre. Comparing them with the invariants of the local blocks gives the congruence \eqref{eq:cong}. By Proposition~\ref{prop:slopes}, any deviation from the standard values then depends only on the grades at infinity.

Fix a geometric place \(y_v\) above each place \(v\) of \(\Q\). The standard map sends \(\lambda\) to slope \(\lambda(y_v)\) at a finite place and grade \(2\lambda(y_\infty)\) at infinity. Let \(F_v:\I\to\operatorname{Isoc}_{\Q_v}\) be a \(\Q\)-linear strong symmetric tensor functor.

The objects of Theorem~\ref{th:abelian} all have constant grade at infinity. Section~\ref{sec:trtest} gives a functor at \(31\) which changes the slope map but leaves the slopes of every object in this subcategory unchanged. We need objects whose grades distinguish the different infinite places.

The field actions of \S\ref{sec:shimura} supply these objects. For each finite Galois field \(H/\Q\) containing \(i=\sqrt{-1}\), let \(E\) be the fixed field in \(H\) of complex conjugation at \(y_\infty\). Choose any \(u\mid2\) of \(E\). Let \(Y_H\) be the simple object whose weight is \(1/(2[E_u:\Q_2])\) above \(u\), \(-1/2\) above the real place \(y_\infty|_E\), and zero elsewhere. Its endomorphism algebra is quaternionic (\S\ref{sec:localtest}).

\begin{mainthm}[Characterization of the standard local values]\label{th:detect}
The functor \(F_v\) induces the standard map on all weights if and only if, along a cofinal sequence of such \(H\), the signed values \(t_i\) of \(F_v(Y_H)\), counted with multiplicity, satisfy
\begin{equation}\label{eq:onebound}
                         t_i\ge 0,\qquad \sum_i t_i\le 1 .
\end{equation}
Here \(t_i\) is the slope at a finite place and minus half the grade at infinity.
\end{mainthm}

The conjugate weights of \(Y_H\) distinguish the infinite places at level \(H\). Ramification of the quaternion algebra fixes the parity of the contributions to the sum in \eqref{eq:onebound}. At \(2\), for instance, the contribution at \(u\) is odd and all others are even. The inequalities force these contributions to be \(1\) and \(0\), respectively. All the determinants are \(L_2\), so the sum bound need only be checked once.

Suppose \(F_v\) is defined on all of \(\I\). For a finite family in Theorem~\ref{th:matrices} take one \(H\) through which the grade functions at infinity factor. The inequalities for this single \(Y_H\) suffice for the standard values on every summand of every tensor word in the family (Proposition~\ref{prop:finitebound}). No matching of slopes with embeddings is required.

Theorem~\ref{th:detect} starts with labelled weights. A multiplication table for the algebra alone determines the local invariants only modulo integers. Section~\ref{sec:determinant} selects rational lifts by a minimum condition across all places. The objects attached to degree-four algebras with a unique lift of minimum height generate \(\I\) under tensor products, duals, sums and summands (Theorem~\ref{th:quartic} and \S\ref{sec:expansion}).

Agreement on weights gives a tensor isomorphism with standard localization at each finite stage. As with the lifts in \S\ref{sec:arrows}, these isomorphisms need not be compatible as the stage varies. By Theorem~\ref{th:glue}, every family of local functors with standard weight maps arises, up to tensor isomorphism at each place, by precomposing the localizations with one global weight-preserving tensor autoequivalence. The kernel on isomorphism classes contains a copy of \(\widehat{\Z}/\Z\).

\newpage

\subsection{Vector bundles and descent by two shifts}
Scholze proposes a tensor realization of \(\I\) by vector bundles on a space associated with \(\Spec\Z\) \cite[Expectation~9.6]{JT}. His local models guided our choice of operators and gradings. Theorem~\ref{th:matrices} describes the source of the proposed functor. In particular it specifies the algebras which must act on the bundles and the tensor products on which these actions must agree.

For an ordinary \(\Q\)-scheme the two steps of the construction have geometric counterparts. The cyclic field in Theorem~\ref{th:matrices} splits each basis algebra after extension of its centre. Here one needs splitting bundles on the scheme after base change to the respective centres. The contractions of \S\ref{sec:tables} then give the functor on a finite stage. In comparing two stages one may have to tensor the bundles by line bundles. Theorem~\ref{th:scheme} expresses the obstruction to compatibility in terms of Picard groups. Already the splitting condition rules out any nonempty scheme locally of finite type over \(\Q\) (Corollary~\ref{cor:points}).

On the Kottwitz gerbe itself the vector bundles already exist. To compute their pullbacks we take the eigenspaces of \(F^n\) and correct the powers of \(F\) in Theorem~\ref{th:cycl} by the cochain comparing the cyclic and gerbe cocycles, as in \eqref{eq:recovery}.

Fix a faithfully flat affine cover of the gerbe. On the cover, pullback gives a finite projective module. Its descent datum compares the two pullbacks to the fibre square. For a cover by frames this is the action of the group changing the frames.

Form the fibre product over the gerbe of copies of the cover indexed by the positive rationals. A shift multiplies the indices by a positive rational. A semilinear lift of a shift is \emph{normalized} if it restricts to the identity on the diagonal.

\medskip
\noindent\textbf{Descent by two shifts} \textup{(Theorem~\ref{th:twoshifts}).}
\emph{Pullback identifies \(\I\) with the tensor category of finite projective modules on this fibre product with commuting normalized shifts by \(2\) and \(3\). A homomorphism of modules intertwining the first shift also intertwines the second.}
\medskip

The proof recovers the comparison on the fibre square from the two shifts. Each shift matrix involves only finitely many indices. Outside this finite set we compare its translates on the grid \(2^\Z3^\Z\), where deleting finitely many vertices leaves just one infinite component. For the frame covers of \S\ref{sec:frames} a single normalized shift admits extra objects (Proposition~\ref{prop:ends}).

There is a direct formula for the module attached to a cyclic presentation. In Theorem~\ref{th:abelian} the paired weights add to \(\Lwt\). Here we take total weight zero. Formula~\eqref{eq:bridge} tensors the eigenspace of weight \(\lambda\) with coefficients of weight \(-\lambda\). After comparison with the gerbe the two twists cancel. Ordinary Galois descent gives the module. The shifts act on the coefficients, and a matrix intertwining the cyclic operators acts on the eigenspaces.

The two shifts extend uniquely to a normalized action of the positive rationals. Fix either countable frame cover of \S\ref{sec:frames} and a prime \(p\). We construct a specialization intertwining the shift by \(p\) with Frobenius and realizing Kottwitz's localization (Theorem~\ref{th:specialize}). Frobenius equivariance alone leaves the slopes undetermined.

The orbits of Frobenius-equivariant specializations under changes of frame classify local tensor functors up to tensor isomorphism (Theorem~\ref{th:orbits}). Applying Theorem~\ref{th:detect} to the modules attached to \(Y_H\) singles out the orbits with the prescribed slopes (Corollary~\ref{cor:standardorbit}). Thus the test on cyclic presentations applies directly to the projective modules. The arithmetic of the cover still comes from the gerbe. The geometric realization proposed by Scholze remains open.

\newpage
\section*{Contents}
\begingroup\small
\setlength{\parskip}{.2pt}
\contentslineitem{sec:intro}{Introduction and Theorems~\ref*{th:matrices}--\ref*{th:detect}}
\contentsgroup{I. Cyclic presentations and descent}
\contentslineitem{sec:cyclic}{Weights and parameters for cyclic algebras}
\contentslineitem{sec:identify}{Comparison with the Kottwitz gerbe (Theorem~\ref*{th:matrices})}
\contentslineitem{sec:numberfields}{\textit{Cyclic presentations over a number field}}
\contentslineitem{sec:four}{Tensor products and the sign of the Brauer class}
\contentslineitem{sec:tables}{Transporting morphisms by tensor contractions}
\contentslineitem{sec:algorithm}{\textit{An algorithm for cyclic presentations}}
\contentslineitem{sec:cycl}{Cyclotomic descent and the obstruction to semilinear lifts (Theorem~\ref*{th:cycl})}
\contentslineitem{sec:obstrarrow}{\textit{The obstruction to lifting on the whole category}}
\contentslineitem{sec:dense}{\textit{A dense subgroup with a multiplicative lift}}
\contentslineitem{sec:cut}{\textit{Dependence of the subgroup on the fibre functor}}
\contentsgroup{II. Frobenius and abelian varieties}
\contentslineitem{sec:elliptic}{Cyclic presentations with a specified Frobenius}
\contentslineitem{sec:positive}{Positive pairings and abelian varieties (Theorem~\ref*{th:abelian})}
\contentslineitem{sec:localobjects}{\textit{Recovering global objects from their local images}}
\contentslineitem{sec:shimura}{Field actions and the basic Newton class}
\contentsgroup{III. Local values and tensor functors}
\contentslineitem{sec:coherence}{Local values and comparison of tensor functors}
\contentslineitem{sec:limone}{\textit{Compatible comparisons at all places (Theorem~\ref*{th:glue})}}
\contentslineitem{sec:possiblevalues}{\textit{Classification of local maps on weights}}
\contentslineitem{sec:localtest}{Detecting the standard weight map by quaternion algebras (Theorem~\ref*{th:detect})}
\contentslineitem{sec:determinant}{Weights from algebras of degree four}
\contentsgroup{IV. Vector bundles, shifts and specialization}
\contentslineitem{sec:geometric}{Tensor realizations and absolute shtukas}
\contentslineitem{sec:weights}{Frame covers and the rings \(B_\Q\) and \(T_\Q\) (Theorem~\ref*{th:twoshifts})}
\contentslineitem{sec:frommatrix}{\textit{From the cyclic matrix to the projective module}}
\contentslineitem{sec:shift}{Descent by shifts}
\contentslineitem{sec:fieldframes}{\textit{Frame presentations over number fields}}
\contentslineitem{sec:spec}{Frobenius and specialization at finite primes (Theorem~\ref*{th:specialize})}
\contentslineitem{sec:orbits}{\textit{Local tensor functors and changes of frame (Theorem~\ref*{th:orbits})}}
\contentslineitem{sec:meaning}{\textit{Specializations with the prescribed slopes}}
\contentsgroup{Appendix}
\contentslineitem{sec:examples}{Arithmetic of the cyclic and frame presentations}
\contentslineitem{sec:valuations}{\textit{Integral forms from the valuations of monomials}}
\contentslineitem{sec:rankfourdetail}{\textit{Projectors and integral lattices in a tensor square}}
\contentslineitem{sec:biquad}{\textit{Restriction to an augmentation lattice}}
\contentslineitem{sec:equalcolumns}{\textit{Different simple objects with the same localizations}}
\contentslineitem{sec:fourmatrices}{\textit{Four lifts of the ordinary local data at eleven}}
\medskip
\noindent\hyperref[sec:credits]{Acknowledgements and preparation of the manuscript}\nobreak\hspace{.5em}\dotfill\nobreak\hspace{.5em}\makebox[1.4em][r]{\pageref{sec:credits}}\par
\noindent\hyperref[sec:references]{References}\nobreak\hspace{.5em}\dotfill\nobreak\hspace{.5em}\makebox[1.4em][r]{\pageref{sec:references}}\par
\endgroup
\newpage

\part{Cyclic presentations and descent}\label{part:matrices}
\section{Weights and parameters for cyclic algebras}\label{sec:cyclic}

The proof of Theorem~\ref{th:matrices} starts with an arithmetic problem. A cyclic algebra determines its parameter only modulo norms. A tensor product requires actual parameters, chosen multiplicatively and without collisions. We solve the problem by passing to a lattice with a permutation basis. Its torus is a product of restrictions of scalars, so each basis orbit can be treated separately.

We give the construction first for \(\Q\). Section~\ref{sec:numberfields} treats the change of base. After identifying the required local invariants we compute the character ring of the matrix category. We then construct the cyclic field and separate the eigenvalues.

\subsection{Weights and their local values}
Fix an algebraic closure \(\Qalg\) of \(\Q\) and put \(\Gamma=\Gal(\Qalg/\Q)\). A \emph{geometric place} is a place of \(\Qalg\). We write \(v\) for a place of \(\Q\), \(w\) for a place of a number field over \(v\), and \(y\) for a geometric place over \(w\). The function \(1_w\) is the indicator of the set of geometric places above \(w\). We use \(1_v\) in the same way.

The same weight can be written over many fields. Let \(H/\Q\) be finite Galois in \(\Qalg\), with set of places \(V_H\), and write \(h=[H:\Q]\). At \(w\mid v\) let \(H_w\) and \(\Q_v\) be the completions, and put \(d_w=[H_w:\Q_v]\).

An integer column \((a_w)_{w\in V_H}\) of finite support with \(\sum_w a_w=0\) is an element of \(\Z[V_H]_0\). For a finite calculation one can start with finitely many such columns, passing to a Galois closure if necessary.

Over \(\Qalg\) the commutative group of the Kottwitz gerbe, its \emph{band}, acts by characters. The characters occurring in a representation are its geometric weights. The full character group \(X\) is the following direct limit \cite[\S\S4--5]{Iak}. The second formula gives Kottwitz's transition map on augmentation kernels from \(H\) to a larger Galois field \(H'\) \cite[\S8.3, (8.12)]{Kot}.
\begin{equation}\label{eq:X}
 X=\colim_H\Z[V_H]_0,\qquad
          a_{w'}=[H'_{w'}:H_w]\,a_w\quad(w'\mid w).
\end{equation}
Both \(a_w\) and \(d_w\) acquire the factor \([H'_{w'}:H_w]\) under extension. Their ratio therefore gives a function \(\lambda\) independent of the field. For \(y\) above \(w\) we have
\[
           \lambda(y)=a_w/d_w,\qquad
           \sum_v\sum_{w\mid v}(d_w/h)\lambda(y_w)=0 ,
\]
where \(y_w\) is any extension of \(w\) to \(\Qalg\). At each \(v\), the coefficients \(d_w/h\) with \(w\mid v\) sum to one. We call the sum of these local averages the \emph{mass} of \(\lambda\). It vanishes because it is \(\sum_w a_w/h\). Galois transports the values, so \((g\lambda)(gy)=\lambda(y)\) for \(g\in\Gamma\).

Thus the elements of \(X\) are locally constant rational-valued functions of mass zero, supported over finitely many rational places and factoring there through a finite level. Above infinity their values lie in \(\tfrac12\Z\).

Conversely, we can recover an integral column from any such function. Choose \(N\) clearing the finite denominators. Enlarge a field of definition to contain \(i=\sqrt{-1}\) and a root \(p^{1/N}\) for each finite prime \(p\) in the support. In the Galois closure the local degrees above \(p\) are multiples of \(N\) by Eisenstein. Those at infinity are two. Hence \(a_w=d_w\lambda(y_w)\) is integral everywhere and the mass condition gives \(\sum_w a_w=0\). This also lets us specify functions on a nonnormal field and pull them back to \(\Qalg\).

We write \(D_X\) for the band, a protorus with character group \(X\). If \(P\subset X\) is a Galois-stable lattice, that is, a free subgroup of finite rank stable under \(\Gamma\), the inclusion gives a quotient torus \(D_P\) with character group \(P\). Write \(\I(P)\) for the full subcategory of \(\I\) whose weights belong to \(P\). We call \(P\) a \emph{permutation lattice} if it has a basis permuted by \(\Gamma\).

For example, the weight \(b=(1_2-1_\infty)/2\) is fixed by \(\Gamma\). Thus \(H=\Q\) suffices to describe the action on \(\Z b\). To write \(b\) as an integer column, take \(L=\Q(i)\). The unique places above \(2\) and infinity both have local degree two, so the two entries are \(1\) and \(-1\). In general, the field \(H\) describing the action on a basis may be much smaller than the field \(L\) on which we write its columns.

\subsection{The algebra attached to a weight}

The centre of the algebra must remember which conjugate of a weight we have chosen. Let \(\Gamma_\lambda\subset\Gamma\) be the stabilizer of \(\lambda\) and \(E_\lambda=\Qalg^{\Gamma_\lambda}\) its fixed field. Write \(E=E_\lambda\). The embeddings of \(E\) into \(\Qalg\) label the conjugates of \(\lambda\).

We seek a class \(\alpha_\lambda\) in the Brauer group \(\Br(E)\) of central simple algebras up to Brauer equivalence. Let \(z\mid v\) be a place of \(E\) and \(\inv_z\) the local invariant with values in \(\Q/\Z\). For any geometric place \(y\) above \(z\), prescribe
\begin{equation}\label{eq:inv}
                      \inv_z\alpha_\lambda=[E_z:\Q_v]\lambda(y)
                              \pmod{\Z}.
\end{equation}
The stabilizer of \(\lambda\) acts transitively on the places above \(z\), so this value depends only on \(z\). At a complex place it vanishes. At a real place its order divides two. Summing over \(z\) gives \([E:\Q]\) times the mass of \(\lambda\), hence zero. We can therefore apply the exact Brauer sequence for a number field \(E\) \cite[VIII, Theorem~4.2, p.~241]{Mil},
\begin{equation}\label{eq:ABHN}
 0\longrightarrow\Br(E)\xrightarrow{\mathrm{loc}}\bigoplus_z\Br(E_z)
       \xrightarrow{\sum_z\inv_z}\Q/\Z\longrightarrow 0 .
\end{equation}
Exactness gives existence and uniqueness of \(\alpha_\lambda\). Restriction multiplies a local invariant by the local degree, precisely the factor in \eqref{eq:inv}. Thus the class of a sum of weights is the sum of their classes after restriction to a common field of definition.

To choose the parameters multiplicatively, we would like to choose them on a basis and extend by products. This would be particularly convenient if Galois permuted the basis. We can achieve this by enlarging the lattice.

The class \(\alpha_P\) below belongs to \(H^2(\Q,D_P)\). A character \(b\) defined over \(E_b\) evaluates it in \(\Br(E_b)\). We write \(\Gm\) for the multiplicative group and \(\Res_{E/\Q}\) for restriction of scalars from \(E\) to \(\Q\).

\begin{lemma}\label{lem:perm}
Every finite subset of \(X\) lies in a lattice with a permutation basis. For any such lattice \(P\), a class \(\alpha_P\) exists and is uniquely determined by \eqref{eq:inv} on representatives of the basis orbits.
\end{lemma}
\begin{proof}
Represent the weights on \(H\), with support over a finite set \(\Sigma\) of places of \(\Q\). We balance each coordinate separately at the same auxiliary prime. Choose \(q\notin\Sigma\) split completely in \(H\). For \(w\mid\Sigma\) put
\begin{equation}\label{eq:perm}
     b_w=\frac{1_w}{d_w}-\frac{1_q}{h},\qquad
                   P=\bigoplus_{w\mid \Sigma}\Z b_w ,
\end{equation}
where the indicators refer to the inverse images of \(w\) and \(q\). Both terms have mass \(1/h\). Passing to a normal closure of \(H(q^{1/h})\) clears the local denominator at \(q\) by Eisenstein, so \(b_w\in X\).

To read the coefficient of \(b_w\) in a linear combination, evaluate above \(w\) and multiply by \(d_w\). This proves independence. Conversely, in \(\sum_w a_w b_w\) the coefficient of \(1_q\) is \(-\sum_w a_w/h=0\). Thus \(\lambda=\sum_w a_w b_w\), and \(\Gamma\) permutes the \(b_w\).

For any permutation basis with orbit representatives \(b\) and stabilizer fields \(E_b\), Shapiro's lemma and Hilbert 90 \cite[II, Propositions~1.11 and 1.22]{Mil} give
\begin{equation}\label{eq:shapiro}
 D_P=\prod_{[b]}\Res_{E_b/\Q}\Gm,\qquad
 H^1(L,D_P)=0,\qquad H^2(\Q,D_P)=\prod_{[b]}\Br(E_b)
\end{equation}
for every field \(L/\Q\) in the middle equality. The components on the right are the evaluations at \(b\). We have just seen from \eqref{eq:ABHN} that each component exists and is unique, since its invariants sum to \([E_b:\Q]\) times the mass of \(b\).
\end{proof}

We may use the normal closure in the proof as a field of definition for the whole basis. Its ramified primes all divide \(h q\,\mathrm{disc}(H)\). We avoid these primes below when choosing a new conductor.

Since \(X\) is countable, we can include one more weight at each step, keeping the preceding basis in the finite set. This gives a sequence \(P_1\subset P_2\subset\cdots\) with union \(X\), each of the form \eqref{eq:perm}. The bases need not be nested. Write \(D_j=D_{P_j}\).

We will need \eqref{eq:inv} also for a weight \(\lambda\in P\) which is not a basis vector. Over \(E_\lambda\) its coefficients are constant on the orbits of the basis. It suffices to evaluate an orbit sum. Under Shapiro's lemma that sum corresponds to a norm on tori, hence to corestriction of the Brauer class at a representative from its stabilizer field over \(E_\lambda\).

At a place of \(E_\lambda\), corestriction adds the invariants over all places above it. For each such place the local degree over \(E_\lambda\) counts the corresponding conjugates in the orbit sum. Thus the resulting invariant is the degree over the rational base times the sum of their geometric values. This is \eqref{eq:inv}. Applying it to each old basis vector in a new lattice also shows that the classes agree under restriction.

\subsection{A criterion for a cyclic presentation}\label{sec:criterion}
Fix a permutation lattice \(P\subset X\) and a finite Galois field \(H\) through which the action on its basis factors. We now begin the proof of Theorem~\ref{th:matrices}. We first give a criterion on \(K,\sigma,u\) for this one stage.

Let \(K/\Q\) be cyclic of degree \(n\), disjoint from \(H\), with generator \(\sigma\). Let \(u:P\to \Qalg^\times\) be an injective \(\Gamma\)-equivariant homomorphism. Then \(u_\lambda=u(\lambda)\) belongs to \(E_\lambda^\times\). The stabilizers of \(\lambda\) and \(u_\lambda\) coincide. In particular \(E_\lambda=\Q(u_\lambda)\).

Extend \(\sigma\) to \(E_\lambda K\) by fixing \(E_\lambda\). For \(a\in E_\lambda K\), the defining relations of the cyclic algebra on the orbit of \(\lambda\) are
\[
  (E_\lambda K/E_\lambda,\sigma,u_\lambda),\qquad
  Fa=\sigma(a)F,\qquad F^{[K:\Q]}=u_\lambda .
\]
Gille and Szamuely \cite[Proposition~2.5.2, (5)]{GS} write \(ay=y\sigma(a)\). Thus their presentation with the same generator and parameter gives the opposite algebra. To obtain our presentation in their notation one uses \(\sigma^{-1}\).

We call a simple left module a \emph{simple column}. The name comes from the action of a matrix algebra over a division algebra on column vectors. We write \(F\) both for the generator and for its action on the module.

\subsubsection*{The Brauer condition}
Take one representative \(b\) of each basis orbit. The equivalence with the weight labels in Theorem~\ref{th:matrices} exists if and only if, for every such \(b\) and every place \(z\) of \(E_b\),
\begin{equation}\label{eq:basisnorm}
 \inv_z(E_bK/E_b,\sigma,u_b)
       =[E_{b,z}:\Q_v]\,b(y_z)\pmod{\Z}\qquad (y_z\mid z\mid v).
\end{equation}
Here \(E_{b,z}\) is the completion at \(z\), and \(y_z\) is any geometric place above it.

In other words, the cyclic algebra on \(b\) must have class \(\alpha_b\). To fix the sign, for an unramified extension \(L/\Q_p\) of degree \(n\) and arithmetic Frobenius \(\phi\) we use \(\inv_p(L/\Q_p,\phi,p)=1/n\) (Lemma~\ref{lem:signlocal}).

The sign depends on which algebra we are describing. Write \(S_\lambda\) for the simple isocrystal of the orbit of \(\lambda\) and \(\Delta_\lambda\) for its endomorphism division algebra. On a simple column this is the commutant of the left action. Right multiplications compose in reverse order, so its class is opposite to that of the acting algebra. Thus the local invariant we need for \(\Delta_\lambda\) is
\[
             -[E_{\lambda,z}:\Q_v]\lambda(y_z)\pmod{\Z}
                       \quad (y_z\mid z\mid v).
\]
\subsubsection*{The quaternionic parameter}
For \(b=(1_2-1_\infty)/2\) take \(K=\Q(i)\) with complex conjugation. The choice \(u_b=-2\) gives
\[
             F(x,y)=(-2\bar y,\bar x),\qquad F^2=-2\,\id .
\]
This cyclic algebra is Hamilton's quaternion algebra. Indeed \(2\) is the norm of \(1+i\), so \(-2\) and \(-1\) give the same class. The parameter \(+2\) still separates the multiples of \(b\) but gives a split algebra. Both choices give \(4\) on the tensor square. Thus the spectrum on that square alone cannot detect the missing Brauer class.

The field \(\Q(\sqrt{-3})\) also splits the class, since \(2\) is inert and the infinite place becomes complex. In either presentation the endomorphism algebra is a division algebra of dimension four. It cannot act faithfully on a rational vector space of dimension two.

For the next two subsections suppose that we have made the choices and that \eqref{eq:basisnorm} holds for every \(\lambda\in P\) in place of \(b\). We will show in \S\ref{sec:splitsep} that it is enough to check the basis orbits, and that the required choices exist. Section~\ref{sec:identify} identifies these algebra classes and local functors with those of the Kottwitz gerbe.

\subsection{Tensor operations on the matrices}
In \(\cM_P\), matrices act on columns. The semilinear bijection \(F=B\sigma\) has linear power \(C_B=F^n=B\,\sigma(B)\cdots\sigma^{n-1}(B)\), since \(\sigma^n=1\). The condition defining an object is that \(C_B\) be semisimple with spectrum in \(u(P)\) over \(\Qalg\).

A \(K\)-linear map \(X_0\) commutes with the two operators precisely when \(X_0 B=B'\sigma(X_0)\). For objects of ranks \(r,r'\), expanding in a basis of \(K\) gives \(nrr'\) rational linear equations in that many unknowns. The unit is \((1)\) and sums are block sums.

The formula \(C_{B\otimes B'}=C_B\otimes C_{B'}\) shows that the Kronecker product adds weights. Similarly \(C_{(B^{-1})^{\mathsf t}}=(C_B^{-1})^{\mathsf t}\), so duality negates the weights. All these operations preserve the spectral condition. Kernels and images inherit it by restriction.

\subsection{The simple objects and their multiplicities}
The spectrum of \(F^n\) is Galois stable. Indeed \(\sigma(C_B)=B^{-1}C_B B\), so the characteristic polynomial has rational coefficients. Decompose the spectrum into Galois orbits. The projector onto each orbit is a rational polynomial in \(F^n\), by the Chinese remainder theorem, and hence commutes with \(F\). We can therefore work with one orbit at a time.

Fix the orbit of \(\lambda\). Since \(E_\lambda=\Q(u_\lambda)\), the rule \(u_\lambda\mapsto F^n\) makes \(E_\lambda\) act centrally, and \(K\otimes_\Q E_\lambda=KE_\lambda\). The objects supported on this orbit are exactly the finite left modules over the cyclic algebra \((KE_\lambda/E_\lambda,\sigma,u_\lambda)\). The description of their simple modules is the Artin--Wedderburn theorem \cite[Tags 0744 and 0748]{Stacks}. We keep track of the side on which the cyclic algebra acts.

By injectivity in \eqref{eq:ABHN}, the exponent of the algebra is the least common multiple of the orders of its local invariants. Its index is the degree of the division algebra in its Brauer class. Index equals exponent over a number field \cite[VIII, Theorem~2.6, p.~233]{Mil}. Writing \(\operatorname{den}\) for the positive denominator in lowest terms, we obtain the index
\[
       d_\lambda=\lcm_{z\mid v,\,v\text{ any}}
             \operatorname{den}\bigl([E_{\lambda,z}:\Q_v]\lambda(y_z)\bigr).
\]
There is one simple \(S_\lambda\) on this orbit, of rank \([E_\lambda:\Q]d_\lambda\), and
\begin{equation}\label{eq:index}
 \inv_z\End(S_\lambda)=-[E_{\lambda,z}:\Q_v]\lambda(y_z)\pmod{\Z}.
\end{equation}
Indeed, a simple column of a central simple algebra of degree \(n\) and index \(d\) has dimension \(nd\) over its centre. Here this gives rational dimension \(n d_\lambda[E_\lambda:\Q]\). Dividing by \([K:\Q]=n\) gives the asserted rank. All conjugate weights occur equally often, hence \(d_\lambda\) times each. The endomorphism algebra is the opposite division algebra, which accounts for the sign in \eqref{eq:index}.

For an object \(V\), write \(m_\lambda(V)\) for the dimension of its geometric weight space at \(\lambda\). Tensoring adds weights, so we first count all pairs of weights with sum \(\nu\). Each copy of \(S_\nu\) accounts for \(d_\nu\) of these dimensions. Thus the multiplicity of \(S_\nu\) in \(V\otimes W\) is
\begin{equation}\label{eq:product}
 [V\otimes W:S_\nu]=d_\nu^{-1}
                  \sum_{\lambda+\mu=\nu}m_\lambda(V)m_\mu(W).
\end{equation}
For our rank-two object, the only pair in the sum is \((b,b)\). It contributes \(2\cdot2\) and \(d_{2b}=1\). Thus we get four copies of the line of weight \(2b\).

More generally, rank one requires \(E_\lambda=\Q\) and \(d_\lambda=1\). The invertible objects therefore correspond to integral finitely supported functions of sum zero on the places of \(\Q\).

\subsubsection*{The character ring}\label{sec:char}
Assuming the Tate conjecture, Milne \cite[Proposition~2.17, p.~19]{Mot} computes the Grothendieck ring of motives over a finite field by counting Frobenius eigenvalues in each orbit. The same argument applies here to weights. The index of the cyclic algebra supplies the orbit multiplicity, with no motivic assumption. In the group ring \(\Z[X]\) write \(e^\lambda\) for the basis element at \(\lambda\), so that \(e^\lambda e^\mu=e^{\lambda+\mu}\). Put
\begin{equation}\label{eq:char}
  \operatorname{ch}(V)=\sum_\lambda m_\lambda(V)e^\lambda,\qquad
  \operatorname{ch}(S_\lambda)
       =d_\lambda\sum_{\nu\in\Gamma\lambda}e^\nu .
\end{equation}
The Grothendieck ring of the matrix category therefore embeds by the character as
\[
 K_0(\cM_P)\ \lhook\joinrel\longrightarrow\ \Z[P]^\Gamma .
\]
Its image has additive basis \(d_\lambda\sum_{\nu\in\Gamma\lambda}e^\nu\), one element for each orbit in \(P\). Indeed, semisimplicity gives the simple classes as a basis of \(K_0\), and their characters have disjoint support. A character in this image comes from an object precisely when all its coefficients are nonnegative. Division by \(d_\lambda\) on each orbit recovers the simple multiplicities. This proves independence of the cyclic presentation once the weights have been identified.

Formula \eqref{eq:product} is ordinary multiplication of characters followed by this division. Duality sends \(e^\lambda\) to \(e^{-\lambda}\). For exterior powers, introduce an indeterminate \(T\). A basis of weight vectors gives
\begin{equation}\label{eq:wedgechar}
    \sum_{j\ge0}\operatorname{ch}(\textstyle\bigwedge^j V)\,T^j
        =\prod_\lambda(1+e^\lambda T)^{m_\lambda(V)} .
\end{equation}
In particular the weight of the determinant is \(\sum_\lambda m_\lambda(V)\lambda\).

The character tells us which summands to look for. To exhibit a summand or to carry a map between tensor products to a different presentation we will need the endomorphism algebras and their actions. We develop this calculation in \S\ref{sec:tables}.

\subsubsection*{Generators supported at two places}
We can already give a family of simple generators. For a number field \(L\subset \Qalg\) and distinct places \(u,w\) of \(L\), consider the two-place weight \(1_u/[L_u:\Q_{v_u}]-1_w/[L_w:\Q_{v_w}]\), where \(v_u,v_w\) are the underlying rational places. As \(L\) ranges over finite Galois extensions these weights generate \(X\) by \eqref{eq:X}. For each \(L\) the corresponding simple has rank \([L:\Q]\).

To see the rank assertion, let \(E\subset L\) be the stabilizer field. The positive and negative supports are each a single fibre over \(E\), by transitivity of \(\Gal(\Qalg/E)\). Each distinguished place of \(E\) therefore has a unique extension to \(L\), of local degree \([L:E]\). Both invariants have denominator \([L:E]\). The rank is consequently \([E:\Q][L:E]=[L:\Q]\). Formula \eqref{eq:product} shows that these simples generate \(\I\) under direct sums, tensor products and summands.

\subsection{Splitting and separation}\label{sec:splitsep}
We first choose a field that splits all the basis classes and is disjoint from \(H\). The divisibility we need is a consequence of Iakovenko's stronger prime-selection theorem \cite[Theorem~13.3, condition~\((\star\star)\)]{Iak}. Take \(r=cm\) in his notation. We include a direct Kummer argument for this part. Write \(\ord_{\F_\ell^\times}(p)\) for the multiplicative order of \(p\) modulo \(\ell\).

\begin{lemma}\label{lem:cyclotomic}
Let \(m\ge1\) and let \(\Sigma\) be a finite set of rational primes. Infinitely many primes \(\ell\) have the property that \(m\) divides \(\ord_{\F_\ell^\times}(p)\) for every \(p\in \Sigma\).
\end{lemma}
\begin{proof}
Put \(n=2m\), \(L=\Q(\zeta_n)\) and \(L'=L(p^{1/n}:p\in \Sigma)\), taking positive radicals. Identify \(\Gal(L'/L)\) with a subgroup of \((\Z/n)^\Sigma\) by the exponents of \(\zeta_n\) multiplying the radicals. We claim that the vector with every coordinate equal to \(2\) belongs to this subgroup.

Indeed, let \(a\) annihilate the subgroup for the dot product. Then \(x=\prod_p p^{a_p/n}\) belongs to \(L\). The field \(\Q(x)\) is real and Galois over \(\Q\), being a subfield of an abelian extension. Each conjugate of \(x\) is real with the same \(n\)-th power. Thus \(x^2\in\Q\) and \(n\mid 2a_p\) for each \(p\). This proves the claim by finite abelian duality. The factor two in \(n=2m\) allows this quadratic ambiguity, also when \(2\in\Sigma\).

Apply Chebotarev \cite[Theorem~8.31]{ANT} to the conjugacy class of this vector in \(\Gal(L'/\Q)\). For each resulting prime away from \(n\) and \(\Sigma\), we have \(n\mid\ell-1\). Frobenius on the radicals gives \(p^{(\ell-1)/n}\) equal to the reduction of \(\zeta_n^{2t}\) for some unit \(t\bmod n\). This element has order \(m\), which therefore divides the order of \(p\).
\end{proof}

For any permutation lattice \(P\), let \(H\) be a finite Galois field through which \(\Gamma\) acts on its basis. Take \(m\) clearing the denominators of the basis values at all finite places. Apply Lemma~\ref{lem:cyclotomic} to the finite primes in the support of \(P\). Choose \(\ell\) outside that support, different from \(2\) and unramified in \(H\). Write \(\zeta_\ell\) for a primitive \(\ell\)-th root of unity and set
\[
           K=\Q(\zeta_\ell),\qquad \Gal(K/\Q)=\langle\sigma\rangle,
                 \qquad n=[K:\Q].
\]
Total ramification of \(K\) at \(\ell\) and the absence of ramification there in \(H\) give \(K\cap H=\Q\). To check splitting, restrict \(\alpha_b\) to a completion of \(E_bK\). By \eqref{eq:inv} the invariant is the local degree over the rational base times \(b(y)\).

Over a prime \(p\) in the support, the local degree is a multiple of that of \(K\), namely the order of \(p\bmod\ell\). Thus \(m\) divides it and the invariant vanishes. The infinite places of \(K\) are complex. Applying injectivity in \eqref{eq:ABHN} over each \(E_bK\) and then \eqref{eq:shapiro} gives \(\alpha_P|_K=0\).

For the particular enlargement \eqref{eq:perm} made over \(H\), \(m=[H:\Q]\) works, including at the extra prime \(q\). The degree of a smaller field of action need not suffice for \(m\). For \(P\) generated by \((1_2-1_\infty)/2\) take \(H=\Q\). The choice \(\ell=7\) passes the test with \(m=1\), but \(2\) has order three modulo \(7\). The invariant above \(2\) is \(3/2=1/2\bmod\Z\), so this field fails to split the class.

\proofstep{The parameters modulo norms}
By inflation-restriction and \(H^1(K,D_P)=0\), the class comes from \(H^2(\Gal(K/\Q),D_P(K))\) \cite[II, Proposition~1.34]{Mil}. Take a lift of \(\sigma\) in the corresponding extension. Its \(n\)-th power \(u\in D_P(\Q)\) is well defined modulo norms from \(D_P(K)\) by cyclic periodicity \cite[II, Proposition~3.4]{Mil}. We view this torus point as a \(\Gamma\)-equivariant homomorphism \(P\to \Qalg^\times\).

Use consecutive powers of the lift as a section. In multiplying two powers we pick up the factor \(u\) precisely when their exponents add to at least \(n\). Thus for \(g,h\in\Gamma\) the inflated cocycle is
\begin{equation}\label{eq:carry}
 c_u(g,h)=u^{\lfloor(i(g)+i(h))/n\rfloor},\qquad
       g|_K=\sigma^{i(g)},\quad 0\le i(g)<n .
\end{equation}
Evaluation at a basis representative \(b\) gives the cyclic algebra \((E_bK/E_b,\sigma,u_b)\), where \(u_b=u(b)\) and \(\sigma\) fixes \(E_b\) in the compositum. For this labelling, \eqref{eq:basisnorm} fixes precisely the required coset of \(u_b\) modulo \(N_{E_bK/E_b}((E_bK)^\times)\), by \eqref{eq:ABHN} and the cyclic norm criterion \cite[Corollaries~4.7.4--4.7.5]{GS}.

Conversely, if the basis test holds, \eqref{eq:shapiro} identifies the class of \(c_u\) with \(\alpha_P\), one component at a time. Evaluating at any \(\lambda\in P\) now gives \eqref{eq:inv}, as required for the simple-object calculation.

The labels are essential for necessity. An equivalence taking weight \(b\) to the \(u_b\)-eigenspace identifies the centres of the corresponding simple blocks via \(E_b\). Indeed, after splitting it preserves the factors indexed by each embedding of \(E_b\). Thus the commutant of a simple cyclic module is \(E_b\)-isomorphic to the endomorphism algebra of the corresponding simple isocrystal. The acting algebra has the opposite class. Proposition~\ref{prop:fundamental} therefore forces \eqref{eq:basisnorm}.

For instance, invert \(u_b\) and all its conjugates on one basis orbit. This leaves \(u(P)\) and the matrix category unchanged. It negates the weight labels on that orbit and the associated Brauer class. A class of order at most two cannot detect the reversal. The cubic example of \S\ref{sec:cubic} does.

\proofstep{Separating the eigenvalues}
We are free to multiply the parameters by norms. The idea is to reserve one valuation for each basis element, so that the valuation of \(u_\lambda\) at that place reads off the corresponding coefficient of \(\lambda\).

\begin{lemma}\label{lem:sep}
For \(H\) and \(K\) as above, some \(x\in D_P(K)\) makes \(u\,N_{K/\Q}(x):P\to H^\times\) injective. This is one field norm per basis orbit, assembled into the norm of a single torus point.
\end{lemma}
\begin{proof}
Since \(H\) and \(K\) are linearly disjoint, \(\Gamma_K=\Gal(\Qalg/K)\) and \(\Gamma\) have the same orbits on the basis. Choose distinct primes \(r_b\), one per basis orbit, split completely in \(HK\), avoiding the zeros and poles of the current coordinates. At each \(r_b\) choose a prime of \(H\), restrict it to \(E_b\), and choose one extension to \(E_bK\).

In the \(b\)-factor of \(D_P(K)\) take an element of valuation \(1\) at that extension and \(0\) at all other primes over all the \(r_{b'}\), by weak approximation \cite[Theorem~7.20]{ANT}. Apply the norm \(N_{E_bK/E_b}\) on this factor. Since \(r_b\) splits completely in \(HK\), the valuation of the norm is the sum of the valuations over the selected prime, each with residue degree one.

Thus at the selected prime of \(H\) the norm has valuation \(1\) in the \(b\)-coordinate and zero in every other basis coordinate. This also separates the conjugates of \(b\), since distinct embeddings of \(E_b\) induce distinct primes there. The old coordinates were units at the chosen primes. Conjugating these valuations therefore gives a left inverse on the free basis of \(P\).
\end{proof}

\begin{corollary}[Simultaneous parameters]\label{cor:parameters}
Every permutation lattice \(P\) admits a prime cyclotomic field \(K\) and an injective parameter \(u\) satisfying \eqref{eq:basisnorm}.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:cyclotomic} gives the common splitting field as above. The cyclic class then supplies the parameters modulo norms. Apply Lemma~\ref{lem:sep} to any representatives.
\end{proof}
The argument from inflation-restriction onwards works for any cyclic \(K\) disjoint from \(H\) for which \(E_bK\) splits \(\Delta_b\) for each basis representative \(b\). For the weight \((1_2-1_5)/3\) the real cubic subfield \(\Q(\zeta_7)^+\) suffices (\S\ref{sec:cubic}). Here \(H=\Q\). We shall use the full fields of prime conductor again for their inertia groups in \S\ref{sec:dense}.

We henceforth denote the modified character by \(u\). Its auxiliary valuations distinguish weights even at primes where all the local slopes vanish. The algorithm of \S\ref{sec:algorithm} uses these same valuations to recover a weight from a given eigenvalue.

\subsection{The local blocks and the sign of their invariants}
To localize a generator of weight \(b\), we must realize the algebra \(\Delta_b\) on the local object. This requires the endomorphism algebra of a simple local block, including its sign.

At a finite prime \(p\) let \(l_p=\breve{\Q}_p\) be the completion of the maximal unramified extension of \(\Q_p\). Write \(\vphi_p\) for the lift of \(x\mapsto x^p\) on its residue field. For a slope \(s=a/e\) in lowest terms with \(e>0\), let \(U_s\) denote the rank \(e\) block over \(l_p\) with operator \(\Phi\) given on the standard basis by
\begin{equation}\label{eq:localcomp}
 \Phi e_j=e_{j+1}\quad (j<e),\qquad \Phi e_e=p^a e_1 ,
                  \qquad \Phi(xv)=\vphi_p(x)\Phi(v).
\end{equation}
At the real place the target consists of finite-dimensional \(\Z\)-graded complex vector spaces with a grade-preserving conjugate-linear \(J\) satisfying \(J^2=(-1)^g\) in grade \(g\). Maps preserve the grade and commute with \(J\). We use the ordinary tensor symmetry, also on odd grades.

For \(s\in\tfrac12\Z\), take \(U_s\) in grade \(2s\). In even grade take a complex line with ordinary conjugation. In odd grade take a complex plane with \(\smat{0}{-1}{1}{0}\) followed by conjugation.

For example, the weight \((1_2-1_\infty)/2\) gives grade \(-1\). To pass to the convention in which it has grade \(1\), replace \(g\) by \(-g\) and retain \(J\). This preserves \(J^2=(-1)^g\) and changes the grade of the determinant from \(-2\) to \(2\). The bundle convention is given in \S\ref{sec:vanish}.

\begin{lemma}[The two signs]\label{lem:signlocal}
With \(e=\operatorname{den}(s)\), the local block \(U_s\) has rank \(e\) and its commutant \(\Delta_s=\End(U_s)\) has invariant \(-s\) in \(\Q/\Z\).
\end{lemma}
\begin{proof}
At \(p\) let \(L=l_p^{\vphi_p^e}\) and \(\tau=\vphi_p|_L\). The left cyclic algebra \((L/\Q_p,\tau,p^a)\) has factor set \(p^{a\lfloor(i+j)/e\rfloor}\) on \(\tau^i,\tau^j\), with \(0\le i,j<e\). Its valuation is the coboundary of \(i\mapsto ai/e\). The unramified invariant map applies valuation, inverts the boundary from \(\Q/\Z\) to \(\Z\), and evaluates the resulting character at arithmetic Frobenius \cite[III, \S1, p.~99]{Mil}. Hence the invariant is \(a/e\).

To pass to the endomorphism algebra, observe that an intertwining matrix commutes with \(\Phi^e=p^a\vphi_p^e\). Its entries therefore lie in \(L\). On \(L^e\) identify \(e_j\) with the \((j-1)\)-st power of the cyclic generator in the left regular module. Left multiplication by the generator is exactly \eqref{eq:localcomp}. The commutant consists of right multiplications, so has the opposite class.

At infinity the commutants are \(\R\) and Hamilton's quaternions in even and odd grade, respectively. Their invariants are \(0\) and \(1/2\), as required.
\end{proof}

Compare the formula printed for \(D_\lambda=\End(V_\lambda)\) in the lecture draft \cite[Theorem~5.9, p.~41]{JT}, which gives \(\lambda\bmod\Z\). We do not use that assertion to fix the invariant map. Here the cyclic generator acts by arithmetic Frobenius on the left, its algebra has invariant \(+s\), and the algebra with composition on the commuting operators has invariant \(-s\). The cubic calculation in \S\ref{sec:cubic} checks the distinction.

For later comparison, fix \(z\mid p\) in \(E_\lambda\) and put \(s=\lambda(y_z)\), \(r_z=[E_{\lambda,z}:\Q_p]\). The following table separates slopes from Brauer invariants.
\[
\begin{array}{ll}
 \text{Object at a finite place} & \text{Value}\\ \hline
 \text{Isocrystal and associated bundle} & s,\ -s\quad\text{(slopes in }\Q\text{)}\\
 \text{Local simple, acting algebra and commutant} & s,\ -s\pmod{\Z}\\
 \text{Global simple, commutant at }z & -r_zs\pmod{\Z}\\
 \text{Abelian variety in Theorem~\ref{th:abelian}, endomorphisms at }z
                                      & r_zs\pmod{\Z}
\end{array}
\]
The two signs in each of the first two rows have different explanations. The bundle construction reverses slope. The commutant reverses the Brauer class.

The comparison of the local endomorphism algebras in \S\ref{sec:tablelocal} will require a splitting module. We record how to find one when the algebra is split.

\begin{lemma}\label{lem:localtest}
For a central simple algebra \(A\) of degree \(m\) over a finite extension \(L\) of \(\Q_v\), given by algebraic structure constants, splitting admits a finite positive certificate. If \(A\) is split one can find the certificate and a splitting module by search. The search makes no termination claim in the nonsplit case.
\end{lemma}
\begin{proof}
A left ideal of dimension \(m\) suffices. The action of \(A\) on the ideal is faithful by simplicity and is an isomorphism onto its endomorphism ring by dimension. To obtain such an ideal we look for \(x\in A\) whose reduced characteristic polynomial has a simple root \(t\in L\). The kernel of right multiplication by \(x-t\) is then a left ideal of dimension \(m\), as one sees over a splitting field.

Enumerate elements \(x\) whose coordinates lie in a countable dense subfield of algebraic elements of \(L\). Compute the reduced polynomial as the monic \(m\)-th root of the characteristic polynomial of left multiplication. At a finite prime a strict Hensel inequality at an algebraic approximation certifies a simple root, after scaling to integral coefficients. Enumerate approximations and elements together. At infinity use ordinary algebraic root isolation. The root is algebraic and the isolating neighbourhood specifies it.

If \(A\simeq\Mat_m(L)\), diagonal matrices with distinct diagonal entries have neighbourhoods in \(A\) on which all eigenvalues remain distinct and in \(L\), by simple-root lifting at finite places and continuity at infinity. Density forces the search to reach such a neighbourhood. All subsequent arithmetic takes place in finite extensions with the specified embeddings.
\end{proof}

This constructs the category of matrices at a fixed stage and its tensor operations. We next identify the class that governs descent. This will give a way to pass between the matrices even when their cyclic fields are unrelated.

\section{Comparison with the Kottwitz gerbe}\label{sec:identify}

We first prove Theorem~\ref{th:matrices} over \(\Q\). By Corollary~\ref{cor:parameters} we already have a multiplicative system of eigenvalues. We compare its cyclic algebras with the class of the gerbe, then recover the semilinear operator by ordinary Galois descent. At a place we carry out the same descent after evaluating the weights there. Section~\ref{sec:numberfields} gives the proof over an arbitrary number field.

\subsection{Tate's class and the sign of the algebra}\label{sec:gerbeclass}
Two algebras occur in the calculation. One acts on a simple column from the left. The other is its endomorphism algebra. By \eqref{eq:index} their classes are opposite. To justify our prescription in \S\ref{sec:cyclic}, we must identify the first of these classes.

Let \(H/\Q\) be finite Galois. Kottwitz uses Tate's class \(\alpha_3\) in the global case and the local fundamental class in the local case \cite[\S10.1, p.~46]{Kot}. We write \(u_{L/F}\) for the local fundamental class of a finite Galois extension of local fields \(L/F\). We normalize its invariant to be \(1/[L:F]\) in \(\Q/\Z\) \cite[III, \S2, pp.~105--106]{Mil}. In the unramified case this is the arithmetic Frobenius calculation of Lemma~\ref{lem:signlocal}. 

Inverting the defining class while keeping the character labels fixed would negate \eqref{eq:inv}. A quaternion algebra cannot distinguish the conventions, since its class has order at most two. The sign here is independent of variance in Honda--Tate theory.

Tate relates his global class \(\alpha_3\) to the local fundamental classes through an idelic class \(\alpha_2\). We write \(\mathbb A_H^\times\) for the group of ideles of \(H\), and \([x]\) for the basis element attached to a place \(x\). If \(Y_0\) denotes the group of degree-zero sums of places, then \(\alpha_3\) has coefficients in \(\Hom(Y_0,H^\times)\). For the calculation at a place \(w\), only one coefficient of such a sum will matter.

For the extension \(H/\Q\) put \(\Pi=\Gal(H/\Q)\), \(Y=\Z[V_H]\), \(Y_0=\Z[V_H]_0\). For \(w\mid v\) denote the decomposition group by \(\Pi_w\) and write \(\epsilon_w:Y\to\Z\) for the coefficient at \(w\). Put \(J_H=\mathbb A_H^\times\). Write \(i_x:H_x^\times\to J_H\) for insertion at \(x\) and \(p_x:J_H\to H_x^\times\) for projection. We use two defining properties of Tate's classes \cite[pp.~711--716]{Tat}, \cite[\S6.2, pp.~27--28]{Kot}.
\begin{enumerate}
\item The pullback of the idelic class \(\alpha_2\in H^2(\Pi,\Hom(Y,J_H))\) along \(Y_0\hookrightarrow Y\) equals the image of \(\alpha_3\) under the diagonal embedding \(H^\times\hookrightarrow J_H\).
\item For every \(x\mid t\), evaluation at \([x]\) after restriction to \(\Pi_x\) sends \(\alpha_2\) to \(i_{x,*}u_{H_x/\Q_t}\). This is the Shapiro prescription in \cite[Lemma~6.2 and (6.4)]{Kot}.
\end{enumerate}
\begin{lemma}[Projection to one completion]\label{lem:ideleprojection}
The image of Tate's class \(\alpha_3\) under restriction and completion is
\begin{equation}\label{eq:tateprojection}
      (\epsilon_w|_{Y_0})^* u_{H_w/\Q_v}
       \quad\text{in}\quad H^2(\Pi_w,\Hom(Y_0,H_w^\times)).
\end{equation}
Here the star means precomposition, under \(\Hom(\Z,H_w^\times)=H_w^\times\).
\end{lemma}
\begin{proof}

First work with all of \(Y\). To determine \(p_{w,*}\Res_{\Pi_w}\alpha_2\), decompose \(Y\) into permutation modules for the orbits of \(\Pi_w\). Choose a place \(x\) in one orbit, lying over \(t\), and put \(U=\Pi_w\cap\Pi_x\). The Shapiro component for this orbit in \(H^2(U,H_w^\times)\) is
\[
            (p_w i_x)_* \Res^{\Pi_x}_U u_{H_x/\Q_t}.
\]
Indeed restriction to \(U\) commutes with evaluation at \([x]\) and with projection to \(w\). For \(x\ne w\) this component vanishes because \(p_w i_x\) is trivial. For \(x=w\) it is the local fundamental class. These are precisely the components of \(\epsilon_w^*u_{H_w/\Q_v}\). 

The components determine the class even though there are infinitely many orbits. Indeed, \(\Hom\) takes the direct sum to a product, and the differential of the cochain complex acts coordinatewise. Restricting to \(Y_0\) now gives \eqref{eq:tateprojection} by the first property.
\end{proof}

Compare \cite[Lemma~7.1(2), (7.5)--(7.7)]{Kot}. The use of orbits in the proof is essential. A subgroup fixing a sum of places can permute its terms. Evaluation at an individual term then need not be equivariant for that subgroup.

In particular the field \(E_\lambda\) fixed by the stabilizer of a weight \(\lambda\) may be smaller than the field used to write its coefficients. We apply the lemma before we pass to the stabilizer.

\begin{proposition}[The class on a permutation lattice]\label{prop:fundamental}
For \(P\) as in Lemma~\ref{lem:perm}, the pushout of the Kottwitz gerbe to \(D_P\) has class \(\alpha_P\). For any \(\lambda\in P\) the class obtained by restricting to \(E=E_\lambda\) and evaluating at \(\lambda\) is \(\alpha_\lambda\) of \eqref{eq:inv}.
\end{proposition}

\begin{proof}
Choose a finite Galois \(H/\Q\) in \(\Qalg\) on which all the generators are represented. Thus \(E\subset H\). Enlarging \(H\) is permitted by \cite[\S8.4, Lemma~8.3, (8.17)]{Kot}. Write \(\lambda=\sum_x a_x[x]\). Restrict \(\alpha_3\) to \(\Gal(H/E)\) and evaluate at \(\lambda\). This gives a class in \(H^2(\Gal(H/E),H^\times)\).

To compute its localization at \(z\mid v\) of \(E\), choose \(w\mid z\) of \(H\) and \(y\) above \(w\). We must restrict to \(\Gal(H_w/E_z)\) and extend coefficients to \(H_w^\times\). Since \(\lambda\) is fixed by \(\Gal(H/E)\), we can evaluate after these operations. Lemma~\ref{lem:ideleprojection} gives
\[
              a_w\,\Res^{\Pi_w}_{\Gal(H_w/E_z)}u_{H_w/\Q_v}.
\]
The class \(u_{H_w/\Q_v}\) restricts to \(u_{H_w/E_z}\), also when \(H_w/\Q_v\) is ramified \cite[III, \S2, (29), Lemma~2.7, pp.~105--106]{Mil}. The invariant is therefore
\[
      \frac{a_w}{[H_w:E_z]}=[E_z:\Q_v]\frac{a_w}{[H_w:\Q_v]}
             =[E_z:\Q_v]\lambda(y)\pmod{\Z}.
\]
The same calculation uses the nonzero class of invariant \(1/2\) for \(\C/\R\) and zero for the trivial extension. 

Injectivity in \eqref{eq:ABHN} proves the assertion over \(E\). For the permutation basis, restriction followed by evaluation at each orbit representative is the Shapiro isomorphism \eqref{eq:shapiro}. These components determine the whole class on \(D_P\).
\end{proof}

In the function field case Iakovenko \cite[\S12.6, (12.18)--(12.20)]{Iak} computes the same coefficient divided by the local degree. Here restriction to the stabilizer field contributes the factor \([E_z:\Q_v]\) in \eqref{eq:inv}. The side of the action matters. Iakovenko \cite[Proposition~12.1 and \S12.7]{Iak} expresses the local class in terms of endomorphisms. With the convention below the invariant in \eqref{eq:inv} belongs to the algebra acting on the left. Its commutant has the opposite class.

The last step of the proof also explains our insistence on a permutation basis. For a general sublattice there may be several classes with the same localizations (\S\ref{sec:biquad}).

\subsubsection*{The crossed-product convention}
Identify the characters of the band by \eqref{eq:X}. For an invariant character \(x\) and a left inhomogeneous cocycle \(c\), let \(e_g\) denote the basis elements of the crossed product and \(a\) an element of the coefficient field. Our convention is
\[
            (x\smile c)(g,h)=c(g,h)(x),\qquad
            e_g e_h=(x\smile c)(g,h)e_{gh},\quad e_g a=g(a)e_g .
\]
Thus we evaluate at \(x\) and use the left crossed product. Inverting either the character or the class changes the sign. We check the convention on a class of order three in \S\ref{sec:cubic}.

\subsubsection*{One cocycle for all the lattices}
A calculation with the class suffices for the division algebras. For the operators we need representatives that agree on restriction. Let \(P_j\) be an increasing sequence as in Theorem~\ref{th:matrices}, write \(D_j=D_{P_j}\) and put \(\Gamma=\Gal(\Qalg/\Q)\). We seek a cocycle \(a(g,h)\) in \(D_X(\Qalg)\) representing the gerbe. Here \(g,h\in\Gamma\). We require \(a(1,g)=a(g,1)=1\) and continuity on each \(P_j\) with discrete coefficients.

Suppose we have chosen the representative at stage \(j\). Choose any representative at stage \(j+1\). Its restriction differs from the prescribed one by a coboundary. The map \(D_{j+1}(\Qalg)\to D_j(\Qalg)\) is surjective since \(\Qalg^\times\) is divisible. We can therefore lift a correcting cochain. Its finite image allows us to choose the lift locally constant and normalized. Multiplying the new representative by the corresponding coboundary gives equality on \(P_j\).

Now compare two such systems representing the same finite classes. Suppose we have fixed a cochain comparing them at stage \(j\). The restriction of any comparing cochain at \(j+1\) differs from this one by a \(1\)-cocycle in \(D_j(\Qalg)\). It is a coboundary by \eqref{eq:shapiro}. Lift the point giving this coboundary to \(D_{j+1}(\Qalg)\) and correct the upper cochain. Induction gives a comparison of the two systems.

Thus the possible obstruction in \(\varprojlim^1 H^1(\Q,D_j)\) vanishes, cf.~\cite[\S3.8, p.~23]{KT} and \cite[(10.4)--(10.5)]{Thesis}. For tensor isomorphisms between two comparisons the obstruction lies one degree lower, in \(\varprojlim^1 H^0\) (\S\ref{sec:coherence}).

\subsubsection*{The representation law}
Fix such a cocycle. An object \(W\) of \(\I\) is a finite-dimensional \(\Qalg\)-space with a decomposition \(W=\bigoplus_{\lambda\in X}W_\lambda\). Write \(\rho\) for the weight action, so that \(d\in D_X(\Qalg)\) acts on \(W_\lambda\) by the scalar \(d(\lambda)\). 

For \(g\in\Gamma\) let \(R_g\) be a semilinear lift, meaning that \(R_g(xw)=g(x)R_g(w)\) for \(x\in \Qalg\). The lifts vary continuously with the discrete topology on \(W\). Applying \(R_h\) and then \(R_g\) puts a vector of weight \(\lambda\) in weight \(gh\lambda\). It is at this final weight that we evaluate the cocycle. We have
\begin{equation}\label{eq:descent}
 R_gW_\lambda=W_{g\lambda},\qquad
 R_g R_h w=a(g,h)(gh\lambda)\,R_{gh}w\quad(w\in W_\lambda).
\end{equation}
Maps preserve degrees and commute with the lifts. The tensor product adds degrees and has the usual symmetry. This is Iakovenko's description after splitting the band and choosing a section of the extension \cite[\S\S4.3, 5.3]{Iak}. His fully faithful transition functors and passage to the direct limit \cite[(5.7)--(5.8), Proposition~5.2]{Iak} underlie the comparison below. We compute their effect on the cyclic operators in \S\ref{sec:cycl}.

Each finite diagram is defined over a finite Galois extension. Indeed there are finitely many weights and entries, and the maps of \(g\) given by the images of a basis are locally constant. On graded endomorphisms the scalar in \eqref{eq:descent} cancels. Conjugation by the lifts is therefore an ordinary action. Averaging a graded projection onto a subobject gives an equivariant projection. This proves semisimplicity.

Changing the section means multiplying the lifts by a family of torus elements, a cochain \(g\mapsto d_g\). Its coboundary is \(\delta d(g,h)=d_g g(d_h)d_{gh}^{-1}\). Replacing \(R_g\) by \(\rho(d_g)R_g\) replaces \(a\) by \((\delta d)a\). On \(W_\lambda\) the extra scalar is \(d_g(g\lambda)\), since the correction acts after \(R_g\).

\subsection{The equivalence by Galois descent}\label{sec:recover}
Fix a stage \(P\) and a cyclic presentation \(K,\sigma,u\) of degree \(n\). By Proposition~\ref{prop:fundamental}, \(a|_P\) represents the same class as the carry cocycle \(c_u\) of \eqref{eq:carry}. Choose a continuous normalized cochain \(d_g\in D_P(\Qalg)\) such that \((\delta d)a|_P=c_u\). For \(W\in\I(P)\) set \(S_g=\rho(d_g)R_g\). The new lifts have a useful property. Whenever one argument of \(c_u\) belongs to \(\Gamma_K=\Gal(\Qalg/K)\), its exponent is zero and there is no carry.

\proofstep{From the lifts to one operator}Suppose \(n=[K:\Q]\ge2\). The restriction of \(S\) to \(\Gamma_K\) is now an ordinary descent datum. For \(h\in\Gamma_K\) we have \(S_gS_h=S_{gh}=S_{ghg^{-1}}S_g\). Thus \(S_g\) preserves the space fixed by \(\Gamma_K\), and its restriction depends only on \(g|_K\). Consequently
\[
        V=W^{S(\Gamma_K)},\qquad
        F=S_g|_V\quad(g|_K=\sigma)
\]
are well defined. By continuity, an open normal subgroup of \(\Gamma_K\) fixes a basis of \(W\). Applying finite Galois descent \cite[Tag 0CDQ]{Stacks} over its fixed field and extending scalars gives \(\Qalg\otimes_K V=W\). In \(n\) successive applications of a lift of \(\sigma\), the exponents \(1,\ldots,n-1\) give no carry until the last multiplication. The remaining lift belongs to \(\Gamma_K\) and fixes \(V\). Hence \(1\otimes F^n=\rho(u)\).

For the split case \(K=\Q\) use instead
\begin{equation}\label{eq:splitrecovery}
                  V=W^{S(\Gamma)},\qquad F=\rho(u)|_V .
\end{equation}
The point \(u\) is rational, so \(\rho(u)\) descends. There is no carry for the trivial group. Taking its identity lift would lose the eigenvalues. For instance, if \(\delta_p=1_p-1_\infty\) for a prime \(p\) and \(L_p\) denotes the line of weight \(\delta_p\), we may have \(u_{\delta_2}=2\) on \(L_2\). We also use \eqref{eq:splitrecovery} on passing to a degree-one presentation.

\proofstep{From one operator to the lifts}Conversely, let \((V,F)\) be as in Theorem~\ref{th:matrices}. Put \(W=\Qalg\otimes_K V\). Read the weights from \(F^n\), use powers of \(F\) for the cyclic action and undo the cochain correction. With the exponents \(i(g)\) of \eqref{eq:carry} the formulas are
\begin{equation}\label{eq:recovery}
 \begin{split}
 W_\lambda&=\ker(1\otimes F^n-u_\lambda),\\
 S_g(x\otimes v)&=g(x)\otimes F^{i(g)}v,\qquad
 R_g=\rho(d_g)^{-1} S_g .
 \end{split}
\end{equation}
Semisimplicity and Lemma~\ref{lem:sep} give the grading. The formula for \(S_g\) is balanced over \(K\) since \(g|_K=\sigma^{i(g)}\). The linear operator \(F^n\) commutes with \(F\), and \(g(u_\lambda)=u_{g\lambda}\). Hence \(S_g W_\lambda=W_{g\lambda}\).

The exponent of \(F\) in \(S_g S_h\) is \(i(g)+i(h)\). Subtracting \(i(gh)\) leaves either zero or \(n\). In the second case the extra \(F^n\) acts by \(u_{gh\lambda}\) on the final eigenspace. This is precisely \eqref{eq:carry}. Undoing the correction gives \eqref{eq:descent} for \(R_g\).

Galois descent identifies the extension of the fixed space with the original \(W\). In the other direction the fixed vectors in \(\Qalg\otimes_K V\) identify with \(V\), and the rule for \(F\) recovers its original value. Every \(K\)-linear intertwiner preserves the eigenspaces after extension, so it commutes with the corrections. Conversely a graded map commuting with the lifts descends to an intertwiner. This proves the equivalence on maps.

On a tensor product the \(u_\nu\)-eigenspace is the sum of the tensor products with \(\lambda+\mu=\nu\), since \(u\) is an injective homomorphism. The factors \(d_g\) act by characters, so their values multiply under this addition. The usual scalar-extension constraints therefore give a symmetric tensor equivalence.

\proofstep{Changing the field or the lattice}Write \(r:D_{j+1}\to D_j\) for restriction and \(c_j,c_{j+1}\) for the carry cocycles \eqref{eq:carry}. The cyclic fields need not be nested. Write both cocycles over a common Galois extension. We want to transfer the old operator while preserving the original weights.

A cochain \(b\) satisfying \((\delta b)c_j=r c_{j+1}\) does exactly this. Recover the old lifts \(S_g\), replace them by \(\rho(b_g)S_g\) and take fixed vectors for the new field. Recover the operator by the rule for its degree. On the old support the inverse uses \(b^{-1}\). Any two choices are tensor isomorphic by \eqref{eq:shapiro}.

If \(d_j\) denotes the correcting cochain at stage \(j\), one can take \(b=r(d_{j+1})d_j^{-1}\). We can also compute \(b\) from the two finite presentations alone. Choose a finite Galois field \(M\) containing both fields and the splitting data. Inflation on \(H^2\) is injective by \(H^1(M,D_j)=0\). Thus the equation has a solution on \(\Gal(M/\Q)\) with entries in \(D_j(M)\).

Enumerate these finite tuples and verify the equality on pairs of group elements. Apply the correction at the target eigenvalue, and take invariants under \(\Gal(M/K')\) by rational linear equations, where \(K'\) is the new cyclic field. In particular this change of presentation carries all intertwiners to intertwiners. The equations for the cochain concern the two presentations and are independent of the object.

\proofstep{Passage to the union}The comparisons along consecutive inclusions give a symmetric tensor equivalence
\begin{equation}\label{eq:main}
                     \colim_j\cM_{P_j}\ \simeq\ \I
\end{equation}
along our sequence. To see the compatibility, first take the transition cochains \(r(d_{j+1})d_j^{-1}\). For any other choices the vanishing of \(H^1(\Q,D_j)\) gives a tensor isomorphism at each adjacent pair. Compose these isomorphisms along the sequence. No compatibility for an infinite choice of cyclic fields is needed.

Every object has finite support, so belongs to one stage. This proves essential surjectivity. We check full faithfulness at any common stage. The zero object and the tensor unit are included throughout.

\subsection{The local comparison}\label{sec:local}
Fix a geometric place \(y_v\) above each place \(v\) of \(\Q\), with a corresponding embedding \(\iota_v:\Qalg\hookrightarrow\overline{\Q}_v\). Denote Kottwitz's localization by \(\cL_v\). We use its map on bands from \cite[\S7]{Kot} and \cite[\S\S7--8]{Iak}. For the local categories compare \cite[Construction~9.3, p.~23]{Sch}.

Localization evaluates the weights. To realize it on the matrices, we compare the restriction of the global factor set with the local fundamental class. This comparison also specifies the image of every map.

\proofstep{The local coefficients}
At a finite prime write \(l_p=\unr=W(\overline{\F}_p)[1/p]\) where \(W\) denotes Witt vectors, and let \(\vphi_p\) lift \(x\mapsto x^p\). At infinity take \(l_\infty=\C\) with complex conjugation \(\vphi_\infty\). 

Write \(\omega_v\) for the underlying \(l_v\)-space of \(\cL_v\) and \(\Phi_v\) for its \(\vphi_v\)-semilinear operator. At infinity \(\Phi_\infty\) is the conjugate-linear operator \(J\) of \S\ref{sec:cyclic}. We retain the integer grading, with \(\Phi_\infty^2=(-1)^m\) in grade \(m\). We use the ordinary tensor symmetry.

\proofstep{The local class}On \(P=P_j\) put \(s_\lambda=\lambda(y_v)\). At a finite prime take an unramified extension \(L/\Q_p\) of degree \(N\ge2\) clearing the denominators of the \(s_\lambda\). At infinity set \(L=\C\), \(N=2\). The characters
\[
 u_v(\lambda)=
 \begin{cases}
          p^{N s_\lambda}&v=p,\\
          (-1)^{2s_\lambda}&v=\infty
 \end{cases}
\]
are points of \(D_P(\Q_v)\), since \(s_\lambda\) is constant on local Galois orbits. Form the cocycle \(c_v\) as in \eqref{eq:carry}, using \(L/\Q_v,\vphi_v|_L,u_v\). Its class is the restriction of \(\alpha_P\).

At a finite prime the \(N\)-th power of a lift of Frobenius represents the class of a uniformizer modulo norms \cite[Proposition~7.1]{Iak}. Take the representative \(p\). For arithmetic Frobenius \(\phi\) and \(Fa=\phi(a)F\), the invariant of \((L/\Q_p,\phi,p)\) is \(1/N\) by Lemma~\ref{lem:signlocal}. Raising to \(N s_\lambda\) gives the invariant \(s_\lambda\) modulo \(\Z\). Restriction to the completion of the stabilizer field multiplies this by the local degree, giving \eqref{eq:inv}. This holds even when that completion meets \(L\) nontrivially.

At a real place the sign gives the invariant \(s_\lambda\bmod\Z\), and at a complex place the class is zero. Applying local Shapiro proves the claim.

Here too the endomorphism algebra has the opposite class, as in Lemma~\ref{lem:signlocal}.

\proofstep{The local operator}It remains to pass from the global column to a vector space over \(L\). The field \(K\) of the matrix need not embed in \(L\), as in the ramified case of Appendix~\ref{sec:rankfourdetail}. Use \(\iota_v|_K\) for the scalar extension of \(V\). Thus we use the factor \(K_{y_v|_K}\) of \(K\otimes_\Q\Q_v\). For \(g\) in the local Galois group define \(0\le i_v(g)<n\) by
\[
           g\iota_v|_K=\iota_v\sigma^{i_v(g)}|_K .
\]
Only the decomposition subgroup of \(K\) occurs. Restrict \(c_u\) using this same embedding and these exponents. Since the classes agree, we can choose a continuous normalized cochain \(t\) with \((\delta t)c_u|_v=c_v\).

Take a finite Galois extension \(M_v/\Q_v\) containing \(L\), \(\iota_v(HK)\) and the coordinates of \(t\), large enough that \(t\) factors through \(\Gal(M_v/\Q_v)\).

On \(M_v\otimes_{K,\iota_v}V\) use \(S_g(x\otimes w)=g(x)\otimes F^{i_v(g)}w\), as in \eqref{eq:recovery}. Form
\[
 A_g=\rho(t_g)S_g,\qquad
 V_v=(M_v\otimes_{K,\iota_v} V)^{A(\Gal(M_v/L))}.
\]
If one argument lies in \(\Gal(M_v/L)\), then \(c_v\) has value one. The same fixed-vector argument as in the global proof shows that \(V_v\) is a form over \(L\). Any lift of \(\vphi_v|_L\) induces the same semilinear operator on \(V_v\). Extend to \(l_v\) using \(\vphi_v\) on scalars.

At \(p\) the \(N\)-th power on the finite model is \(p^{Ns_\lambda}\) on the sum with value \(s_\lambda\). At infinity that sum has grade \(2s_\lambda\). Since the same character-valued correction works on all degrees, we have a tensor functor. The construction permits ramification of \(K\) at \(p\).

\proofstep{Comparison with Kottwitz's functor}The map on bands of the local gerbe is dual to evaluation at \(y_v\). By the calculation above, its pushout has class represented by \(c_v\). Two lifts with this band map differ by a \(D_P\)-valued \(1\)-cocycle. The group \(H^1(\Q_v,D_P)\) vanishes by \eqref{eq:shapiro}. It follows that the functor just constructed is tensor isomorphic to \(\cL_v\) on \(\I(P)\). In particular the comparison holds for every admissible choice of \(N\). This proves Theorem~\ref{th:matrices} over \(\Q\).

We shall give a second calculation of this comparison in \S\ref{sec:tablelocal}. It uses only simple modules over local algebras and avoids finding \(t\). The problem of making the comparisons compatible on the entire category is taken up in \S\ref{sec:coherence}.

\subsection{Cyclic presentations over a number field}\label{sec:numberfields}

We prove Theorem~\ref{th:matrices} and \eqref{eq:overview} for an arbitrary number field \(L\). The two points that involve the base are the normalization of a weight and the choice of conductor. A prime conductor which works over \(\Q\) can fail over \(L\).

\subsubsection*{Weights and the Brauer class}
Fix an embedding \(L\hookrightarrow\Qalg\), take \(\Lalg=\Qalg\) and put \(\Gamma_L=\Gal(\Lalg/L)\). For a finite Galois extension \(H/L\), write \(V_H\) for its places, \(h=[H:L]\) and \(d_w=[H_w:L_v]\) for \(w\mid v\). The character group of the Kottwitz band is
\[
 X_L=\colim_{H/L}\Z[V_H]_0,\qquad
           \lambda(y)=a_w/d_w\quad(y\mid w)
\]
for a column \((a_w)\) of sum zero. The transition is \eqref{eq:X}. Thus the mass is \(\sum_v\sum_{w\mid v}d_w\lambda(y_w)/h\). Above a real place the values lie in \(\tfrac12\Z\), and above a complex place in \(\Z\).

Conversely these conditions, together with vanishing mass, finite support over \(L\) and factorization through a finite level, suffice. At each finite \(v\) in the support choose \(\pi_v\in L\) of valuation one. If \(N\) clears the finite denominators, adjoining the \(\pi_v^{1/N}\) and \(i\) to a field of definition and taking a Galois closure makes every \(d_w\lambda(y_w)\) integral. This is the proof of \S\ref{sec:cyclic}, now using Eisenstein over \(L_v\).

For a basis weight \(b\) let \(E_b\) be the fixed field of its stabilizer in \(\Gamma_L\). Write \(\alpha_b\) for the class of the algebra acting on a simple column. The required condition on \(K,\sigma,u_b\) is
\begin{equation}\label{eq:baseinv}
 \inv_z(E_bK/E_b,\sigma,u_b)
     =\inv_z\alpha_b=[E_{b,z}:L_v]\,b(y_z)\pmod{\Z},
              \qquad y_z\mid z\mid v .
\end{equation}
Indeed, Tate's two identities used in Lemma~\ref{lem:ideleprojection} hold over any number field \cite[\S\S6.2, 7.1, 8.3, 10.1]{Kot}. Choose \(H\) representing \(b\). At \(w\mid z\) the fundamental class has invariant \(1/[H_w:L_v]\). Restriction to \(E_{b,z}\) multiplies the invariant by \([E_{b,z}:L_v]\), and evaluation multiplies it by \(a_w\). This proves the second equality. The endomorphism algebra again has the opposite class.

More generally, let \(\lambda\in P\) and let \(E_\lambda\) be the fixed field of its stabilizer. Restrict the class \(\alpha_P\) to \(E_\lambda\) and apply the character \(\lambda\) of \(D_P\), which is defined over this field. Denote the resulting Brauer class by \(\alpha_\lambda\). The calculation with the column representing \(\lambda\) gives
\begin{equation}\label{eq:evaluatedinv}
    \inv_z\alpha_\lambda=[E_{\lambda,z}:L_v]\,\lambda(y_z)
                           \pmod{\Z},\qquad y_z\mid z\mid v .
\end{equation}
This calculation uses only invariance under the stabilizer. It applies even when \(\lambda\) is not part of a permutation basis. In particular any cocycle representing \(\alpha_P\) gives the same invariants after restriction and evaluation.

Iakovenko's reduction to disjointness and local degrees already starts over a number field \cite[\S13.1]{Iak}. For the permutation torus it suffices to split each basis class over its centre. To impose the required degrees at several places above one rational prime we include the residue degrees in the common multiple.

\begin{proposition}[A common splitting field]\label{prop:basefield}
For any permutation lattice \(P\subset X_L\) and any finite Galois field \(H/L\) of its basis action, one can take \(K=L(\zeta_\ell)\) linearly disjoint from \(H\) over \(L\), with \(\ell\) prime. All the classes \(\alpha_b\) split over \(E_bK\).
\end{proposition}
\begin{proof}
Let \(m\) clear the denominators at the finite places in the support of the basis. For \(v\mid p\) let \(\kappa(v)\) be the residue field and \(f_v=[\kappa(v):\F_p]\). Write \(\ord_\ell(p)\) for the multiplicative order of \(p\) modulo \(\ell\). Choose a common multiple \(m'\) of the integers \(m f_v\) on this support. By Lemma~\ref{lem:cyclotomic} we may require \(m'\mid\ord_\ell(p)\) for every underlying prime \(p\). Avoid these primes, \(2\) and the ramified primes of the normal closure of \(H/\Q\). Total ramification at \(\ell\) gives \(H\cap\Q(\zeta_\ell)=\Q\). Thus \(K/L\) is cyclic of degree \(\ell-1\) and \(K\cap H=L\).

At \(v\mid p\) in the support the local degree of \(K/L\) is the order of the residue Frobenius on the roots of unity. It equals
\[
            \ord_\ell(p^{f_v})=
            \frac{\ord_\ell(p)}{\gcd(\ord_\ell(p),f_v)} .
\]
This is divisible by \(m\), as is the degree of every completion of \(E_bK\) above \(L_v\). The restricted invariant in \eqref{eq:baseinv} vanishes. The infinite places of \(K\) are complex. Applying \eqref{eq:ABHN} over \(E_bK\) finishes the proof.
\end{proof}

The factor \(f_v\) matters. In \(L=\Q(\sqrt5)\) the prime \(2\) is inert. Although \(2\) has order two modulo \(3\), the residue cardinality \(4\) has order one. Adjoining \(\zeta_3\) therefore leaves a local invariant \(1/2\) at \(v\mid2\) unchanged.

\subsubsection*{Proof of Theorem~\ref{th:matrices} over \(L\)}
For a finite set of weights choose \(H\) on which all are integral columns. In \eqref{eq:perm} take a single auxiliary place \(q\) of \(L\) split completely in \(H\), outside their support. The basis vectors \(1_w/d_w-1_q/h\) have mass zero. The coefficient calculation of Lemma~\ref{lem:perm} gives a permutation lattice containing the weights. This also constructs a cofinal sequence by retaining a basis at each enlargement.

The torus \(D_P=\prod_{[b]}\Res_{E_b/L}\Gm\) has trivial \(H^1\) over every extension of \(L\). By Proposition~\ref{prop:basefield} the class in \(H^2(L,D_P)\) restricts to zero over \(K\). Inflation-restriction and cyclic cohomology give a representative \(u\in D_P(L)\) modulo norms. To make \(u\) injective, choose one finite place of \(L\) per basis orbit, split completely in \(HK\), and prescribe valuations as in Lemma~\ref{lem:sep}. The resulting norm changes preserve \eqref{eq:baseinv}.

Now the action \eqref{eq:recovery} on \(\Lalg\otimes_K V\) has exactly the required class. The inverse takes fixed vectors under \(\Gal(\Lalg/K)\) after the cochain correction. The proof on maps and tensor products uses only Galois descent over \(L\). The vanishing of \(H^1\) above identifies each change of stage with the one from the gerbe, giving \eqref{eq:overview} as in \eqref{eq:main}.

For localization choose a geometric place above \(v\) and put \(s=\lambda(y_v)\). At finite \(v\) use the completed maximal unramified extension of \(L_v\) and the lift of \(x\mapsto x^{\#\kappa(v)}\). Replace \(p^a\) in \eqref{eq:localcomp} by \(\pi_v^a\), and \(p^{Ns}\) in \S\ref{sec:local} by \(\pi_v^{Ns}\) \cite[Theorem~7.1 and Proposition~7.1]{Iak}. The invariant of the acting algebra is \(s\bmod\Z\). At real places retain \(J\) and grade \(2s\) \cite[Theorem~8.1]{Iak}. At a complex place use an ordinary complex vector space of grade \(s\). The local Galois group and the twisting class there are trivial.

The invariant formula \eqref{eq:baseinv} identifies the local factor set with the restriction of the global one just as in \S\ref{sec:local}. Since \(H^1(L_v,D_P)=0\), the functor on each stage is tensor isomorphic to localization. The comparison also respects maps, which descend by the same cochain on the source and the target. This completes the proof of Theorem~\ref{th:matrices}.\qed

\subsubsection*{Extension of the coefficient field}
There is a second description of the passage from \(\Q\) to \(L\). An \(L\)-action on a rational isocrystal singles out a summand for each embedding of \(L\). The normalization of its weights changes by a local degree.

\begin{proposition}[Extension of coefficients]\label{prop:coefficients}
There is an \(L\)-linear symmetric tensor equivalence
\[
  \operatorname{Isoc}_L \simeq L\text{-}\operatorname{Mod}(\I),
\]
where the right side consists of objects of \(\I\) with a unital \(L\)-action, with tensor product over \(L\). For \(y\mid v\mid v_0\) over \(L\) and \(\Q\), the weights on the summand for the chosen embedding \(L\subset \Lalg\) correspond by
\begin{equation}\label{eq:baseweight}
          \lambda_L(y)=[L_v:\Q_{v_0}]\,\lambda_\Q(y).
\end{equation}
\end{proposition}
\begin{proof}
Compute both character groups using fields \(H\) Galois over \(\Q\) containing \(L\). These fields are cofinal in both systems. The same integral columns have the same transition maps. Their denominators are \([H_w:\Q_{v_0}]\) and \([H_w:L_v]\), respectively, which proves \eqref{eq:baseweight}. In particular \(X_L\) is the restriction of \(X\) to \(\Gamma_L\). Dividing the sum of the common column by \([H:L]\) in place of \([H:\Q]\) multiplies the mass by \([L:\Q]\). At a complex place above infinity the factor two in \eqref{eq:baseweight} turns the half-integral value into the integral complex grade.

To compare the factor sets take a cofinal increasing sequence of rational permutation lattices \(P_j\). Write \(D_{j,L}\) for the corresponding tori after extension of scalars to \(L\). A permutation basis over \(\Q\) is still a permutation basis over \(L\), possibly with more orbits. Take any representative \(b\) of an orbit over \(L\). If its field over \(\Q\) is \(E_b\), its field over \(L\) is \(E'=E_bL\). For \(z'\) over \(z\) in these two fields and \(y\mid z'\), we have
\[
 [E'_{z'}:L_v]\,b_L(y)
   =[E'_{z'}:E_{b,z}]\,[E_{b,z}:\Q_{v_0}]\,b_\Q(y).
\]
Thus \eqref{eq:baseinv} is precisely restriction of the rational class on each orbit. Here one restricts the rational cocycle to the stabilizer of \(b\) and evaluates at \(b\), then restricts further to \(\Gal(\Lalg/E')\). By Shapiro's lemma and \eqref{eq:ABHN} the classes agree on each lattice. The tori \(D_{j,L}\) are still products of restrictions of scalars of \(\Gm\), so \(H^1(L,D_{j,L})=0\). Since \(\Lalg^\times\) is divisible, \(D_{j+1}(\Lalg)\to D_j(\Lalg)\) is surjective. Thus we can choose compatible comparing cochains as in \S\ref{sec:gerbeclass}.

Use this comparison to write \(\operatorname{Isoc}_L\) with the restricted factor set. The idempotents of \(L\otimes_\Q \Lalg\) split an object with \(L\)-action over \(\Lalg\). The Galois lifts permute the summands transitively. Keeping the summand for \(L\subset \Lalg\) therefore gives an object with the restricted descent. It preserves tensor products since tensoring over \(L\) pairs exactly the summands with matching embeddings. The relative tensor unit \(L\otimes_\Q\mathbf 1\) goes to the unit.

A map commuting with \(L\) is determined by its component on this summand. Conversely, translate any map there by the Galois lifts. The result is independent of the translating element with prescribed effect on \(L\). Indeed the map intertwines the \(\Gamma_L\)-lifts and the scalar defects cancel on each weight. This proves full faithfulness.

Every simple over \(L\) is a summand of an object obtained this way. For one of its weights choose the corresponding rational weight by \eqref{eq:baseweight} and the rational simple \(S\) containing it. The chosen summand of \(L\otimes_\Q S\) contains this weight. By the orbit classification only one simple isomorphism class over \(L\) contains it. Semisimplicity therefore gives the desired summand. Full faithfulness lifts the projector, which splits in the category with \(L\)-action. This proves essential surjectivity.
\end{proof}

The comparison of factor sets involves a choice. Forgetting the \(L\)-action multiplies rank by \([L:\Q]\) and does not preserve the tensor unit unless \(L=\Q\).

This completes the proof of Theorem~\ref{th:matrices} and \eqref{eq:overview} for number fields. In \S\S\ref{sec:four}--\ref{sec:tables} we work over \(\Q\) to describe maps between tensor products and their localizations. We return to general \(L\) in \S\ref{sec:cycl} for cyclotomic descent.

\section{Tensor products and the sign of the Brauer class}\label{sec:four}

Theorem~\ref{th:matrices} identifies a tensor product from its operator. To transport maps without solving a cochain equation, we need to know which operations generate the endomorphisms of a tensor product. A tensor square already shows why the separate algebra actions do not suffice. A second example fixes the sign convention for those actions.

\subsection{The transposition in a tensor square}
Let \(H=\Q(i)\). The primes \(5\) and \(17\) split in \(H\). Write \(w_\pm=(2\pm i)\) for the places over \(5\). We take the lattice with basis \(b_+,b_-\) and the cyclic field \(K\) with generator \(\sigma\) given by
\[
 b_\pm=1_{w_\pm}-\tfrac12 1_{17},\qquad
 K=\Q(\sqrt{-3}),\qquad \sigma(\sqrt{-3})=-\sqrt{-3}.
\]
The indicator \(1_{w_\pm}\) selects one place over \(5\), whereas \(1_{17}\) includes both places over \(17\). Thus each weight has mass \(1/2-1/2=0\). Conjugation interchanges the two weights, so the stabilizer field of each is \(H\).

We first find the class for the two weights. The cyclic algebra over \(\Q\) with field \(K\) and parameter \(17\) is nonsplit at \(17\), since \(17\) is inert in \(K\) and has odd valuation. Away from \(3,17\) it splits by the unit norm test and the positive sign at infinity. Reciprocity gives invariant \(1/2\) at \(3\).

On extending to \(H\), the local degree at \(3\) is two, so this invariant vanishes. The two places over \(17\) each retain invariant \(1/2\). At the places over \(5\) both weights have integral values, invisible in \(\Q/\Z\). This gives exactly the class required for either basis weight.

Thus \(u_+=u_-=17\) passes every Brauer test. But the nonzero weight \(b_+-b_-\) would then have the same eigenvalue as the zero weight.

The norm from \(HK\) to \(H\) of \(2\pm i\) is \((2\pm i)^2\). We may therefore replace the two parameters by
\[
             u_\pm=17(2\pm i)^2=51\pm68i .
\]
The two valuations at \(w_+,w_-\) of \(u_+^a u_-^b\) are \(2a,2b\). Thus the eigenvalues separate the weights precisely at the places where the Brauer class had lost the distinction.

The simple object \(V=S_{b_+}\) has character \(2e^{b_+}+2e^{b_-}\). Its two conjugate weights have index two. Their doubles and their sum have index one. Let \(L_\nu\) denote the line of weight \(\nu=b_++b_-\). Multiplying characters gives
\[
             V^{\otimes2}\simeq S_{2b_+}^{\oplus4}\oplus L_\nu^{\oplus8}.
\]
The first summand accounts for the two doubled weights. Both orders of the mixed weight contribute to the second. In particular
\[
  \dim_\Q\End(S_{b_+})=8,\qquad
  \dim_\Q\End(S_{b_+}^{\otimes2})=4^2\cdot 2+8^2=96 .
\]
Endomorphisms acting in the two factors separately span only \(8^2=64\) dimensions. Over a splitting field they preserve the two orders of the opposite embeddings. Both give the weight \(b_++b_-\). The transposition interchanges the two four-dimensional spaces, supplying, together with the separate actions, the missing \(2\cdot4^2=32\) dimensions.

Appendix~\ref{sec:rankfourdetail} gives the matrix over \(K\), the projectors and the local operators. In particular \(K\) ramifies at \(3\). There one must first descend the column before extending scalars to the completed maximal unramified field.

\subsection{The sign in degree three}\label{sec:cubic}
All nonzero Brauer classes in the preceding calculation have order two, so they cannot distinguish the acting algebra from its opposite. We finish with a separate calculation that distinguishes them.

Take \(K=\Q(\zeta_7)^+\), the real cubic subfield, and let \(\sigma=\mathrm{Frob}_2\) be arithmetic Frobenius at \(2\). Here \(\mathrm{Frob}_5=\mathrm{Frob}_2\) since \(5\equiv-2\bmod7\). For the weight \((1_2-1_5)/3\) take
\[
         F=\begin{pmatrix}0&0&2/5\\1&0&0\\0&1&0\end{pmatrix}\sigma .
\]
With arithmetic Frobenius the invariants of the cyclic algebra at \(2,5\) are \(1/3,-1/3\) by the valuation calculation in Lemma~\ref{lem:signlocal}. At \(7\) the parameter is a cube already over \(\Q_7\), since \(2/5\equiv-1\bmod7\) and the derivative of \(T^3-2/5\) at \(-1\) is \(3\). In fact \(5\cdot300^3\equiv2\bmod343\). The other local invariants vanish.

We can read the sign of the commutant directly. For right multiplication \(R_x\) on the regular left module,
\[
            R_F R_a=R_{aF}=R_{\sigma^{-1}(a)}R_F,\qquad a\in K.
\]
Thus the commutant uses \(\sigma^{-1}\), with the same cube \(2/5\). Its invariants are \(-1/3,1/3\).

Multiplying \(F\) locally by \(\sqrt[3]{5}\in\Q_2\) and \(\sqrt[3]{1/2}\in\Q_5\), respectively, gives cubes \(2\) and \(1/5\) on the finite models. Simple-root lifting gives both cube roots. The slopes away from \(2,5\) and the real grade vanish.

\subsubsection*{The idelic calculation}
We recover the parameter directly from the Tate class, with the conventions of \S\ref{sec:gerbeclass}. Write \(H=K\), let \(w_2,w_5\) be its unique places above \(2,5\), and set \(x=[w_2]-[w_5]\). This is the weight \((1_2-1_5)/3\) in \eqref{eq:X}. Since \(5\equiv-2\bmod 7\), the two Frobenius elements coincide in \((\Z/7)^\times/\{\pm1\}\). Their common value \(\sigma\) has order three. Both decomposition groups are the entire group.

Use the defining compatible triple of Tate classes \cite[\S6.2, (6.3)--(6.4), Lemmas~6.2--6.3]{Kot}. Evaluation of \(\alpha_2\) at \([w_p]\), \(p=2,5\), is \(i_{w_p,*}u_{H_{w_p}/\Q_p}\), since restriction to this decomposition group is the identity. Compatibility on the augmentation kernel says that the image of \(\alpha_3(x)\) under the diagonal map from \(H^\times\) to the ideles is \(\alpha_2([w_2])-\alpha_2([w_5])\). The idele parameter, taken modulo norms, is therefore
\[
                        i_{w_2}(2)\,i_{w_5}(5)^{-1}.
\]
Indeed each local fundamental class has a uniformizer for its parameter. The ratio has valuations \(1,-1\) at \(2,5\), respectively. We claim that we may replace it by the diagonal element \(2/5\).

It suffices to divide the two ideles and produce local norms. At \(2\) and \(5\) the extra factors are units in unramified extensions. At \(7\) use the cube root just found. At every remaining finite place use the unramified unit norm, and infinity splits. The local preimages can be chosen to be units almost everywhere, so they give an idele. 

Put \(C=\Gal(H/\Q)\). The map
\[
   \Q^\times/\Nm_{H/\Q}H^\times=H^2(C,H^\times)
            \longrightarrow H^2(C,\mathbb A_H^\times)
\]
is injective by the Hasse norm theorem for the cyclic extension \(H/\Q\) \cite[VIII, Theorem~3.1, p.~234]{Mil}. Indeed a rational parameter in the kernel is a norm at every place. Thus \(\alpha_3(x)\) is the class of \((H/\Q,\sigma,2/5)\), of order three. Replacing the inclusion of the augmentation kernel by its negative would interchange the two invariants.

The class of order three will reappear in Corollary~\ref{cor:nococycle}. It obstructs describing the entire category by a single factor set over the cyclotomic field. For the finite tensor calculation the distinction between an algebra and its commutant tells us which algebra is to act on a generator. We now use these actions to transport the maps between tensor products.

\section{Transporting morphisms by tensor contractions}\label{sec:tables}

In the tensor square of \S\ref{sec:four}, transposition supplied precisely the maps missing from the two separate endomorphism algebras. This phenomenon is general. Once we allow duals, the endomorphism algebras of the simple generators, the symmetries and the duality maps suffice to recover every morphism.

This gives a second presentation of the category. Its purpose is to transport a diagram without identifying the cyclic fields or solving the cochain equation of \S\ref{sec:recover}. We keep the generators and their endomorphism algebras over the ground field. A change of cyclic presentation then amounts to realizing the same algebras on new generators.

For a split torus the tensor law is addition of degrees \cite[Example~9.29 and Remark~12.13]{AG}. The independence of the basis in Lemma~\ref{lem:perm} implies that in a tensor of weight zero each basis weight occurs as often as its negative. Pairing opposite factors by evaluation is called a \emph{contraction}. An integral relation among the generating weights would give a tensor of weight zero for which this argument fails.

Milne uses this argument for a torus in the proof of \cite[Lemma~3.8]{Lef} and then passes to exterior powers. Here the order of the factors matters. The division algebra actions give all elementary tensors on each pair of opposite weight spaces. We then descend the spaces of maps to the ground field.

\subsection{Tensor words and their direct summands}
Work first over \(\Q\). Fix a permutation basis of \(P\). For each representative \(b\) of a basis orbit, keep the centre \(E_b\), its labelled embeddings \(t:E_b\to \Qalg\), and a multiplication table for the division algebra \(\Delta_b\) of degree \(d_b\). For each embedding \(t\), choose a vector space \(V_{b,t}\) and a splitting
\[
  \Delta_b\otimes_{E_b,t}\Qalg=\End_{\Qalg}(V_{b,t}),\qquad
  \dim_{\Qalg} V_{b,t}=d_b .
\]
Give \(V_{b,t}\) weight \(tb\), where \(t\) acts by any extension to \(\Qalg\). The weight is independent of the extension because \(E_b\) is the stabilizer field of \(b\). Give the dual space weight \(-tb\). We call these individual factors \emph{letters}. Write \(V_b=\bigoplus_t V_{b,t}\) with the resulting grading. A finite normal extension suffices for the splittings and the grading.

Define \(\cT_P\) to be the additive idempotent completion of the following category. Its objects are tensor words in \(V_b,V_b^\vee\), the empty word being the unit \(\one\). To form a map between words we may permute factors, evaluate a pair, insert a coevaluation, or apply an element of \(\Delta_b\) on the corresponding factor. Take identities and close these maps under composition, tensor product and \(\Q\)-linear combination. Equality means ordinary matrix equality in the split spaces. On sums take matrices of maps.

Passing to the completion adjoins finite sums and images of idempotents. Thus a map from the image of \(e\) to the image of \(f\) is represented by \(fXe\), where \(X\) is a map between the ambient sums. Changing the splittings gives a tensor equivalence by Skolem--Noether \cite[Tag 074P]{Stacks}. This construction uses the embedding labels as well as the abstract algebras.

The following descent statement is the reason for retaining the centre labels. Write \(\Hom_{P\text{-}\mathrm{gr}}\) for the space of maps preserving the grading. Over the splitting field the endomorphisms of a letter span a matrix algebra. On spaces of maps the scalar ambiguity in splitting these algebras cancels.

\begin{proposition}[Descent of contractions]\label{prop:diagrams}
Suppose the letters \(tb\), over the chosen representatives and their distinct embeddings, form a \(\Z\)-basis of \(P\) permuted by \(\Gamma\). For sums of words \(U,V\) the natural map
\begin{equation}\label{eq:diaghom}
 \Qalg\otimes_\Q\Hom_{\cT_P}(U,V)
                  \longrightarrow \Hom_{P\text{-}\mathrm{gr}}(U,V)
\end{equation}
is an isomorphism. If objects \(S_b\) in a rational symmetric tensor category have this split graded realization with the indicated table actions and all graded Hom spaces after scalar extension, they generate a copy of \(\cT_P\) under sums, tensors, duals and summands.
\end{proposition}
\begin{proof}
By duality we can take \(U=\one\). In each summand of weight zero every geometric letter occurs as often as its dual, since the \(tb\) form a free basis. Pair their occurrences.

On a pair \(V_{b,t}\otimes V_{b,t}^\vee\), coevaluation gives the identity matrix. The algebra \(\Qalg\otimes_\Q\Delta_b\) contains the projectors onto the embeddings and all matrix units in each factor. Project onto \(t\) and act on the first factor by a matrix unit. This produces the corresponding pure basis tensor. Tensor products and permutations give every basis tensor of weight zero. This proves surjectivity.

For injectivity we descend the space of graded maps. Work over a finite Galois field \(M\) containing the splittings. For each \(g\in\Gal(M/\Q)\), choose a \(g\)-semilinear bijection \(V_{b,t}\to V_{b,gt}\) intertwining the rational table. Such a map exists by simplicity of the split modules. On duals use the inverse transpose with the same scalar action.

These choices need not give an action on a letter. Write \(T_g\) for the lifts extended to words. On \(V_{b,t}\), the operator \(T_g T_h T_{gh}^{-1}\) commutes with the full matrix algebra and hence is a scalar \(a_{b,t}(g,h)\). On the dual it is the inverse scalar. Thus on any summand of total weight \(\nu=\sum_{b,t}n_{b,t}\,tb\) the defect is
\[
                       \prod_{b,t} a_{b,t}(g,h)^{n_{b,t}} .
\]
Each exponent counts ordinary letters minus dual letters. Freeness makes this number depend only on \(\nu\), independently of the word. Hence on a graded map \(f:U\to V\) between any sums of words the two defects cancel. The rule \(f\mapsto T_g^V f(T_g^U)^{-1}\) gives a genuine semilinear action on the graded Hom space over \(M\).

All our generators are invariant. In particular the lift on the dual makes evaluation invariant, and the lift on a letter intertwines every rational table entry. Thus the rational span lies in the fixed space. By Galois descent the rational dimension of this fixed space equals the \(M\)-dimension of the graded Hom space. Surjectivity gives the reverse bound for the rational span. It follows that the span equals the fixed space and \eqref{eq:diaghom} is an isomorphism.

For the last assertion, faithful scalar extension detects exactly the same relations in the given category. Taking the subspaces of maps \(fXe\) proves the assertion for summands.
\end{proof}

This proof gives a finite calculation. Move the source to the target by duality. Pair the factors in all possible ways, using only a letter and its dual in each pair. Insert a member of a rational basis of the corresponding table at one end of each pair. These finitely many diagrams already span.

A closed loop carrying \(a\in\Delta_b\) contributes the reduced trace followed by the field trace, namely \(\Tr_{E_b/\Q}\operatorname{Trd}_{\Delta_b/E_b}(a)\). Indeed, over the splitting field the loop is the sum of the ordinary matrix traces over the embeddings. Expand the split entries in a rational basis of \(M\) and row reduce over \(\Q\).

\subsection{Realizing the generators and comparing the realizations}\label{sec:realizing}
We record how to use this presentation when the target has more morphisms. This is the situation both for localization and for passage to vector bundles. The same argument describes changes of the cyclic field.

In the targets just mentioned we can check equality of maps on underlying vector spaces or on vector bundles after a faithfully flat extension. In the first case we may further extend the field. In the second we may work locally on the cover. In either case we split the centres and the algebras \(\Delta_b\). All tensor symmetries here are the ordinary ones.

\proofstep{The images of the generators}For each \(b\) take an object \(Y_b\) in the target and a unital action of \(\Delta_b\) on it. In the factor of an embedding \(t\), require a diagonal matrix unit of the split algebra to have image of rank one. This is necessary for a symmetric tensor functor. Indeed, after extending scalars on maps and taking summands, a diagonal matrix unit cuts out a line in the source. Its trace is one, and the functor preserves traces.

This condition also suffices to evaluate every rational diagram. The matrix units identify the whole \(t\)-factor with a column of length \(d_b\) tensored with the line just obtained. Trivialize the finitely many lines locally. The tables, permutations and contractions now act by the very matrices used to define \(\cT_P\). Thus every relation holds after extension and hence before it. Images of idempotents exist in each of these targets. This defines the functor on the entire stage.

\proofstep{The images of maps}In particular, suppose \(U,V\) are images of idempotents \(e,f\) on sums of words. Write a map as \(fXe\) using Proposition~\ref{prop:diagrams}. Evaluate the same expression on the \(Y_b\) and restrict it to the image of the new \(e\). This is independent of the expression for the map. Additional maps in the target need not have such expressions.

\proofstep{Comparisons}To compare two resulting functors, it is necessary and sufficient to give an isomorphism \(Y_b\to Y'_b\) commuting with \(\Delta_b\) for each \(b\). Indeed, extend it by the inverse transpose on duals and by tensor products on words. These maps intertwine every generating diagram, so they restrict to all summands. Naturality on the inclusions and projections forces this extension.

After splitting, an isomorphism commuting with a full matrix algebra is exactly an isomorphism of its two lines. This explains why scalars enter the comparison over fields and line bundles enter it over schemes. The further problem of comparing infinitely many stages will occupy \S\S\ref{sec:cycl}, \ref{sec:coherence} and~\ref{sec:geometric}.

\newpage
\subsection{Transitions without a common cyclic field}
\begin{proposition}[A presentation by endomorphism algebras]\label{prop:contractions}
For every cyclic presentation at \(P\), identifying the labelled algebras \(\Delta_b\) with the endomorphism algebras of the simple generators gives a symmetric tensor equivalence
\[
                        \cT_P\simeq\cM_P .
\]
It is unique up to tensor isomorphism for the prescribed images and algebra actions.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:diagrams} reduces the assertion on maps to descent after splitting. For a matrix object \(V\) in \(\cM_P\), the \(u_\lambda\)-eigenspaces of \(F^n\) give its grading. Choose a finite Galois field \(M\supset HK\). For \(g\in\Gal(M/\Q)\), let \(i(g)\) be the exponent of \(g|_K\) as in \eqref{eq:carry}. On \(M\otimes_K V\) set
\begin{equation}\label{eq:lifts}
  S_g(x\otimes v)=g(x)\otimes F^{i(g)}v .
\end{equation}
The two factors agree on \(K\), so this is well defined. On a final eigenspace the two maps \(S_gS_h\) and \(S_{gh}\) differ by the scalar obtained by evaluating \(c_u(g,h)\) on its weight. Once again these scalars cancel on graded maps.

We can now identify the fixed maps. Invariance under \(\Gal(M/K)\) descends the entries to \(K\). For \(n>1\), invariance under a lift of \(\sigma\) then gives precisely the intertwiner equation.

For \(K=\Q\) the identity lift adds no condition. In this case preserving the grading already gives the equation, since \(F\) acts as \(u_\lambda\) on the summand of weight \(\lambda\). Thus \eqref{eq:diaghom} holds for the corresponding matrix words in either case.

Every weight of \(P\) is a sum of basis weights and their negatives. By \eqref{eq:product}, words in the \(S_b\) and their duals therefore contain every simple as a summand. This proves essential surjectivity. The assertion on uniqueness follows from \S\ref{sec:realizing}.
\end{proof}

\proofstep{The role of the grading}
Take \(K=\Q\) and choose one place of \(\Q(i)\) over each of \(5\) and \(17\). Both primes split. Give the first place value \(1\), the second value \(-1\), and all other places value zero. The resulting weight \(b\) and its conjugate \(\bar b\) have disjoint support and generate a permutation lattice. The local Brauer invariants vanish.

The parameters \(2+i,2-i\) distinguish the weights by their valuations at the two primes over \(5\). On the rational space \(\Q(i)\) multiplication by \(2+i\) has matrix
\[
           F=\smat{2}{-1}{1}{2}.
\]
On the tensor square the eigenvalues \(3+4i,5,3-4i\) have multiplicities \(1,2,1\), corresponding to \(2b,b+\bar b,2\bar b\). Its rational endomorphism algebra has dimension \(1^2+2^2+1^2=6\). Keeping only invariance under the identity lift would give all \(16\) rational matrix entries.

\proofstep{Enlarging the lattice}
Now let \(P\subset P'\) be two successive stages. A generator at the old stage need no longer be a generator at the new one. We must find its image and transport the entire algebra acting on it.

Take the simple of the old orbit of \(b\) in the new matrix category. The index calculation in \S\ref{sec:cyclic} gives its rank. The companion matrix \eqref{eq:companion} gives the regular module. Take the image of a primitive idempotent as in Step~4 of \S\ref{sec:algorithm} to obtain a simple column. Its centre is again \(E_b\) and its division algebra has the same local invariants. Choose an \(E_b\)-algebra isomorphism from the old table onto this new endomorphism algebra. One can enumerate the matrices of a linear map over \(E_b\) until the multiplication, unit and determinant tests pass.

Apply \S\ref{sec:realizing} to these objects with the transported tables. Proposition~\ref{prop:diagrams} gives a fully faithful symmetric tensor functor with image the objects supported on \(P\).

To apply the functor to a given matrix, split it into columns by its intertwining idempotents. Realize each simple as the image of an idempotent on a word. The requisite isomorphisms are found in the rational Hom spaces by the rank test. Use the same change of basis on incoming and outgoing maps.

Any two choices give isomorphic functors on this stage. Indeed choose isomorphisms on the generating simples. The ambiguity in their action on each table is inner by Skolem--Noether \cite[Tag 074P]{Stacks}, as the centre identification is fixed. Correct by these inner automorphisms and extend by tensor operations. Composing the chosen consecutive maps specifies the whole sequence. No equality of the bases at two levels, or inclusion of the cyclic fields, is required.

The cochain construction of \S\ref{sec:recover} carries each generator to the same simple and preserves the labels on its centre. The preceding argument therefore identifies the two transition functors up to tensor isomorphism. The proof over \(L\) uses the permutation basis of \S\ref{sec:numberfields} and \(L\)-linear combinations of diagrams. Composing the comparisons along a sequence gives
\begin{equation}\label{eq:algebratransitions}
                \colim_j\cT_{P_j}\ \simeq\ \colim_j\cM_{P_j}\
                       \simeq\ \operatorname{Isoc}_L .
\end{equation}
Only the middle presentation requires a choice of cyclic field.

\subsection{Localizing the generators}\label{sec:tablelocal}
The same description applies at a place \(v\). First we specify the local object for each generator. We then need an action of its rational endomorphism table, so that localization also acts on maps.

Fix \(y_v\) above \(v\). For each place \(z\mid v\) of \(E_b\), choose \(y_z\) above \(z\) and put \(r_z=[E_{b,z}:\Q_v]\), \(s_z=b(y_z)\) and \(e_z=\operatorname{den}(s_z)\). The local block \(U_{s_z}\) of Lemma~\ref{lem:signlocal} has rank \(e_z\). The \(z\)-summand on the generating object is
\begin{equation}\label{eq:directlocal}
              U_{s_z}^{\oplus r_z d_b/e_z}.
\end{equation}
Indeed \(r_z\) embeddings induce the place \(z\), and each contributes \(d_b\) dimensions. One copy of \(U_{s_z}\) accounts for \(e_z\) of these. The quotient is integral since \(d_b r_zs_z\in\Z\).

It remains to make \(\Delta_b\) act on this sum. Recall that \(\Delta_{s_z}=\End(U_{s_z})\), and write \(\opp\) for the opposite algebra. A left action of the local table commuting with a right \(\Delta_{s_z}\)-action amounts to a left module over the following \(E_{b,z}\)-algebra.
\[
       (\Delta_b\otimes_{E_b}E_{b,z})
                    \otimes_{\Q_v}\Delta_{s_z}^{\opp}.
\]
The first factor has invariant \(-r_zs_z\) by \eqref{eq:index}. The second contributes \(r_zs_z\) after scalar extension, by the local sign calculation. Their tensor product is therefore split.

A simple column, found by Lemma~\ref{lem:localtest}, has dimension \(d_b e_z\) over \(E_{b,z}\). Its dimension over \(\Q_v\) is \(r_zd_b e_z\). Dividing by \(\dim_{\Q_v}\Delta_{s_z}=e_z^2\) gives the right \(\Delta_{s_z}\)-dimension \(r_z d_b/e_z\). A basis gives exactly the desired commuting left action on \eqref{eq:directlocal}. Take the sum over \(z\) and evaluate the same rational diagrams, including their idempotents, on these spaces.

Over an algebraic closure, each \(t:E_b\to\overline{\Q}_v\) singles out \(d_b\) copies of the corresponding one-dimensional geometric space. Thus the rank condition of \S\ref{sec:realizing} holds. This defines a tensor functor to local isocrystals. Locally different letters may have equal values, so the target can contain additional maps.

The localization of \S\ref{sec:local} has the same labelled central factors and the same slope or grade at each \(z\). On each factor the two actions are simple modules over the same split algebra. Choose an isomorphism of these modules for each basis orbit and each \(z\). Section~\ref{sec:realizing} extends them to a tensor comparison on all objects and maps. In particular this compares any two choices of the denominator-clearing degree \(N\) without putting their coefficient fields into a common unramified field.

Over a number field \(L\) the same calculation gives \([E_{b,z}:L_v]d_b/\operatorname{den}(b(y_z))\) copies of the simple local block. The two Brauer classes cancel by \eqref{eq:baseinv}. This includes a complex place, where the denominator is one. The local calculation is thus independent of the cyclic presentation up to tensor isomorphism at a fixed stage.

\subsection{An algorithm for cyclic presentations}\label{sec:algorithm}

We give the algorithm over \(\Q\), with the replacements of \S\ref{sec:numberfields} over \(L\). Steps~1--4 construct the simple matrices. Step~5 expresses a finite diagram in terms of generators. Steps~6 and~7 use this single expression for localization and change of presentation.

\noindent\textbf{Input.} Specify the weights by integer columns on the places of a finite Galois field, as in \eqref{eq:X}. Give the fields by exact algebraic data. For localization, specify finitely many places \(v\) of \(\Q\) and compatible embeddings into \(\overline{\Q}_v\) on the fields used. For a change of presentation, give the old labelled basis, cyclic field, generator, parameters, matrices, maps and inclusion of lattices. Supply the separating valuations of Lemma~\ref{lem:sep} for each such presentation, with the primes and embeddings labelled.

\smallskip\noindent\textbf{Step 1. Put the weights in one lattice.}
Include the old basis weights if there is a previous stage. Express all columns over a common Galois field \(H\) using \eqref{eq:X}. Let \(\Sigma\) be the union of their supports over \(\Q\). Choose a prime \(q\) outside \(\Sigma\) split completely in \(H\). For each \(w\mid v\) with \(v\in\Sigma\) take \(b_w=1_w/d_w-1_q/h\), where \(h=[H:\Q]\) and \(d_w=[H_w:\Q_v]\). Take \(P\) with basis \((b_w)_{w\mid\Sigma}\) as in \eqref{eq:perm}. The coordinates of a weight are its coefficients \(a_w\), since their sum is zero.

One may instead start with a given permutation lattice \(P\) containing the weights. In that case take for \(H\) any finite Galois field through which the action on the basis factors.

\smallskip\noindent\textbf{Step 2. Choose a common cyclic field.}
For each representative \(b\) of a basis orbit, compute its stabilizer field \(E_b\). Take a positive integer \(m\) clearing the denominators of the basis values at finite places. Choose an odd prime \(\ell\) unramified in \(H\) and outside the support of the basis. Require \(m\) to divide the order of \(p\bmod\ell\) at each finite prime \(p\) in that support. Lemma~\ref{lem:cyclotomic} ensures that the search ends. Set \(K=\Q(\zeta_\ell)\), \(n=[K:\Q]\), and choose a generator~\(\sigma\) of \(\Gal(K/\Q)\).

Alternatively, take any cyclic \(K\) disjoint from \(H\) such that \(E_bK\) splits \(\Delta_b\) for each \(b\). A totally real \(K\) requires trivial real Brauer classes. On changing \(\sigma\), check \eqref{eq:basisnorm} again.

\smallskip\noindent\textbf{Step 3. Choose and separate the eigenvalues.}
For each representative \(b\), enumerate \(a\in E_b^\times\). Test the infinite places, the support of \(b\), the places ramified in \(E_bK/E_b\) and the zeros and poles of \(a\). At each such \(z\mid v\) test whether the local cyclic algebra with parameter \(a\), tensored over \(\Q_v\) with \(\Delta_{b(y_z)}\), splits over \(E_{b,z}\). Interleave the searches as in Proposition~\ref{prop:find}. Keep the first \(a\) certified at every required place. It satisfies \eqref{eq:basisnorm}.

Choose distinct primes \(r_b\), one per basis orbit, split completely in \(HK\) and away from the zeros and poles of the chosen parameters. Over each \(r_b\) mark one prime of \(E_bK\). Multiply the parameter for \(b\) by the norm of an element with valuation one there and zero at all other primes of \(E_bK\) above the chosen rational primes. This gives \(u_b\). Extend by Galois conjugation and multiplication. Record the scalars and the separating valuations of Lemma~\ref{lem:sep}.

\smallskip\noindent\textbf{Step 4. Construct a simple matrix.}
For each requested orbit and each basis orbit, compute \(d_\lambda\) from the denominators in \eqref{eq:inv}. On \((KE_\lambda)^n\) with standard basis \(e_1,\ldots,e_n\), let \(F\) apply \(\sigma\) to the entries, fixing \(E_\lambda\), and take
\begin{equation}\label{eq:companion}
       e_1\longmapsto e_2\longmapsto\cdots
       \longmapsto e_n\longmapsto u_\lambda e_1 .
\end{equation}
Expand multiplication in \(E_\lambda\) in a rational basis. This is the regular left module over the cyclic algebra, written over \(K\). It has \(n/d_\lambda\) simple summands.

In the rational solution space \(X_0B=B\sigma(X_0)\), take an idempotent of \(K\)-rank \(d_\lambda[E_\lambda:\Q]\). It exists by the column decomposition, hence enumeration of rational coordinates by increasing height terminates. For a matrix \(P_0\) of independent columns spanning its image, solve \(P_0 B_0=B\sigma(P_0)\). The resulting \(B_0\) is the promised simple matrix. Solving its intertwiner equation also gives the multiplication table for the division algebra of \eqref{eq:index}.

\smallskip\noindent\textbf{Step 5. Compute maps and tensor products.}
With \(F=B\sigma\) use the following formulas. The matrices act on columns.
\begin{align*}
 \text{Objects}\quad &B\in\GL_r(K),\quad
      C_B=B\,\sigma(B)\cdots\sigma^{n-1}(B),\\
 \text{Conditions}\quad &C_B\text{ semisimple},\qquad \mathrm{Spec}(C_B)\subset u(P),\\
 \text{Maps}\quad &X_0 B=B'\sigma(X_0),\qquad X_0\in\Mat_{r'\times r}(K),\\
 \text{Tensor and dual}\quad &B\otimes B',\qquad (B^{-1})^{\mathsf t}.
\end{align*}
For \(K=\Q\) this gives semisimple rational matrices with the stated spectrum and ordinary intertwiners. The operator \(F=B\) acts by \(u_\lambda\) on weight \(\lambda\), as in \eqref{eq:splitrecovery}.

To recognize a matrix supplied in these coordinates, check the spectral condition and recover its weights. For \(B\in\GL_r(K)\) the identity \(\sigma(C_B)=B^{-1}C_B B\) shows that the minimal polynomial of \(C_B\) lies in \(\Q[T]\). Factor it over \(H\). A repeated factor rules out semisimplicity. A factor of degree greater than one rules out a spectrum in \(u(P)\subset H^\times\). 

For each root \(x\) read off its proposed exponents \(j_b\) at the separating primes of Lemma~\ref{lem:sep}, including their conjugates. Require the exact equality
\[
                  x=\prod_b u_b^{j_b}.
\]
The exponents determine \(\lambda=\sum_b j_b b\). In examples with another choice of separating valuations one solves the resulting full-rank integral system. Here and below a product indexed by all basis elements includes their conjugates. The re-substitution detects units and extraneous prime factors.

The separating valuations are part of the input to this procedure. Injectivity of \(u\) alone does not ensure that its finite valuations separate the exponents. For example, \(2(1+\sqrt2)\) and \(2(1-\sqrt2)\) differ by a unit factor. Yet they are multiplicatively independent. Taking absolute norms in a relation forces the sum of the exponents to vanish, and their quotient has infinite order.

Solve for \(X_0\) over \(\Q\) in a rational basis of \(K\). For the simple multiplicities in a tensor product use \eqref{eq:product}.

For Steps~6 and~7 express each vertex \(U\) as a direct summand of a sum of tensor words in the generators and their duals. Find an inclusion \(i_U\) and a retraction \(p_U\) with \(p_Ui_U=1_U\). Represent \(U\) by the image of \(i_Up_U\) and an arrow \(X_0:U\to V\) by \(i_V X_0 p_U\). Expand these idempotents and arrows over \(\Q\) in the diagrams of Proposition~\ref{prop:diagrams}.

\smallskip\noindent\textbf{Step 6. Localize the diagram.}
For each \(z\mid v\) of \(E_b\), use \(r_z=[E_{b,z}:\Q_v]\) and \(e_z=\operatorname{den}(b(y_z))\). Take \(r_zd_b/e_z\) copies of the local block of slope \(b(y_z)\) at a finite prime or grade \(2b(y_z)\) at infinity. Give them the table action from a simple column of
\[
  (\Delta_b\otimes_{E_b}E_{b,z})\otimes_{\Q_v}\Delta_{s_z}^{\opp},
                   \qquad s_z=b(y_z).
\]
Sum over \(z\), evaluate the diagrams of Step~5 and take the images of their idempotents. The labels supply the exact slopes and real grades. An unlabelled Brauer class gives only the residues in \eqref{eq:inv}.

\smallskip\noindent\textbf{Step 7. Change the presentation.}
For a specified lattice inclusion, construct each old generating simple in the new presentation by Step~4. Identify the old endomorphism table with the new one. Enumerate linear maps over the labelled centre until one preserves the unit and multiplication and is invertible (\S\ref{sec:tables}). Evaluate the diagrams from Step~5 with these new table actions. This gives the transition on objects and maps.

\smallskip\noindent\textit{The quaternionic tensor square.} Take \(P=\Z b\), with \(b=(1_2-1_\infty)/2\). Here \(H=\Q\) suffices for the basis action. Take \(K=\Q(i)\) and \(u_b=-2\). The index is two, so the regular module in Step~4 is already simple. The operator sends \(e_1\) to \(e_2\) and \(e_2\) to \(-2e_1\). For the tensor square, \((F\otimes F)^2\) has eigenvalue \(4=u_{2b}\). The weight space has dimension four and \(d_{2b}=1\), giving four copies of the line of weight \(2b\). At \(2\) this line has slope \(1\), and at infinity it has grade \(-2\).

\subsection{Termination of the algorithm}

One feature of Step~3 needs explanation. The local test in Lemma~\ref{lem:localtest} certifies splitting. If we wait for the outcome on a single candidate that fails to split at one place, the search may never end. We must allow the other candidates to proceed.

\begin{proposition}\label{prop:find}
From a finite list as in \eqref{eq:perm}, one can find the parameters of Theorem~\ref{th:matrices} using number field arithmetic and the preceding local test.
\end{proposition}
\begin{proof}
Search for \(\ell\) by the order test in Lemma~\ref{lem:cyclotomic}, and choose \(\sigma\). For each basis representative \(b\) enumerate \(u_b\in E_b^\times\). At \(z\mid v\) put \(s=b(y_z)\) and \(A(u_b)=(E_b K/E_b,\sigma,u_b)\). Test the algebra
\begin{equation}\label{eq:loccert}
        A(u_b)_{z}\otimes_{\Q_v}\Delta_s
\end{equation}
for splitting over \(E_{b,z}\). Its invariant is \(\inv_z A(u_b)-[E_{b,z}:\Q_v]s\). Only the infinite places, the support of \(b\), the primes ramified in the extension and the zeros and poles of \(u_b\) require a test. Elsewhere units are norms in an unramified extension.

Interleave the searches. At round \(h\) give each of the first \(h\) candidates one more step of its search at each required place. Stop at the first one certified at every required place. By the splitting argument in \S\ref{sec:splitsep} some candidate has a certificate at each of its finitely many places. Eventually that candidate enters the search and all its certificates are found, unless we have stopped earlier. Injectivity in \eqref{eq:ABHN} then determines its class.

Finally apply Lemma~\ref{lem:sep}. The elements with the prescribed finite list of valuations can again be found by enumeration. If \(u'_b=N_{E_bK/E_b}(c)u_b\), send the new generator to \(cF\) in the old algebra. Its \(n\)-th power is \(u'_b\). Transport the splitting modules along this isomorphism. If a new prime occurs in the support, the class there is unchanged, so the positive search also terminates there.
\end{proof}

We now apply this argument to the exact input of \S\ref{sec:algorithm}. The point for a diagram is to transport its arrows together with its vertices.

\begin{proposition}[Computation on finite diagrams]\label{prop:effdiagram}
On the exact algebraic input above the algorithm terminates. It computes the simple matrices and their intertwiner spaces. For a finite diagram it gives
\begin{enumerate}
\item the vertices and arrows as rational diagrams on the generators,
\item the localization of the diagram at each specified place, up to tensor isomorphism,
\item the transition on the diagram for a specified inclusion of stages.
\end{enumerate}
These are finite computations. They do not choose a comparison on the infinite union. The comparisons in \textup{(2)} with Kottwitz's localization on the whole stage form a torsor under \(D_P(\Q_v)\).
\end{proposition}
\begin{proof}
The field data include embeddings and, at finite places, prime ideals or isolating data for local algebraic numbers. Extend them by factoring over the given place. At infinity use isolated complex roots. Thus every output uses only algebraic coordinates.

\proofstep{The matrices}For the enlargement enumerate primes until one splits completely away from the support, as in Lemma~\ref{lem:perm}. Proposition~\ref{prop:find} gives the field and the parameters. The valuations in Lemma~\ref{lem:sep} recover the exponents of a proposed eigenvalue, after which one checks the product itself. The index from \eqref{eq:inv} is a least common multiple of finitely many denominators. The idempotent search in \eqref{eq:companion} gives simple columns of the required rank. Linear systems over \(\Q\) give the maps and their compositions.

\proofstep{One expression for a diagram}Write each vertex \(U\) as the image of an idempotent on a sum of words in the basis objects and their duals. Enumerate these sums and pairs of rational intertwiners \(i_U,p_U\) with \(p_Ui_U=1_U\). They exist by \S\ref{sec:tables}. Put \(e_U=i_Up_U\) and make just one such choice for each vertex.

On tensor products use the induced inclusions and retractions. If \(W=U\otimes V\) also has its own presentation, the comparison between the two images is \(i_W(p_U\otimes p_V)\) with inverse \((i_U\otimes i_V)p_W\). For \(X_0:U\to V\) write
\[
       X=i_V X_0 p_U=e_V X e_U .
\]
Compositions are preserved because the intervening factors \(p_Vi_V\) are identities. Over a finite Galois splitting field \(M\supset HK\), express \(X\) and the idempotents in a basis of the diagrams in Proposition~\ref{prop:diagrams}. Take an independent subset of the finite spanning list there by elimination over \(M\). The coefficients of the unique expansions belong to \(\Q\), since the diagrams and the maps are invariant for the same semilinear action on the graded Hom space.

\proofstep{Evaluation at a place}For each \(t:E_b\to \Qalg\), the embedding \(\iota_v t\) specifies \(z\mid v\). Indeed \((tb)(y_v)=b(\widetilde t^{-1}y_v)\) for any extension \(\widetilde t\) to \(\Qalg\), and \(\widetilde t^{-1}y_v\) lies above \(z\). Evaluate the rational diagrams on \eqref{eq:directlocal} with these labels. The local vertex is the image of \(e_{U,v}\), and the arrow is the restriction of \(e_{V,v}X_v e_{U,v}\) to that image. This is finite linear algebra over the fields used for the columns in \S\ref{sec:tablelocal}.

After splitting, each labelled factor carries the same simple matrix module as before. By \S\ref{sec:realizing} all diagram identities, including the tensor and duality identities, persist. The comparison of the two realizations in \S\ref{sec:tablelocal}, together with \S\ref{sec:local}, identifies the resulting functor up to tensor isomorphism without computing its cochain \(t\).

\proofstep{Change of presentation}For a transition use the finite cochain equation after \eqref{eq:recovery}, or the table isomorphisms of \S\ref{sec:tables}. Both searches have solutions by the earlier arguments. The same expansions of maps then compute the transition on the entire diagram.

Finally, two tensor comparisons on the stage differ by exactly one tensor automorphism of the local functor. Its group is \(D_P(\Q_v)\) by Lemma~\ref{lem:aut} and the finite-stage argument of Proposition~\ref{prop:classify}.
\end{proof}

The identification in (2) uses the map on bands cited in \S\ref{sec:local}. A comparison at a finite stage need not be unique. At a finite prime, the ambiguity disappears for automorphisms of the fixed localization on the whole category (Lemma~\ref{lem:aut}).

Termination uses only positive certificates. We give no bound on the running time, and search by height can be impractical. Lemma~\ref{lem:localtest} gives no decision procedure for nonsplitting. The algorithm requires no computable comparison on an infinite tower.

\subsection{The increase in the space of maps under localization}
Transport of maps to a local category need not be full. A global map preserves each weight. After localization, it need only preserve the value of the weight at the chosen place. The difference can be expressed in terms of the multiplicities \(m_\lambda\) of \eqref{eq:product}.

\begin{proposition}[Local intertwiners]\label{prop:hom}
The map
\[
  \Q_v\otimes_\Q\Hom_{\I}(V,W)
            \longrightarrow \Hom(\cL_v(V),\cL_v(W))
\]
is injective. The dimension of its cokernel over \(\Q_v\) is
\begin{equation}\label{eq:hom}
       \sum_{\substack{\lambda\ne\mu\\\lambda(y_v)=\mu(y_v)}}
                    m_\lambda(V)m_\mu(W).
\end{equation}
Each \(\cL_v\) is essentially surjective.
\end{proposition}
\begin{proof}
After extending scalars the global Hom space consists of all degree-preserving maps by descent on Hom. At \(p\) an entry \(x\) of a local map between components of values \(s,s'\) satisfies \(\vphi_p^N(x)=p^{N(s-s')}x\) in finite-model bases. Since Frobenius preserves the valuation, \(x=0\) for \(s\ne s'\). For \(s=s'\) one has \(x\in L\) by Witt expansion, and conjugation by the two operators gives ordinary cyclic descent on Hom. At infinity the grading separates different values, and we apply the same descent to equal grades over \(\C\).

Thus after extension to a splitting field the global maps are the blocks with \(\lambda=\mu\), and the local maps are all blocks with \(\lambda(y_v)=\mu(y_v)\). This proves injectivity. Each additional block contributes \(m_\lambda(V)m_\mu(W)\), which gives \eqref{eq:hom}.

For essential surjectivity it suffices to realize each local simple. For a finite slope \(a/b\) in lowest terms, a rationally invariant weight with values \(a/b,-a/b\) at \(p\) and an auxiliary finite prime has index \(b\). Its simple localizes to the simple of that slope by the Dieudonn\'e--Manin classification (see \cite[Ch.~II, Theorem~2.1]{Man} for the skew module formulation and \cite[Theorem~6]{Lur} for isocrystals). 

At infinity take \(m/2,-m/2\) at infinity and a finite prime. The resulting rank is one in even grade and two in odd grade, giving the simple real or quaternionic object. Both local categories are semisimple.
\end{proof}

\subsection{Comparing realizations as the lattice grows}\label{sec:compat}

We now have two ways to use a cyclic presentation. To identify an object up to isomorphism we take its character \eqref{eq:char}. To transport a diagram we express its maps by contractions and evaluate them on the new generators (\S\ref{sec:realizing}). We explain how these two calculations fit together. This will allow us to vary the fields, the local functors and eventually the base scheme.

\proofstep{Changing the parameters in a fixed field}First keep \(P,K,\sigma\) fixed. Suppose \(u\) and \(u'\) both satisfy the criterion of \S\ref{sec:criterion}. For each basis representative \(b\), choose \(x_b\in (E_bK)^\times\) of norm \(u'_b/u_b\). These choices exist by \eqref{eq:basisnorm} and the cyclic norm criterion. Extend by conjugation over \(K\) and multiplication to obtain \(x\in D_P(K)\), as in Lemma~\ref{lem:sep}. Thus \(x_{\lambda+\mu}=x_\lambda x_\mu\).

Over \(HK\), let \(A_x\) act on the \(u_\lambda\)-eigenspace of \(F^n\) by \(x_\lambda\). This defines a \(K\)-linear automorphism of \(V\), since conjugation over \(K\) transports both the eigenspaces and the scalars. Extend \(\sigma\) by the identity on \(H\). The semilinear extension of \(F\) then preserves each eigenspace and conjugates \(A_x\) to \(A_{\sigma x}\). Consequently
\begin{equation}\label{eq:parameterchange}
 F'=A_x F,\qquad
 (F')^n|_{V_\lambda}=
 \left(\prod_{i=0}^{n-1}\sigma^i(x_\lambda)\right)u_\lambda\,\id
 =u'_\lambda\,\id ,
\end{equation}
where \(V_\lambda\) denotes the eigenspace over \(HK\). The rule leaves intertwining maps unchanged and respects tensor products by multiplicativity of \(x\). Applying the rule for \(x^{-1}\) takes us back.

Another solution \(y\) has \(y/x=z/(\sigma z)\) by Hilbert~90 on each basis orbit. Then \(A_z A_x F=A_y F A_z\), so the change of solution gives a tensor isomorphism. The equation for a norm changes the parameter. The equation of Hilbert~90 compares two ways of making that change.

\proofstep{An obstruction to keeping the parameters}Even a fixed cyclic field need not allow the old and new eigenvalues to agree. Let \(\lambda\) take the values \(1,-1\) at \(2,3\) and vanish elsewhere. For \(\Z\lambda\subset\Z(\lambda/2)\) take \(K=\Q(\sqrt{-19})\). Both primes are inert. We can use the norm \(5=N((1+\sqrt{-19})/2)\) as the old parameter for \(\lambda\). Extending that parameter would require a rational square root of \(5\).

For \(\lambda/2\) we may use \(2/3\). It has odd valuation at \(2,3\), is positive and is a square at \(19\) by \(2/3\equiv 8^2\bmod 19\). Thus the new value at \(\lambda\) is \(4/9\). The ratio \(5/(4/9)=45/4\) equals \(N(c)\) for \(c=3(1+\sqrt{-19})/4\). On the old summand of weight \(j\lambda\) the transition \eqref{eq:parameterchange} \(F\mapsto c^{-j}F\) changes the square from \(5^j\) to \((4/9)^j\). The exponent \(j\) ensures compatibility with tensor products.

\proofstep{Values on weights}Suppose a realization sends every geometric line of weight \(\nu\) to a line of value \(s(\nu)\), with values adding on tensor products. For instance, for localization the value is the slope or half the real grade. The character of the image is obtained by the substitution
\begin{equation}\label{eq:substitute}
        \sum_\nu m_\nu e^\nu\ \longmapsto
                  \sum_\nu m_\nu e^{s(\nu)} .
\end{equation}
This holds simply by splitting into lines. In particular one adds the coefficients at equal values. This accounts both for the extra maps of Proposition~\ref{prop:hom} and for the loss of information on objects in \S\ref{sec:localobjects}.

To go further, consider two realizations with the same values. Even when two lines acquire the same value, their original projectors still have to be respected by a comparison. We must therefore keep the individual lines when we change the basis of the lattice.

\proofstep{Restriction in coordinates}Split the centres and use the basis of individual weights. Write an old basis weight \(\nu\) in the new basis as \(\nu=\sum_a n_a a\). Then \(s(\nu)=\sum_a n_a s(a)\). The same integers govern changes of the individual lines. The restriction \(r_j:D_{j+1}\to D_j\) on automorphisms of the columns is given by
\begin{equation}\label{eq:restrictcolumns}
        r_j(x)(\nu)=\prod_a x(a)^{n_a}.
\end{equation}
Indeed, multiply the column at \(a\) by \(x(a)\). On its dual the scalar is \(x(a)^{-1}\). Every word of weight \(\nu\) acquires the same scalar, since the total exponent of each letter is its coefficient \(n_a\). The formula commutes with every contraction and passes to all summands. Galois permutes the labels, so the calculation descends.

\proofstep{Comparison over a field}Suppose we have a comparison \(f_j\) at each stage. This could be a lift of a fixed Galois element on the fibre functor, or a tensor isomorphism between two localizations. Identify the restrictions using the given transitions. Write the restriction of \(f_{j+1}\) as \(\gamma_j f_j\), where \(\gamma_j\) acts on the target. For a coefficient field \(L\) the groups of target automorphisms in these two cases are \(D_j(L)\), as proved in \S\S\ref{sec:cycl} and~\ref{sec:coherence}.

Replace \(f_j\) by \(x_j f_j\) with \(x_j\in D_j(L)\). The new comparisons agree on every inclusion precisely when
\begin{equation}\label{eq:onecomparison}
              x_j=\gamma_j\,r_j(x_{j+1})\qquad(j\ge1).
\end{equation}
Indeed the restriction of the new comparison from above is \(r_j(x_{j+1})\gamma_j f_j\). Conversely, once these equalities hold, we can evaluate the comparison on any object at any stage containing it. Naturality and the tensor identity can each be checked at one common stage.

\proofstep{Comparison over a scheme}For bundles there may be no isomorphism at a given stage. Instead we can compare the two columns by their line of module homomorphisms. A change at \(a\) by a line bundle \(L_a\) changes the old column by \(\bigotimes_a L_a^{\otimes n_a}\), with duals for negative powers. This follows by the same contraction argument. Section~\ref{sec:geometric} gives the descent of this formula and the obstruction in the Picard groups.

\proofstep{Invariance under comparison}A change by norms in \eqref{eq:parameterchange} may change every eigenvalue and preserve every weight. Passing to local values in \eqref{eq:substitute} can instead identify distinct weights. Equality of local values only compares the images of objects up to isomorphism.

The distinction also matters if the operator is given to us. A specified Frobenius can single out a parameter within a norm class (\S\ref{sec:markedfield}). To recognize an isogeny class from a matrix we need only its labelled character (\S\ref{sec:reconstructav}). To compare two tensor realizations on maps we must still solve \eqref{eq:onecomparison}. Its exponents are known from the lattice inclusions. Solving the equations simultaneously is a separate problem, even over a field containing all roots of unity. We turn to that case first.

\section{Cyclotomic descent and the obstruction to semilinear lifts}\label{sec:cycl}

Theorem~\ref{th:matrices} replaces the representation of the gerbe by one operator over a cyclic field. We now compare these operators over a common field, including the case where the centres of the simple algebras do not split there. The distinction between a finite family and the whole category is essential to this comparison.

Iakovenko proves neutrality over \(\Q^{\mathrm{cycl}}\) for \(L=\Q\) \cite[Theorem~9.1]{Iak}. His argument over fields of cohomological dimension at most one \cite[\S9, especially (9.18)]{Iak} applies also to \(L(\mu_\infty)\), a finite extension of \(\Q^{\mathrm{cycl}}\). He explains the remaining difficulty after Theorem~0.4 of his Bonn dissertation \cite[p.~4]{Thesis}. For descent from \(\Q^{\mathrm{cycl}}\) to \(\Q\) he writes that \textquotedblleft the descent cannot be made sufficiently explicit at the moment\textquotedblright.

For a finite Galois extension \(K/\Q\) and an admissible set of places he gives prime cyclotomic splitting fields for the corresponding algebraic quotients. The result is Theorem~13.1 in both the dissertation \cite{Thesis} and the preprint \cite{Iak}. He points out the difficulty of computing cohomology for nonsplit tori over these fields \cite[p.~5, following Theorem~0.7]{Thesis}.

Explicit cocycles have a longer history. In his work on global rigid inner forms, Ta\"ibi constructs compatible Tate cocycles in a tower using the Akizuki--Witt and Eckmann--Shapiro maps \cite[Theorem~4.4.2, pp.~21--22]{Tai}. Sempliner and Taylor explain which choices specify algebraic cocycles for Kottwitz cohomology and how the localization maps vary \cite[pp.~3--4]{ST}.

For representations the permutation lattices reduce descent to two operations. Inside a stage one takes powers of \(F\). Between successive stages one solves a finite cochain equation over the compositum of the two cyclic fields. Neither operation requires computing cohomology for an arbitrary nonsplit torus.

\subsection{Twisted descent and the proof of Theorem~\ref{th:cycl}}\label{sec:finitecycl}
Let \(L\) be a number field, \(\Lalg\) an algebraic closure, \(\Omega=L(\mu_\infty)\) and \(G=\Gal(\Omega/L)\). Fix a stage of \eqref{eq:overview} with \(K_j\subset\Omega\). Let \(H_j\) be a Galois field of the basis action on \(P_j\). Write \(D_j\) for the torus with character group \(P_j\). The parameter \(u_j\in D_j(L)\) is a multiplicative function on \(P_j\). Let \(n_j=[K_j:L]\) and take a generator \(\sigma_j\) of \(\Gal(K_j/L)\). For \(g\in G\) define \(i_j(g)\) by \(g|_{K_j}=\sigma_j^{i_j(g)}\) and \(0\le i_j(g)<n_j\).

An object consists of a finite-dimensional \(\Omega\)-space \(W\), a representation \(\rho\) of \(D_{j,\Omega}\) on \(W\) and a \(g\)-semilinear bijection \(A_g\) for each \(g\in G\).

Write \({}^g W\) for the scalar twist by \(g\). The map \(A_g:{}^g W\to W\) must intertwine the conjugate representation with \(\rho\). Require \(A_1=1\) and continuity for the discrete topology on \(W\). Thus \(g\mapsto A_g(w)\) is locally constant for every \(w\in W\). The product law is
\[
  A_g A_h=\rho(c_j(g,h))A_{gh},\qquad
  c_j(g,h)=u_j^{\lfloor(i_j(g)+i_j(h))/n_j\rfloor}.
\]
Here \(c_j\) is \eqref{eq:carry} inflated to \(G\). A morphism is an \(\Omega\)-linear map intertwining both structures.

\begin{proof}[Proof of Theorem~\ref{th:cycl}]
For \(W=\Omega\otimes_{K_j} V\), the operator in \eqref{eq:cyclact} is well defined since \(F^{i_j(g)}\) acts on scalars in \(K_j\) by \(g|_{K_j}\). It is \(g\)-semilinear and has locally constant orbit maps.

The eigenspaces of \(F^{n_j}\) over \(\Lalg\) give the action of the split torus. The group \(\Gal(\Lalg/\Omega)\) permutes these spaces together with their labels. Hence the representation descends to \(D_{j,\Omega}\) even when the individual eigenspaces do not descend. Extending \(g\) to \(\Lalg\) carries the space of weight \(\lambda\) to that of weight \(g\lambda\). This is the required intertwining property.

On composing two operators one obtains the power \(F^{i_j(g)+i_j(h)}\). If the exponent reaches \(n_j\), the extra factor \(F^{n_j}\) acts by \(u_{gh\lambda}\) on the final weight space. This gives the stated product law.

Conversely, on \(\Gal(\Omega/K_j)\) the exponent is zero, so the operators give ordinary descent. Write \(V\) for the fixed space. The natural map \(\Omega\otimes_{K_j}V\to W\) is an isomorphism by Galois descent. Indeed continuity supplies an open normal subgroup fixing a basis, reducing to finite descent.

If \(n_j>1\), any lift of \(\sigma_j\) preserves \(V\) and induces the same semilinear map \(F\) there. This follows by composing on either side with elements of \(\Gal(\Omega/K_j)\), when there is no carry. Taking the \(n_j\)-th power gives \(F^{n_j}=\rho(u_j)\) after scalar extension. If \(n_j=1\), take \(F=\rho(u_j)|_V\) as in \eqref{eq:splitrecovery}. Injectivity of \(u_j\) recovers the original grading in both cases.

An intertwiner commutes with \(F^{n_j}\), hence preserves the labelled eigenspaces. It intertwines the powers in \eqref{eq:cyclact} as well. Conversely a morphism with descent restricts to an intertwiner on the fixed spaces. These constructions are inverse and respect tensor products since the eigenvalues multiply with the weights.
\end{proof}

\subsection{Descent between two cyclic fields}\label{sec:cyclchange}
Choose the entire sequence \((P_j,K_j,\sigma_j,u_j)\) in \eqref{eq:overview} with \(K_j\subset\Omega\), as permitted by Proposition~\ref{prop:basefield}. Write \(r_j:D_{j+1}\to D_j\) for restriction. To keep the product law on enlarging \(P_j\), we must correct the difference between \(c_j\) and \(r_j c_{j+1}\).

\begin{proposition}[Change of cyclic presentation]\label{prop:cycltransition}
One can compute the transition on twisted representations over \(M=K_jK_{j+1}\) without changing the underlying \(\Omega\)-space. The direct limit of these categories is tensor equivalent to \(\operatorname{Isoc}_L\).
\end{proposition}
\begin{proof}
Even if \(D_j\) is nonsplit over \(M\), we have \(H^1(M,D_j)=0\) by \eqref{eq:shapiro}. Inflation therefore gives an injection
\[
           H^2(\Gal(M/L),D_j(M))\lhook\joinrel\longrightarrow H^2(L,D_j).
\]
The two cocycles have the same image. Indeed \eqref{eq:evaluatedinv} identifies both images with the projection of the gerbe class to \(D_j\), as in the proof of Theorem~\ref{th:matrices} over \(L\). We may therefore solve for a normalized cochain \(b_j\), with \(b_j(1)=1\), satisfying
\begin{equation}\label{eq:edge}
 b_j(g)\,g(b_j(h))\,c_j(g,h)=r_j(c_{j+1}(g,h))\,b_j(gh)
\end{equation}
on \(\Gal(M/L)\). Each unknown lies in
\(D_j(M)=\prod_{[b]}(E_b\otimes_L M)^\times\).
Each tensor product \(E_b\otimes_L M\) is a product of fields. Enumerate their coordinates by height, testing the finite set of identities. Inflation gives locally constant functions on \(G\).

To pass from stage \(j\) to stage \(j+1\), keep \(W\), replace \(\rho\) by \(\rho r_j\), and put \(A'_g=\rho(b_j(g))A_g\). Equation \eqref{eq:edge} is exactly the product rule for \(A'_g\).

To compare two objects, first pass to a common stage. There take the \(\Omega\)-linear maps preserving the band action and commuting with the operators. A further enlargement gives the same maps. Indeed \(r_j\) is surjective as a morphism of tori, and any map intertwining the band actions intertwines the corrections.

The construction respects tensor products since \(\rho(b_j(g))\) acts multiplicatively on weights. It agrees up to tensor isomorphism with the transition of \S\ref{sec:recover}. Indeed two solutions of \eqref{eq:edge} differ by a \(1\)-cocycle, which is a coboundary by \eqref{eq:shapiro} over \(L\) and inflation--restriction. Composing these isomorphisms along the sequence identifies the direct limit with \eqref{eq:overview}.
\end{proof}

Forgetting the operators and torus action therefore gives a fibre functor over \(\Omega\). Before studying its symmetries, we illustrate the two conditions on the operators in the case \(L=\Q\).

\proofstep{The continuity hypothesis}The product law by itself allows extra objects even on a line of weight zero. Using the action on roots of unity, the map
\[
  G=\prod_\ell\Z_\ell^\times\longrightarrow
        \prod_{\ell>2}\F_2\longrightarrow
        \left(\prod_{\ell>2}\F_2\right)\big/\left(\bigoplus_{\ell>2}\F_2\right)
\]
is onto. Its coordinates are the quadratic characters modulo the odd primes, written additively. Choose a linear functional on the quotient taking the class of the constant sequence \(1\) to \(1\). With values written as signs the composite gives a character \(\chi:G\to\{\pm1\}\), nontrivial but trivial on the dense subgroup of elements of finite support.

Then \(A_g(x)=\chi(g)g(x)\) satisfies the product law on the trivial band representation. It is discontinuous. A change of basis multiplies the character by a locally constant coboundary and cannot remove the defect.

\proofstep{Comparing two quaternion presentations}We apply \eqref{eq:edge} with the lattice held fixed. Take the quaternion algebra of \S\ref{sec:cyclic} with parameter \(-2\), first over \(K=\Q(i)\) and then over \(K'=\Q(d)\), \(d^2=-3\). Put \(t=i d\), so \(t^2=3\). 

In \(\Gal(KK'/\Q)\) let \(s\) change the sign of \(i\) alone and \(r\) that of \(d\) alone. For the degree-one character take
\begin{equation}\label{eq:smallchange}
 b(1)=1,\qquad b(s)=x=(1+t)/2,\qquad b(r)=y=1+t,\qquad b(sr)=-1 .
\end{equation}
Indeed \(x s(x)=-1/2\), \(y r(y)=-2\) and \(x s(y)=y r(x)=-1\). These identities give \eqref{eq:edge} on the two generators and their commutation relation.

On the old column let \(A_s\) send \(e_1\) to \(e_2\) and \(e_2\) to \(-2e_1\) semilinearly. Let \(A_r\) fix the basis. After correction \(A'_s=x A_s\) has square one and commutes with \(A'_r=y A_r\) of square \(-2\). The vectors
\[
                  w=e_1+x e_2,\qquad A'_r w=y e_1-e_2
\]
are fixed by \(A'_s\) and their determinant is \(-3-t\ne0\). They give the new column over \(K'\), with the same companion matrix. 

In degree \(m\) use \(b^m\). Changing \(b(sr)\) to \(+1\) would violate \(b(s)s(b(r))=b(sr)\) while leaving every even tensor power unchanged.

If the original generating weights satisfy relations, first enlarge their span to \(P_j\). Carry out this construction there and retain only spectra supported on the given lattice. Membership is an integral lattice calculation. Equivalently, push \eqref{eq:carry} along the map of bands. This avoids computing the cohomology of the original nonsplit torus. It does not choose cochains comparing with an unspecified section of a gerbe.

\subsection{Semilinear lifts of the cyclotomic Galois group}\label{sec:arrows}

Return to an arbitrary number field \(L\). The group \(G=\Gal(\Omega/L)\) is abelian, since its action on the roots of unity is faithful. A fibre functor \(\omega\) over \(\Omega\) is a faithful exact \(L\)-linear symmetric tensor functor from \(\operatorname{Isoc}_L\) to finite-dimensional \(\Omega\)-spaces.

An \emph{arrow over \(g\)} is a tensor-compatible family of \(g\)-semilinear automorphisms of \(\omega(V)\), natural in \(V\). We write \(S(\omega)\subset G\) for the subgroup of elements admitting an arrow. That is, \(g\in S(\omega)\) if \(g^*\omega\simeq^\otimes\omega\). We require no group law or continuity for the choice of arrows.

At a single stage there is always an arrow. On the whole category its existence is a question about rational points of an inverse limit. To make this distinction precise, take first the fibre functor obtained by forgetting the operators.

We now fix \(g\in G\). For each \(j\), \eqref{eq:cyclact} gives one arrow \(U_{j,g}\) on the whole finite stage. Any other arrow has the form \(d_j U_{j,g}\) for a unique \(d_j\in D_j(\Omega)\), acting through \(\rho\).

Indeed a tensor automorphism commutes with the actions of the endomorphism algebras of the generators. After extension to \(\Lalg\), matrix units force it to be scalar on each labelled column. Tensor products and duals make the scalars multiplicative in the weight. Descent gives \(D_j\). The matrix-unit calculation works over \(\Omega\)-algebras as well. Thus the group of automorphisms acts freely and transitively on the arrows whenever the latter exist.

Under the transition, \(U_{j+1,g}\) restricts to \(b_j(g)U_{j,g}\). The discrepancy \(\gamma_j\) of \S\ref{sec:compat} is therefore \(b_j(g)\). Equation~\eqref{eq:onecomparison} for a lift on the whole category becomes
\begin{equation}\label{eq:arr}
            d_j=b_j(g)\,r_j(d_{j+1})\qquad(j\ge1).
\end{equation}
There is a second equation if we want the lifts to respect multiplication in \(G\). Compose an arrow over \(g\) with coordinates \(d_j\) with one over \(h\) with coordinates \(e_j\), applying the latter first. Semilinearity and the factor set give the coordinate over \(gh\)
\begin{equation}\label{eq:arrprod}
                 d_j\,g(e_j)\,c_j(g,h).
\end{equation}
Equivalently, let \(\widetilde G_j\) be the extension of \(G\) by \(D_j(\Omega)\) with multiplication \eqref{eq:arrprod}. Equation~\eqref{eq:edge} makes
\[
      (d,g)\longmapsto (b_j(g)r_j(d),g)
\]
a homomorphism \(\widetilde G_{j+1}\to\widetilde G_j\). With \(D_X\) the protorus of character group \(X_L\), we have an exact sequence of abstract groups
\begin{equation}\label{eq:arrowextension}
  1\longrightarrow D_X(\Omega)\longrightarrow
     \varprojlim_j\widetilde G_j\longrightarrow S(\omega)\longrightarrow 1 .
\end{equation}
Thus an individual arrow is a lift in this sequence. A multiplicative choice of arrows is a splitting.

\proofstep{The groupoid of descent} For a fibre functor, Deligne's reconstruction theorem identifies the category with representations of its groupoid \cite[Th\'eor\`eme~1.12]{Del}. We use Iakovenko's description by the torsor of isomorphisms and its composition law \cite[(1.3)--(1.5)]{Iak}. Equations \eqref{eq:arr}--\eqref{eq:arrprod} give these data over the cover \(\Spec\Omega\to\Spec L\), first at finite level and then by passage to the limit. Recall that \(\Omega\otimes_L\Omega\) is the ring of locally constant functions \(G\to\Omega\) by \(x\otimes y\mapsto (g\mapsto xg(y))\), as one sees by taking the union over finite Galois subfields.

For each object at a finite stage choose an \(\Omega\)-basis. The matrices of the operators \(U_{j,g}\) in these bases have locally constant entries as functions of \(g\), and so do their inverses. They therefore give isomorphisms between the two pullbacks over \(\Omega\otimes_L\Omega\). Their compatibility with morphisms and tensor products follows by evaluation at every \(g\). This gives a section of the finite-stage torsor of arrows.

On triples the corresponding map evaluates the three factors at \(1,g,gh\). On a test algebra for this product the formula is \(d_j^{12}e_j^{23}c_j^{123}\), with superscripts denoting pullback. The term \(g(e_j)\) in \eqref{eq:arrprod} expresses the second pullback in the first coordinates at \((g,h)\). There is no action of \(g\) required on the test algebra.

The transitions on the arrow torsors are faithfully flat. After trivialization they are translates of \(r_j\). The inclusion of character lattices makes the larger split group algebra free over the smaller one, with a basis of coset representatives. Their affine inverse limit is therefore faithfully flat and gives the isomorphism torsor, since every object and every diagram occur at a finite stage. 

Faithful flatness of this inverse limit does not give surjectivity on \(\Omega\)-points. Over \(\Lalg\) one solves \eqref{eq:arr} recursively by surjectivity on \(\Lalg\)-points. Over \(\Omega\) the same recursion need not have a solution. Before considering that obstruction, we record how a change of fibre functor changes the equations.

\begin{lemma}\label{lem:transportomega}
For every fibre functor \(\omega'\) over \(\Omega\), its arrow equations have the form \eqref{eq:arr} with the same \(c_j\) and with \(b_j(g)\) replaced by \(b_j(g)a_j/g(a_j)\) for some \(a_j\in D_j(\Omega)\).
\end{lemma}
\begin{proof}
Over \(\Omega\) the torus \(D_j\) is a product of restrictions of scalars of \(\Gm\) from the field factors of \(E_b\otimes_L\Omega\). Thus \(H^1(\Omega,D_j)=0\) by Hilbert 90. The torsor of comparisons at each stage therefore has a point. Choose tensor isomorphisms \(f_j:\omega|_{\operatorname{Isoc}_L(P_j)}\to\omega'|_{\operatorname{Isoc}_L(P_j)}\) independently.

On \(\operatorname{Isoc}_L(P_j)\) write \(f_{j+1}=f_j a_j\). Transport \(U_{j,g}\) by \(f_j\). The factor set remains \(c_j\), since \(f_j\) identifies the band actions. Restricting the next operator to this stage gives
\[
 f_j a_j b_j(g)U_{j,g}a_j^{-1}f_j^{-1}
       = f_j\bigl(b_j(g)a_j/g(a_j)\bigr)U_{j,g}f_j^{-1}.
\]
In the second expression we used semilinearity to move \(a_j^{-1}\) past \(U_{j,g}\). Thus \eqref{eq:edge} and local constancy persist without any compatibility assumption on the \(f_j\).
\end{proof}

For \(\omega'\) we use the same groups \(\widetilde G_j\) with the transition maps given by these transported cochains. In either case we give the inverse limit in \eqref{eq:arrowextension} the subspace topology from \(G\times\prod_jD_j(\Omega)\), with \(D_j(\Omega)\) discrete.

\subsection{The obstruction to lifting on the whole category}\label{sec:obstrarrow}
Give \(G\) its profinite topology and normalized Haar measure. A set is meagre if it is a countable union of nowhere dense sets. We determine how large the image of the projection of the inverse limit to \(G\) can be.

\begin{theorem}[Size of the subgroup admitting lifts]\label{th:arrowbound}
Every element of \(G\) admits an arrow at every finite stage. For any fibre functor \(\omega\) on \(\operatorname{Isoc}_L\) over \(\Omega\), the subgroup \(S(\omega)\) is Borel, meagre and of Haar measure zero.
\end{theorem}

At finite level this follows from \eqref{eq:cyclact} and Lemma~\ref{lem:transportomega}. On the union it will suffice for the bounds to consider the rational span of one weight. We prove Borel measurability separately in Lemma~\ref{lem:borelarrows}.

\begin{proof}[Proof of the bounds in Theorem~\ref{th:arrowbound}]

Fix \emph{any} fibre functor \(\omega\) over \(\Omega\). Apply Lemma~\ref{lem:transportomega} and write \(b_j\) for the resulting normalized transition cochains. They are locally constant. Choose distinct finite places \(v,v'\) of \(L\). Write \(1_v\) for the characteristic function of the places of \(\Lalg\) above \(v\). By \S\ref{sec:numberfields} we have weights
\[
                 \lambda_m=(1_v-1_{v'})/m!\in X_L,\qquad m\ge1 .
\]
Choose a strictly increasing subsequence of stages, relabelled \(P_m\), with \(\lambda_m\in P_m\). Write \(c_m\) for the carry cocycle of the retained stage \(P_m\). 

For each interval between retained stages multiply the successive cochains after restricting them to \(P_m\). The composite \(b_m\) still satisfies \eqref{eq:edge}, since the intermediate carry cocycles cancel. An arrow on this subsequence recovers its intervening coordinates uniquely by backwards substitution in \eqref{eq:arr}.

\proofstep{Removing roots of unity}Write \(\mu_\infty\subset\Omega^\times\) for the group of all roots of unity and \(M_{\mathrm{cyc}}=\Omega^\times/\mu_\infty\), written additively. This is a countable torsion-free discrete group. We first show that an element divisible by every factorial in this group must vanish, that is,
\begin{equation}\label{eq:reduced}
                     \bigcap_{m\ge1}m!M_{\mathrm{cyc}}=0 .
\end{equation}
Let \(x\) represent a class in the intersection and choose an intermediate field \(L\subset E\subset\Omega\), finite over \(L\), containing \(x\). For every prime \(\ell\), divisibility of the class gives \(x=y^\ell\) in \(\Omega\), since we can absorb a root of unity into \(y\). Write \(\mu_\ell\) for the \(\ell\)-th roots of unity. 

Take \(\ell\) odd and unramified in \(E\). Total ramification in \(\Q(\mu_\ell)\) gives \(E\cap\Q(\mu_\ell)=\Q\). Thus there is \(\gamma\in\Gal(\Omega/E)\) acting by squaring on \(\mu_\ell\). Each \(\eta\in\Gal(\Omega/E)\) sends \(y\) to \(\zeta y\) for some \(\zeta\in\mu_\ell\). Commutativity gives
\[
           \eta\left(\frac{y^2}{\gamma(y)}\right)
             =\frac{\zeta^2y^2}{\gamma(\zeta)\gamma(y)}
             =\frac{y^2}{\gamma(y)} .
\]
The quotient has \(\ell\)-th power \(x^2/\gamma(x)=x\). Thus \(x\) has an \(\ell\)-th root in the \emph{fixed} number field \(E\) for every sufficiently large prime \(\ell\). Its finite valuations all vanish. The free part of the unit group is finitely generated by the unit theorem \cite[Theorem~5.1]{ANT}, so the image of \(x\) there is zero as well. This proves \eqref{eq:reduced}.

\proofstep{The recurrence}Since the \(\lambda_m\) are Galois invariant we may work over \(\Omega\) itself. After inflation to \(\Gal(\Lalg/L)\), the evaluation of \(c_m\) at \(\lambda_m\) represents \(\alpha_{\lambda_m}\) by \eqref{eq:evaluatedinv} and the choice of the cyclic presentation. Evaluate \(b_m(g)\) and \(c_m(g,h)\) on \(\lambda_m\) and pass to \(M_{\mathrm{cyc}}\), writing the results as \(\beta_m(g)\) and \(\kappa_m(g,h)\). The relation \(\lambda_m=(m+1)\lambda_{m+1}\) turns the arrow equation \eqref{eq:arr} into
\begin{equation}\label{eq:div}
          x_m=\beta_m(g)+(m+1)x_{m+1}\qquad(m\ge1).
\end{equation}
Here \(x_m\) is the class of \(d_m(\lambda_m)\). If we subtract two solutions and iterate, the difference at the first index belongs to \(m!M_{\mathrm{cyc}}\) for every \(m\). By \eqref{eq:reduced} it vanishes. Torsion-freeness then gives uniqueness at every index.

Denote by \(S_{\mathrm{rat}}\) the set of \(g\) for which \eqref{eq:div} has a solution. It is exactly the locus of arrows on the subcategory supported on \(\Q(1_v-1_{v'})\). Indeed the sublattices \(\Z\lambda_m\) are cofinal there. Restricting an arrow gives a solution, and we can reverse the passage to the quotient as follows.

Lift the \(x_m\) to \(\Omega^\times\). The discrepancies in \eqref{eq:arr} evaluated on \(\lambda_m\) are roots of unity. Keep the first lift. Given the \(m\)-th lift, multiply the next one by a root of unity to remove the discrepancy, using surjectivity of the \((m+1)\)-st power map on \(\mu_\infty\). Extend by powers on each \(\Z\lambda_m\). This gives an arrow on the indicated subcategory. Extension to other weights is a further requirement.

In particular \(S_{\mathrm{rat}}\) is a subgroup of \(G\). Indeed \eqref{eq:edge} gives
\[
 \beta_m(g)+g\beta_m(h)+\kappa_m(g,h)
            =\beta_m(gh)+(m+1)\kappa_{m+1}(g,h).
\]
Thus the solutions over \(g,h\) give the solution
\begin{equation}\label{eq:S}
        x_m(gh)=x_m(g)+g x_m(h)+\kappa_m(g,h).
\end{equation}
The zero sequence works at the identity, and
\(-g^{-1}x_m(g)-\kappa_m(g^{-1},g)\) gives the inverse.

\proofstep{Fixing the first value}Fix \(x_1\in M_{\mathrm{cyc}}\). Equation~\eqref{eq:div} determines \(x_2\) wherever \(x_1-\beta_1(g)\) is divisible by two. This is a closed condition because \(\beta_1\) is locally constant and the group is discrete. At every further step impose divisibility of \(x_m-\beta_m(g)\) by \(m+1\) and divide uniquely on the closed set obtained. The intersection is exactly the locus where the prescribed \(x_1\) starts a solution. Each coordinate is continuous there.

\proofstep{Empty interior}Suppose one such closed set had interior. It would contain a coset \(g_0 G_E\) of an open subgroup \(G_E=\Gal(\Omega/E)\), where \(L\subset E\subset\Omega\) and \([E:L]<\infty\). On this coset \(x_1\) is constant and each \(x_m\) is continuous by the closed-set construction. 

Since \(S_{\mathrm{rat}}\) is a subgroup, \(G_E\subset S_{\mathrm{rat}}\). Solving \eqref{eq:S} for \(x_m(h)\) with \(g=g_0\) transports continuity to \(G_E\) for every \(m\).

We now use continuity to constrain a Brauer class. Compose \(x_m\) with any set section of \(\Omega^\times\to M_{\mathrm{cyc}}\). This lift is locally constant on \(G_E\). Equation~\eqref{eq:S} says that multiplying \(c_m(\lambda_m)\) by its coboundary gives a continuous cocycle valued in \(\mu_\infty\). Such cocycles have a restriction on their order that is independent of \(m\).

Choose a prime \(\ell>[E:\Q]+1\). We claim that the class of any such cocycle has order prime to \(\ell\). To see this, project to the group \(\mu_{\ell^\infty}\) of roots of unity of \(\ell\)-power order and write the resulting cocycle \(f\) additively. Since \([\Q(\zeta_\ell):\Q]=\ell-1>[E:\Q]\), \(E\) cannot contain \(\mu_\ell\). Thus some \(a\in G_E\) acts nontrivially on \(\mu_\ell\).

The central element \(a\) acts trivially in cohomology \cite[II, Example~1.27(d)]{Mil}. We give the degree-two calculation. The familiar degree-one argument is Sah's lemma \cite[Lemma~A.2, p.~15]{BR}. Write
\[
  \partial f(x,y,z)=x f(y,z)-f(xy,z)+f(x,yz)-f(x,y)=0 .
\]
Expand \(\partial f(a,g,h)-\partial f(g,a,h)+\partial f(g,h,a)\). The terms containing \(ag=ga\) and \(ah=ha\) cancel, leaving
\[
 (a-1)f(g,h)=t(g)+g t(h)-t(gh),\qquad
               t(g)=f(a,g)-f(g,a).
\]
Since \(a\) acts nontrivially on \(\mu_\ell\), the operator \(a-1\) acts invertibly on \(\mu_{\ell^\infty}\). Applying its inverse to \(t\) exhibits \(f\) as a coboundary. The prime-to-\(\ell\) part has finite image by compactness, so some integer prime to \(\ell\) kills it. This proves the claim.

To obtain the contradiction, inflate along \(\Gal(\Lalg/E)\to G_E\) and include the coefficients in \(\Lalg^\times\). The image in \(\Br(E)\) has order prime to \(\ell\). The lifted cochain changed only the representative, so this is also the restriction to \(E\) of the class of \(c_m(\lambda_m)\). At any \(w\mid v\) its invariant by \eqref{eq:evaluatedinv} and restriction is
\[
                 [E_w:L_v]/m!\pmod{\Z}
\]
and has order divisible by \(\ell\) for \(m\ge\ell\), since \(1\le [E_w:L_v]\le [E:L]\le [E:\Q]<\ell-1\). This is a contradiction in \(\Br(E)\).

\proofstep{Measure and category}All the closed sets above are therefore nowhere dense. Since \(M_{\mathrm{cyc}}\) is countable, \(S_{\mathrm{rat}}\) is a meagre \(F_\sigma\) subgroup, that is, a countable union of closed sets with empty interior. In particular it is Borel.

It also has Haar measure zero. Otherwise one of the closed sets \(C\subset S_{\mathrm{rat}}\) has positive measure. By regularity there is a clopen neighbourhood \(U\supset C\) of measure less than twice that of \(C\). Choose an open subgroup preserving \(U\) by translation. For any element \(h\) of this subgroup, \(C\) and \(hC\) lie in \(U\) and have total measure greater than that of \(U\). Thus they meet. The open subgroup lies in \(CC^{-1}\subset S_{\mathrm{rat}}\), contrary to Baire's theorem.

The set of \(g\) admitting an arrow on the full category lies in \(S_{\mathrm{rat}}\), hence is meagre and has Haar outer measure zero. These statements concern individual arrows, without any continuity requirement on their choice.
\end{proof}

The inclusion in \(S_{\mathrm{rat}}\) alone does not give Borel measurability. The projection of a closed set need not be Borel. Here each nonempty fibre is a torsor under the kernel of \eqref{eq:arrowextension}. This permits a choice of a single solution.

\begin{lemma}\label{lem:borelarrows}
The subgroup \(S(\omega)\) is Borel and \eqref{eq:arrowextension} admits a Borel section as a map of sets.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:transportomega} it suffices to work with \eqref{eq:arr} and the transported \(b_j\). The solution set is closed in the Polish space
\[
                        G\times\prod_j D_j(\Omega),
\]
since the factors after \(G\) are countable discrete groups and the \(b_j\) are locally constant. 

Let \(N\) be the group of solutions over the identity and \(N_j\) its projection to the first \(j\) coordinates. By normalization the constant identity sequence belongs to \(N\). Over a fixed \(g\) admitting an arrow, the set of extendible prefixes of length \(j\) is a coset of \(N_j\), by division of two solutions.

Order each countable factor by an enumeration. At each finite length the lexicographic order is a well-order, since we can minimize the coordinates successively. Require each finite prefix to be lexicographically least in its coset of \(N_j\). This is a closed condition on the product, since it is a condition on finitely many discrete coordinates.

For a nonempty fibre the least extendible prefixes are compatible, because the longer prefixes project onto the shorter ones. Their limit solves \eqref{eq:arr} since each equation uses only two adjacent coordinates. We thus obtain a closed set projecting injectively onto the full locus. The Lusin--Souslin theorem \cite[Theorem~14.3]{Tse} implies that its image is Borel.

The inverse on that Borel image is Borel by the same theorem applied to Borel subsets of the closed set. This selects individual arrows. The argument gives neither a continuous section nor a section compatible with composition.
\end{proof}

The calculation also shows why the cochains between stages cannot in general be replaced by one factor set over \(\Omega\).

\begin{corollary}[Obstruction to a single cyclotomic factor set]\label{cor:nococycle}
There is no \(2\)-cocycle \(G\times G\to D_X(\Omega)\) whose projection to each \(D_{P_j}(\Omega)\) is continuous and inflates to the class \(\alpha_{P_j}\) in \(H^2(L,D_{P_j})\).
\end{corollary}
\begin{proof}
Choose a prime \(\ell>[L:\Q]+1\) and distinct finite places \(v,v'\) of \(L\). Evaluate the cocycle on \(\lambda=(1_v-1_{v'})/\ell\). Since \(\lambda/n\in X_L\) is Galois invariant for every \(n>0\), each value has roots of every order in \(\Omega^\times\). By \eqref{eq:reduced} it belongs to \(\mu_\infty\). The evaluated cocycle is continuous, since \(\lambda\) occurs at a finite stage. The preceding calculation with \(E=L\) excludes a class of order \(\ell\). But the invariant at \(v\) is \(1/\ell\) by \eqref{eq:evaluatedinv}.
\end{proof}

For \(L=\Q\) one may take \(\ell=3\) and the two primes of \S\ref{sec:cubic}. The distinction is in the coefficients. In \eqref{eq:descent} the cocycle is defined on \(\Gal(\Qalg/\Q)\) and takes values in \(D_X(\Qalg)\). Over \(\Qalg\) the vanishing \eqref{eq:reduced} fails.

\subsection{A dense subgroup with a multiplicative lift}\label{sec:dense}

For the rest of the section take \(L=\Q\), \(\Omega=\Q^{\mathrm{cycl}}\), \(G=\Gal(\Omega/\Q)\) and \(\Gamma=\Gal(\Qalg/\Q)\).

Theorem~\ref{th:arrowbound} holds for every fibre functor, independently of the cyclic tower. We now make a particular choice of tower to show that the subgroup of measure zero can be dense. We construct a dense subgroup on which the equations for an arrow and for composition can both be solved by a finite product. It suffices that the chosen Galois element act trivially on every sufficiently late cyclic field. We first impose a stronger condition that is independent of the fields. We will also see how to recover the weight labels from the resulting action.

Via the action on roots of unity write
\[
 G=\prod_\ell\Z_\ell^\times,\qquad
 G_0=\bigoplus_\ell\Z_\ell^\times,\qquad
 \Gamma_0=\{\gamma\in\Gamma:\gamma|_\Omega\in G_0\}.
\]
Elements of \(G_0\) have only finitely many nonidentity coordinates. Since any finite list of coordinates occurs, \(G_0\) is dense. So is \(\Gamma_0\), by openness of the quotient map. Give both groups their subspace topologies. Write \(r_{jm}:D_m\to D_j\) for restriction when \(m\ge j\), with \(r_{jj}=\id\).

Choose the prime conductors \(\ell_m\) of the fields \(K_m\) strictly increasing, as permitted by Lemma~\ref{lem:cyclotomic}. Compute \(b_m\) over \(K_m K_{m+1}\) as in \eqref{eq:edge}. For \(g\in G_0\) iterate \eqref{eq:arr} backwards from the identity on the later stages. This gives
\begin{equation}\label{eq:finiteprod}
                 d_j(g)=\prod_{m\ge j}r_{jm}(b_m(g))\in D_j(\Omega).
\end{equation}
Only finitely many factors differ from \(1\), since \(b_m(1)=1\) and \(b_m\) factors through \(K_m K_{m+1}\). Given the support of \(g\), stop when \(\ell_m\) exceeds every prime in that support. Separating the first factor gives the comparison equation. For the product law multiply \eqref{eq:edge} on an interval long enough for both \(g\) and \(h\). The intermediate \(c_m\)'s cancel and the last one is trivial. We obtain
\begin{equation}\label{eq:honest}
 d_j=b_j\, r_j(d_{j+1}),\qquad
 d_j(g)\,g(d_j(h))\,c_j(g,h)=d_j(gh).
\end{equation}
Consequently \(\rho(d_j(g))A_g\) gives a genuine \(G_0\)-action on the \(\Omega\)-space \eqref{eq:cyclact}. The first equality identifies the actions before and after each enlargement.

\proofstep{The weight of a vector}The finite-stage matrices are constant near the identity, but the corrections from later stages can still vary. This distinction allows us to recover the weights from the action alone.

Two functions have the same \emph{germ at \(1\)} if they agree on some neighbourhood of \(1\) in \(\Gamma_0\). For \(\lambda\in P_j\) the germ \(\chi_\lambda\) takes values in \(\Qalg^\times\) and is given by
\begin{equation}\label{eq:germ}
        \chi_\lambda(\gamma)=d_j(\gamma|_\Omega)(\lambda).
\end{equation}
This germ is independent of \(j\). Passing from \(j\) to a later stage removes only finitely many factors, each identically one near \(1\). We have \(\chi_{\lambda+\mu}=\chi_\lambda\chi_\mu\). The functions need not be continuous. We often omit restriction to \(\Omega\) in their arguments.

The next lemma plays the role of Lemma~\ref{lem:sep} for the whole tower. There we separated the eigenvalues on one lattice. Here we separate the functions seen arbitrarily close to the identity.

\begin{lemma}\label{lem:germsep}
One can choose \(b_m\) successively so that the germs \(\chi_\lambda\) are pairwise distinct.
\end{lemma}
\begin{proof}
For each \(m\ge2\) fix a prime of \(\Qalg\) over \(\ell_m\). Total ramification in \(K_m\) allows us to lift \(\sigma_m\) to an element \(\gamma_m\) of the inertia group at this prime. Then \(\gamma_m\) fixes roots of unity of order prime to \(\ell_m\), so \(\gamma_m\in\Gamma_0\). Also \(\gamma_m\to1\), since a fixed number field ramifies at only finitely many primes. We chose \(\ell_m\) unramified in \(H_m\), so \(\gamma_m\) fixes \(H_m\) as well.

Keep \(b_{m-1}\) fixed. For \(j<m\) only \(b_{m-1}\) and \(b_m\) can contribute to \(d_j(\gamma_m)\), since a factor can vary only on its two cyclic fields. We will make \(d_{m-1}(\gamma_m)\) injective on \(P_{m-1}\). To do so, replace the initial solution \(b_m(g)\) by
\[
                   b_m(g)\,a/g(a),\qquad a\in D_m(K_m).
\]
This preserves \eqref{eq:edge} and the field of definition. 

Choose a new rational prime for each basis orbit of \(P_m\), split completely in \(H_mK_mK_{m+1}\). Avoid the divisors of all the original coordinates of \(b_{m-1}(\gamma_m)\) and \(b_m(\gamma_m)\). For an orbit representative \(b\), choose one prime over its new prime in the compositum. In \(E_bK_m\) prescribe the valuation of \(a(b)\) to be one at the prime below it, and zero at all other primes over the new rational primes. Use weak approximation in each factor.

At the selected prime, the coordinates of \(a\) have valuations \(\delta_{bb'}\) for basis elements \(b'\) of \(P_m\). All coordinates of \(\gamma_m(a)\) have valuation zero there. Indeed \(\gamma_m\) fixes \(H_m\) and acts nontrivially on \(K_m\), so it moves the prime above the completely split rational prime. Conjugate the selected primes by \(\Gal(H_mK_m/K_m)\) and extend them to the compositum. This gives the other basis coordinates.

Consequently the valuations of \(d_{m-1}(\gamma_m)\) on \(P_{m-1}\) are precisely the coordinates of the inclusion \(P_{m-1}\subset P_m\). Later corrections cannot change them. For \(i>m\) the element \(\gamma_m\) acts trivially on \(K_i K_{i+1}\), so \(b_i(\gamma_m)=1\).

Any two distinct weights lie in \(P_{m-1}\) for all sufficiently large \(m\). For each such \(m\), some basis coordinate of \(P_m\) distinguishes them. The corresponding valuation distinguishes their values in \eqref{eq:germ} along a sequence tending to \(1\), as required.
\end{proof}

With these choices we can recognize the objects from their actions alone. The following condition on the germs takes the place of continuity on \(G_0\).

\begin{theorem}[Recovery of the weights from germs]\label{th:germ}
Fix the transition cochains of Lemma~\ref{lem:germsep} and the resulting germs \(\chi_\lambda\). The following category, with ordinary tensor product over \(\Qalg\), is symmetrically tensor equivalent to \(\I\).
\begin{itemize}
\item An object is a finite-dimensional \(\Qalg\)-space \(W\) with a genuine semilinear action \(R\) of \(\Gamma_0\). It must admit a basis \(w_i\) such that, for some \(\lambda_i\in X\),
\[
                R_\gamma w_i=\chi_{\lambda_i}(\gamma)w_i
                       \quad\text{for all \(\gamma\) sufficiently close to \(1\).}
\]
\item The maps are all \(\Qalg\)-linear intertwiners.
\end{itemize}
Neither a grading nor a basis is part of the object. Any nonzero weight forces discontinuity on the discrete space \(W\). Equivalently one may use semilinear \(G_0\)-actions over \(\Omega\), with the same test after scalar extension to \(\Qalg\).
\end{theorem}
\begin{proof}
In the notation of \eqref{eq:recovery}, set \(R_\gamma=\rho(d_j(\gamma))S_\gamma\) on the space over \(\Qalg\). Equation \eqref{eq:honest} proves the action and its compatibility with transitions. For \(\gamma\) close to \(1\), \(S_\gamma\) fixes the finitely many vectors of any given homogeneous basis. The correcting factor acts on them by the required germs.

\proofstep{Recovering the grading}Conversely, let \(W_\lambda\) consist of all vectors satisfying the displayed condition with germ \(\chi_\lambda\). This is a \(\Qalg\)-subspace, since every scalar is fixed on some open subgroup. In a basis as in the statement, express a vector of \(W_\lambda\) in coordinates and shrink the subgroup to fix those coordinates. Every nonzero coordinate must have germ \(\chi_\lambda\). By Lemma~\ref{lem:germsep}, precisely the basis vectors of label \(\lambda\) can have nonzero coefficients. Hence \(W=\bigoplus_\lambda W_\lambda\), and every intertwiner preserves this decomposition.

Choose \(j\) containing all the labels. To use the grading we must check how it transforms. For \(g\in\Gamma_0\) fixed and \(h\) sufficiently near \(1\), apply \eqref{eq:honest} in both orders. The quotient \(G_0\) is abelian and \(c_j\) is symmetric. Since \(h\) fixes \(d_j(g)\), cancellation gives \(g(d_j(h))=d_j(h)\).

Also \(d_j(g^{-1}hg)=d_j(h)\), since \(d_j\) factors through \(G_0\). For \(h\) sufficiently close to \(1\), the identity \(R_hR_g=R_gR_{g^{-1}hg}\) therefore gives
\[
          R_hR_g w=g\bigl(d_j(h)(\lambda)\bigr)R_g w
                  =d_j(h)(g\lambda)R_g w\quad(w\in W_\lambda).
\]
In the second equality we used the action on the character lattice as well as that on scalars. Thus \(R_g W_\lambda=W_{g\lambda}\).

\proofstep{Recovering the matrix}Let \(\rho\) denote the recovered weight action. Put \(S_g=\rho(d_j(g))^{-1}R_g\). Its factor set is \(c_j\) by \eqref{eq:honest}, and \(S\) fixes a homogeneous basis near \(1\).

Choose a finite Galois extension \(M/\Q\) containing \(H_jK_j\) such that \(N=\Gamma_0\cap\Gamma_M\) fixes this basis under \(S\). Its fixed space is precisely the \(M\)-span of the basis, by density in \(\Gamma_M\). For \(h\in N\), both mixed carries in \(S_hS_g=S_gS_{g^{-1}hg}\) vanish, so \(S_g\) preserves the span. Density also gives \(\Gamma_0/N=\Gal(M/\Q)\). We now have twisted descent over a finite group.

Take ordinary invariants under \(\Gal(M/K_j)\) and use a lift of \(\sigma_j\). As in \eqref{eq:recovery}, the resulting \(F\) has \(n_j\)-th power acting by \(u_\lambda\) on \(W_\lambda\). This recovers the requisite matrix.

The constructions are inverse on objects and on intertwiners, since these preserve the recovered weights and commute with the corrections. The product of germs gives the ordinary tensor constraints. 

Finally \(S=R\) on \(\Gal(\Qalg/\Omega)\). Galois descent there gives the equivalent \(\Omega\)-description. The basis in the test may still require \(\Qalg\), since the weights need not split over \(\Omega\).
\end{proof}

\proofstep{Necessity of the condition on germs}Dropping the condition admits additional objects. On a line take the ordinary action on scalars multiplied by the product of the quadratic characters modulo all odd primes. This is well defined on \(G_0\). Its tensor square is the unit, so its possible weight satisfies \(2\lambda=0\) and must be zero. But the product is nontrivial arbitrarily close to \(1\), even after a basis change, since the scalar changing the basis is fixed near \(1\).

Conversely, requiring continuity on the discrete space \(W\) would allow only weight zero. Thus density does not supply continuous descent to \(G\). 

The prescribed germs still depend on the cyclic algebras and on their transitions. On the inverse image of any fixed finite subproduct of \(G_0\) the action is continuous, since \eqref{eq:finiteprod} is then uniformly finite. The test by germs characterizes the category without giving a decision procedure for an arbitrary function on an infinite group.

\subsection{Eventual triviality on the cyclic fields}\label{sec:ev}

The product \eqref{eq:finiteprod} is finite whenever the restrictions to the cyclic fields eventually become trivial. We now choose the transition cochains so that this condition is also necessary. Put
\[
  G_{\mathrm{ev}}=\{g\in G : g|_{K_m}=1\ \text{for all sufficiently large }m\}.
\]
This group contains \(G_0\) strictly. For example, take nonidentity principal units at all the \(\ell_m\) and identity elsewhere. Here and below \(K_m=\Q(\zeta_{\ell_m})\).

\begin{proposition}\label{prop:exactlocus}
One can choose the tower and the transition cochains in Lemma~\ref{lem:germsep} so that for the resulting fibre functor \(\omega\) the following conditions on \(g\in G\) are equivalent.
\begin{enumerate}
\item There is an arrow over \(g\) on \(\I\).
\item There is such an arrow on the subcategory supported on \(\Q(1_2-1_5)\).
\item \(g\in G_{\mathrm{ev}}\).
\end{enumerate}
The arrows on \(G_{\mathrm{ev}}\) can be chosen multiplicatively. Theorem~\ref{th:germ} holds also with this group and its inverse image in \(\Gamma\).
\end{proposition}
\begin{proof}
We will force a nonzero valuation of a single algebraic number at a new prime for each nontrivial restriction of \(g\).

\proofstep{The lattices}Write \(\lambda=1_2-1_5\) and include it in \(P_1\). After fixing \(P_m,H_m,K_m\), choose an odd prime \(q_m\) unramified in \(H_m K_m\) and larger than the absolute values of all basis coefficients of \(\lambda\) in \(P_m\). Include \(\lambda/q_m\) in \(P_{m+1}\) and take \(\ell_{m+1}\ne q_m\). The extra weight belongs to \(X\) by \S\ref{sec:cyclic}. We may still include the next weight of any enumeration of \(X\).

\proofstep{The transition cochains}Choose \(a\) as in Lemma~\ref{lem:germsep}, now also at \(m=1\). Take distinct primes for all the orbits and all the stages. We impose two more requirements on each such prime \(r\).
First, avoid the divisors of all the coordinates of the earlier cochains and of the \emph{unmodified} \(b_m\), at every argument. This excludes only finitely many primes. At any remaining prime those cochains take unit values on \(\lambda\), since evaluation is a product of integral powers of their coordinates. 

Second, require
\[
      r\equiv-1\bmod q_m,\qquad
      r\text{ split completely in }H_m K_m K_{m+1}.
\]
These conditions are compatible by Chebotarev \cite[Theorem~8.31]{ANT}. Indeed the displayed field is unramified at \(q_m\), whereas \(\Q(\zeta_{q_m})\) is totally ramified there.

\proofstep{A valuation that detects a nontrivial restriction}Choose an orbit on which the coefficient of \(\lambda\) is \(c\ne0\). It is constant on that orbit by rational invariance. At the prime \(r\) for this orbit, \(a(\lambda)\in K_m^\times\) has valuation \(c\) at one prime over \(r\) and zero at all the others. 

To see this, multiply the conjugate coordinates in that orbit. This takes the norm from \(E_bK_m\) to \(K_m\), raised to \(c\). Only the prescribed prime contributes. Every nonidentity element of \(\Gal(K_m/\Q)\) moves its restriction to \(K_m\). At any extension of this valuation, normalized by \(v_r(r)=1\), we have therefore arranged
\[
   v_r\left(\prod_{j=1}^m b_j(g)(\lambda)\right)=c
                 \qquad\text{if }g|_{K_m}\ne1 .
\]

\proofstep{The obstruction on one direction}An arrow on the rational direction already gives, by iterating \eqref{eq:arr},
\[
 e_1(\lambda)=
  \left(\prod_{j=1}^m b_j(g)(\lambda)\right)
           e_{m+1}(\lambda/q_m)^{q_m}.
\]
Indeed on \(P_j\cap\Q\lambda\) matrix units force the correction to be scalar on each weight, and tensor compatibility makes these scalars a character \(e_j\). The weights on this line are rational, so its values lie in \(\Omega^\times\). 

The denominators of \(v_r\) on a finite cyclotomic field divide \((r-1)r^a\) for some \(a\ge0\), since roots of unity of order prime to \(r\) give unramified extensions and the \(r\)-power part is totally ramified \cite[Proposition~6.2(c,d) and Theorem~6.4(c), pp.~96, 99]{ANT}. Since \(r\equiv-1\bmod q_m\) and \(q_m\) is odd, this integer is prime to \(q_m\). For \(g|_{K_m}\ne1\) we obtain
\[
  v_r(e_1(\lambda))
       = c+q_m v_r\bigl(e_{m+1}(\lambda/q_m)\bigr)\ne0,
\]
since \(0<|c|<q_m\). All later choices enter only through the \(q_m\)-th power in the tail. Infinitely many nontrivial restrictions would give infinitely many prime divisors of the one number \(e_1(\lambda)\), which is impossible.

\proofstep{Sufficiency and recovery of the action}Conversely, on \(G_{\mathrm{ev}}\) the product \eqref{eq:finiteprod} is finite and \eqref{eq:honest} still holds. This proves both existence and multiplicativity. To compute it one needs a bound on the indices with nonidentity restriction. 

Put \(\Gamma_{\mathrm{ev}}=\{\gamma\in\Gamma:\gamma|_\Omega\in G_{\mathrm{ev}}\}\). For Theorem~\ref{th:germ} we now test the germs on this larger group. Their restrictions to \(\Gamma_0\) still separate the weights, by the same \(\gamma_m\). Thus the test first gives the same direct sum decomposition. 

For any \(g\in\Gamma_{\mathrm{ev}}\), \(d_j(g)\) has algebraic coordinates. Every sufficiently small \(h\) fixes it. Since \(G_{\mathrm{ev}}\) is abelian, \eqref{eq:honest} in both orders again gives \(g(d_j(h))=d_j(h)\). This proves that \(R_g\) carries the recovered weight \(\lambda\) to \(g\lambda\). 

Untwisting therefore fixes a basis near \(1\), now in \(\Gamma_{\mathrm{ev}}\). For the resulting finite Galois field \(M\), the subgroup \(\Gamma_{\mathrm{ev}}\cap\Gamma_M\) contains \(\Gamma_0\cap\Gamma_M\) and is dense in \(\Gamma_M\). The same descent gives a matrix recovering the entire action, including \(g\). Conversely the finite-stage lifts fix a homogeneous basis near \(1\) before twisting, so their twists satisfy the larger test. Here too the condition on germs is essential. For the excluded quadratic character take the product just at the \(\ell_m\), which is finite on every element of \(G_{\mathrm{ev}}\).
\end{proof}

For this fibre functor the exact sequence \eqref{eq:arrowextension} splits over the whole of \(S(\omega)=G_{\mathrm{ev}}\), and \(S(\omega)\) is dense since it contains \(G_0\). One rational direction detects every failure of \eqref{eq:arr}. For arbitrary transition cochains this direction gave the bound in Theorem~\ref{th:arrowbound}.

\subsection{Dependence of the subgroup on the fibre functor}\label{sec:cut}

We next vary the fibre functor. Recall that
\[
  S(\omega)=\{g\in G:\text{there is an arrow of }\omega\text{ over }g\}.
\]
Changing only the identifications between stages lets us impose a sequence of finite field restrictions on this group. The key is to choose a discrepancy in \eqref{eq:onecomparison} that is visible on the single weight \(1_2-1_5\).

\begin{proposition}\label{prop:cut}
Let \(\omega\) be any fibre functor over \(\Omega\), and let \(F_m\subset\Omega\) be finite extensions of \(\Q\), with no nesting assumption. Put
\[
       T=\{g\in G:g|_{F_m}=1\text{ for all sufficiently large }m\}.
\]
There is a fibre functor \(\omega'\) over \(\Omega\) with
\[
                     S(\omega')=S(\omega)\cap T .
\]
Over \(T\) the construction identifies the two groups of individual arrows, compatibly with the projection to \(T\).
\end{proposition}
\begin{proof}
\proofstep{A functional on each stage}Pass to a cofinal subsequence of the lattices, starting with \(\lambda=1_2-1_5\in P_1\). Given \(P_m\), clear denominators in the mean of a weight over the places above \(2\). This gives a Galois-invariant integral functional
\[
 v_m(\mu)=n_m\sum_{w\mid 2}
       \frac{[H_{m,w}:\Q_2]}{[H_m:\Q]}\,\mu(y_w),\qquad
                  n_m=v_m(\lambda)>0
\]
on \(P_m\). Here \(H_m\) is a Galois field of definition of the weights and \(y_w\) extends \(w\). The normalization follows because \(\lambda\) is identically one above \(2\).

Choose an odd prime \(q_m>n_m\) unramified in \(F_m\). Take the next stage far enough to contain \(\lambda/q_m\). This constructs the subsequence before we change any gluing.

\proofstep{Changing the comparisons}Use Lemma~\ref{lem:transportomega} to write the arrow equations for \(\omega\) on this subsequence, with transition cochains \(b_m\). They still have finite range. 

Choose distinct rational primes \(r_m\) successively, split completely in \(F_m\) and congruent to \(-1\) modulo \(q_m\). At step \(m\) avoid the prime divisors of all the \(b_m(g)(\lambda)\) and of the earlier modified terms evaluated on \(\lambda\), for all \(g\). This is a finite exclusion. Each \(F_m\) is Galois over \(\Q\) because it lies in the abelian extension \(\Omega\), and the same disjointness argument as in Proposition~\ref{prop:exactlocus} applies. We need no disjointness from the fields of the \(b_m\).

By weak approximation choose \(x_m\in F_m^\times\) of valuation one at a single prime over \(r_m\) and valuation zero at the others. Make the change
\[
 a_m(\mu)=x_m^{v_m(\mu)},\qquad
 \widetilde b_m(g)=b_m(g)\,a_m/g(a_m).
\]
Invariance of \(v_m\) makes it a cocharacter of \(D_m\) over \(\Q\). Thus \(a_m\in D_m(F_m)\), even for a nonsplit torus, and \((g a_m)(\mu)=g(x_m)^{v_m(\mu)}\).

To obtain \(\omega'\), keep a copy of \(\omega\) on each selected stage. Use \(a_m\) to identify the restriction of the next copy with the current one. Over longer intervals compose the identifications. 

Take the value on an object from the first stage containing it. Compute morphisms, tensor constraints and exact sequences at a common stage and transport them back. The result is independent of that stage because the identifications are tensor isomorphisms. Faithfulness and exactness follow there as well. This gives a fibre functor on the same category, and the transport calculation in Lemma~\ref{lem:transportomega} gives exactly \(\widetilde b_m\).

\proofstep{Necessity of the field restrictions}If \(g|_{F_m}\ne1\), it moves the selected prime, whose decomposition group is trivial. At any prolongation of that prime the product of \(\widetilde b_j(g)(\lambda)\) through \(m\) has valuation \(n_m\). Indeed \(x_m/g(x_m)\) has valuation one and every other factor is a unit. For the coordinates \(d_j\) of an arrow of \(\omega'\), iteration of \eqref{eq:arr} gives
\[
 v_{r_m}\bigl(d_1(\lambda)\bigr)
   = n_m+q_m v_{r_m}\bigl(d_{m+1}(\lambda/q_m)\bigr)\ne0 .
\]
All later modifications enter only through a \(q_m\)-th power. As in Proposition~\ref{prop:exactlocus}, the denominator of \(v_{r_m}(d_{m+1}(\lambda/q_m))\) divides \((r_m-1)r_m^a\) for some \(a\). This is prime to \(q_m\) and \(0<n_m<q_m\). Since \(d_1(\lambda)\) has only finitely many prime divisors, \(g\) fixes \(F_m\) for all sufficiently large \(m\). This proves \(S(\omega')\subseteq T\).

\proofstep{The arrows that remain}For \(g\in T\), the two systems agree on a tail, on every weight. The identification of arrows can be written
\[
  d_j\longmapsto d_j\,t_j(g),\qquad
  t_j(g)=\prod_{m\ge j}r_{jm}\bigl(a_m/g(a_m)\bigr).
\]
These products are finite. They give a bijection on solutions of \eqref{eq:arr}, and \(t_j(gh)=t_j(g)g(t_j(h))\) shows that it respects \eqref{eq:arrprod}. This proves the asserted equality and the compatibility with composition.
\end{proof}

\begin{corollary}\label{cor:trivial}
For any fibre functor \(\omega\) over \(\Omega\) and closed subgroup \(L\le G\), there is a fibre functor \(\omega'\) with
\[
             S(\omega')=S(\omega)\cap L .
\]
The two functors are tensor isomorphic on every finite stage.
\end{corollary}
\begin{proof}
Exhaust the fixed field \(\Omega^L\) by an increasing sequence \(F_m\) of finite subfields. Here \(T=L\). Indeed, since these \(F_m\) are increasing, fixing the tail is equivalent to fixing the union \(\Omega^L\), and \(L\) is closed. The finite-stage isomorphisms follow from \(H^1(\Omega,D_j)=0\), as in Lemma~\ref{lem:transportomega}.
\end{proof}

In particular, \(L=\{1\}\) gives a fibre functor admitting only the identity. Thus the intersection of \(S(\omega)\) over all fibre functors is trivial. On the other hand Proposition~\ref{prop:exactlocus} gives a dense subgroup with multiplicative lifts.

To see what changes for an individual element, take \(g\) acting by inversion on all roots of unity of \(2\)-power order and trivially on those of odd order. The conductors in Proposition~\ref{prop:exactlocus} are odd, so \(g\) admits an arrow there. Taking \(F_m=\Q(i)\) at every stage removes it. 

The finite-stage functors remain isomorphic throughout. These examples concern rational points of the arrow torsors. Their faithful flatness is unchanged.

\newpage
\subsection{The semilinear action on the dense subgroup}
A finite diagram requires only the changes of operators in Proposition~\ref{prop:cycltransition}. An arrow on the whole category must also respect all later stages. For the subgroup of Proposition~\ref{prop:exactlocus}, the construction reduces to a finite product for each element and each object.

\proofstep{The fields}Choose strictly increasing prime conductors \(\ell_j\) and put \(\lambda=1_2-1_5\) in \(P_1\). Given \(P_j,H_j,K_j\), write \(\lambda=\sum_O c_O\sum_{b\in O}b\), where \(O\) runs through the basis orbits of \(P_j\). This is possible since \(\Gamma\) fixes \(\lambda\). Choose an odd prime \(q_j>\max_O|c_O|\) unramified in \(H_jK_j\). Include \(\lambda/q_j\) in \(P_{j+1}\) and require \(\ell_{j+1}\ne q_j\).

\proofstep{The comparisons}Once \(K_{j+1}\) is fixed, make the choices of Lemma~\ref{lem:germsep} and Proposition~\ref{prop:exactlocus} together for \(b_j\). Use fresh primes \(r\equiv-1\bmod q_j\) split completely in \(H_jK_jK_{j+1}\), avoiding the earlier supports and the support of the unmodified cochain. The resulting fibre functor satisfies
\[
  S(\omega)=G_{\mathrm{ev}}
  :=\{g\in G:g|_{K_j}=1\text{ for all sufficiently large }j\}.
\]
This subgroup depends on the tower and strictly contains the dense subgroup \(G_0\) of \S\ref{sec:dense}.

\proofstep{The operator}Given \(g\in G_{\mathrm{ev}}\) and a bound on the indices of its nonidentity restrictions, compute the product in \eqref{eq:finiteprod} up to that bound. The corrected lifts give a genuine semilinear action. 

On \(G_0\) the action near \(1\) recovers the weights after extension to \(\overline\Q\). It is discontinuous for the discrete topology on every object with a nonzero weight. Theorem~\ref{th:germ} describes the image and gives the tensor equivalence with all intertwiners.

In this section we chose the cyclic presentations in order to lift Galois elements. A different application of Theorem~\ref{th:matrices} starts with an operator supplied by geometry. In that case the operator itself restricts the choice of cyclic field.

\clearpage
\part{Frobenius and abelian varieties}\label{part:elliptic}
\section{Cyclic presentations with a specified Frobenius}\label{sec:elliptic}

Honda computes the endomorphism algebra of a reduction of a CM abelian variety as a cyclic algebra in the setting of \cite[Propositions~8 and~9, pp.~90--92]{Hon}. Here we fix the endomorphism that is to act as the generator.

For a simple object the Brauer class determines the cyclic parameter only up to a norm, once the cyclic field and its generator have been fixed. Frobenius on an abelian variety gives more. It specifies an element of the endomorphism algebra. We determine which cyclic fields admit this element as the semilinear operator, and how the different presentations of the resulting tensor category are related. We call the specified element the \emph{marking}.

\subsection{The field of scalars and the power of the operator}\label{sec:markedfield}

Let \(D\) be a central division algebra of degree \(n\) over a number field \(E\). Fix \(\pi\in D^\times\). For a cyclic subfield \(L/E\) of degree \(n\) in \(D\) and a generator \(\tau\) of \(\Gal(L/E)\), view \(D\) as a right \(L\)-vector space. Put \(F(v)=v\pi\). Then \(F(va)=F(v)\tau(a)\) for every \(v\in D\) and every \(a\in L\) if and only if
\begin{equation}\label{eq:rightmark}
                     \pi^{-1}a\pi=\tau(a)\qquad(a\in L).
\end{equation}
This fixes the direction of conjugation. Right multiplications compose in reverse order.

\proofstep{The field is given inside \(D\)}One element \(z\in D\) suffices. First check that \(1,z,\ldots,z^{n-1}\) are linearly independent over \(E\) and span a space containing \(z^n\). That space is then the field \(E[z]\), since \(D\) is a division algebra. Check that \(\pi^{-1}z\pi\) belongs to this space and that the first positive \(j\) with \(\pi^{-j}z\pi^j=z\) is \(n\). Only \(1\le j\le n\) need be tried. The restricted automorphism now has order \(n\), so the field is cyclic and \eqref{eq:rightmark} holds. Conversely every admissible field is obtained from any of its primitive elements. Two such elements give the same embedded field exactly when their power bases span the same subspace. This decides a proposed generator. It gives no bound for finding one.

Suppose \eqref{eq:rightmark} holds. For a primitive element \(a\) of \(L/E\), left multiplication by \(a\) has eigenvectors \(1,\pi,\ldots,\pi^{n-1}\) with distinct eigenvalues \(\tau^i(a)\). These vectors form an \(L\)-basis by dimension. The centralizer of \(L\) is the eigenspace with eigenvalue \(a\), namely \(L\) itself. As \(\pi^n\) centralizes \(L\) and commutes with \(\pi\), it belongs to \(E^\times\). In this basis \(F\) is the companion operator \eqref{eq:companion} with parameter \(\pi^n\). Its commutant among \(L\)-linear maps consists of the left multiplications by \(D\), since \(L\) and \(\pi\) generate \(D\).

If we forget the marking but keep \(L\) and \(\tau\), all other right multipliers inducing \(\tau\) are \(c\pi\) with \(c\in L^\times\), by the centralizer calculation. Their \(n\)-th powers are \(\Nm_{L/E}(c)\pi^n\). Thus a marking fixes the parameter within its norm coset.

Now let \(L/E\) be an abstract cyclic extension of degree \(n\), with generator \(\tau\). Assume that \(\pi^n=a\) belongs to \(E^\times\).

\begin{lemma}\label{lem:markedcriterion}
An embedding \(L\hookrightarrow D\) satisfying \eqref{eq:rightmark} exists if and only if
\begin{equation}\label{eq:markedclass}
            [(L/E,\tau,a)]=-[D]\qquad\text{in }\Br(E).
\end{equation}
All such embeddings are conjugate under the centralizer of \(\pi\) in \(D^\times\).
\end{lemma}

\begin{proof}

Write \(A=(L/E,\tau,a)\) and let \(U\) denote its cyclic generator. Given such an embedding, sending \(U\) to \(\pi\) defines an isomorphism \(A\to D^\opp\) by the power basis above. The opposite algebra occurs because the action is by right multiplication.

Conversely, \eqref{eq:markedclass} gives an isomorphism \(A\simeq D^\opp\), since the degrees agree (\href{https://stacks.math.columbia.edu/tag/074K}{Stacks, Tag 074K}). With multiplication tables, one finds such an isomorphism by enumerating invertible \(E\)-linear maps by height and testing products of basis elements. The existence just proved guarantees termination. Write \(j\) for the image of \(U\). We must arrange that \(j\) becomes \(\pi\). By the cyclic basis, \(1,j,\ldots,j^{n-1}\) are linearly independent over \(E\). Hence \(T^n-a\) is the minimal polynomial of \(j\). It is irreducible since \(D\) is a division algebra. The same polynomial annihilates \(\pi\), so \(j\mapsto\pi\) identifies the two subfields they generate.

By \href{https://stacks.math.columbia.edu/tag/074Q}{Skolem--Noether} this identification extends to conjugation in \(D\). Concretely, solve \(xj=\pi x\) in \(D\) by linear algebra over \(E\). Any nonzero solution is invertible. Conjugate the image of \(L\) by \(x\). The resulting embedding satisfies \eqref{eq:rightmark}.

Any two such embeddings differ by conjugation by an element commuting with \(\pi\). Indeed, each extends to an isomorphism \(A\to D^\opp\) sending \(U\) to \(\pi\). Composing one with the inverse of the other gives an inner automorphism fixing \(\pi\). Conversely, these conjugations preserve the marking.
\end{proof}

By \eqref{eq:ABHN}, the criterion reduces to equality of local invariants. It concerns a single marked algebra. The choice of a common cyclic field for a family of objects is the separate problem treated in \S\ref{sec:splitsep}.

\proofstep{The quaternion case}For a quaternion division algebra a nonscalar \(\pi\) with \(\pi^2\in E^\times\) gives a particularly simple answer. The involution \(z\mapsto\pi^{-1}z\pi\) has fixed space \(E(\pi)\). Indeed an element outside \(E(\pi)\) commuting with \(\pi\) would generate, together with \(E(\pi)\), a commutative subalgebra of dimension four, necessarily all of \(D\). The negative eigenspace is therefore a plane. Every nonzero vector \(z\) in this plane has reduced trace zero, since conjugation preserves the trace and sends \(z\) to \(-z\). Hence \(z^2\in E^\times\), and \(E(z)\) is a quadratic field. Conversely the trace-zero line of every quadratic field satisfying \eqref{eq:rightmark} lies in this plane. Its lines therefore classify the embedded fields.

We apply the criterion to the two columns compared in \eqref{eq:smallchange}. Both have \(F^2=-2\), one over \(\Q(i)\) and one over \(\Q(\sqrt{-3})\). We will obtain the marking from an elliptic curve over \(\F_2\), then realize the whole tensor category generated by its column before choosing a line.

\subsection{Frobenius on an elliptic curve in characteristic two}
Let \(C/\F_2\) be the projective cubic \(Y^2Z+YZ^2=X^3\) with origin \([0:1:0]\). The partial derivatives have no common projective zero, so \(C\) is smooth. On the chart \(Z=1\) the equation is \(y^2+y=x^3\). Write \(\pi(x,y)=(x^2,y^2)\) for Frobenius. 

To compute its square in the elliptic group, consider the tangent at \((x,y)\). Its slope is \(x^2\). Substituting its equation into the cubic gives a double root \(x\) and a third root \(x^4\), since the sum of the three roots is the square of the slope. The ordinate at the third intersection is
\[
             y+x^2(x^4+x)=y+x^6+x^3=y^4 .
\]
The third intersection is therefore \(\pi^2(x,y)\). The tangent rule gives \(\pi^2=[-2]\) as endomorphisms of \(C\). Here \([-2]\) denotes multiplication by \(-2\) in the elliptic group. Negation acts by \((x,y)\mapsto(x,y+1)\).

Choose a primitive cube root of unity \(\omega\in\F_4\). The map \(r(x,y)=(\omega x,y)\) fixes the origin. Since \(r^3=1\) and the nonzero endomorphism \(r-1\) is an isogeny, cancellation in the rational endomorphism algebra gives \(r^2+r+1=0\). Frobenius satisfies \(\pi r=r^2\pi\). Thus \(d=1+2r\) has square \(-3\) and anticommutes with \(\pi\).

The element \(\pi\) does not commute with \(d\), so it lies outside \(\Q(d)\). The relations show that \(\Q(d)+\Q(d)\pi\) is an algebra, necessarily of dimension four. By the endomorphism bound \cite[Theorem~10.15]{AV} it is the full rational endomorphism algebra over \(\overline{\F}_2\). With \(a,b\in\Q(d)\), bar denoting conjugation and \(\operatorname{Nrd}\) the reduced norm, we obtain
\[
    D=\End_{\overline{\F}_2}(C)\otimes\Q
       =\Q(d)\oplus\Q(d)\pi,\qquad
    \operatorname{Nrd}(a+b\pi)=a\bar a+2b\bar b .
\]
Over \(\F_2\) itself, the rational endomorphisms form the centralizer \(\Q(\pi)\) of Frobenius. The cubic symmetries require the geometric endomorphism algebra \(D\). The marking here is the original Frobenius over \(\F_2\). It is noncentral in \(D\). After extension to \(\F_4\), Frobenius is \(\pi^2=-2\), which is central. It is such a power that will mark the centre in \S\ref{sec:positive}.

Write \(i,j,k_0=ij\) for the Hamilton units. An isomorphism with Hamilton's quaternion algebra over \(\Q\) sends \(d\) to \(i+j+k_0\) and \(\pi\) to \(j-i\). The two images have the required squares and anticommute. In particular \(D\) is ramified exactly at \(2,\infty\). Indeed \((-1,-1)\) splits at all odd primes by the unramified unit norm test or by splitting of \(\Q(i)\), and is nonsplit at infinity. Reciprocity gives ramification at \(2\).

The Frobenius and the cubic symmetries therefore give the cyclic presentation
\[
        D=K+K\pi,\qquad K=\Q(\sqrt{-3}),\qquad
        \pi a=\bar a\pi,\quad \pi^2=-2 .
\]
Here \(K=\Q(d)\) and the bar denotes its nontrivial automorphism. Regard \(D\) as a vector space over \(K\) on the right. Write a vector as \(x+\pi y\) with \(x,y\in K\). Since \(x\pi=\pi\bar x\) and \(\pi y\pi=-2\bar y\), right multiplication by \(\pi\) sends the vector to \(-2\bar y+\pi\bar x\). Thus in the basis \(1,\pi\) we obtain the operator
\[
         F\binom{x}{y}=\binom{-2\bar y}{\bar x}.
\]
Thus \(F(va)=F(v)\bar a\) and \(F^2=-2\). The commutant is \(D\) acting on the left, by \S\ref{sec:markedfield}.

Put \(\lambda=\delta_2/2=(1_2-1_\infty)/2\). By \eqref{eq:index} \(D\) is the division algebra of the rank-two object \(S_\lambda\). This column has slope \(1/2\) at \(2\), slope zero at every odd prime and real grade \(-1\). In the convention of \S\ref{sec:cyclic}, this is the grade of \(H^1\) of the curve. 

The multiplicity formula \eqref{eq:product} gives four copies of the determinant line in \(S_\lambda\otimes S_\lambda\). We will see the isomorphism on a conic in \eqref{eq:square}.

\subsection{Quadratic subfields compatible with Frobenius}
We now keep \(D\) and \(\pi\), allowing the scalar field to vary. By \eqref{eq:rightmark} we must compute the negative eigenspace of conjugation by \(\pi\). For \(\pi=j-i\) we obtain the rational plane
\[
  P_\pi=\{z:\pi z=-z\pi\}=\Q(i+j)+\Q k_0,\qquad
       (a(i+j)+bk_0)^2=-2a^2-b^2 .
\]
Consequently all the embedded quadratic subfields \(K\) on which conjugation by \(\pi\) acts nontrivially are obtained as follows. Choose a rational line in \(P_\pi\), write a generator as \(z=a(i+j)+bk_0\), and take \(K=\Q(z)\). The inverse sends \(K\) to its trace-zero line. The choices \((a,b)=(0,1),(1,1),(1,3)\) give square classes \(-1,-3,-11\), respectively. The first two recover the two fields of \eqref{eq:smallchange}.

A field may split \(D\) and still fail \eqref{eq:markedclass}. For instance, \(i+2j\) generates a copy of \(\Q(\sqrt{-5})\) in \(D\). An embedding compatible with \(\pi\) would give \(2a^2+b^2=5c^2\) for relatively prime integers \(a,b,c\) with \(c\ne0\). Since \(-2\) is not a square modulo \(5\), first \(5\mid a,b\) and then \(5\mid c\), a contradiction. This is the obstruction at \(5\) in \eqref{eq:markedclass}. The algebra \(D\) splits there, whereas the norm of a unit in \(\Q_5(\sqrt{-5})\) reduces to a square and cannot be \(-2\).

Write \(D_K\) here for \(D\) viewed as a \emph{right} \(K\)-space. In the basis \(1,\pi\) the formula for \(F(x)=x\pi\) is the same in every case. If we keep \(K\) and its nontrivial automorphism but drop the requirement that the right multiplier be the specified \(\pi\), the calculation of \S\ref{sec:markedfield} gives all possible squares. For \(c\in K^\times\) they are
\begin{equation}\label{eq:markednorm}
                 (c\pi)^2=-2\,\Nm_{K/\Q}(c).
\end{equation}
For \(c=2+\sqrt{-3}\) and \(c=2+\sqrt{-11}\) these are \(-14\) and \(-30\), respectively. Since \(x(c\pi)=(x\pi)\bar c\), the new operator is \(\bar c F\). The correction in degree \(m\) is \(\bar c^{\,m}\). 

Thus the marked \(\pi\) selects \(-2\). The unmarked Brauer class only specifies a norm coset.

\subsection{Realizing the generated category over a conic}
The preceding calculation describes every field separately. To evaluate the contractions of \S\ref{sec:realizing} before choosing one, we need a single column with an action of \(D\). The plane \(P_\pi\) supplies it. Normalize a generator of a line over a splitting field by the equation \(x^2=1\). With \(a,b\) as above, put
\[
 X_\pi=\{x\in P_\pi:x^2=1\}
       =\Spec\Q[a,b]/(2a^2+b^2+1),\qquad
 G_\pi=\Res_{\Q(\pi)/\Q}\Gm .
\]
Here \(X_\pi\) is an affine conic and \(G_\pi\) a torus. Use the action \(g\cdot x=g^{-1}xg\). This is a left action since \(G_\pi\) is commutative. 

Over \(\Qalg\), diagonalize \(\pi\). The point \(x\) then has matrix \(\smat{0}{z}{z^{-1}}{0}\), with \(\operatorname{diag}(c,d')\) sending \(z\) to \(d'z/c\). The action is transitive with stabilizer the scalar torus. The element \(\pi\) sends \(x\) to \(-x\).

For \(0\ne z_0\in P_\pi(\Q)\), choose \(t\) with \(t^2=z_0^2\). The point \(x=z_0/t\) lies over \(K=\Q(t)\) and satisfies \(\sigma x=-x\) for the nonidentity automorphism \(\sigma\) of \(K\). Conversely, if a quadratic point satisfies \(\sigma x=-x\), multiply it by any nonzero trace-zero element of its field. The product is rational, recovering the line.

Since \(\pi\) and \(\sigma\) send \(x\) to the same point, equivariance relates the conjugate fibre to the original fibre. This will turn the isomorphism of conjugate fibres into a semilinear operator.

Let \(\mathcal M_K\) consist of finite-dimensional \(K\)-spaces with an invertible \(\sigma\)-semilinear map \(F\) such that \(F^2\) is diagonalizable with spectrum in \((-2)^\Z\). Morphisms are \(K\)-linear intertwiners. This is the cyclic presentation of \(\I(\Z\lambda)\) attached to \(K\). Here the subscript records the varying field, whereas in \(\cM_P\) it records the lattice.

Write \(\Proj^{G_\pi}(\cO(X_\pi))\) for the category of \(G_\pi\)-equivariant finite projective modules over the coordinate ring of the conic. Equivalently, these are equivariant vector bundles on \(X_\pi\).

\begin{proposition}\label{prop:marked}
Evaluation at the chosen point and the cyclic module construction give symmetric tensor equivalences
\[
            \Proj^{G_\pi}(\cO(X_\pi))
            \ \simeq\ \mathcal M_K\ \simeq\ \I(\Z\lambda).
\]
\end{proposition}
\begin{proof}
Denote the equivariant action on a bundle by \(\rho\). The scalar stabilizer acts on each fibre. Decompose the bundle according to the characters \(c\mapsto c^m\) of this central torus. On the fibre at \(x\), the map \(\sigma\) takes us to the fibre at \(-x\) and \(\rho_\pi\) brings us back. Thus \(F=\rho_\pi\sigma\) is semilinear. In central degree \(m\) its square is \((-2)^m\), since \(\pi\) is rational and \(\pi^2=-2\). The distinct powers recover the degree.

Conversely, work over \(K\) on the eigenspace of a fixed degree \(m\). The action is transitive with stabilizer the scalar torus. The associated bundle has points \([g,v]\) above \(g\cdot x\), with \([gc,v]=[g,c^m v]\). Given \(F\), descend it by
\[
                   [g,v]\longmapsto[\sigma(g)\pi^{-1},Fv].
\]
Semilinearity makes the formula compatible with the relation defining \([g,v]\). The image lies over the conjugate point, since \(\pi^{-1}\cdot x=-x\). The square is \([g(-2)^{-1},(-2)^m v]=[g,v]\). These constructions are inverse on objects. A map of fibres extends by equivariance exactly when it respects the stabilizer, and descends exactly when it commutes with \(F\). Tensor products add the degrees and use \(F\otimes F'\). This proves the first symmetric tensor equivalence.

For the second, the central degree one simple has commutant \(D\) as above. The contraction description for the free basis \(\lambda\) now applies. Equivalently, the cyclic algebra has the prescribed two local invariants. The degree \(m\) simples have rank one for \(m\) even and two for \(m\) odd.
\end{proof}

\proofstep{The generating bundle}For \(x\in X_\pi\) put \(f_x=(1+x)/2\) and \(\cS_x=D f_x\), with the scalars extended to the field of the point. Since \(x^2=1\) and \(x\) has trace zero, \(f_x\) is a rank-one idempotent after splitting. These left ideals therefore form a rank-two bundle. Right multiplication \(v\mapsto vg\) sends the fibre at \(x\) to that at \(g\cdot x\) and commutes with the left action of \(D\).

At \(x=z_0/t\) the map \(y\mapsto y f_x\) identifies the right \(\Q(z_0)\)-space \(D\) with this fibre under \(z_0\mapsto t\). Indeed \(z_0 f_x=t f_x\) gives linearity, and invertibility of any nonzero rational quaternion gives injectivity. Both spaces have dimension two over \(K\). The identity \(f_{-x}\pi=\pi f_x\) identifies the return with right multiplication by \(\pi\). This recovers the operator \(F\) from the curve.

\proofstep{The tensor square}We can now perform the contraction on this bundle. Write \(M=\bigwedge^2\cS\) for the determinant line. The four-dimensional space \(D\) acts on the left, giving the equivariant isomorphism
\begin{equation}\label{eq:square}
 D\otimes_\Q M\longrightarrow\cS\otimes\cS,\qquad
 a\otimes(v\wedge w)\longmapsto av\otimes w-aw\otimes v .
\end{equation}
To check this, split \(D\) and use a basis \(v,w\) of the column. The four matrix units send \(v\wedge w\) to the four basis tensors, up to signs. The transposition of the two tensor factors sends \(a\) to \(a-\operatorname{Trd}(a)1=-\bar a\), where \(\operatorname{Trd}\) denotes reduced trace and the bar now denotes quaternion conjugation. 

Consequently the scalar and trace-zero directions give \(M\) and \(\operatorname{Sym}^2\cS\), respectively. Here \(M\) corresponds to \(L_2\). Thus the tensor square consists of four copies of the determinant line, as asserted.

\subsection{Extension across infinity and the real grade}
The marked column determines the grade using the weight label \(\lambda\). If we keep only the underlying bundle on the affine conic, the extension across infinity is ambiguous. To see the ambiguity, consider the projective completion \(2a^2+b^2+c^2=0\) over \(\R\). It is the nonsplit conic of \cite[Definition~9.2]{JT}. The complement is the degree-two divisor \(c=0\).

Put \(z=a(i+j)+bk_0\). The image left ideal \(D(z+c)\) extends \(\cS\) over the completion, since \(z+c\) has matrix rank one everywhere after splitting. The ideal is unchanged by a common rescaling of the homogeneous coordinates. Call the resulting bundle \(\overline{\cS}\), and write \(\overline{\cS}(m)\) for its twist by the \(m\)-th power of the hyperplane line.

Over a splitting field \(z+c\) runs through a plane section of the projective quadric of rank-one matrices. In an eigenbasis of \(\pi\) the matrices have the form \(\smat{c}{u}{v}{c}\) with \(uv=c^2\). Parametrizing by \((u,c,v)=(s^2,st,t^2)\) exhibits the row line as \((t,s)\). Hence
\[
 \overline{\cS}_{\C}\simeq\cO_{\mathbf P^1}(-1)^{\oplus2},
 \qquad
 \overline{\cS}(m)_{\C}\simeq\cO_{\mathbf P^1}(2m-1)^{\oplus2}.
\]
All these twists restrict to the same affine bundle since \(c\) trivializes the hyperplane line there. Our convention sends grade \(g\) to complex degree \(-g\) per line. Hence grade \(-1\) imposes \(2m-1=1\), selecting \(m=1\) among these twists. This explains why the affine chart by itself cannot recover the grade of an extension.

The integral structure also contains information lost over \(\Q\). For the curve above the order \(\Z[r,\pi]\) has index three in the full endomorphism ring. Under the identification \(d\mapsto i+j+k_0\), only the choice \(\pi\mapsto j-i\) of the two signs gives the Hurwitz order. We compute the additional endomorphism and verify the index in Appendix~\ref{sec:fullorder}.

Thus the pair \((D,\pi)\) describes the tensor category for the multiples of \(\lambda\) without singling out one of the quadratic fields. It explains the common parameter of the columns compared in \eqref{eq:smallchange}. This construction uses the given Frobenius and concerns one direction in \(X\). To ask about the geometric origin of an arbitrary matrix, we must work with data invariant under all the changes just described.

\section{Positive pairings and abelian varieties}\label{sec:positive}

The prescription of a particular Frobenius in \S\ref{sec:elliptic} required choices. The isogeny class over \(\overline{\F}_p\) depends only on the weight orbits and their multiplicities. We show how to recognize the objects that occur, using the positivity of an adjoint. The model is the Rosati involution for a polarized abelian variety \cite[I, Theorem~14.3, p.~62]{AV}.

We first prove Theorem~\ref{th:abelian}. We then relate the resulting condition to Weil numbers and use Honda--Tate theory to identify the simple objects and their endomorphism algebras. This gives a comparison on sums and maps. Localization loses part of the information used in this argument. We describe the loss by a system of equations on characters.

\subsection{The adjoint on the centre}
Fix a prime \(p\). Recall that \(\Lp\) is the line of weight \(\Lwt=1_p-1_\infty\), of real grade \(-2\). Let \(W\in\I\) have real grade \(-1\), with slopes in \([0,1]\) at \(p\) and slope zero at every other finite prime.

A perfect alternating pairing \(H:W\otimes W\to\Lp\) gives an adjoint \(a\mapsto a^*\) on \(\End(W)\), characterized by \(H(av,w)=H(v,a^*w)\) after splitting. Call the pairing \emph{positive} if the categorical trace \(\Tr(aa^*)\) is positive for every nonzero \(a\in\End(W)\). In Milne's terminology this is a Weil form of parity \(-1\) on an object of weight one \cite[\S1.6, p.~8]{Mot}.

Choose a common cyclic presentation for \(W\) and \(\Lp\). Write \(B\sigma\) for the operator on \(W\) and \(t\sigma\) for the one on \(\Lp\). The categorical trace of \(a\in\End(W)\) equals its ordinary trace on a splitting space, hence also the trace of the matrix over \(K\).

In these bases the pairing is a skew matrix \(H\). Evaluating it on \(B\sigma(v), B\sigma(w)\) must give \(t\sigma(H(v,w))\). Thus the equations for a perfect form and its adjoint are
\begin{equation}\label{eq:skew}
      B^{\mathsf t} H B=t\sigma(H),\qquad \det H\ne0,\qquad
                   a^*=H^{-1}a^{\mathsf t}H .
\end{equation}
The trace condition concerns the rational solution space of \(aB=B\sigma(a)\). Its restriction to the centre already determines the action of complex conjugation. For necessity we apply Milne's argument \cite[proof of Proposition~2.48(c)]{Mot} to the full centre in place of the algebra generated by Frobenius.

\begin{proof}[Proof of Theorem~\ref{th:abelian}]

\emph{Necessity.} After extension to \(\Qalg\), the algebra \(\End(W)\) is a product of full matrix algebras on the weight spaces. The primitive central idempotent belonging to \(\lambda\) projects onto its weight space. A perfect form pairs this space only with the \(\Lwt-\lambda\)-space. Its adjoint therefore sends that projector to the one for \(\Lwt-\lambda\).

Suppose the trace test holds. The quadratic form \(a\mapsto\Tr(aa^*)\) stays positive definite over \(\R\). Indeed, a negative value persists on a rational approximation. If the form is positive semidefinite and singular, its rational Gram matrix has a nonzero rational kernel.

Over \(\R\) the centre is a product of copies of \(\R\) and \(\C\). The involution preserves each factor. Otherwise a nonzero factor idempotent would have product zero with its adjoint. On a complex factor the involution must be conjugation, since \(i\) supported there would give negative trace for the identity involution.

After splitting over \(\C\), the adjoint therefore permutes the geometric idempotents by complex conjugation. We already computed this permutation as \(\lambda\mapsto\Lwt-\lambda\). This last operation commutes with \(\Gamma\), so the assertion holds for every conjugate of the chosen complex conjugation. This proves \eqref{eq:weilrelation}.

\emph{Sufficiency.} Assume \eqref{eq:weilrelation}. Fix an embedding \(\Qalg\subset\C\) and let \(c\) be its conjugation. Write \(V\) for the complex space at infinity and \(J\) for its antilinear operator. The real grade gives \(J^2=-1\), and \(J\) carries the \(\lambda\)-space onto the \(c\lambda\)-space. Choose a complex basis of the target line fixed by its antilinear operator.

We must keep the global weights when we work at infinity. The real scalar extension of the space of global alternating forms consists of the \emph{weight-preserving} forms on \(V\) satisfying
\[
                  H(Jv,Jw)=\overline{H(v,w)}.
\]
One inclusion follows by functoriality. To see equality, extend both spaces to \(\C\). For the global space Proposition~\ref{prop:hom} gives all alternating pairings of complementary weights. For the other space real descent gives exactly the same pairings.

On each pair of distinct complementary spaces take a basis \(e_i\) on one and \(Je_i\) on the other. On the self-complementary space take pairs \(e_i,Je_i\) by quaternionic linear algebra. Declare different blocks orthogonal. Set \(H(e_i,Je_j)=\delta_{ij}\), extend by alternation, and set the pairings within each list to zero. Since \(J^2=-1\), the form \(H(v,Jw)\) has identity matrix in this basis. In particular it is Hermitian positive definite.

Every endomorphism in the real extension of \(\End(W)\) commutes with \(J\). Its adjoint for \(H\) is thus its Hermitian adjoint. In an orthonormal basis \(\Tr(aa^*)\) is the sum of the squared absolute values of its entries. Both positivity of this trace form and nondegeneracy of \(H\) are open conditions. A rational approximation in the global space of forms therefore gives \eqref{eq:skew} with the required positivity.
\end{proof}

The distinction between existence and choice is already visible on a repeated summand. On the elliptic object \(S=S_{\delta_2/2}\) choose a positive form \(H\). On \(S\oplus S\) both \(H\oplus H\) and \(H\oplus(-H)\) are perfect alternating forms. The first is positive by the orthogonal sum construction. For the second, the exchange \(a\) of the summands satisfies \(a^*=-a\). Hence \(\Tr(aa^*)=-4\) on the very same object.

\subsection{Weil numbers and their weights}\label{sec:weilweights}
We now identify the orbits satisfying \eqref{eq:weilrelation}. Tate \cite[Lemma~6 and the following remark, pp.~105--106]{HTate} explains why normalized valuations determine a Weil number up to passage to powers. We use Iakovenko's embedding of germs of Weil numbers into the character group \cite[Proposition~14.2 and (14.10)--(14.11)]{Iak}. On a CM field the map into \(X\) involves two normalizations. In passing from (14.10) to (14.11), Iakovenko already divides by \(n\) for a base field of size \(p^n\). Our coordinates further divide by the local degrees as in \eqref{eq:X}. We restrict to weight one and impose integrality.

For \(q\) a power of \(p\), a Weil \(q\)-number is an algebraic integer \(\pi\) whose complex conjugates all have absolute value \(\sqrt q\). Write \(\bar\pi\) for its complex conjugate.

Extending the finite field by degree \(r\) replaces \((q,\pi)\) by \((q^r,\pi^r)\). We identify two pairs if, after taking powers, the field sizes agree and the resulting Frobenius numbers are conjugate. Such a class retains just what is visible over \(\overline{\F}_p\). Write \(v_y\) for an additive valuation at \(y\mid p\). The associated geometric weight is
\begin{equation}\label{eq:Weil}
 \lambda_\pi(y)=
 \begin{cases}
  v_y(\pi)/v_y(q)& y\mid p,\\
  -1/2& y\mid\infty,\\
  0&\text{otherwise},
 \end{cases}
\end{equation}
where the ratio is independent of the normalization of \(v_y\).

\begin{lemma}\label{lem:weilweight}
Formula \eqref{eq:Weil} identifies the above classes with the Galois orbits of weights satisfying the slope and grade bounds of Theorem~\ref{th:abelian} and relation \eqref{eq:weilrelation}. One may choose \(\pi\) so that \(\Q(\pi^r)=E_{\lambda_\pi}\) for all \(r\ge 1\).
\end{lemma}
\begin{proof}
Every complex conjugation \(c\) satisfies \(\pi c(\pi)=q\). Both factors are integral, so the finite values lie in \([0,1]\). Conjugation pairs values over \(p\) with their complements, which gives average \(1/2\) there. Thus the total mass is zero and \eqref{eq:weilrelation} holds. The formula is unchanged by simultaneous powers, and conjugation carries it to the conjugate weight.

The orbit of this weight determines the class. Indeed, if the weight orbits coincide, first take powers so that the field sizes agree. Match the weights by conjugating one number. The quotient has valuation zero everywhere finite and absolute value one at every complex embedding. It is a root of unity by Kronecker's theorem, as also follows by bounding the integer coefficients of the polynomials of all its powers. One further power gives equality.

For surjectivity, let \(\lambda\) satisfy the hypotheses and \eqref{eq:weilrelation}, and take \(E=E_\lambda\). On the orbit of \(\lambda\) every complex conjugation acts by \(\nu\mapsto\Lwt-\nu\). If it has a fixed point, that point is \(\Lwt/2\), itself fixed by Galois. Then \(\lambda=\Lwt/2\) and \(E=\Q\).

Otherwise the common permutation of the embeddings of \(E\) is a central fixed-point-free involution. In particular it preserves the stabilizer of \(\lambda\) under conjugation. Its action restricts to an involution \(a\mapsto\bar a\) on \(E\), acting by complex conjugation at every embedding. Its fixed field is totally real and \(E\) is a CM field, a totally imaginary quadratic extension of that fixed field.

Normalize the additive valuations on \(E\) over \(p\) by \(v_z(p)=1\). Choose \(n>0\) and \(a\in E^\times\) supported above \(p\), with \(v_z(a)=n\lambda(y_z)\) for every \(z\mid p\). In fact, for ramification index \(e_z\), the desired ideal exponent at \(z\) is \(e_z n\lambda(y_z)\). First clear all denominators, then raise the resulting ideal to its class number power, increasing \(n\) by the same factor.

The generator \(a\) of the principal ideal need not have the prescribed absolute values at infinity. We enforce them without changing the normalized slopes. Use the identity involution for \(E=\Q\) and put
\begin{equation}\label{eq:honda}
               \pi=p^n a/\bar a,\qquad q=p^{2n}.
\end{equation}
At \(z\mid p\), we have \(v_z(\bar a)=n(1-\lambda(y_z))\). Hence \(v_z(\pi)=n+n\lambda(y_z)-n(1-\lambda(y_z))=2n\lambda(y_z)\). This proves integrality, and \(\pi\bar\pi=q\) in every embedding. We have constructed a Weil number with precisely the given weight.

Moreover \(\Q(\pi^r)=E\) for all \(r\ge1\). Indeed an automorphism fixing the power fixes its weight, and the reverse inclusion of stabilizers follows from \(\pi\in E\). This stability will give geometric simplicity.
\end{proof}

\proofstep{The slope bounds}The slope bounds in Theorem~\ref{th:abelian} are essential to this interpretation. Take \(p=5\), with values \(2,-1\) at the two primes of \(\Q(i)\) above \(5\), value \(-1/2\) at infinity and zero elsewhere. The mass is zero and \eqref{eq:weilrelation} holds. In fact
\[
  \alpha=\frac{(2+i)^2}{2-i}=\frac{2+11i}{5},\qquad
  \alpha\bar\alpha=5 .
\]
This gives the required absolute values and the specified valuations at \(2+i,2-i\), respectively. A Frobenius number over \(\F_{5^n}\) with these values would have valuation \(-n\) at one prime when \(v(5)=1\). No such number is integral.

\subsection{The endomorphism algebras and the isogeny category}
The sign depends on the way we identify the centres. We use the classification of Honda and Tate \cite{Hon}, \cite[Theorem~1, p.~96]{HTate}. For the local invariants and dimension see Waterhouse \cite[pp.~526--528]{Wat} and Eisentr\"ager \cite[Theorem~4.1(2), (4.1)--(4.2)]{HT}. The cyclic algebra convention is that of \cite[Theorem~9.4]{HT}.

\proofstep{Simple classes}With the \(q\)-power Frobenius endomorphism convention, simple isogeny classes over \(\F_q\) correspond to conjugacy classes of Weil \(q\)-numbers. The rational endomorphism division algebra has centre \(\Q(\pi)\), local invariants
\[
       [E_z:\Q_p]\lambda_\pi(y_z)\ (z\mid p),\qquad
       1/2\ (z\text{ real}),\qquad 0\ \text{elsewhere}
\]
when \(\Q(\pi)=E\). Its degree times \([E:\Q]\) is twice the dimension. The sign at \(p\) is opposite to \eqref{eq:index}.

For the pair \((q,\pi)\) of \eqref{eq:honda}, extension of degree \(r\) gives \((q^r,\pi^r)\). The centre \(E\) and the displayed invariants are unchanged. Over such an extension the Frobenius roots are powers of the original roots. Thus all simple constituents belong to the same isogeny class. The formula for the dimension gives each constituent the dimension of the original variety. There is only one copy. Since every decomposition up to isogeny descends to a finite extension, the variety is geometrically simple.

Moreover the original rational endomorphism algebra injects into the one after extension. Both have the same dimension over \(\Q\), since the centre and the degree of the division algebra have not changed. Hence the inclusion is an equality. Every geometric endomorphism is defined over some finite extension, so the same algebra computes the geometric endomorphisms.

Conversely, let a geometrically simple variety over \(\overline{\F}_p\) be given. It descends to a finite field over which all its endomorphisms are defined, by finite generation \cite[Theorem~10.15]{AV}. Over this field the centre stays fixed on further extension and is generated by every power of Frobenius. It equals the stabilizer field of \(\lambda_\pi\) by the root-of-unity argument above. Isogenies likewise descend to finite fields. Thus \eqref{eq:Weil} and \eqref{eq:honda} give inverse correspondences on geometric simple classes.

\proofstep{The marked centre}Let \(A\) correspond to the simple \(S_\lambda\). Write \(\End^0(A)=\End(A)\otimes_\Z\Q\). Choose a finite field of definition over which all endomorphisms are defined and a corresponding pair \((q,\pi)\) with \(\lambda_\pi=\lambda\). Identify the centre of \(\End^0(A)\) with \(E=E_\lambda=\Q(\pi)\) by sending the \(q\)-power Frobenius to \(\pi\). The displayed invariants are those of \(\End(S_\lambda)^{\opp}\). Equality of Brauer classes gives
\begin{equation}\label{eq:markedcentre}
              \End(S_\lambda)\simeq_E\End^0(A)^{\opp}.
\end{equation}
Indeed both algebras are division algebras. If instead we send the same Frobenius to \(\bar\pi\), the invariant at \(z\mid p\) becomes
\[
 [E_z:\Q_p]\bigl(1-\lambda_\pi(y_z)\bigr)
             \equiv -[E_z:\Q_p]\lambda_\pi(y_z)\pmod{\Z}.
\]
All other invariants are unchanged and have order at most two. This gives \(\End(S_\lambda)\simeq_E\End^0(A)\), hence an additive equivalence with this other identification of the centres. 

Conjugating the identification interchanges the labels of conjugate local factors of \(E\). It preserves the geometric simple isogeny class, since \(\pi\) and \(\bar\pi\) are conjugate. For \(E=\Q\) the two identifications coincide.

\proofstep{An orbit of index three}Take \(p=5\), \(E=\Q(i)\) and \(\pi_0=10+5i\). Its norm is \(125\). Since \(\pi_0=(2+i)^2(2-i)\), the two slopes over \(5\) are \(2/3,1/3\). With \(n=3\) and \(a=\pi_0\), formula \eqref{eq:honda} gives
\[
                 125\,\pi_0/\bar\pi_0=75+100i=\pi_0^2.
\]
The construction has therefore recovered the original class after extending the finite field. The simple isocrystal has index three and rank six by \eqref{eq:index}. In the order \(2+i,2-i\), the invariants of the endomorphism algebra of the abelian variety are \((2/3,1/3)\). Those of the isocrystal are \((1/3,2/3)\) modulo one.

\begin{corollary}[The isogeny category]\label{cor:abelian}
The full subcategory of \(\I\) satisfying the hypotheses of Theorem~\ref{th:abelian} and admitting a positive pairing is noncanonically anti-equivalent, as a \(\Q\)-linear additive category, to abelian varieties over \(\overline{\F}_p\) up to isogeny. Rank corresponds to twice the dimension.
\end{corollary}
\begin{proof}
By \eqref{eq:weilrelation} the condition on objects holds orbit by orbit. Both categories are semisimple, on the abelian variety side by complete reducibility \cite[I, Proposition~10.1]{AV}. Lemma~\ref{lem:weilweight} and Honda--Tate theory match the simples, with the specified rank by the dimension formula.

Choose representatives of the simple classes and identifications \eqref{eq:markedcentre}. On sums transpose the matrices of maps and apply the chosen anti-isomorphism to their entries. Composition is reversed, and this gives a bijection on each Hom space. All objects on either side are finite sums of these simples.
\end{proof}

For the conjugate identification one uses the direct isomorphisms entrywise, without transposing. The abstract additive equivalence by itself cannot verify the sign. The full subcategory is defined by the existence of a pairing. It does not include the choice of one, and the comparison supplies no polarization or cohomology functor.

The pseudomotivic groupoid goes back to Langlands and Rapoport \cite[\S3]{LR}. Milne proves existence and uniqueness up to equivalence for the gerbe with its prescribed local data \cite[\S6.2, Theorem~6.3 and Definition~6.6]{Ger}. Assuming the Tate conjecture, he describes the groupoid attached to a fibre functor on motives over \(\overline{\F}_p\) \cite[Conjecture~1.14 and Theorem~3.29]{Mot}. Iakovenko computes the image of the Kottwitz class \cite[Proposition~14.3]{Iak} and, assuming the full Tate conjecture, obtains a tensor comparison with motives \cite[\S14.4, Theorem~14.1 and Corollary~14.1]{Iak}.

Here the comparison is additive. The tensor product of two objects of weight one has weight two. The argument for weight one requires no conjecture on higher algebraic cycles.

\subsection{The isogeny class of a cyclic presentation}\label{sec:reconstructav}
For a cyclic presentation of \(W\) we can now decide membership and recover the corresponding isogeny class from the character \eqref{eq:char}. The pairing itself will require the maps as well.

\proofstep{The weight condition}Read \(\lambda\) and \(m_\lambda(W)\) from the eigenvalues and eigenspace dimensions of \(F^n\). Check the grade and slope hypotheses on the full orbits. In a finite normal field of definition take all the conjugates \(c\) of one complex conjugation. For each exponent \(\lambda\) occurring in the character require \(c\lambda=\Lwt-\lambda\), as in \eqref{eq:weilrelation}. A single failure excludes the object. The equality must hold term by term. Invariance of the list under \(\lambda\mapsto\Lwt-\lambda\) would only say that \(W\) is isomorphic to \(W^\vee\otimes\Lp\).

\proofstep{The simple factors}For each surviving orbit take one representative \(\lambda\), form \eqref{eq:honda} and let \(A_\lambda\) denote the corresponding simple isogeny class. The isogeny class corresponding to \(W\) is
\begin{equation}\label{eq:isogenyanswer}
             \prod_{[\lambda]} A_\lambda^{\,m_\lambda(W)/d_\lambda}.
\end{equation}
The exponent is integral because every copy of \(S_\lambda\) contributes \(d_\lambda\) dimensions at the chosen weight. The dimension is \(\operatorname{rk}(W)/2\). All choices made in constructing the Weil numbers disappear in the isogeny class. Choosing the anti-isomorphisms for the maps is an additional step.

\proofstep{A rational pairing}Choose a common stage with \(\Lp\). Enumerate the rational solutions of the linear equations in \eqref{eq:skew}, discarding singular forms. For each remaining \(H\), test the trace matrix on a rational basis of \(\End(W)\) by principal minors. The existence argument in the first part of the proof guarantees termination after the weight criterion has succeeded. This gives a pairing on the matrix, without choosing a polarization of a variety.

\subsection{Recovering global objects from their local images}\label{sec:localobjects}

We now reverse the local character calculation. Given the local isomorphism classes alone, we can describe all global objects with these images over a prescribed field of definition for their weights. This part of the argument applies without the slope bounds in Theorem~\ref{th:abelian}.

\proofstep{The local character}For a presentation \(V\) write \(m_\lambda(V)\) for the dimension of the eigenspace with label \(\lambda\), as in \eqref{eq:char}. Apply \eqref{eq:substitute} with \(s(\lambda)=\lambda(y_v)\). The coefficient at \(e^a\) in the resulting local character is
\begin{equation}\label{eq:forgetlabels}
             m_{v,a}(V)=\sum_{\lambda(y_v)=a}m_\lambda(V).
\end{equation}
At infinity \(a\) is half the grade. These sums need only be computed at infinity and at the finitely many primes in the supports. At any remaining prime the list consists of the rank at value zero, so we also compare the ranks.

Two global objects are isomorphic if and only if their characters \eqref{eq:char} agree. Indeed, dividing by the index on each orbit recovers the multiplicities of the simple objects. Locally the same argument applies after summing as in \eqref{eq:forgetlabels}. The multiplicity of the local simple of value \(a\) is \(m_{v,a}/\operatorname{den}(a)\) by Lemma~\ref{lem:signlocal}. Equality of the sums for all \(v,a\) is therefore necessary and sufficient for local isomorphism everywhere. Proposition~\ref{prop:hom} measures the corresponding enlargement of Hom spaces.

If local objects come from a global one, they have a common rank \(r\) and are sums of units outside a finite set \(S\) of places of \(\Q\). Include infinity in \(S\). Let \(m_{v,a}\) denote the given multiplicity of the value \(a\), counted in the underlying space, so that \(\sum_a m_{v,a}=r\). A further necessary condition is
\[
                        \sum_{v\in S}\sum_a a\,m_{v,a}=0,
\]
since the left side is the mass of the weight of the determinant.

Fix a finite Galois extension \(H/\Q\). We ask that the weights factor as functions through the places of \(H\). The integral columns representing them can require a larger field.

\begin{proposition}[Global objects with prescribed local images]\label{prop:reconstruction}
For the local data above, the global isomorphism classes with weights factoring through \(H\) are in bijection with the nonnegative integral solutions of a finite linear system. When the data satisfy the bounds of Theorem~\ref{th:abelian}, deleting the columns that fail \eqref{eq:weilrelation} gives exactly the classes admitting a positive pairing.
\end{proposition}
\begin{proof}
At every place \(w\) of \(H\) above \(v\in S\), choose one of the values \(a\) with \(m_{v,a}>0\). Put zero elsewhere. Keep the functions of mass zero satisfying the condition at infinity in \S\ref{sec:cyclic}. This gives a finite union of orbits in \(X\).

For each remaining orbit \(O=\Gamma\lambda\), compute its index \(d_\lambda\) by \eqref{eq:index} and form the column
\[
                 M_{(v,a),O}
                  =d_\lambda\,\#\{\nu\in O:\nu(y_v)=a\}.
\]
It is the list of local weight dimensions of \(S_\lambda\). Discard the column if the rank \(d_\lambda |O|\) exceeds \(r\). With \(m=(m_{v,a})\), solve
\begin{equation}\label{eq:locallifts}
                   M n=m,\qquad n_O\in\Z_{\ge0}.
\end{equation}
The rows run over \(v\in S\) and the values occurring there. No omitted value can occur in a retained column. Summing the rows at one place bounds each \(n_O\) by \(r/(d_\lambda|O|)\), so this is a finite calculation.

Every solution gives the object \(\bigoplus_O S_\lambda^{\oplus n_O}\), with one \(\lambda\) per orbit. Formula \eqref{eq:forgetlabels} gives the required localizations. Conversely, if a geometric weight occurs then so do all its conjugates. Its value at every \(w\) above \(v\) must therefore occur at \(y_v\) among those conjugates. Our list omits no weight of the object. Uniqueness of simple multiplicities gives a bijection between the solutions and the global isomorphism classes at this level. Rank zero gives the zero object.

Now fix \(p\) and assume the local bounds of Theorem~\ref{th:abelian}. Retain only the columns satisfying \eqref{eq:weilrelation}. The solutions of this smaller system give precisely the isogeny classes of \eqref{eq:isogenyanswer} with the prescribed local objects and weights defined over \(H\).
\end{proof}

Two solutions differ by an integral vector in the kernel of \(M\). Conversely we can add any such vector to one solution as long as all entries stay nonnegative. Thus the given localizations determine the object at this level precisely when there is one solution. Appendix~\ref{sec:equalcolumns} describes a family in which even the columns of distinct simple objects coincide.

The existence of a solution in the smaller system need not force every solution to belong to the abelian part. This can also be decided in the original system. For each deleted column in turn, require its coefficient to be at least one. Any solution then gives a counterexample at this level.

\proofstep{Returning to the matrices}Take all the columns of the original system together. By Theorem~\ref{th:matrices} and \S\ref{sec:algorithm} we can choose a single cyclic field and construct one matrix for each of the corresponding simples. Each solution now gives a block sum. For two resulting matrices \(B,B'\) the tensor product has matrix \(B\otimes B'\), and the maps are the solutions of \(X_0B=B'\sigma(X_0)\). A change of parameters as in \eqref{eq:parameterchange} can change the intertwiner equations. It preserves the integer system for the multiplicities and hence the solutions of the reconstruction problem.

\proofstep{The role of the field}The extension \(H\) controls the labels, whereas the cyclic field controls the scalars of the matrices. Enlarging \(H\) retains the old columns and can add new ones. Indeed, pulling back a weight changes neither its orbit as a function on geometric places nor its index. An old solution is extended by zeros.

Taking the union over \(H\) gives all global possibilities. For each object of rank \(r\) there is such an \(H\) of degree at most \(r!\). Take the fixed field of the kernel of the action on the set of its distinct weights. There are at most \(r\) of them. This bounds the degree, but gives no finite list of fields to try.
\subsection{Ordinary localizations and the real centre}\label{sec:ordinary}
In rank two the character criterion gives a complete list for the abelian part. A Galois-invariant weight must equal \(\Lwt/2\), whose index is two by \eqref{eq:index}. This gives the supersingular object. Any other orbit has at least two elements, so in rank two it has precisely two and index one. Its centre is quadratic. It must be imaginary by \eqref{eq:weilrelation}. The prime \(p\) must split there, since a single place above \(p\) would make the weight Galois-invariant. At each split place the index condition makes the value integral. The two values are therefore \(0,1\). Conversely every imaginary quadratic field split at \(p\) gives one such orbit.

Even in this list the local isomorphism classes do not recover the orbit. At \(11\) take \(3+\sqrt{-2}\) and \(2+\sqrt{-7}\). Both norms are \(11\), and their conjugate ideals are distinct. The corresponding ordinary elliptic classes have the same object at every completion. They have no nonzero map between them globally since their weight orbits have different stabilizer fields.

\proofstep{Four global classes in rank four}Keep \(p=11\) and fix \(H=\Q(\sqrt{-2},\sqrt5)\). Prescribe slopes \(0,0,1,1\) at \(11\), grade \(-1\) at infinity and slope zero at the other primes. We apply \eqref{eq:locallifts}.

Both \(-2\) and \(5\) are squares modulo \(11\), with roots \(3\) and \(4\), respectively. Thus \(11\) splits completely in \(H\). The infinite values are all \(-1/2\), so mass zero requires two of the four primes over \(11\) to have value one and the other two zero. The Galois group acts simply transitively on the four primes. In \((\Z/2\Z)^2\) each pair is a coset of a subgroup of order two. Hence the six pairs form three orbits. Their stabilizer fields are the quadratic subfields of \(H\).

Order the columns by the square roots of \(-2,-10,5\). In the imaginary fields the local degrees at infinity are two, so the indices are one. In the real field the two real places have invariant \(1/2\), so the index is two. With rows for slopes zero and one at \(11\) and for the value \(-1/2\) at infinity, \eqref{eq:locallifts} becomes
\[
  \begin{pmatrix}1&1&2\\1&1&2\\2&2&4\end{pmatrix}
  \begin{pmatrix}n_1\\n_2\\n_3\end{pmatrix}
       =\begin{pmatrix}2\\2\\4\end{pmatrix}.
\]
Thus \(n_1+n_2+2n_3=2\). There are four global classes at this level. Complex conjugation exchanges the two primes in each imaginary field and fixes them in the real field. Condition \eqref{eq:weilrelation} therefore deletes exactly the third column.

The solutions \((2,0,0),(1,1,0),(0,2,0)\) give the products of the ordinary elliptic classes of \(3+\sqrt{-2}\) and \(-1+\sqrt{-10}\), allowing repetition. Both numbers have norm \(11\). The field \(\Q(\sqrt{-7})\) considered above lies outside \(H\), so its elliptic class does not enter this count.

\proofstep{The fourth solution}The vector \((0,0,1)\) gives a single simple object. Let \(E=\Q(\sqrt5)\) and take \(\lambda\) equal to \(1\) at one of its two places above \(11\), \(0\) at the other and \(-1/2\) at both real places. The two conjugate weights of \(S_\lambda\) are complementary, each of multiplicity two. They are exchanged by the nonidentity automorphism of \(E\), although each is fixed by complex conjugation.

There is a perfect alternating form to \(L_{11}\). Over a splitting field take any perfect pairing between the two spaces and its negative transpose in the other direction. Nonvanishing of the determinant defines a nonempty open subset of a rational vector space, which has a rational point.

But every such adjoint exchanges the two embeddings of the real centre. Consequently
\[
           (\sqrt5)^*=-\sqrt5,\qquad
           \Tr\bigl(\sqrt5(\sqrt5)^*\bigr)=4(-5)=-20 .
\]
Thus the fourth object has a perfect alternating pairing but no positive one. Its localizations agree with those of all three products. Nevertheless the multiplicity of \(L_{11}\) in its tensor product with any one of the three is zero. In its tensor square the multiplicity is eight. Indeed the pairing identifies the twisted dual with the object itself, reducing the calculation to the dimension of a Hom space. The endomorphism algebra has degree two over a quadratic centre.

Appendix~\ref{sec:fourmatrices} realizes the four solutions over a common cyclic field and computes the pairings and all the tensor multiplicities.

\section{Field actions and the basic Newton class}\label{sec:shimura}

In \S\ref{sec:positive} the centre distinguished objects whose localizations agreed. We now prescribe a field \(E\) of endomorphisms from the outset. Given weights and multiplicities at the embeddings of \(E\), we determine whether such an action exists and compute its commutant.

The obstruction is an index attached to the weight. It must divide the prescribed multiplicity. From a central simple algebra we can construct a weight realizing it as the commuting algebra. This will give a supply of objects on which to determine a localization in \S\ref{sec:localtest} and to test a proposed geometry in \S\ref{sec:geometric}.

We first apply the calculation to a cocharacter of \(\Res_{E/\Q}\GL_2\). The determinant determines the basic Newton class. Retaining the labels at the real places determines a global isocrystal with that class at \(p\). We then examine the further data needed to pass from the isocrystal to a Shimura datum.

\subsection{Prescribing a field of endomorphisms}
Fix a number field \(E\subset \Qalg\). A unital action \(E\to\End(Y)\) on \(Y\in\I\) splits the underlying \(\Qalg\)-space into summands indexed by the embeddings \(t:E\to \Qalg\). On the summand at \(t\), each \(a\in E\) acts by \(t(a)\). By Proposition~\ref{prop:coefficients} this is the description over \(\Q\) of an isocrystal over \(E\).

Let \(\lambda\in X\) factor through the places of \(E\), and let \(m>0\) be an integer. We prescribe the single weight \(t\lambda\) with multiplicity \(m\) at each \(t\). Equivalently, the relative weight over \(E\) at \(w\mid v\) has value \([E_w:\Q_v]\lambda(y_w)\), where \(y_w\) is any geometric place over \(w\). Put
\[
  E_0=E_\lambda,\qquad \Delta=\End(S_\lambda),\qquad
  d=\deg\Delta,\qquad e=\ind(\Delta\otimes_{E_0}E).
\]
Here \(E_0\subset E\) and the index is the degree of the division algebra representing the indicated Brauer class. The divisibility below is the field case of the embedding criterion of Shih, Yang and Yu \cite[Lemma~2.3, (2.4)]{SYY}. We express it in terms of the multiplicity at each embedding and compute the commutant with the sign of \eqref{eq:inv}.

\begin{lemma}\label{lem:central}
An object with these weights and \(E\)-action exists precisely when \(e\mid m\). It is then unique up to \(E\)-linear isomorphism. Its commuting algebra \(\End_E(Y)\) has degree \(m\) over \(E\) and local invariants
\[
             \inv_w\End_E(Y)=-[E_w:\Q_v]\lambda(y_w)
                  \pmod{\Z}\qquad(w\mid v).
\]
\end{lemma}
\begin{proof}
\proofstep{The multiplicity space}Every such \(Y\) is a sum of copies of \(S_\lambda\). The action of \(E_0\) through \(E\) agrees with the central action on this sum since the two agree on every geometric summand. The space \(M=\Hom(S_\lambda,Y)\) is a right \(\Delta\)-space by precomposition. Postcomposition gives the commuting \(E\)-action. Thus \(M\) is a right module over \(\Delta\otimes_{E_0}E\).

The \(\Qalg\)-space at an embedding \(t\) of \(E\) is obtained by tensoring the corresponding factor of \(M\) over \(\Mat_d(\Qalg)\) with its standard column. A single row tensored with this column has dimension one. To obtain multiplicity \(m\) we therefore want \(m\) rows, or equivalently \(\dim_E M=md\).

\proofstep{Existence and uniqueness}The algebra \(\Delta\otimes_{E_0}E\) has degree \(d\) and index \(e\). Its simple right module has dimension \(de\) over \(E\). Hence the required module exists precisely when \(e\mid m\), and is then the sum of \(m/e\) copies of that simple module. Over \(\Delta\) it has dimension \(m[E:E_0]/d\). Taking this many copies of \(S_\lambda\) and transporting the \(E\)-action back gives \(Y\).

The commuting algebra is the endomorphism algebra of this right module. It has degree \(m\) and the class of \(\Delta\otimes_{E_0}E\), with the same sign because the modules are on the right. Restricting \eqref{eq:index} gives the stated formula.
\end{proof}

\proofstep{Using the calculation on an arbitrary object}Given an object with an \(E\)-action, split the field and the weights together. We thus refine the character \eqref{eq:char} by recording the coefficient of \(e^\nu\) separately at each embedding \(t\). This gives the multiplicities of pairs \((t,\nu)\). The projector onto any Galois orbit of pairs is rational. Indeed the projectors onto the embeddings come from \(E\otimes_\Q \Qalg\), those onto the weights from the split centre, and the sum of their products over an orbit is invariant. Descent on maps gives the assertion.

On an orbit choose a pair \((\id,\lambda)\) and put \(L=E E_\lambda\) inside \(\Qalg\). The embeddings of \(L\) label precisely the pairs in this orbit, since the stabilizer fixes both fields. The two commuting field actions generate \(L\) there. To see this, diagonalize \(E\otimes_\Q E_\lambda\) over \(\Qalg\). The selected pairs correspond to the factor given by multiplication into \(L\). Apply Lemma~\ref{lem:central} with \(L\) in place of \(E\), then retain the action of \(E\). This reduces each orbit to the single-weight case. Different orbits of pairs have no \(E\)-linear maps between them. Consequently two such objects are \(E\)-linearly isomorphic exactly when all their multiplicities of pairs agree.

\subsection{Realizing an algebra by a weight}\label{sec:realizealgebra}
Conversely let \(A\) be a central simple algebra of degree \(m\) over \(E\). To get \(A\) as \(\End_E(Y)\), we need lifts of its local invariants. Write \(d_w=[E_w:\Q_v]\) for \(w\mid v\). Choose finitely supported rational numbers \(b_w\) such that
\begin{equation}\label{eq:algebralifts}
       b_w\equiv-\inv_w(A)\pmod{\Z},\qquad
       \sum_w b_w=0,\qquad
       \lambda(y_w)=b_w/d_w .
\end{equation}
Here the last equality defines \(\lambda\). Take zero at the complex places and half-integers at the real places. To arrange the middle equality, start with any such lifts of finite support. Their sum is integral by reciprocity. Subtract that integer from one finite lift.

The middle equality says that \(\lambda\) has mass zero, so \(\lambda\in X\) by \S\ref{sec:cyclic}. The index in Lemma~\ref{lem:central} is the least common denominator of the \(b_w\). This is the index of \(A\), hence divides \(m\). The lemma gives \(Y\), and \(\End_E(Y)\simeq A\) since the two algebras have the same invariants and degree.

Consequently any such table occurs. The table alone specifies the residues of the \(b_w\). The freedom to add integers of sum zero is precisely what will matter in \S\ref{sec:determinant}.

\subsection{The basic class for a set of real embeddings}
Scholze's discussion of the Hilbert--Blumenthal case suggests keeping the individual real embeddings of the coefficient field \cite[\S\S1.4--1.5, pp.~12--14]{JT}. Marking some of them prescribes the values of a weight at infinity. A determinant condition will fix its remaining values once we require the local object at \(p\) to be basic.

Let \(E\) be a number field and \(\Sigma\) a subset of its real embeddings. Fix \(\Qalg\subset\C\) and an embedding \(\Qalg\to\overline\Q_p\). For \(w\mid p\) put \(d_w=[E_w:\Q_p]\) and let \(a_w\) count the embeddings in \(\Sigma\) inducing \(w\) under this transport. In \(\Res_{E/\Q}\GL_2\) take the geometric cocharacter \(\mu_\Sigma\) given by \((1,0)\) on \(\Sigma\) and \((0,0)\) elsewhere. The pair \((r,s)\) denotes the cocharacter \(z\mapsto\operatorname{diag}(z^r,z^s)\).

For the local group \(G\) below, \(B(G,\{\mu_\Sigma\})\) denotes the set of Frobenius conjugacy classes with the Kottwitz invariant and Newton bound prescribed by the conjugacy class of \(\mu_\Sigma\). The Newton vector lists the slopes with multiplicity. We use positive slopes on the isocrystal, as in \S\ref{sec:local}.

A class is \emph{basic} if its Newton cocharacter is central. On a given factor this makes the two slopes equal. There are \(d_w\) embeddings over \(w\), so a determinant of slope \(a_w\) on their sum forces each slope to be \(a_w/(2d_w)\). We check the determinant and the Newton bound below.

Consider \(E\)-linear objects of geometric rank two at each embedding of \(E\). On every labelled summand we prescribe the following local values.
\[
 \begin{array}{c|c}
  w\mid p &\text{pure slope }a_w/(2d_w)\\
  w\text{ finite},\ w\nmid p &\text{slope }0\\
  w\mid\infty &\text{grade }-1\text{ on }\Sigma,\ \text{grade }0\text{ elsewhere}.
 \end{array}
\]
\begin{proposition}\label{prop:markedplaces}
These data determine a unique \(E\)-linear isomorphism class in \(\I\). Its commuting algebra is the quaternion algebra over \(E\) ramified at the places in \(\Sigma\) and at the \(w\mid p\) with \(a_w\) odd. It is split exactly when \(\Sigma\) is empty.
\end{proposition}
\begin{proof}
\proofstep{The global weight}Specify \(\lambda\) on the places of \(E\) by the displayed slopes and half the grades. Its mass multiplied by \([E:\Q]\) is
\[
             \sum_{w\mid p}d_w\frac{a_w}{2d_w}
                            -\frac{|\Sigma|}{2}=0.
\]
It belongs to \(X\) by \S\ref{sec:cyclic}. The invariants of Lemma~\ref{lem:central} are \(-a_w/2\) at \(p\), \(1/2\) on \(\Sigma\) and zero elsewhere. Their common denominator divides two. Take \(m=2\) in the lemma. This gives existence and the claimed ramification.

For uniqueness, fix any weight in the summand for the identity embedding. To evaluate it at an arbitrary geometric place, move the place by Galois to the chosen one over \(v\), moving the embedding with it. Purity on that labelled summand now forces the displayed value. Thus the original weight is \(\lambda\) everywhere. The other summands are its transports, so uniqueness follows from the lemma. If \(\Sigma\) is empty then every \(a_w=0\). Otherwise the algebra is ramified at a real place, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:basic}
For \(G=(\Res_{E/\Q}\GL_2)_{\Q_p}\) the localization at \(p\) represents the unique basic class in \(B(G,\{\mu_\Sigma\})\).
\end{corollary}
\begin{proof}

\proofstep{The Kottwitz invariant}For the local assertion we use \cite[(2.9), Definition~2.3 and proof of Lemma~2.5, p.~9]{RV}. Work on one factor \(G_w=\Res_{E_w/\Q_p}\GL_2\), using \(B(\Q_p,G_w)=B(E_w,\GL_2)\) \cite[(12.21), p.~63]{Kot}. Over \(\overline{\Q}_p\) the determinant identifies the algebraic fundamental group \(\pi_1(G_w)\) with a direct sum of \(d_w\) copies of \(\Z\), one per embedding. The Galois action is transitive on the embeddings.

In the coinvariants the sum of the coordinates identifies the common generator with \(1\), so \(\mu_\Sigma\) has image \(a_w\). The norm of the determinant induces this very sum. By functoriality the invariant of our local object is therefore the slope of its determinant over \(\Q_p\), namely \(2d_w\cdot a_w/(2d_w)=a_w\).

\proofstep{The Newton bound}The Galois average of the dominant Hodge vector is \((a_w/d_w,0)\) at each embedding. A central Newton vector with the given determinant must be
\[
                      \left(\frac{a_w}{2d_w},\frac{a_w}{2d_w}\right).
\]
The average exceeds it by \(a_w/(2d_w)\) times the coroot \((1,-1)\) at each embedding. This proves the Newton bound, including when \(a_w=0\). Our object has this vector by construction. The pure local summand with its \(E_w\)-action is unique by the same column calculation as \eqref{eq:directlocal}.
\end{proof}

\proofstep{Normalizations}To compare this rational slope with the slope over \(E_w\), let \(e_w,f_w\) be the ramification index and residue degree at \(w\). After scalar extension to \(\breve{\Q}_p\) there are \(f_w\) factors permuted by Frobenius. Returning to one factor takes \(f_w\) steps. Normalizing the valuation there by a uniformizer of \(E_w\) multiplies the old valuation by \(e_w\). The relative slope in each of the two coordinates is therefore \(e_w f_w a_w/(2d_w)=a_w/2\). The relative determinant coordinate is \(a_w\).

Centrality is relative to the group with its \(E\)-action. If the ratios \(a_w/d_w\) are different for two places, forgetting \(E\) gives a noncentral Newton vector.

\subsection{The Hodge filtration on the modular curve}
Take \(E=\Q\) and mark its real place. Let \(\mathbb S=\Res_{\C/\R}\Gm\) be the Deligne torus. Here \(G=\GSp_2=\GL_2\), with similitude the determinant. On the real plane \(\C\) the homomorphism \(h:\mathbb S\to G_\R\) acts by multiplication. In the homology convention the corresponding cocharacter over \(\C\) is conjugate to \(\mu(z)=\operatorname{diag}(z,1)\) \cite[pp.~55, 68--69]{SV}.

At \(p\) the determinant condition fixes the sum of the slopes at one. Domination by \((1,0)\) bounds each slope between zero and one. A rational slope with denominator \(d\) has multiplicity divisible by \(d\). Thus the possibilities are \((1,0)\) and \((1/2,1/2)\). The second is the basic class just constructed.

On the global simple of constant half-slope the group of automorphisms is \(D_p^\times\), where \(D_p\) is the quaternion algebra ramified at \(p,\infty\). Its action on the determinant is the reduced norm since this equality holds on a split two-dimensional column. Localization at \(p\) gives the same calculation with \(D_p\otimes\Q_p\). At \(p=2\), \eqref{eq:square} exhibits both the determinant and the action.

The real isocrystal retains only part of the information in \(h\). Let \(V\) be the complexification of the real plane, with conjugation \(\tau\). If \(H=h(i)\), then \(J=H\tau\) has square \(-1\), as required in grade \(-1\). Given only \(J\), every complex line \(M\subset V\) has \(M\oplus JM=V\), since a \(J\)-stable line would have nonnegative square.

For any such \(M\), let \(H_M\) act by \(i\) on \(M\) and by \(-i\) on \(JM\). Since \(J\) is conjugate-linear, \(H_M\) commutes with \(J\). Hence
\[
           \tau_M=-H_MJ,\qquad \tau_M^2=1,\qquad H_M\tau_M=J .
\]
Acting by \(z\) on \(M\) and by \(\bar z\) on \(JM\), for \(z\in\C^\times\), defines a Hodge action for the real structure \(\tau_M\). Its restriction to \(U(1)\) commutes with \(J\). The character \(z\mapsto z\) on the circle recovers \(M\), so distinct lines give distinct actions on \(V\).

This construction fixes \(J\) while allowing the real structure to vary. It does not assert that every line is allowed for the original \(\tau\). The isocrystal alone singles out neither a Hodge line nor a point of the period domain. Jaburi \cite[Theorem~7.1.2 and \S7.3]{Jab} starts with a Hodge homomorphism satisfying SV1, obtains a basic real class and a cocharacter, and interprets the Cartan condition using the associated inner form. This last condition is a separate requirement here.

\newpage
\subsection{Full and partial markings}
For \(E\) totally real and \(\Sigma\) full one gets exactly \(S_{\Lwt/2}\otimes_\Q E\). This notation means extending the multiplicity space by the regular representation of \(E\). Its commuting algebra is \(D_p\otimes_\Q E\). For the Hilbert modular moduli problem see Milne \cite[p.~94]{SV}. The calculation above gives its basic isocrystal in the standard representation.

For \(E=\Q(\sqrt5)\) and \(p=2\), the prime is inert since \(T^2-T-1\) is irreducible modulo two. Hence \(d_w=2\). With both embeddings marked, \(a_w=2\) and the slope is \(1/2\). The two real places ramify in the commuting algebra and the dyadic place splits. With just one marked, \(a_w=1\) and the slope is \(1/4\) on the rank-four space. The dyadic place and that one real place ramify. In general the reduced denominator is \(2d_w/\gcd(a_w,2d_w)\), so one cannot recover \(d_w\) from a half-slope.

With a proper nonempty marking the real grades include both \(0\) and \(-1\). Such an object is outside the pure grade hypothesis of Theorem~\ref{th:abelian}. The example with only one marked place also shows why the proposition stops at a cocharacter and its labelled Newton data. A trivial Hodge homomorphism on an unmarked split real factor gives the identity involution on \(\mathrm{PGL}_2(\R)\), which is not Cartan. This fails the condition SV2 of \cite[p.~55]{SV}.

Proposition~\ref{prop:markedplaces} therefore stops short of constructing a generalized Shimura datum. In the example on p.~13 of \cite{JT}, we understand the proposed Galois actions on cohomology to commute, one for each real embedding. Separate labels on embeddings supply no such actions. A comparison with the geometry in \cite[p.~35]{JT} would also require families.

For comparison, on the good reduction locus Zhang \cite[Theorems~1.3 and~8.13]{Zha} constructs a Cartesian diagram over the stack \(\mathrm{Bun}_{G,\Q_p}\) of \(G\)-bundles in the unramified PEL case of type AC. Daniels, van Hoften, Kim and Zhang \cite[Theorem~I]{Ig} give the diagram for Hodge type, with target an open substack. In both cases its lower arrow is defined on an Igusa stack. Our calculation gives a single basic class and supplies no such map in families.

The calculation does give a way to vary a single marked place while controlling the endomorphism algebra and determinant. In \S\ref{sec:localtest} we shall use these objects to determine what the local functors can see. We first have to distinguish agreement on all the weights from agreement of the functors themselves.

\clearpage
\part{Local values and tensor functors}\label{part:coherence}
\section{Local values and comparison of tensor functors}\label{sec:coherence}

A localization assigns a local value to each geometric weight and transports maps and tensor products to the local category. In \S\ref{sec:shimura} the values sufficed to recognize a basic class. Here we classify the functors inducing a given map on weights.

For the pseudomotivic groupoid Milne \cite[Notes after Definition~6.6, p.~38]{Ger} observes that an earlier argument established compatibility with the local morphisms only after projection to each algebraic quotient. Here the analogous question is whether the tensor isomorphisms at the individual stages can be chosen compatibly.

We compare the columns of \S\ref{sec:realizing}. At a single stage the values of \S\ref{sec:local} determine the functor up to tensor isomorphism. On the union a further obstruction appears. Its calculation is the same for every choice of values and uses only the integer matrices relating successive bases. This is the comparison problem of \S\ref{sec:compat}. Proposition~\ref{prop:classify} identifies the obstruction group. Theorem~\ref{th:glue} relates the global group to the family of local groups.

We then let the values themselves vary. Proposition~\ref{prop:slopes} describes exactly which maps on weights occur. The only possible change to evaluation comes from the restriction of weights to infinity, even when the target is \(p\)-adic. The proof of Theorem~\ref{th:detect} uses this classification in \S\ref{sec:possiblevalues} independently of the simultaneous comparison.

All functors in this section are \(\Q\)-linear strong symmetric tensor functors. For a countable tower of tori with surjective transition maps, Milne \cite[Proposition~2.8 and Lemma~2.10]{Ger} compares continuous and fpqc cohomology and gives the derived limit sequence. See also Iakovenko \cite[Proposition~9.1 and (9.4)]{Iak} for the fpqc sequence. We compute the discrepancies directly on the generators.

\subsection{Automorphisms of a localization}
Recall that \(\cL_v\) denotes Kottwitz's localization at the chosen geometric place over \(v\), and \(D_X\) is the protorus with character group \(X\). Write \(\Aut^\otimes\) for the group of natural automorphisms respecting tensor products and the unit. We first need to know how much we can change a comparison once it exists. In particular we shall see that, although localization at a finite prime \(p\) can enlarge Hom spaces,
\[
                 \Aut^\otimes(\cL_p)=D_X(\Q_p)=1,
\]
which constrains the specializations in \S\ref{sec:spec}. The reason involves both divisibility at the finite places and norms in local fields.

\begin{lemma}\label{lem:aut}
There are canonical identifications
\[
 \Aut^\otimes(\cL_v|_{\I(P_j)})=D_j(\Q_v),\qquad
 \Aut^\otimes(\cL_v)=D_X(\Q_v).
\]
For every finite prime \(p\) one has \(D_X(\Q_p)=1\).
\end{lemma}
\begin{proof}
\proofstep{The columns}Work on \(\I(P_j)\). After extending the Hom spaces to \(\overline{\Q}_v\) and splitting idempotents, the map in Proposition~\ref{prop:hom} becomes the inclusion
\[
 \bigoplus_\lambda\Hom(V_\lambda,W_\lambda)
       \ \longrightarrow\
 \bigoplus_{\lambda(y_v)=\mu(y_v)}\Hom(V_\lambda,W_\mu).
\]
Here \(V_\lambda,W_\mu\) denote the split weight spaces. An automorphism of the functor has to be natural for the entire left side, by linearity. In particular, for \(W=V\) use the projector which is the identity in one block and zero elsewhere. It is enough that this projector be a linear combination of global maps after extending scalars.

It follows that the automorphism preserves every \(\lambda\)-block, even when different weights have the same local value. The matrix units force a scalar on that block. Taking maps between different objects shows that the scalar depends only on \(\lambda\). This is the comparison of columns of \S\ref{sec:realizing} applied to the same functor twice.

Every weight in \(P_j\) occurs. The unit and tensor constraints make the scalars a character on \(P_j\). The action of the local Galois group transports the identity of a block to that of the conjugate block. The scalar family therefore descends exactly when the character is Galois equivariant. Conversely an equivariant family acts by local morphisms since each component lies in the descended Hom space. This gives \(D_j(\Q_v)\). Taking the inverse limit under restriction gives the second identification.

\proofstep{The part supported at finite places}Let \(\Gamma_p\) denote the local absolute Galois group, viewed as a decomposition group in \(\Gamma\). Let \(Y_\infty\) be the profinite space of geometric infinite places. Write \(C_{\mathrm{lc}}(Y_\infty,\Z)\) for its locally constant integer-valued functions. There is an exact sequence of \(\Gamma\)-modules
\[
 0\longrightarrow X_{\mathrm f}\longrightarrow X
     \xrightarrow{\ \lambda\mapsto 2\lambda|_{Y_\infty}\ }
            C_{\mathrm{lc}}(Y_\infty,\Z)\longrightarrow 0 .
\]
Here \(X_{\mathrm f}\) consists of weights supported at finite places. To lift a locally constant function, choose a totally imaginary Galois field on which it is defined. The given values are then the integral coefficients at infinity in \eqref{eq:X}. Balance their sum at a single finite place of that field.

Moreover \(X_{\mathrm f}\) is uniquely divisible. Indeed, dividing a function in \(X_{\mathrm f}\) by \(n\) preserves the mass condition and gives another function of the type described in \S\ref{sec:cyclic}. In the integral description, pass from a field \(H\) representing the weight to a Galois extension containing \(p'^{1/(n[H:\Q])}\) for each supporting rational prime \(p'\). The absolute local degrees at \(p'\) are then multiples of \(n[H:\Q]\).

Take a \(\Gamma_p\)-equivariant character \(t:X\to\overline{\Q}_p^\times\). For \(\lambda\in X_{\mathrm f}\), every \(\lambda/n\) is fixed by the same open subgroup as \(\lambda\). Thus \(t(\lambda)=t(\lambda/n)^n\) for all \(n\) inside a single finite extension of \(\Q_p\). Its valuation is divisible by every \(n\). Its image in each finite quotient of the unit group is trivial by taking \(n\) equal to the order of that quotient. Hence \(t(\lambda)=1\) and \(t\) factors through \(C_{\mathrm{lc}}(Y_\infty,\Z)\).

\proofstep{The remaining characters}Write \(t\) also for the induced character. A clopen set \(A\subset Y_\infty\) is both open and closed. Choose a finite extension \(L/\Q_p\) such that \(\Gamma_L\) preserves \(A\). We show that \(t(1_A)\in L^\times\) is a norm from every finite abelian extension \(M/L\).

For a given \(M\), choose a finite Galois field \(H/\Q\) defining \(A\) such that
\[
     \Gamma_p\cap\Gal(\Qalg/H)\ \subset\ \Gamma_M .
\]
This is possible by the subspace topology on the decomposition group. Enlarge \(H\) to contain an imaginary quadratic field split at \(p\). For instance use \(\Q(\sqrt{-7})\) at \(2\) and \(\Q(\sqrt{1-p})\) at odd \(p\). The image of \(\Gamma_p\) on \(H\) acts trivially on this quadratic field. It therefore has trivial stabilizer at every infinite place of \(H\). The only possible nonidentity element of such a stabilizer would be a complex conjugation, which acts nontrivially on the quadratic field.

Partition \(A\) into the fibres over infinite places of \(H\). For any such fibre \(A'\), its stabilizer in \(\Gamma_L\) consequently acts trivially on \(H\). Hence its fixed field \(L'\) is a finite extension of \(L\) containing \(M\). The indicator of the orbit union is the sum of the translates of \(1_{A'}\), one per coset of the stabilizer. Applying \(t\) gives the product of the corresponding conjugates, namely
\[
                   N_{L'/L}\bigl(t(1_{A'})\bigr).
\]
By transitivity of norms this lies in \(N_{M/L}M^\times\). Taking the product over the orbits gives the same conclusion for \(t(1_A)\). Local class field theory identifies these norm groups with all open subgroups of finite index in \(L^\times\) \cite[I, Theorem~1.4]{Mil}. Their intersection is trivial. Since the \(1_A\) generate, \(t=1\).
\end{proof}

Consequently, a tensor isomorphism to \(\cL_p\) on the whole category, if it exists, is unique. The same holds for automorphisms of the global identity functor since \(D_X(\Q)\subset D_X(\Q_p)\). At a finite stage both groups can be large.

\subsection{Compatible comparisons at all places}\label{sec:limone}

Uniqueness leaves open the question of existence. Write \(r_j:D_{j+1}\to D_j\) for restriction. For \(F=\Q\) or \(\Q_v\), a choice \(x_j\in D_j(F)\) changes the comparison at stage \(j\). In the coordinates of \eqref{eq:restrictcolumns} one computes \(r_j\) by multiplying integral powers of scalars. The simultaneous equations \eqref{eq:onecomparison} lead to the quotient
\[
  L(F)=\varprojlim\nolimits^1_j D_j(F)
       =\prod_j D_j(F)\big/\{(x_j\,r_j(x_{j+1})^{-1})_j\}.
\]
This is the first derived inverse limit for this sequence of commutative groups \cite[Tag 07KW]{Stacks}. A representative is a sequence of discrepancies. Its class vanishes precisely when one choice of the \(x_j\) removes all discrepancies at once.

By a \emph{geometric line} we mean a rank-one summand of a specified weight after extending scalars and splitting idempotents. A weight-preserving equivalence induces the identity on the weights of these lines. We include the tensor constraint in the equivalence. Even the identity on objects and maps can admit inequivalent tensor constraints.

A local functor has the standard map on weights if it takes the line of weight \(\lambda\) to slope \(\lambda(y_p)\) at \(p\), or grade \(2\lambda(y_\infty)\) at infinity.

\begin{proposition}[The group of comparison classes]\label{prop:classify}
The group of tensor isomorphism classes of weight-preserving tensor autoequivalences of \(\I\) identifies with \(L(\Q)\). Using \(\cL_v\) as origin, the classes of functors to local isocrystals with the standard map on weights identify with \(L(\Q_v)\).
\end{proposition}

\begin{proof}
\proofstep{Comparison at one stage}Restrict to \(\I(P_j)\). Extend the Hom spaces to an algebraic closure of \(F\) and split idempotents. The source then consists of \(P_j\)-graded spaces. For a local target, use the finite models of \S\ref{sec:local} on the finitely many generating objects. Proposition~\ref{prop:hom} identifies the target they generate after this scalar extension with spaces graded by the subgroup generated by their local values.

For two functors with the same map on weights, choose isomorphisms on the basis lines of \(P_j\). Duality, symmetry and tensor products extend these uniquely to all lines. Matrix units extend them to all multiplicities. This is precisely where a permutation \emph{basis} is useful. An arbitrary choice on the basis requires no further relations between its elements.

The space of comparisons is thus a \(D_j\)-torsor. Its descent is defined over a finite extension, since a finite list of basis lines, projectors and comparisons determines it. By \eqref{eq:shapiro} a comparison exists over \(F\). This argument applies over \(\Q\) to equivalences of the finite global categories as well.

\proofstep{The discrepancy}Let \(J\) be the identity or the chosen localization. For a second functor \(J'\) with the same map on weights choose tensor isomorphisms \(f_j:J'|_{\I(P_j)}\to J|_{\I(P_j)}\). On the smaller stage put
\[
       a_j=f_j(f_{j+1}|_{\I(P_j)})^{-1}\in D_j(F).
\]
Here we used Lemma~\ref{lem:aut} or its global counterpart. In the notation of \S\ref{sec:compat} we have \(a_j=\gamma_j^{-1}\). Replacing \(f_j\) by \(x_j f_j\) changes \(a_j\) to \(a_j x_j/r_j(x_{j+1})\). Thus the class in \(L(F)\) is well defined.

Two systems \(f_j,f'_j\) for two functors give the same class precisely when we can change one system to make their discrepancies equal. In that case the maps \((f'_j)^{-1}f_j\) agree under restriction. Their union is a tensor isomorphism. Conversely a tensor isomorphism transports one system to another with identical discrepancies. This proves injectivity.

\proofstep{Constructing the functor from its discrepancies}Start with an arbitrary sequence \(a_j\in D_j(F)\). Use copies of \(J\) on all stages with \(a_j\) as the comparison from the next copy to the current one. For each object take the value at its first stage. To define the image of a morphism or the tensor constraint, transport the values to a common stage with these comparisons and then transport the result back.

Increasing the common stage changes neither map by naturality and tensor compatibility of the \(a_j\). All coherence identities can be checked at one common stage. The resulting functor has comparisons \(f_j\) given by transport to stage \(j\), with \(f_j=a_j f_{j+1}\) on the smaller stage. In the global case this is an equivalence on each stage and hence on the union.

Under composition the discrepancies multiply. This can be checked on the geometric lines since the global equivalence preserves the weights. Under localization their scalars extend from \(\Q\) to \(\Q_v\).
\end{proof}

Milne \cite[Proposition~2.15 and Remark~2.17]{Ger} explains how a protorus can fail the Hasse principle even if each torus in the tower satisfies it. His comparison uses adelic points. Here the local classes can be prescribed independently at every place. For the Kottwitz tower we also exhibit an explicit subgroup of the kernel.

\begin{theorem}[Simultaneous comparison at all places]\label{th:glue}
With the identifications of Proposition~\ref{prop:classify}, precomposition induces a surjection
\begin{equation}\label{eq:lim}
                 L(\Q)\longrightarrow\prod_v L(\Q_v).
\end{equation}
The product runs over all places with no adelic boundedness condition. One has \(L(\R)=0\), and the kernel of \eqref{eq:lim} contains a copy of \(\widehat{\Z}/\Z\).
\end{theorem}

Thus any family of local tensor-isomorphism classes with the standard weight maps is realized by precomposing the standard localizations with a single weight-preserving tensor autoequivalence. The kernel measures the classes of such autoequivalences which are invisible at every place. This assertion concerns the classes of the functors. It gives no lift of prescribed natural transformations.

The quotient occurring in the kernel is familiar from inverse systems of power maps \cite[Exercise~1.7(b) and Example~2.11]{Ger}. We realize it by means of a quadratic character and check the local trivializations.
\begin{proof}

\proofstep{Meeting all the local prescriptions}Enumerate the finite primes \(p_1,p_2,\ldots\). Let \(d_{j,v}\in D_j(\Q_v)\) represent the prescribed classes. Write \(U_{j,p}\subset D_j(\Q_p)\) for the product of the local unit groups in \eqref{eq:shapiro}. It suffices to approximate valuations. At stage \(j\) use weak approximation \cite[Theorem~7.20]{ANT}, separately in each factor \(E_b\), to choose \(c_j\in D_j(\Q)\) with
\[
           c_j d_{j,p_i}^{-1}\in U_{j,p_i}\qquad(1\le i\le j).
\]
These are open conditions at finitely many places of the finitely many fields. Fix \(p=p_i\). From \(j=i\) onwards the discrepancy is a unit. We want to solve
\[
     x_{j,p}=c_jd_{j,p}^{-1}\,r_j(x_{j+1,p})
      \qquad\text{in }\prod_{j\ge i}U_{j,p}.
\]
Restriction preserves units by \eqref{eq:restrictcolumns}. Each equation defines a closed set. To solve through \(j=n\), set \(x_{n+1,p}=1\) and work backwards. Every finite set of equations occurs in such an initial segment. The finite intersection property in the compact product therefore gives a simultaneous solution on the tail.

Now solve the \(i-1\) omitted equations backwards in \(D_j(\Q_p)\). This writes \((c_jd_{j,p}^{-1})_j\) as a coboundary. The same global sequence \((c_j)\) works for every \(i\), since the comparison variables \(x_{j,p}\) are local.

\proofstep{The real place}Take logarithms of absolute values. The induced maps \(\Hom(P_{j+1},\R)\to\Hom(P_j,\R)\) are surjective by linear extension over \(\R\). They stay surjective on conjugation invariants by averaging. Thus, starting from zero at the first stage, we can solve the additive difference equations forwards.

Lift these solutions by the real exponential in every geometric coordinate. This commutes with complex conjugation and with the integral monomial maps. After division by the resulting coboundary, the remaining discrepancies have absolute value one. Their groups are products of signs and circles. They are compact and preserved by restriction, so the same finite intersection argument gives a coboundary there as well. This proves \(L(\R)=0\) and completes the proof of surjectivity. No adelic bound on the comparisons is imposed.

\proofstep{A source of globally distinct comparisons}We now construct tensor constraints on the identity which split at every completion. A single rational direction in \(X\) suffices, provided that Galois can act on it by a sign.

Take \(E=\Q(\sqrt{17})\) and its totally positive unit \(\eta=33+8\sqrt{17}\) of norm one. Since \(17\equiv 2^2\bmod 13\), the two places of \(E\) above \(13\) give a split quotient of \(\Gamma\)-modules
\[
                          X\ \xrightarrow{q}\ \Q(\chi_E).
\]
Here \(\chi_E\) is the quadratic character, and \(q\) is half the difference of the two averages of a weight above these places, each average normalized to have mass one. Equivalently, on \(H\supset E\) take the difference of the sums of \(d_w\lambda(y_w)/[H:\Q]\) over the two fibres. Each fibre has mass \(1/2\). The function \(x(z)\) taking the values \(z,-z\) on them and zero elsewhere belongs to \(X_{\mathrm f}\) for \(z\in\Q\) and satisfies \(q(x(z))=z\).

For \(\alpha\in\widehat\Z\), let \(\alpha_n\) denote its representative in \([0,n)\) modulo \(n\). Choose an odd function \(u:\Q\to\Q\) lifting the homomorphism
\[
             \Q\longrightarrow\Q/\Z,\qquad
             m/n\longmapsto m\alpha_n/n\bmod\Z ,
\]
using fractional parts for positive arguments. Give the identity functor the tensor constraint acting on the pair of weights \(\lambda,\mu\) by
\begin{equation}\label{eq:constraint}
         \eta^{u(z)+u(z')-u(z+z')},\qquad z=q(\lambda),\quad z'=q(\mu).
\end{equation}
The exponent is integral because \(u\) is additive modulo \(\Z\). Under the nontrivial automorphism of the real quadratic field \(E\) both arguments change sign and \(\eta\) is inverted, so oddness gives descent. The exponent is symmetric and its two sums on a triple both reduce to the sum of three \(u\)-values minus the value on their sum. This proves tensor compatibility.

Changing the lift adds the coboundary of an odd integral function. Hence the construction is additive on isomorphism classes. For an integer \(\alpha\) the exponent splits via \(u(z)-\alpha z\), which is integral.

\proofstep{Local trivializations}Fix a finite prime \(p\). The expression \(u(z)-\alpha z\) still makes sense componentwise for a profinite integer \(\alpha\). For \(z=m/n\) with \(n>0\) put
\[
 \beta_\ell(z)=u(z)-\alpha^{(\ell)}z\quad\text{in }\Q_\ell,
 \qquad
 \beta(z)=(\beta_\ell(z))_\ell,\qquad
 \alpha=(\alpha^{(\ell)})_\ell\in\prod_\ell\Z_\ell.
\]
We have \(u(z)-m\alpha_n/n\in\Z\) and \(\alpha^{(\ell)}-\alpha_n\in n\Z_\ell\) for every \(\ell\). Thus \(\beta(z)\in\widehat\Z\). Here we have subtracted in each \(\Q_\ell\) before asserting integrality.

The map \(n\mapsto\eta^n\) extends from \(\Z\) to \(\widehat\Z\) in the profinite group \((\cO_E\otimes\Z_p)^\times\). Use the scalar \(\eta^{\beta(q(\lambda))}\) on each geometric weight \(\lambda\), at the chosen embedding of \(E\). Its coboundary is \eqref{eq:constraint}, since the linear terms cancel.

For \(\gamma\in\Gamma_p\) nontrivial on \(E\), both \(q(\gamma\lambda)=-q(\lambda)\) and \(\gamma\eta=\eta^{-1}\) hold. Oddness of \(\beta\) gives the equivariance of these scalars, including at inert primes. For \(\gamma\) trivial on \(E\) both entries are fixed. 

For each \(W\in\I\) the resulting diagonal operator thus belongs to \(\Q_p\otimes_\Q\End_{\I}(W)\) by descent on the graded Hom space. Proposition~\ref{prop:hom} sends it to an endomorphism of \(\cL_p(W)\), hence one commuting with Frobenius. At infinity use the positive real power \(\eta^{u(z)}\). This splits the constraint there as well.

\proofstep{The obstruction over the rationals}A global trivialization would be given by equivariant scalars on weight lines. Write \(a_z\in E^\times\) for the scalar on \(x(z)\). It lies in \(E\) because the subgroup fixing \(E\) fixes \(x(z)\). Use \(n\) copies of \(x(1/n)\). As \(u(0)=u(1)=0\) and \(u(1/n)=\alpha_n/n\), the exponents in the successive tensor constraints give
\[
   \sum_{j=0}^{n-1}\bigl(u(1/n)+u(j/n)-u((j+1)/n)\bigr)
           =n u(1/n)=\alpha_n .
\]
Thus \(a_{1/n}^{\,n}=\eta^{\alpha_n} a_1\).
Every finite valuation of \(a_1\) is divisible by every \(n\), so \(a_1\) and all the \(a_{1/n}\) are units. In an additive coordinate \(e\) on \(\cO_E^\times\) modulo torsion \cite[Theorem~5.1]{ANT} the equality gives \(e(\eta)\alpha_n\equiv-e(a_1)\bmod n\) for every \(n\). Hence \(e(\eta)\alpha=-e(a_1)\) in \(\widehat\Z\).

Since \(e(\eta)\ne0\), reduction modulo \(|e(\eta)|\) shows that the integer \(e(a_1)\) is divisible by \(e(\eta)\). Multiplication by a nonzero integer is injective on \(\widehat\Z\). Cancelling now gives \(\alpha\in\Z\), as required for the injection.
\end{proof}

The kernel of \eqref{eq:lim} is uncountable, since \(\widehat{\Z}\) is uncountable and each coset of \(\Z\) is countable. Only countably many infinite comparison systems can be specified by algorithms over a fixed finite alphabet without external input. This observation concerns arbitrary choices of comparisons. It leaves intact the finite procedures of Proposition~\ref{prop:effdiagram}.

The kernel of \eqref{eq:lim} also accounts for arbitrary autoequivalences that preserve all localizations up to tensor isomorphism. Indeed the induced permutation of the weights commutes with \(\Gamma\). It preserves evaluation at every \(y_v\), hence at every conjugate of every \(y_v\). By \eqref{eq:X} it is the identity. This argument uses all the places. We next determine the possibilities at a single one.

\subsection{Classification of local maps on weights}\label{sec:possiblevalues}

For the canonical localization, Kottwitz's diagram \cite[\S10.9, (10.7)--(10.9)]{Kot} relates the map on bands to the Newton map. We now allow the tensor functor to vary and ask which other maps on weights respect the division algebra actions.

Fix an embedding \(\Qalg\hookrightarrow\overline{\Q}_v\) inducing \(y_v\). Its decomposition group \(\Gamma_v\subset\Gamma\) is the image of the local Galois group. On both sides extend Hom spaces to \(\overline{\Q}_v\) and split idempotents. In the source the result is the category of \(X\)-graded spaces. Indeed the graded Hom spaces descend, and every weight occurs in a simple object.

In the target a simple block \(U_a\) splits into \(\operatorname{den}(a)\) isomorphic lines by Lemma~\ref{lem:signlocal}. The \emph{value} \(a\) of each line is its slope at a finite place and half its grade at infinity. The local classification and the tensor rule for pure objects make the values additive. Each value is fixed by the local Galois group since the block itself is defined in the target over \(\Q_v\). At infinity this uses both the integer grade and \(J^2=(-1)^g\).

By \eqref{eq:substitute}, to compute the local isomorphism class of every object it suffices to know the value \(s(\lambda)\) assigned to each line. The endomorphism algebra of a generator constrains that value modulo a rational lattice. These congruences at first seem independent for the infinitely many weights. Additivity forces all the errors to come from a single functional at infinity.

Let \(Y_\infty\) be the space of geometric places above infinity, and let \(A=C_{\mathrm{lc}}(Y_\infty,\Z)\) be the group of locally constant integer-valued functions on it. Write \(\Gamma_\lambda\subset\Gamma\) for the stabilizer of \(\lambda\). For a \(\Q\)-linear strong symmetric tensor functor \(F:\I\to\operatorname{Isoc}_{\Q_v}\), denote by \(s(\lambda)\) the value of the image of a geometric line of weight \(\lambda\).

\begin{lemma}\label{lem:localcong}
A map \(s:X\to\Q\) occurs in this way if and only if it is additive, invariant under \(\Gamma_v\), and satisfies
\begin{equation}\label{eq:cong}
      [\Gamma_v:\Gamma_v\cap\Gamma_\lambda]\,
                   \bigl(s(\lambda)-\lambda(y_v)\bigr)\in\Z
                    \qquad(\lambda\in X).
\end{equation}
For any such \(s\) the tensor isomorphism classes of functors inducing it form a torsor under \(L(\Q_v)\).
\end{lemma}
\begin{proof}
\proofstep{The congruence is necessary}The scalar extension of \(F\) preserves invertible objects, hence sends each geometric line to a line. Tensor products give additivity. A local Galois element sends a source line to a line of the conjugate weight. Since the scalar extension of \(F\) commutes with this action and the target values are fixed, \(s\) is \(\Gamma_v\)-invariant.

Put \(E=\Qalg^{\Gamma_\lambda}\), \(z=y_v|_E\), \(r=[E_z:\Q_v]\) and \(d=d_\lambda\). The \(r\) embeddings inducing \(z\) are a single local orbit. Thus \(r\) is the index in \eqref{eq:cong}. Each of the embeddings occurs \(d\) times. It follows that the \(E_z\)-factor of \(F(S_\lambda)\), cut out by \(E\otimes_\Q\Q_v\), has rank \(rd\) and is pure of value \(s(\lambda)\). Its underlying local object is a sum of copies of \(U_{s(\lambda)}\). Its full endomorphism algebra is central simple of invariant \(-s(\lambda)\) by Lemma~\ref{lem:signlocal}.

To compare with the global table we need a single column over \(E_z\). Extend this endomorphism algebra to \(E_z\) and take the corner for the multiplication factor of \(E_z\otimes_{\Q_v} E_z\). Over an algebraic closure its idempotent singles out one embedding with multiplicity \(d\), so the corner has degree \(d\). It receives a unital map from \(\End(S_\lambda)\otimes_E E_z\) by functoriality and compression. The map is an isomorphism by simplicity and dimension.

On the global side \eqref{eq:index} gives invariant \(-r\lambda(y_v)\). On the local side we get \(-r s(\lambda)\), since restriction multiplies the invariant by \(r\) and a nonzero corner preserves the class. Equality modulo \(\Z\) is exactly \eqref{eq:cong}.

\proofstep{Realizing any map satisfying the congruence}Use \(s\) in place of evaluation in \S\ref{sec:local}. At infinity \eqref{eq:cong} implies \(2s\in\Z\), since a local orbit has size one or two and \(2\lambda(y_\infty)\) is integral. On a stage \(P_j\), Shapiro over \(\Q_v\) identifies the comparison group with
\[
        H^2(\Q_v,D_j)=\prod_{b}\prod_{z\mid v}\Br(E_{b,z}),
\]
where \(b\) runs through the global basis orbits. For the factor at \(z\), choose the conjugate \(b'\) inducing \(z\) under our embedding. Put \(r_z=[E_{b,z}:\Q_v]\). The class of the localized source has component of invariant \(r_z b'(y_v)\) by Proposition~\ref{prop:fundamental}. The pushout of the local class along the band map dual to \(s\) has component \(r_zs(b')\) by restriction of the fundamental class. These signs are positive because we are comparing the acting classes. They agree by \eqref{eq:cong}, also over \(\R\) and \(\C\).

Hence a correcting cochain exists. Consecutive restrictions are isomorphic by \eqref{eq:shapiro} since they use the same map on weights. Choose one such comparison at each step and compose along the sequence. This gives a functor on the union.

\proofstep{The remaining ambiguity}For any two lifts the choice of a comparison on geometric basis lines gives a torsor under \(D_j\). Even when their values coincide on several weights, naturality with respect to the global matrix units separates the source lines as in Lemma~\ref{lem:aut}. By \eqref{eq:shapiro} the torsor has a \(\Q_v\)-point. The discrepancies \(f_j(f_{j+1}|_{\I(P_j)})^{-1}\) therefore give precisely the same quotient \(L(\Q_v)\) as in Proposition~\ref{prop:classify}. Choosing a first lift identifies the set of classes with this group, giving the asserted torsor.
\end{proof}

Write \(\operatorname{Av}_{\Gamma_v}\) for averaging the translates of a function over its finite orbit. For an additive map \(m:A^{\Gamma_v}\to\Z\), write \(m_\Q\) for its rational extension.

\begin{proposition}[Possible local values]\label{prop:slopes}
The possible maps on weights are precisely
\begin{equation}\label{eq:slopes}
   s(\lambda)=\lambda(y_v)
    + m_\Q\!\left(\operatorname{Av}_{\Gamma_v}(2\lambda|_{Y_\infty})\right),
             \qquad m:A^{\Gamma_v}\longrightarrow\Z
\end{equation}
as \(m\) ranges over all additive maps. At a finite prime \(p\), requiring slope zero whenever the weight vanishes everywhere above \(p\) forces the standard map on all weights.
\end{proposition}
\begin{proof}

\proofstep{Factorization through the infinite places}Put \(h(\lambda)=s(\lambda)-\lambda(y_v)\) and \(r=[\Gamma_v:\Gamma_v\cap\Gamma_\lambda]\). If \(\lambda\in X_{\mathrm f}\), then \(\lambda/n\) has the same stabilizer for every positive integer \(n\). Apply \eqref{eq:cong} to these weights. The single rational number \(r h(\lambda)\) belongs to \(n\Z\) for every \(n\), so it is zero.

Thus \(h\) factors through \(A\) via \(\lambda\mapsto 2\lambda|_{Y_\infty}\). Every element of \(A\) lifts with the same stabilizer. Prescribe half its values at infinity and balance the total mass by a constant rational value at one finite prime. Adjoining \(i\) and an appropriate radical of that prime clears the denominators as in Lemma~\ref{lem:aut}. In particular an invariant function lifts to an invariant weight. For such a lift the orbit size is one, so \eqref{eq:cong} gives an integer. This defines the additive functional \(m\).

Since \(h\) is invariant, its rational extension has the same value on an element and its average. This gives \eqref{eq:slopes}. Conversely, \(r\) times the average is an invariant integer-valued function, since the size of the orbit being averaged divides \(r\). Thus every additive \(m\) gives \eqref{eq:cong}. At a finite prime the balancing prime may be taken different from \(p\). If the functor has slope zero on all weights vanishing above \(p\), these lifts give \(m=0\).
\end{proof}

This gives a direct criterion for comparing two proposed localizations. First recover their functionals in \eqref{eq:slopes} by lifting invariant functions as in the proof. If the functionals agree, choose comparisons on the generators at each stage. An isomorphism exists precisely when the class of their discrepancies vanishes in \(L(\Q_v)\). This last condition concerns the whole sequence. In particular at infinity agreement of the two functionals suffices.

\subsection{Essential surjectivity}
Requiring every local object to be isomorphic to an image imposes a condition only at infinity.

\begin{corollary}\label{cor:essential}
At every finite place all the functors of Proposition~\ref{prop:slopes} are essentially surjective. At infinity such a functor is essentially surjective if and only if
\[
                       1+2m(\mathbf 1)=\pm1,
\]
where \(\mathbf 1\) is the constant function on \(Y_\infty\).
\end{corollary}
\begin{proof}
\proofstep{Finite places}At \(p\) take the rational weight with values \(a/b,-a/b\) at two finite primes as in Proposition~\ref{prop:hom}, with the first prime equal to \(p\). The correction in \eqref{eq:slopes} vanishes. For \(\gcd(a,b)=1\) and \(b>0\), its simple has rank \(b\), hence maps to the simple of slope \(a/b\).

\proofstep{The real place}At infinity put \(N=1+2m(\mathbf 1)\). A rationally invariant weight with constant value \(j/2\) at infinity maps to grade \(Nj\). If \(N=\pm1\), balancing \(j/2\) at a single finite prime gives the simple of grade \(Nj\), of rank one or two according to the parity of \(j\). Finite direct sums exhaust each target.

Conversely, an inverse image of the real line of grade two must have rank one. Indeed our symmetry is unsigned, so rank is the trace of the identity and is preserved by \(F\). Its sole weight is Galois invariant. Its simple has index one, so its Brauer class is trivial. By the local invariant formula \eqref{eq:index} its value \(h\) at infinity is therefore integral. Its image has grade \(2Nh\). Hence \(Nh=1\) in \(\Z\) and \(N=\pm1\).
\end{proof}

For example, evaluation at \(y_\infty\) as the functional \(m\) in \eqref{eq:slopes} triples every grade, since averaging preserves evaluation at that place. At finite places essential surjectivity alone imposes no restriction on the correction.

The functional \(m\) was defined using individually labelled weights. We next show that two bounds on the underlying local objects of a suitable family force \(m=0\). These bounds make no reference to the individual weight spaces.

\section{Detecting the standard weight map by quaternion algebras}\label{sec:localtest}

We give a way to check a proposed localization on any finite family of cyclic presentations. It suffices to look at the local image of one auxiliary object, of rank depending on the family. We shall use its list of slopes with multiplicities. We need no identification of individual slopes with embeddings and no choice of a comparison with the standard functor.

The construction combines two facts. By Proposition~\ref{prop:slopes}, the possible errors depend only on the grades at infinity. We therefore want an object whose conjugate weights separate all the infinite places at a given level. By \S\ref{sec:shimura}, marking one real embedding gives such weights and puts a quaternion algebra on the object. Its ramification determines the parity of the contributions to the determinant. Two inequalities will then force the contributions themselves.

In the smallest case the object is the rank-two object of \S\ref{sec:elliptic}. As we increase the field, its rank grows but the determinant remains \(L_2\).

Fix the geometric places \(y_v\). Choose an increasing sequence of finite Galois fields \(H\subset \Qalg\) containing \(i=\sqrt{-1}\), cofinal among all finite extensions of \(\Q\) in \(\Qalg\). In each \(H\), let \(E\) be the fixed field of complex conjugation at \(y_\infty\).

We distinguish two places of \(E\). The real place \(z\) is the restriction of \(y_\infty\). The place \(u\) can be \emph{any} place above \(2\). For \(x\mid v\) put \(d_x=[E_x:\Q_v]\). Use the lifts of \eqref{eq:algebralifts} with \(b_u=1/2\), \(b_z=-1/2\) and all others zero. This gives the weight
\begin{equation}\label{eq:testweight}
 \lambda_H(y)=
 \begin{cases}
  1/(2d_u)& y|_E=u,\\
  -1/2& y|_E=z,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}
Denote the corresponding simple object by \(Y_H\). We will see that its endomorphism algebra is the quaternion algebra over \(E\) ramified at \(u,z\). Each embedding of \(E\) occurs twice, and the sum of all the weights gives \(\det Y_H\simeq L_2\).

Fix a place \(v\) and a \(\Q\)-linear strong symmetric tensor functor \(F_v:\I\to\operatorname{Isoc}_{\Q_v}\). We choose signs so that the standard values on our objects are nonnegative. At a finite prime write \(t\) for slope. At infinity take \(\Q_\infty=\R\) with unsigned symmetry and write \(t=-g/2\) in grade \(g\). List the values \(t_i\) on \(F_v(Y_H)\) with multiplicity.

The inequalities in Theorem~\ref{th:detect} are \(t_i\ge0\) for each \(i\) and \(\sum_i t_i\le1\). One choice of \(u\) per field suffices. These choices need not be compatible. The inequalities concern the map on weights. The comparison class of Proposition~\ref{prop:classify} is a separate invariant.

At \(2\), for instance, the ramified factor contributes an odd integer to the sum. All the other contributions are even. The inequalities force the odd integer to be \(1\) and every other contribution to vanish. We first explain how this calculation on one object controls arbitrary weights. We then translate the inequalities into vanishing conditions on the local curve.

\subsection{A quaternion algebra for the archimedean places}
Let \(w=y_\infty|_H\), and let \(c\in\Gal(H/\Q)\) denote the corresponding complex conjugation. Since \(i\in H\), \(c\) is nontrivial. Thus \(z=w|_E\) is real and \(w\) is the only place of \(H\) above it.

For an embedding \(a:E\to \Qalg\), extend \(a\) to \(H\) and transport \(w\) by this extension. The transported place \(aw\) is independent of the extension since \(c\) fixes \(w\). Write \(C_{aw}\) for the subset of \(Y_\infty\) of geometric places that restrict to \(aw\). We call such a subset a cylinder. The grade function of the conjugate weight \(a\lambda_H\) is supported on exactly this cylinder. Writing \(1_{C_{aw}}\) for its indicator, we obtain
\begin{equation}\label{eq:cylinder}
                    2(a\lambda_H)|_{Y_\infty}=-1_{C_{aw}} .
\end{equation}
The stabilizer of \(w\) in \(\Gal(H/\Q)\) is \(\langle c\rangle\). Thus \(a\mapsto aw\) is a bijection from the embeddings of \(E\) to the infinite places of \(H\). In particular all these conjugate weights are distinct and the field of the weight is exactly \(E\), even if \(E\) is not normal.

The two nonzero contributions to the mass of \(\lambda_H\) cancel. The archimedean values are half-integral, so \(\lambda_H\in X\). Its division algebra has invariant \(1/2\) at \(u,z\) and zero elsewhere by \eqref{eq:index}. Its index is two. Thus \(Y_H=S_{\lambda_H}\) has rank \(2[E:\Q]\).

At \(x\mid v\) precisely \(d_x\) of the embeddings \(a\) satisfy \(a^{-1}y_v|_E=x\). Each contributes its weight twice. In particular at \(2\) the sum at \(u\) is \(2d_u/(2d_u)=1\), and at infinity the contribution of \(z\) is \(-1\). Hence
\begin{equation}\label{eq:testdet}
       2\sum_{a:E\to \Qalg} a\lambda_H=1_2-1_\infty,\qquad
                   \det Y_H\simeq L_2 .
\end{equation}
For \(H=\Q(i)\) we recover the rank-two object of \S\ref{sec:elliptic}. As \(H\) grows, the grades in \eqref{eq:cylinder} generally take \(Y_H\) outside the weight-one subcategory of Theorem~\ref{th:abelian}. Their variation is precisely what will detect the possible errors.

\subsection{Detection at a fixed level}

\begin{proposition}[Detection at a fixed level]\label{prop:finitebound}
Let \(F_v\) be defined on all of \(\I\), and fix \(H\) as above. The inequalities \eqref{eq:onebound} for \(F_v(Y_H)\) hold if and only if \(F_v\) induces the standard value on every weight whose grade function at infinity factors through the places of \(H\).
\end{proposition}
\begin{proof}
\proofstep{The quaternionic congruence}Let \(s_v\) be the map on weights of \(F_v\), with the convention of Proposition~\ref{prop:slopes}. It gives the slope at a finite place and half the grade at infinity. We have reversed the sign at infinity in the statement, so put \(\epsilon_v=1\) at a finite place and \(\epsilon_\infty=-1\). For each \(x\mid v\) record the tested value and its contribution to the sum as follows.
\[
 t_x=\epsilon_v s_v(a\lambda_H),\quad
 n_x=2d_x t_x,\qquad x=(a^{-1}y_v)|_E.
\]
Both numbers are independent of \(a\) above \(x\) by local Galois invariance. The multiplicity of \(t_x\) contributed by \(x\) is \(2d_x\), even if other places give the same number. The congruence \eqref{eq:cong} says that \(d_x\bigl(s_v(a\lambda_H)-(a\lambda_H)(y_v)\bigr)\) is integral. Doubling gives
\[
 n_x\in\Z,\qquad
 n_x\equiv
 \begin{cases}1\pmod{2}&x=u\text{ or }z,\\
               0\pmod{2}&\text{otherwise}.
 \end{cases}
\]
In particular the full local degree enters, including ramification. Assume \eqref{eq:onebound}. Then the integers \(n_x\) are nonnegative and their sum at \(v\) is at most one. At \(2\) the only possibility is \(n_u=1\) and all other entries zero. The same proof gives \(n_z=1\) at infinity. At any other place all entries vanish. Thus \(s_v(a\lambda_H)=(a\lambda_H)(y_v)\) for every \(a\). Conversely evaluation has exactly these entries.

\proofstep{Passing to any prescribed weight}Write \(h_v(\nu)=s_v(\nu)-\nu(y_v)\). Take \(\lambda\) with \(2\lambda|_{Y_\infty}\) constant on every cylinder of the given field \(H\). Write \(g_{aw}\) for its integer value on \(C_{aw}\). Then
\begin{equation}\label{eq:recovererror}
    \lambda+\sum_{a:E\to \Qalg}g_{aw}\,a\lambda_H\in X_{\mathrm f},
    \qquad h_v(\lambda)=-\sum_{a:E\to \Qalg}g_{aw}\,h_v(a\lambda_H).
\end{equation}
Indeed, \eqref{eq:cylinder} cancels the grade on each cylinder separately. This proves the first assertion. Proposition~\ref{prop:slopes} forces \(h_v\) to vanish on \(X_{\mathrm f}\), giving the second. The first step of the proof makes every term on the right zero.

Conversely, the grade of every \(a\lambda_H\) factors through \(H\) by \eqref{eq:cylinder}. Agreement on these weights gives the standard entries in the first step, hence both inequalities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:detect}]
The grade function of any weight factors through some \(H\) in the cofinal sequence. Proposition~\ref{prop:finitebound} applied at that level gives the assertion. Moreover, \eqref{eq:testdet} identifies the sum of the signed values with the signed value on \(F_v(L_2)\). The bound on this sum can therefore be checked at one level.
\end{proof}

\proofstep{Finite diagrams}Given a finite family of matrices, take one \(H\) defining the grade functions of all their weights. The inequalities on this single \(Y_H\) suffice for the correct values on every tensor word in the family, and on every summand. Indeed all the new grade functions are integral combinations of the old ones. Substitution in \eqref{eq:substitute} then gives the local isomorphism classes throughout the generated category. Steps~5 and~6 of \S\ref{sec:algorithm} compute the maps in the standard realization. To recover the maps of a given functor on this diagram, choose the tensor comparison on a finite stage as in the proof of Proposition~\ref{prop:classify} and transport the maps along it. Such comparisons need not extend compatibly to all stages. Failure on \(Y_H\) need not mean failure on a smaller prescribed family. The equivalence in the theorem concerns the whole category.

Any single rational prime can replace \(2\) throughout, with the corresponding change of \(L_2\). The choice of prime is independent of the place where we test the functor.

\subsection{Two vanishing conditions on the local curve}\label{sec:vanish}
We can express both inequalities intrinsically on the local curves. A positive summand of a bundle gives a map into an exterior power via its determinant. A line of excessive degree receives a map from a specified twist. These maps may be present even when the Hom spaces of the corresponding isocrystals vanish.

\proofstep{The finite-place convention}At a finite prime \(p\), choose a geometric Fargues--Fontaine curve over \(\Q_p\) using an algebraically closed perfectoid field of characteristic \(p\). We follow the sign convention of Fargues and Scholze \cite[\S II.2, p.~58]{FS}. An isocrystal of slope \(s\) gives a semistable bundle of slope \(-s\). The classification of Fargues and Fontaine \cite[Theorem~8.2.10]{FF} gives all bundles up to isomorphism. For the analytic curve over this geometric point see \cite[Example~II.2.11 and Theorem~II.2.14]{FS}. Passing to bundles can enlarge the spaces of maps \cite[pp.~40--42]{JT}.

\proofstep{The unit of degree at infinity}Take the real twistor conic of Scholze \cite[Definition~9.2, p.~60]{JT}, the real form of \(\mathbf P^1_\C\) defined by the antipodal involution \([x:y]\mapsto[-\bar y:\bar x]\). It has no real point. Its closed points have degree two, so all divisors have even geometric degree. Conversely a pair of conjugate points gives degree two.

A line of degree zero is trivial. After complexification it is trivial and its one-dimensional space of sections descends, giving a nowhere vanishing section. Thus the Picard group is generated by a line \(\cO(1)\) with complexification \(\cO_{\mathbf P^1}(2)\). We divide geometric degrees by two on this conic.

Write \(V_g\) for the space of grade \(g\) and \(J\) for its conjugate-linear operator. Descend \(V_g\otimes_\C\cO_{\mathbf P^1}(-g)\). The lift of the antipodal involution on the tautological line comes from \((x,y)\mapsto(-\bar y,\bar x)\) and has square \(-1\). On the indicated twist its square cancels \(J^2=(-1)^g\). This defines a tensor functor, using duals for negative exponents. This realizes the half-integral slopes in Scholze's description \cite[Theorem~9.5 and the discussion following it, p.~61]{JT}, with normalized slope \(-g/2\). Forgetting the grade would identify Tate twists differing by two grades.

\proofstep{Measuring a line}On either curve count the positive twists that map to a bundle \(M\). Put
\[
       c(M)=\#\{j\in\Z_{\ge1}:\Hom(\cO(j),M)\ne0\}.
\]
For a line of degree \(l\), this count is \(l_+=\max(l,0)\). Indeed \(M\simeq\cO(l)\) (at a finite place use \cite[Proposition~II.2.10]{FS}) and a negative line has no sections. Nonnegative lines on the conic have sections by base change. On the finite-place curve take powers of a nonzero section of \(\cO(1)\), which exists by \cite[Proposition~II.2.2]{FS}. Thus \(\Hom(\cO(j),M)\ne0\) exactly when \(j\le l\). In particular the calculation uses maps \(\cO\to\cO(1)\) that are absent from the isocrystal Hom spaces.

Write \(\cE_v(T)\) for the bundle just attached to a local object \(T\). For \(Y\in\I\) put
\[
 V_v(Y)=
 \begin{cases}
     \cE_v(F_v(Y))&v\text{ finite},\\
     \cE_\infty(F_\infty(Y))^\vee&v=\infty .
 \end{cases}
\]
With this choice the bundle slopes of \(V_v(Y_H)\) are \(-t_i\) at every place. At infinity the dual is taken object by object, so it reverses arrows. We need only exterior powers and determinants.

The first inequality of Theorem~\ref{th:detect} says that no summand has positive bundle slope. To see the connection with maps from \(\cO(1)\), consider the determinant of a summand.

\begin{lemma}\label{lem:even}
On either curve let \(M\) be a direct sum of semistable bundles of even rank. All slopes of \(M\) are nonpositive if and only if
\[
           \Hom(\cO(1),\textstyle\bigwedge^j M)=0
                   \quad(0<j\le\operatorname{rk}M,\ j\ \text{even}).
\]
\end{lemma}
\begin{proof}
Suppose all slopes are nonpositive. Then every exterior power has only nonpositive slopes. At a finite prime this follows from the classification above and tensor compatibility of the isocrystal construction. A product of pure isocrystals is pure of the sum of their slopes, and exterior powers are direct summands in characteristic zero.

On the conic, extend scalars to \(\C\). A semistable summand stays semistable, since a maximal destabilizing subbundle would be invariant under conjugation and descend. It therefore splits into lines of equal degree on \(\mathbf P^1_\C\), where the assertion follows by adding degrees. On either curve semistability now gives the vanishing.

Conversely, if a summand \(N\) has positive slope and rank \(j\), then \(\det N\) is a direct summand of \(\bigwedge^j M\) of integral degree at least one. Hence there is a nonzero map from \(\cO(1)\) to that exterior power. The rank hypothesis makes \(j\) even.
\end{proof}

\begin{corollary}\label{cor:vanish}
Fix a place \(v\) and a tensor functor \(F_v\) as in Theorem~\ref{th:detect}. For the bundles \(V_v\) attached to its images, \eqref{eq:onebound} along the sequence is equivalent to
\begin{align}
  \Hom(\cO(1),\textstyle\bigwedge^j V_v(Y_H))&=0
       &&(H\text{ as above},\ 0<j\le\operatorname{rk} Y_H,\ j\text{ even}),\label{eq:vanisha}\\
  \Hom(\cO(2),V_v(L_2)^\vee)&=0 .\label{eq:vanishb}
\end{align}
\end{corollary}
\begin{proof}
The \(E_x\)-factors give semistable summands of even rank \(2d_x\). Lemma~\ref{lem:even} therefore identifies \eqref{eq:vanisha} with \(t_i\ge0\) for every \(i\). For \(t_x<0\) the determinant of the summand is a line of degree \(-2d_xt_x\ge1\). It detects the violation at exterior index \(j=2d_x\). A smaller even index may already suffice.

For the other inequality use \eqref{eq:testdet} and compatibility of determinants with duals. We get
\[
           V_v(L_2)^\vee\simeq(\det V_v(Y_H))^\vee
                \quad\text{has degree}\quad \sum_i t_i .
\]
The degree is integral. The line receives a nonzero map from \(\cO(2)\) exactly when its degree is at least two. This identifies \eqref{eq:vanishb} with the upper bound.
\end{proof}

The even-rank hypothesis accounts for the restriction to even indices. On the finite-place curve take \(\cO(1)\oplus\cO(-1/3)\), where the second term is stable of rank three. The first summand has positive slope. Yet the second exterior power has maximal slope \(2/3\), and the determinant has degree zero. Neither even power receives a nonzero map from \(\cO(1)\).

On the other hand, \(\Hom(\cO(1),\cO(2))\ne0\) on the curve. Testing only maps coming from the local isocrystal category would miss this case. Thus the extra maps of bundles give a criterion on isocrystals even though the two categories have different morphisms.

\subsection{The role of the determinant and the sign conditions}
The proof of Theorem~\ref{th:detect} used the same two pieces of information at every level. By \eqref{eq:wedgechar}, the determinant keeps just the sum of the values. Nonnegativity prevents cancellation. To see the precise role of each condition we vary the functional \(m\) in \eqref{eq:slopes}. All the variations below come from tensor functors by Proposition~\ref{prop:slopes}.

\proofstep{Keeping the signs}At \(3\) take \(m\) in \eqref{eq:slopes} to be minus evaluation at one point of \(Y_\infty\). On the cylinders in \eqref{eq:cylinder} the average selects one \(\Gamma_3\)-orbit of length \(d\). On that orbit the average of each negative indicator at the chosen point is \(-1/d\). Thus the new slope is \(1/d\) on the \(d\) selected embeddings and zero elsewhere. Each embedding occurs twice. All slopes are nonnegative, but their sum is two. Replacing one by two in \eqref{eq:onebound} would lose the conclusion.

More precisely, parity permits the strict upper bound three at \(2,\infty\) and two elsewhere. The next possible sum occurs also at \(2,\infty\). Use minus evaluation at \(2\) and plus evaluation at infinity in \eqref{eq:slopes}. The choice of sign compensates for the convention \(t=-g/2\) at infinity. In each case the sum increases from one to three.

Even imposing the separate bounds \(0\le t_i<1\) on each \(Y_H\) can fail to detect the error. Take all \(H\) to contain \(\sqrt5\). The prime \(3\) is inert in \(\Q(\sqrt5)\), so \(d\ge2\).

\proofstep{Keeping every determinant}A determinant has a single Galois-invariant weight. Its grade is constant on \(Y_\infty\). Consequently any functional \(m\) which vanishes on constants leaves every determinant unchanged.

At \(11\), choose two points of \(Y_\infty\) restricting to different embeddings of \(E=\Q(\sqrt5)\) and let \(m\) be the difference of the two evaluations. Since \(11\) splits in \(E\), the two infinite cylinders at the level \(H=E(i)\) are separately fixed by \(\Gamma_{11}\). On \(Y_H\) the slopes at \(11\) change from four zeros to \(-1,-1,1,1\). Their sum remains zero. The second exterior power of the resulting bundle contains a line of degree two, which \eqref{eq:vanisha} detects. Thus even all determinants of whole objects cannot replace the signs.

\subsection{Bounds on exterior powers}\label{sec:bound}
For a fixed field \(H\), the ranks \(2d_x\) give a finite list of exterior powers sufficient for \eqref{eq:vanisha}. As \(H\) varies, a uniform bound exists only at the real place.

At infinity we can use \(j=2\) alone, keeping \eqref{eq:vanishb}. If some \(t_x\) is negative, the complexified bundle contains at least two lines of degree \(-2t_x\ge1\). Their product receives a map from the complexification of \(\cO(1)\), which has degree two. Global sections commute with extension to \(\C\), so there is a nonzero map over \(\R\).

At a finite prime an error of \(1/d_x\) can be arbitrarily small. To rule out a uniform bound we construct a single correction that is small simultaneously on every field where it is visible.

\begin{proposition}\label{prop:unbounded}
Fix a finite place \(v\) and an integer \(N\ge1\). There is a local tensor functor with nonstandard slope map such that
\begin{enumerate}
\item the slope map is standard on the tensor subcategory generated by all objects of rank at most \(N\), and on the determinants of all global objects,
\item \eqref{eq:vanishb} holds, and the Hom group in \eqref{eq:vanisha} vanishes for \emph{every} \(H,u\) and every \(1\le j\le N\), with no parity restriction on \(j\).
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{A field with long local orbits}Choose a prime \(\ell>\max(N,3)\). Take a totally real Galois field \(L\) with group \(S_\ell\) in which \(v\) is unramified with Frobenius an \(\ell\)-cycle. To get such a field choose by weak approximation a monic polynomial with \(\ell\) distinct real roots, irreducible reduction at \(v\), and squarefree reduction of type \((2,1,\ldots,1)\) at a second prime larger than \(\ell\). Its splitting field has the required group. Indeed the group contains an \(\ell\)-cycle and a transposition. The conjugates of the transposition under the cycle give the edges of a connected graph since \(\ell\) is prime. They therefore generate \(S_\ell\).

\proofstep{A correction invisible in small rank}Let \(B\) be the compositum of all finite Galois fields in which the decomposition group at \(v\) has order prime to \(\ell\). For a finite compositum the decomposition group injects into the product of those of the factors, by restriction at the chosen place. Restriction to a Galois subfield gives a quotient of the decomposition group. Every finite subfield of \(B\) lies in a finite compositum. The property therefore holds on every finite Galois subfield of \(B\).

In particular the quotient acting on \(L\cap B\) kills the \(\ell\)-cycle. Its kernel contains \(A_\ell\), since the normal closure of the cycle is \(A_\ell\). Choose an even permutation outside the decomposition group in \(L\) and lift it to \(\Gal(\Qalg/B)\). It carries a geometric infinite place \(y\) to \(y'\) whose restriction to \(L\) is in a different \(\Gamma_v\)-orbit. Here total reality makes the action on infinite places of \(L\) free.

Use \(m=\mathrm{ev}_y-\mathrm{ev}_{y'}\) in \eqref{eq:slopes}. The error vanishes on all weights defined over \(B\). Indeed \(B/\Q\) is Galois, so every conjugate of such a weight is fixed by \(\Gal(\Qalg/B)\). The same is true after averaging over \(\Gamma_v\), and the average thus has equal values at \(y,y'\).

The orbit of a weight in rank at most \(N\) has size at most \(N\), so the normal closure of its field has degree dividing \(N!\). Its decomposition group has order prime to \(\ell\), and its field lies in \(B\). This proves the first assertion by additivity. In particular every global line has the correct image, so \eqref{eq:vanishb} holds.

\proofstep{A uniform bound on the error}For \(H\subset B\) the test is unchanged. Otherwise the decomposition group in \(H\) has order divisible by \(\ell\). The bijection \(a\mapsto a(y_\infty|_H)\) from the embeddings of \(E\) to the infinite places of \(H\) is \(\Gamma_v\)-equivariant. The embeddings inducing a given \(x\mid v\) form a single orbit of length \(d_x\). These lengths are divisible by \(\ell\), since the stabilizer of an infinite place in \(\Gal(H/\Q)\) has order two.

By \eqref{eq:cylinder} each correction is \(0\) or \(\pm1/d_x\). Every slope of \(V_v(Y_H)\) is therefore at most \(1/\ell\). For \(j\le N\) all slopes of its \(j\)-th exterior power are at most \(j/\ell<1\). This proves the vanishing.

\proofstep{Nonvanishing of the correction}Take \(H=L(i)\), so \(E=L\). The two different orbits give corrections of opposite sign and size \(1/\ell\). Even when \(v=2\), the standard value at either orbit is at most \(1/(2\ell)\). Thus a negative \(t_x\) occurs and the slope map has changed. The corresponding bundle summand has rank \(2\ell\) and slope at least \(1/(2\ell)\). Its determinant has degree at least one, so \eqref{eq:vanisha} fails at \(j=2\ell\), possibly earlier.
\end{proof}

\proofstep{Dependence on the place \(u\)}In the proposition take \(v=2\) and \(N=4\). We can compute the first exterior index that detects the error. Let \(L\) be the splitting field of
\[
 f(X)=X(X^2-196)(X^2-784)-6X^4-2X^3-5X^2+4X+1 .
\]
The signs of \(f\) alternate at \(-35,-21,-7,7,21,35\). Modulo two, \(X^5+X^2+1\) has no linear or irreducible quadratic factor. Modulo seven the factorization is \((X-1)(X-2)(X-3)(X^2+1)\). Hence the preceding proof applies with \(\ell=5\). For \(H=L(i)\) we have \(E=L\), and the \(120\) embeddings give \(24\) dyadic orbits of size five. Each contributes ten dimensions.

Choose \(u\) outside the two orbits on which the correction is nonzero. The slopes of the \emph{bundle} \(V_2(Y_H)\), with multiplicities in parentheses, are
\[
      1/5\ (10),\qquad 0\ (210),\qquad -1/10\ (10),\qquad -1/5\ (10).
\]
The determinant has degree \(-1\). The maximal exterior slope in degree \(j\le 10\) is \(j/5\). For \(j<5\) this rules out a nonzero map from \(\cO(1)\). A stable rank-five summand of slope \(1/5\) has determinant \(\cO(1)\). Wedging with a trivial line gives a map also in degree six. Thus the first witness has degree five and the first even witness has degree six.

Now mark the orbit with correction \(-1/5\) to \(t\). The positive bundle slope drops to \(1/10\), with multiplicity ten. Its determinant gives the first witness, in degree ten. Even on this one field the first detecting degree depends on the marking.

\subsection{Restricting the fields of definition}\label{sec:trtest}

In the notation of \S\ref{sec:shimura}, each \(Y_H\) is the object of Proposition~\ref{prop:markedplaces} for the single marking \(z\) and \(p=2\). Choose the embedding into \(\C\) inducing \(y_\infty\). With the transport to \(\overline\Q_2\) inducing \(y_2\), the marked inclusion gives \(u=y_2|_E\). This choice alone suffices. To obtain another \(u\), vary the transport of the cocharacter while leaving the localization under test fixed.

We now relate the range of weights determined by these objects to the fields over which the markings are available.

\proofstep{The general principle}Take any nonempty collection of the fields \(H\) above such that any two lie in a third in the collection. Fix \(v\) and again put \(A=C_{\mathrm{lc}}(Y_\infty,\Z)\). The functions on \(Y_\infty\) which factor through an available field form a vector space over \(\Q\) if we allow rational values. Indeed, any finite list can be written on one field. This space is stable under \(\Gamma_v\), since the fields are Galois.

For \(\lambda\in X\) consider the average of its grade function \(2\lambda|_{Y_\infty}\) under \(\Gamma_v\). The available inequalities force the standard value on \(\lambda\) exactly when this average factors through an available field.

To prove sufficiency, the parity calculation forces the correction in \eqref{eq:slopes} to vanish on the cylinder indicators of each available field. These span the indicated space. The correction takes the same value on a function and its average.

For necessity, suppose the average does not factor through any available field. At every such level there are two geometric infinite places with the same restriction but different values of the average. The set of these pairs is closed in the compact space \(Y_\infty^2\), since the average is locally constant. The sets have the finite intersection property by the common-field assumption. Take a pair in their intersection. The difference of the two evaluations defines an integral \(m\) on \(A^{\Gamma_v}\) in \eqref{eq:slopes}. It annihilates every available cylinder average and changes the value on \(\lambda\). Proposition~\ref{prop:slopes} realizes it by a tensor functor.

\proofstep{Totally real fields}The fixed field \(H^{\langle c\rangle}\) has a real embedding but can also have complex places. To restrict to totally real fields \(E\), use \(H=E(i)\) for totally real Galois \(E\). Its infinite places correspond to the real places of \(E\). Every totally real field lies in such a Galois field. A function \emph{factors through a totally real field} if it is the pullback of a function on its real places.

\begin{proposition}\label{prop:trtest}
Fix \(v\). Impose \eqref{eq:onebound} only on the singly marked objects at \(2\) of Proposition~\ref{prop:markedplaces} over totally real fields. A cofinal sequence of totally real Galois fields, with the inclusion marked, suffices. For \(\lambda\in X\) put \(f=2\lambda|_{Y_\infty}\). Then all passing functors give the standard value on \(\lambda\) at \(v\) if and only if
\[
           \operatorname{Av}_{\Gamma_v} f
             \quad\text{factors through a totally real field.}
\]
For the value to be forced at every place, the necessary and sufficient condition is that \(f\) itself factor through a totally real field.
\end{proposition}
\begin{proof}
The preceding argument gives the sufficiency directly. Over a totally real Galois field the conjugates of the single marked grade are the negatives of the individual real-place indicators. The parity argument in the proof of Theorem~\ref{th:detect} applies unchanged. Thus the correction \(m_\Q\circ\operatorname{Av}_{\Gamma_v}\) of \eqref{eq:slopes} vanishes on these indicators and their rational span. Averaging preserves that span.

Here there is an explicit choice of the two points in the converse. On a finite Galois field defining the average, the normal subgroup generated by complex conjugations fixes the largest totally real subfield. Its orbits on the infinite places are the fibres over that subfield. If the average is outside the stated span, it has different values at some \(y\) and \(\tau y\), where \(\tau\) is a complex conjugation. The integral functional
\[
                     m(a)=a(y)-a(\tau y),\qquad a\in A^{\Gamma_v},
\]
therefore changes the value on \(\lambda\). It vanishes on the averaged indicators for every totally real field and is realized by a tensor functor by Proposition~\ref{prop:slopes}.

Finally, if \(f\) itself does not factor in this way, choose a prime splitting completely in a Galois field defining \(f\), by Chebotarev. At this prime averaging leaves \(f\) unchanged. Conversely, if \(f\) factors through a totally real field, so does its average at every place.
\end{proof}

\proofstep{A weight outside this range}Take \(E=\Q(\sqrt[3]{2})\) and mark its real embedding. The dyadic place has degree three, so the resulting rank-six object has slope \(1/6\) at \(2\). On the splitting field of \(T^3-2\), the three conjugate grades are the negatives of the three infinite-place indicators. The Galois group is \(S_3\) and its transpositions generate it. Thus the only totally real subfield is \(\Q\).

Modulo \(31\) the roots are \(4,7,20\), so the prime splits completely. Subtract evaluations at two of these infinite places as above. At \(31\) the six zeros become
\[
                            -1,-1,0,0,1,1 .
\]
This change passes all totally real tests. It also passes all tests on objects of Theorem~\ref{th:abelian}, whose grades are constant. At a place where the decomposition group acts transitively on the three infinite places, the average is constant \(-1/3\), which explains the qualification at a fixed \(v\).

\proofstep{Relation with Shimura data}Under condition SV6 the central weight of a classical Shimura datum is defined over a totally real field \cite[p.~63]{SV}. Grades obtained by pairing a fixed central character with the conjugates of this cocharacter then factor through a totally real field. Under SV4 they are constant.

The quaternionic example of \cite[Example~5.24]{SV} permits a single split real factor by taking the other real factors compact modulo centre. That quaternion algebra is split at the marked place and ramified at the other real places. The commuting algebra in Proposition~\ref{prop:markedplaces} has the reverse real ramification. The calculations concern different algebras.

The distinction between totally real fields and fields of mixed signature in Proposition~\ref{prop:trtest} explains the relevance of the individual real embeddings in \cite[p.~13]{JT} without constructing the cohomological actions proposed there.

The preceding argument starts with labelled weights and recovers their values under a proposed functor. Starting from the algebras alone requires a further step. We must lift their local invariants from residues to rational numbers.

\section{Weights from algebras of degree four}\label{sec:determinant}

In \S\ref{sec:tables} we used a multiplication table together with a weight label at each embedding of its centre. Theorem~\ref{th:detect} also began with labelled quaternion algebras. To obtain labels directly from the tables, we must resolve the ambiguity in \S\ref{sec:realizealgebra}. A table determines the local values \(d_w\lambda(y_w)\) only modulo integers.

Theorem~\ref{th:detect} works at a single place with the weights already specified. Here we impose an additional condition across all places to select lifts of the residues. The resulting criterion, Corollary~\ref{cor:measure}, will give a second way to recognize the values of a specialization in \S\ref{sec:meaning}.

We propose a rule which compares all the places of one algebra. It uses their usual local invariants and treats an algebra and its opposite in the same way. The rule sometimes leaves a choice. We show that the tables for which it leaves \emph{no} choice already give generators for the entire weight group. Two ramification patterns in degree four suffice.

We first decompose an arbitrary weight in these generators. The resulting formula expresses its local value in terms of determinants on the factors cut out by the centres. For quaternion algebras we describe the remaining ambiguity when several algebras are considered together.

\subsection{Brauer invariants from a multiplication table}
Let \(E\subset \Qalg\) be a number field. Let \(A\) be a central simple algebra of degree four over \(E\), given by the multiplication table of a basis of sixteen elements. As in \eqref{eq:algebralifts} the required residue is the negative of the invariant of the commuting algebra. For a place \(w\mid v\) write \(A_w=A\otimes_E E_w\), put \(d_w=[E_w:\Q_v]\) and define
\[
                        r_w=-\inv_w(A)\in\Q/\Z .
\]
\proofstep{Finite places}Let \(L/E_w\) be unramified of degree four, with arithmetic Frobenius \(\phi\). Use \(\ord_w\) also for the extension to \(L\) of the valuation on \(E_w\) normalized by a uniformizer. Restriction kills the class, so realize \(A_w\) in \(\Mat_4(L)\) as in Lemma~\ref{lem:localtest}. We want a semilinear operator commuting with the action of this table. Solve for a nonzero matrix \(B\) by imposing the linear equations
\[
                       B\phi(M)=MB
\]
on the sixteen basis matrices. By Skolem--Noether \cite[Tag 074P]{Stacks} the solutions are scalar multiples of one invertible matrix. With \(\Psi=B\phi\), the fourth power is linear and centralizes the split matrix algebra. Write it as \(\Psi^4=zI\). It commutes with \(\Psi\), so \(z\in E_w^\times\).

The algebra generated by \(L\) and \(\Psi\) on \(L^4\) is the cyclic algebra with parameter \(z\). It centralizes \(A_w\). Both algebras have dimension sixteen over \(E_w\) and the full endomorphism algebra has dimension \(16^2\), so they are mutual centralizers \cite[Tag 074S]{Stacks}. The cyclic algebra thus has invariant \(r_w\). Taking determinants gives
\[
       z^4=\Nm_{L/E_w}\det B,\qquad
       r_w=\tfrac14\ord_w(\det B)\pmod{\Z},
\]
with this normalization. Indeed the norm has valuation \(4\ord_w(\det B)\), so \(\ord_w(z)=\ord_w(\det B)\). Multiplying \(B\) by a scalar changes the valuation of its determinant by a multiple of four.

\proofstep{Infinite places}At a real place solve the conjugate equations over \(\C\). On \(\C^4\) the real centralizer now has dimension \(8^2/16=4\). It is generated by complex scalars and the antilinear operator. A positive square gives residue zero, a negative square gives \(1/2\). At a complex place the residue is zero. Only finitely many residues are nonzero.

\subsection{Lifts of minimal height}
Choose a rational lift \(b_w\in r_w+\Z\) at each place, with finite support. Unlike \eqref{eq:algebralifts}, we start with no relation between the different lifts. We measure the positive and negative parts separately and minimize the larger total. With \(x_+=\max(x,0)\), set
\begin{equation}\label{eq:cost}
 P(b)=\sum_w(b_w)_+,\qquad N(b)=\sum_w(-b_w)_+,\qquad
                 H(b)=\max\{P(b),N(b)\}.
\end{equation}
Call \(H(b)\) the height of the lift. The height is unchanged when we negate the lifts and replace \(A\) by its opposite. We \emph{retain} a table if its lift of least height is unique. The next lemma gives a sorting rule for this decision. Its first assertion explains why the resulting weight has mass zero.

\begin{lemma}\label{lem:min}
For a central simple algebra of any degree, every minimizer satisfies
\[
                        \sum_w b_w=0,\qquad |b_w|<1 .
\]
Take the representatives in \([0,1)\) of the nonzero residues, in decreasing order, with sum \(m\). The minimizers subtract one at the first \(m\) positions. All the freedom consists of ties across the cut.
\end{lemma}
\begin{proof}
A minimum exists by bounded denominators. Write \(P=P(b)\) and \(N=N(b)\). The sum formula in \eqref{eq:ABHN} gives \(P-N\in\Z\).

\proofstep{Balance}If \(P>N\), decrease any positive coordinate by one. Then \(P\) strictly decreases and \(N\) increases by less than one. Since \(P-N\ge1\), both new totals are below the old maximum. Negation treats the other inequality.

\proofstep{Size}At equality, a coordinate at least one can be decreased by one while a negative one is increased by one. Even if the negative coordinate changes sign, its new positive contribution is less than one. Both totals strictly decrease. Negation again applies.

\proofstep{The cut}A zero residue must now have lift zero. Every other lift is the representative in \([0,1)\) or that representative minus one. Balance requires exactly \(m\) subtractions. The positive total consists of the representatives left untouched. To minimize it, subtract at the largest \(m\) representatives. This leaves freedom exactly when equal representatives straddle the cut. For the empty list the only minimum is zero.
\end{proof}

The presence of the cut is important. For three residues \(1/3\), choosing the representative nearest zero at each place would give a sum of one. For two residues \(1/2\) there are two minima. In particular this rule alone cannot select a sign for a quaternion algebra.

\subsection{Two families of generators}\label{sec:twopatterns}
We now use only the retained tables. In the first pattern the two nonzero lifts are \(1/4,-1/4\). In the second they are \(1/4,1/4,-1/2\). The first moves weight between finite places. The second prescribes the grade at a single infinite place.

\begin{theorem}[Generators of degree four]\label{th:quartic}
For every retained table form the function \(\lambda_A\) on geometric places with value \(b_w/d_w\) above \(w\), using its unique minimum. As \(E\) and the tables of degree four vary, these functions generate precisely \(X\) over \(\Z\). Four is the least fixed degree for which this assertion holds with the rule \eqref{eq:cost}.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:min}, balance gives mass zero. The complex values vanish and the real values are half-integral. Hence \(\lambda_A\in X\) by \S\ref{sec:cyclic}. We construct generators for the kernel and the quotient of restriction to infinity in Lemma~\ref{lem:aut}.

\proofstep{The finite part}Take a finite Galois field \(H\) and two distinct finite places \(w,w'\) of \(H\). Prescribe lifts \(1/4,-1/4\) there and zero elsewhere. Exactness at the middle term in \eqref{eq:ABHN} gives a class over \(H\) with the opposite invariants. Its index is four by equality of index and exponent \cite[VIII, Theorem~2.6]{Mil}, so it has a table of the required size.

The two representatives are \(3/4,1/4\). The cut is strict, so the minimum is unique. Multiplying the resulting function by four gives the difference of the two place generators at that level in \eqref{eq:X}. Such differences generate \(X_{\mathrm f}\), the weights supported over finite primes, by clearing denominators at a common level.

\proofstep{The grades at infinity}Take \(H/\Q\) Galois containing \(i\). For any infinite place \(w\) of \(H\), let \(c_w\) be its complex conjugation and \(E=H^{\langle c_w\rangle}\). The place \(z\) below \(w\) in \(E\) is real and \(w\) is its unique extension to \(H\). Prescribe lifts \(-1/2\) at \(z\) and \(1/4,1/4\) at two distinct finite places of \(E\).

Again there is a table, and the cut after the single \(1/2\) is strict. Its label restricts at infinity to minus one half of the indicator of the fibre over \(w\). Every half-integral function at infinity occurring in \(X\) is a sum of integral multiples of these, allowing \(H\) to grow. The remaining difference is in \(X_{\mathrm f}\).

\proofstep{Minimal degree}For odd degree all archimedean residues vanish. In degree two any nonempty list of nonzero residues consists of an even number of halves, with a tie at the cut. Neither case suffices.
\end{proof}

\subsection{From the generators to a given cyclic presentation}\label{sec:expansion}
Let \(\lambda\) be an arbitrary weight, for example one of the labels read from \(F^n\). The proof gives an integral expression for it.

Choose \(H\) defining the grades of \(\lambda\) and containing \(i\) as in the proof. Write \(g_w\) for the value of \(2\lambda\) at an infinite place \(w\) of \(H\), and \(\rho_w\) for the second pattern constructed there. The function
\(\lambda+\sum_{w\mid\infty}g_w\rho_w\) vanishes at infinity. Represent it by an integral column \((a_x)\) on a common Galois extension, using \eqref{eq:X}. Its entries at the finite places sum to zero. Fix one finite place \(x_0\) there. For each other finite \(x\), use the first pattern \(\theta_{x,x_0}\) on this same field, with the positive lift at \(x\). Then
\begin{equation}\label{eq:expansion}
   \lambda=-\sum_{w\mid\infty}g_w\rho_w
                 +4\sum_{\substack{x\ \mathrm{finite}\\ x\ne x_0}}
                          a_x\theta_{x,x_0}.
\end{equation}
Indeed, the second sum with its factor four has column \(a_x\) at every \(x\ne x_0\), and its entry at \(x_0\) is \(-\sum_{x\ne x_0}a_x=a_{x_0}\). Only finitely many terms occur.

\proofstep{Tensor products}For each retained table \(A/E\) of degree four, let \(Y_A\) be the object from Lemma~\ref{lem:central} for the label \(\lambda_A\), with multiplicity four per embedding. The index divides four and \(\End_E(Y_A)\simeq A\) by \S\ref{sec:realizealgebra}. Take the tensor word prescribed by \eqref{eq:expansion}, using duals for negative coefficients. In the product of the characters \eqref{eq:char}, choose the indicated term at each embedding, negating its exponent for a dual. Their product contributes to \(e^\lambda\). All coefficients are nonnegative, so \(S_\lambda\) occurs. Its multiplicity is the full coefficient of \(e^\lambda\) divided by \(d_\lambda\).

Thus the \(Y_A\) for the two patterns generate all of \(\I\) under sums, tensor products, duals and summands. To compute maps or project onto a particular copy of a simple, put the finitely many labels involved in one permutation lattice and apply \S\ref{sec:algorithm}. The labels in \eqref{eq:expansion} need not themselves be a basis. Using them as independent letters in Proposition~\ref{prop:diagrams} could miss maps arising from relations among them.

For the original quaternion example over \(\Q\), two tables with unique minima suffice. In the order \(2,3,\infty\), add
\[
           (1/4,1/4,-1/2)+(1/4,-1/4,0)=(1/2,0,-1/2).
\]
The heights are \(1/2\) and \(1/4\). The cut of Lemma~\ref{lem:min} is strict for each summand, although the sum has a tie. The tensor product therefore contains the quaternion simple. We did specify the desired weight when choosing the two summands. The procedure does not choose between the two lifts of an unlabelled quaternion table.

\subsection{Recognizing the minimum on the local curves}
The minimum in \eqref{eq:cost} can also be detected by degrees of determinant lines. Let \(F_v:\I\to\operatorname{Isoc}_{\Q_v}\) be any family of rational symmetric tensor functors, with \(\Q_\infty=\R\). For each retained \(A/E\), use the \(E\)-object \(Y_A\) with label \(\lambda_A\) and multiplicity four per embedding just constructed by Lemma~\ref{lem:central}.

Project \(F_v(Y_A)\) to the factor indexed by \(E_w\) in \(E\otimes\Q_v\). By invariance in Proposition~\ref{prop:slopes} this gives a pure object of rank \(4d_w\). Denote its slope, or half its real grade, by \(s'_w\). Then
\[
                      b'_w=d_ws'_w\ \equiv\ r_w\pmod{\Z}.
\]
Indeed the stabilizer index in \eqref{eq:cong} for the transported weight divides \(d_w\), since the stabilizer of the embedding fixes the weight. No balance or finiteness condition is automatic for an arbitrary collection of functors.

To recover the two parts of the height, we measure a line and its dual. Use the bundles \(\cE_v\) of \S\ref{sec:vanish} with their original sign at infinity. In particular we omit the dual used there to define \(V_\infty\). Let \(M_w\) be the determinant line of the bundle attached to the whole \(E_w\)-factor, also when \(E_w=\C\). Its rank before taking the determinant is \(4d_w\) and its slope is \(-s'_w\). Thus
\begin{equation}\label{eq:detdegree}
                         \deg M_w=-4b'_w .
\end{equation}

\begin{corollary}[The criterion at all places]\label{cor:measure}
Let \(F_v\) be a family of \(\Q\)-linear strong symmetric tensor functors as above. Use the individual \(E_w\)-factors to define the lines \(M_w\). The induced maps on geometric weights are standard at every place if and only if, for every retained table, the \(F_v(Y_A)\) have only zero slopes at almost all finite places and
\[
       \tfrac14\max\left\{\sum_w c(M_w^\vee),\ \sum_w c(M_w)\right\}
                   =\min_{b_w\equiv r_w} H(b).
\]
The minimum is over finitely supported independent lifts. It suffices to test the two patterns used in the proof of Theorem~\ref{th:quartic}.
\end{corollary}
\begin{proof}
By \eqref{eq:detdegree}, \(c(M_w^\vee)=4(b'_w)_+\) and \(c(M_w)=4(-b'_w)_+\). The left side is therefore \(H(b')\). Uniqueness forces \(b'=b\). Reading the \(E_w\)-factors for all \(w\) tests every conjugate of the label. Theorem~\ref{th:quartic} and additivity finish the proof. More explicitly, \eqref{eq:expansion} computes the value on any weight from the two patterns alone. Conversely standard evaluation gives \(b'=b\) on every factor.
\end{proof}

The local curves supply the individual numbers \(c(M_w)\) and \(c(M_w^\vee)\). Comparing their sums across places is an extra requirement. The rule \eqref{eq:cost} selects lifts once we adopt this comparison. We have not deduced the comparison itself from local geometry. Even when it holds, Theorem~\ref{th:glue} allows inequivalent global weight-preserving tensor autoequivalences to induce isomorphic functors at every place.

\subsection{Simultaneous reversal of the quaternionic signs}\label{sec:orientation}
For the quaternion algebras of Theorem~\ref{th:detect} the symmetric rule \eqref{eq:cost} gives two minimizing lifts for each algebra. We call the choice between them an orientation. The question is whether both choices survive when the local values for all the algebras must come from the same family of functors.

Index the sequence of Theorem~\ref{th:detect} by \(n\), writing \(H_n,E_n,w_n,u_n,z_n\) for the corresponding data. The fields \(E_n\) are nested because we used the same complex conjugation. Write \(e_x\) for the unit vector at a place \(x\) of \(E_n\) and set
\[
 b_n=(e_{u_n}-e_{z_n})/2,\qquad
 b'_{n,x}=d_xs_v(a\lambda_{H_n})
       \quad\bigl(x=(a^{-1}y_v)|_{E_n}\bigr).
\]
Thus \(b_n\) is the prescribed lift. The functors give the lift \(b'_n\) by taking \(s_v\) to be the slope at a finite place and half the grade at infinity. The symmetric test requires \(b'_n\) to have finite support and \(H(b'_n)=1/2\) for every \(n\). It can be applied to the underlying local objects. If \(\nu_{v,i}\) are their slopes, including half the grades, then
\[
 H(b'_n)=\tfrac12\max\left\{
       \sum_{v,i}(\nu_{v,i})_+,\ \sum_{v,i}(-\nu_{v,i})_+
                             \right\}.
\]
Indeed each \(x\) contributes \(2d_x\) identical values. Taking the two sums separately is essential. Summing the determinant values over all places gives their difference, which vanishes for either orientation. An individual determinant value can still distinguish the signs.

\newpage
\begin{proposition}[Compatibility of the signs]\label{prop:orientation}
If some \(u_{n+1}|_{E_n}\ne u_n\), only the standard system of maps on weights passes the symmetric test. If the \(u_n\) are compatible, exactly two systems pass. In the second one \(b'_n=-b_n\) for every \(n\).
\end{proposition}
\begin{proof}
\proofstep{The sign is common to all levels}Lemma~\ref{lem:min} gives \(b'_n=\pm b_n\). The sign equals the slope of \(F_2(L_2)\) by \eqref{eq:testdet}, so it is independent of \(n\). The positive choice is settled by Theorem~\ref{th:detect}.

\proofstep{The consequence of a negative sign}Write \(M_v=m_{v,\Q}\circ\operatorname{Av}_{\Gamma_v}\) as in \eqref{eq:slopes}. The error on \(a\lambda_{H_n}\) is \(-M_v(1_{C_{aw_n}})\). Reversing the sign changes \(-1/2\) at infinity to \(1/2\) and keeps the value zero at odd primes. Thus \(M_\infty=-\mathrm{ev}_{y_\infty}\) and \(M_p=0\) at odd primes.

At \(2\), replacing \(1/(2d_{u_n})\) by its negative gives error \(-1/d_{u_n}\) on the embeddings above \(u_n\). Choose \(h_n\in\Gamma\) such that \((h_n^{-1}y_2)|_{E_n}=u_n\). We must have
\[
 M_2(1_{C_{aw_n}})=
 \begin{cases}
  1/d_{u_n} & aw_n\in\Gamma_2 h_nw_n,\\
  0 &\text{otherwise}.
 \end{cases}
\]
Indeed \(aw_n\) is in this orbit precisely when \(a\in\Gamma_2 h_n\Gamma_{E_n}\), using a prolongation of \(a\). This is the orbit of the \(d_{u_n}\) embeddings inducing \(u_n\).

The displayed values form the uniform probability on one orbit. Under restriction to \(H_{n-1}\) its image is uniform on the orbit associated with \(u_n|_{E_{n-1}}\). Additivity on cylinders forces this to be the orbit for \(u_{n-1}\). Thus the chosen places must be compatible.

\proofstep{Realizing the reversed orientation}Conversely, given compatibility, the nonempty closed conditions on \(h_n\) are nested in the compact group \(\Gamma\). Take a common \(h\) and set \(m_2(f)=f(hy_\infty)\) on \(A^{\Gamma_2}\), where \(A=C_{\mathrm{lc}}(Y_\infty,\Z)\). The average gives exactly the displayed values. This is an integral functional on the invariants. Proposition~\ref{prop:slopes} realizes all the indicated local maps. The cylinders generate \(A\), proving uniqueness of the alternative on weights.
\end{proof}

For instance, include \(\sqrt{17}\) in all fields. The prime \(2\) splits in \(\Q(\sqrt{17})\). Choosing \(u_n\) over opposite primes of this subfield at just two successive levels excludes the reversed system.

One can instead use both choices at a single level. Their labels have identical archimedean part. Proposition~\ref{prop:slopes} forces identical errors on their corresponding embeddings, whereas reversing both signs produces different errors. This is why degree two suffices for simultaneous tests, although degree four is minimal for the individual unique minima in Theorem~\ref{th:quartic}.

These conclusions concern the arithmetic of the labels. To realize the tensor category in vector bundles we must still realize the algebras and compare their columns over the proposed base. We now take up this problem.

\clearpage
\part{Vector bundles, shifts and specialization}\label{part:geometric}
\section{Tensor realizations and absolute shtukas}\label{sec:geometric}

The preceding sections determine what a family of local functors must retain of a global isocrystal. Scholze proposes a single geometric object on which to realize it. Let \(\VB(Z)\) denote vector bundles on \(Z\). In our notation the tensor functor of Expectation~9.6 in \cite[p.~62]{JT} has the form
\begin{equation}\label{eq:dream}
 \I\longrightarrow\VB(\cX_\Q),\qquad
 \cX_\Q=(\Spec\Z)^{\mathrm{Weil}}\times_{\Spec\Z}\Spec\Q .
\end{equation}

Our results describe the source of \eqref{eq:dream}, defined in Scholze's Construction~9.3 \cite[p.~23]{Sch}. An equivalence with all bundles would be stronger than \eqref{eq:dream}. Even over a function field, generic shtukas over the algebraic closure of the constant field see only part of the moduli problem \cite[p.~62]{JT}. The realization of cohomology in the category, asked for in Conjecture~9.5 of \cite[pp.~24--25]{Sch}, also remains open here.

There are two distinct problems even for an ordinary \(\Q\)-scheme. On each permutation lattice we need bundles on which the simple endomorphism algebras act. We must then compare the bundles as the lattice grows. The description by contractions solves the first problem in terms of splitting bundles and expresses the second by an obstruction in Picard groups. This argument returns to the cyclic presentations of \S\ref{sec:identify} and their contractions in \S\ref{sec:tables}. The conic of \S\ref{sec:elliptic} gives one example of a splitting scheme. For the full category we shall pass to an affine cover of the gerbe itself. Only when specializing the resulting projective modules in \S\ref{sec:spec} do we need the criteria for local values.

\subsection{A splitting criterion}
Let \(Z\) be an ordinary \(\Q\)-scheme. For a number field \(E\) write \(Z_E=Z\times_{\Spec\Q}\Spec E\). An action of \(E\) on a vector bundle on \(Z\) makes it a bundle on \(Z_E\), as one sees by splitting the finite \'{e}tale algebra locally.

Suppose that the simple generator in question has endomorphism algebra \(\Delta\) with centre \(E\) and degree \(d\) over \(E\). The rank of its image on \(Z_E\) has to be \(d\). Thus the action of the whole algebra asks for a \emph{splitting bundle}, that is, a rank \(d\) vector bundle \(U\) with an isomorphism
\[
             \Delta\otimes_E\cO_{Z_E}\simeq\mathcal{E}\mathit{nd}_{\cO_{Z_E}}(U).
\]
Two such bundles for the same algebra differ by tensoring with a line bundle. These line bundles govern the passage between lattices. We use additive notation for \(\operatorname{Pic}\), the group of isomorphism classes of line bundles under tensor product. For an inverse sequence the quotient \(\varprojlim^1\) has the meaning of \S\ref{sec:coherence}.

The argument uses extension of coefficients, descent and direct summands for ordinary vector bundles. An application to another geometry would require these properties there.

\begin{proposition}[Splitting bundles at one stage]\label{prop:finitebundles}
Fix the sequence in \eqref{eq:overview}. For a permutation lattice \(P_j\) the groupoid of \(\Q\)-linear strong symmetric monoidal functors \(\I(P_j)\to\VB(Z)\) and tensor isomorphisms is equivalent to the product, over the basis orbits, of the groupoids of splitting bundles for \(\Delta_b\) on \(Z_{E_b}\).
\end{proposition}
\begin{proof}
\proofstep{The rank of a column}A tensor functor gives a unital \(\Delta_b\)-action on the image of \(S_b\). Its centre makes this image a bundle \(U_b\) on \(Z_{E_b}\). Choose a finite Galois field \(H\) splitting the centre and the algebra. Extend Hom spaces in the source by \(H\), pull the bundles back to \(Z_H\) and split idempotents on both sides.

The projector for each embedding has trace \(d_b\) in the source. A tensor functor preserves this trace. Hence each component of the pullback has rank \(d_b\). On each fibre the action of the split simple algebra is injective and both algebras have dimension \(d_b^2\). The map of bundles of algebras is therefore an isomorphism.

\proofstep{Recovering the functor}Conversely, push \(U_b\) down along \(Z_{E_b}\to Z\) for each basis orbit. We can apply the construction of \S\ref{sec:realizing}. Indeed, after splitting the fields and tables, the diagonal matrix units cut out \(d_b\) mutually isomorphic summands of total rank \(d_b\). Each is a line.

Trivialize these lines on a faithfully flat cover. All diagrams of \S\ref{sec:tables} are now the usual diagrams on columns of matrices. This proves their relations as equalities over the structure sheaf, even on a nonreduced base. Direct summands give vector bundles. Isomorphisms of the labelled splitting bundles extend uniquely to tensor isomorphisms, again by \S\ref{sec:realizing}. This proves the assertion about the groupoid at a finite stage.
\end{proof}

Writing \(D_j\) for the torus of \(P_j\), let \(r_j:D_{j+1}\to D_j\) be restriction. Let \(J_j\) be the functors furnished by a choice of splitting bundles at all stages. For each basis orbit at stage \(j\), the bundles attached to \(J_j\) and \(J_{j+1}|_{\I(P_j)}\) differ by a line bundle on \(Z_{E_b}\), as in the comparison of two splittings of an Azumaya algebra \cite[Tag 0A2K]{Stacks}. Their classes define the discrepancy of these choices. The obstruction below is the usual first derived limit of a sequence \cite[Tag 07KW]{Stacks}. We compute its transition maps from the expressions of old weights in the new basis.

\begin{theorem}[Compatible splitting bundles]\label{th:scheme}
A \(\Q\)-linear strong symmetric monoidal functor \(\I\to\VB(Z)\) exists if and only if both of the following conditions hold.
\begin{enumerate}
\item Every central simple algebra over every number field \(E\) admits a splitting bundle on \(Z_E\).
\item For some, equivalently any, choice of splitting bundles for the basis algebras in the first condition, the class of discrepancies of the finite splittings vanishes in
\begin{equation}\label{eq:pic}
        \varprojlim\nolimits^1_j\ \prod_{[b]\text{ in }P_j}
                              \operatorname{Pic}(Z_{E_b}).
\end{equation}
The transition on the product is induced by \(r_j:D_{j+1}\to D_j\).
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Realization of all central simple algebras}Let \(A/E\) have degree \(m\). The lifts in \S\ref{sec:realizealgebra} give a weight by \S\ref{sec:cyclic}. By Lemma~\ref{lem:central} the resulting \(E\)-object has commuting algebra \(A\) and multiplicity \(m\) at each embedding. Applying the rank calculation to this object splits \(A\) on \(Z_E\). Thus any functor on the whole category satisfies the first condition.

\proofstep{Comparing two stages}Conversely, assume the first condition. It gives a functor \(J_j\) on each stage. For a basis orbit in \(P_j\) write \(U\) for its splitting bundle under \(J_j\) and \(U'\) for the one under \(J_{j+1}|_{\I(P_j)}\). On \(Z_{E_b}\) put
\[
            N_b=\mathcal{H}\mathit{om}_{\Delta_b}(U,U').
\]
In local matrix coordinates a module map is determined by its restriction to the two lines cut out by the first diagonal matrix unit. Thus \(N_b\) is invertible and evaluation gives an isomorphism \(U\otimes N_b\to U'\). A frame of \(N_b\), that is, a nowhere vanishing section, is an isomorphism of the two modules.

By the finite-stage assertion, for every \(Z'\to Z\) a tensor isomorphism over \(Z'\) is a tuple of such frames over \(Z'_{E_b}\). Hence the isomorphism sheaf is a torsor under \(D_j=\prod_{[b]}\Res_{E_b/\Q}\Gm\) over \(Z\). Its class is the tuple \(q_j=([N_b])_{[b]}\) in the indicated Picard groups.

\proofstep{Restriction of a twist}Split the centres by a common finite Galois extension. Write an old geometric basis element as \(\nu=\sum_a n_a a\) in the new basis. Replace the new columns by their twists by lines \(L_a\). The calculation of \eqref{eq:restrictcolumns} now gives the line \(\bigotimes_a L_a^{\otimes n_a}\) on every word of weight \(\nu\), with duals for negative exponents.

Each contraction cancels two opposite twists. Thus the formula passes to the old summand, independently of how it is exhibited in a word or a sum of words. Galois permutes its labels. Finite \'{e}tale descent of the lines and their comparison maps gives the asserted transition over \(Z\). We write \(r_j\) also for this map on Picard groups.

Twisting the two stages by tuples of line classes \(x_j,x_{j+1}\) therefore changes \(q_j\) to \(q_j-x_j+r_j(x_{j+1})\). The minus sign comes from the first argument of \(\mathcal{H}\mathit{om}\). As every change of splitting has this form, the class of \((q_j)_j\) in \eqref{eq:pic} is independent of the choices, as in \S\ref{sec:coherence}.

The class vanishes precisely when we can trivialize every discrepancy line after changing the splittings. Choose such trivializations. They give tensor identifications on consecutive stages. Compose these along the sequence and use the construction of Proposition~\ref{prop:classify} to obtain a functor on the union. Conversely, restricting a functor on the union gives trivial discrepancies.
\end{proof}

\subsection{Extending a prescription and comparing the extensions}\label{sec:prescription}
Suppose the functor at stage \(j\) is prescribed. Choose any splitting bundles at the next stage, provided they exist. Compute the tuple \(q_j\) by evaluating the old projectors on these bundles. We are allowed to change only the new bundles. The calculation in the proof gives the criterion
\begin{equation}\label{eq:prescription}
     \text{the prescription extends to stage }j+1
             \quad\Longleftrightarrow\quad -q_j\in\im r_j .
\end{equation}
Indeed, the possible discrepancies are exactly \(q_j+r_j(x_{j+1})\). This question can depend on the particular prescription even when a functor on the whole category exists.

For \(\Z(2\lambda)\subset\Z\lambda\) in \S\ref{sec:elliptic}, the restriction on line classes is multiplication by two. By \eqref{eq:square}, the object of weight \(2\lambda\) must become \(\det U\) for the new splitting column \(U\). Twisting \(U\) by a line \(N\) changes that determinant by \(N^2\).

On the projective real conic of \S\ref{sec:elliptic}, the column \(\overline{\cS}\) has determinant \(\cO(-1)\) in normalized degree. The column \(\overline{\cS}(1)\) selected by the real grade has determinant \(\cO(1)\). Both degrees are odd. A prescribed trivial line on the smaller category therefore fails \eqref{eq:prescription}. If we are free to choose the line, \eqref{eq:pic} poses no obstruction here. Indeed, real localization followed by the functor \(\cE_\infty\) of \S\ref{sec:vanish} gives a functor on all of \(\I\).

\proofstep{Comparing two functors on the union}Now let \(J,J'\) be given on all of \(\I\). First compare their two columns at each \(b\) in each stage. The associated Hom lines must all be trivial for a tensor isomorphism to exist. If they are, choose tensor isomorphisms \(f_j:J'|_{\I(P_j)}\to J|_{\I(P_j)}\) using frames. Write the restriction of \(f_{j+1}\) as \(\gamma_j f_j\).

The remaining question is precisely \eqref{eq:onecomparison}, now with \(x_j,\gamma_j\in D_j(Z)\). Thus the comparison exists if and only if the class of \((\gamma_j)_j\) in \(\varprojlim^1_j D_j(Z)\) is zero. Any two solutions differ by a compatible sequence of automorphisms. The choices, when they exist, form a torsor under \(\varprojlim_j D_j(Z)\).

The two inverse-limit calculations occur in a fixed order. The first, in \eqref{eq:pic}, concerns the classes of the lines. The second concerns changes of their frames by units. Even over a field the second calculation can be necessary.

\begin{corollary}\label{cor:points}
Over a field \(L/\Q\) the splitting condition alone is necessary and sufficient. No scheme \(Z\) admitting such a functor on \(\I\) has a point over a number field, a finite extension of \(\Q_p\), or \(\R\). In particular no nonempty scheme locally of finite type over \(\Q\) can be the target.
\end{corollary}
\begin{proof}
For a field \(L\) each finite \'{e}tale \(L\)-algebra has trivial Picard group. This proves the first assertion. Any point of \(Z\) over \(L\) would pull the functor back to one over \(L\).

For a number field \(L\), choose a prime split completely in \(L\) and the rational quaternion algebra ramified there and at infinity. Its class remains nonzero above that prime. For \(L/\Q_p\) finite, take a rational algebra with invariant \(1/n\) at \(p\) and \(-1/n\) at another finite prime, with \(n>[L:\Q_p]\). Its invariant over \(L\) is \([L:\Q_p]/n\) modulo \(\Z\), hence nonzero. Hamilton's algebra excludes \(\R\). Finally any nonempty affine open of finite type over \(\Q\) has a closed point of finite degree.
\end{proof}

For comparison, \(\Spec\Omega\) satisfies the splitting criterion by cyclotomic splitting. But to lift a Galois element we must compare a functor with its conjugate over \(\Omega\). Theorem~\ref{th:arrowbound} shows that some such comparisons fail. It is the calculation with units, of the type occurring in \eqref{eq:lim}, that detects this failure. All the Picard groups in \eqref{eq:pic} vanish here.

\subsection{Projective modules and pullback along an affine cover}\label{sec:affineoverview}
Corollary~\ref{cor:points} rules out many schemes as a source of simultaneous splitting bundles. There is a natural source if we start with the gerbe itself. The universal bundle associated with a simple object carries an action of its endomorphism algebra. Pulling back to a cover therefore gives splitting bundles together with their comparisons. We describe how much descent data one needs to recover the category from the cover.

Let \(\cK\) be the Kottwitz gerbe over \(\Q\), viewed as the fpqc gerbe of fibre functors on \(\I\). By Tannakian reconstruction \cite[Theorem~1.12(ii)--(iii)]{Del}, the objects of \(\I\) correspond to vector bundles on \(\cK\). We spell out the identification in the notation of \S\ref{sec:identify}. Indeed, after choosing a fibre functor over \(\Qalg\), the gerbe becomes the classifying stack of the group \(D_{X,\Qalg}\) with character group \(X\). A bundle there is a finite-dimensional \(X\)-graded \(\Qalg\)-space. To descend it, compare the chosen fibre functor with its Galois conjugates. Composing two comparisons acts on each weight by the evaluation of the gerbe cocycle, exactly as in \eqref{eq:descent}. This identifies \(\I\) with the category of vector bundles on \(\cK\).

The diagonal of \(\cK\) is affine. Indeed the sheaf of isomorphisms between two fibre functors is a torsor under an affine group, and affineness descends for the fpqc topology. Choose an affine fpqc presentation
\[
                            Y=\Spec B\longrightarrow\cK ,
\]
that is, a faithfully flat and quasi-compact cover by an affine scheme. A bundle pulls back to a finite projective \(B\)-module. On \(Y\times_{\cK}Y\) its two pullbacks are canonically isomorphic. Over the triple fibre product the comparisons compose. These data recover the bundle by fpqc descent. On schemes the two inputs are descent of quasi-coherent sheaves and descent of finite local freeness \cite[Tags 023T and 05B2]{Stacks}.

For a frame cover the comparison has a familiar form. The points of \(Y\) give frames, that is, choices of bases. If \(G\) is the group changing the frames, then
\[
                       Y\times_{\cK}Y\simeq Y\times G .
\]
An isomorphism between the two pullbacks satisfying the condition on triples is precisely an algebraic \(G\)-equivariant structure. Thus the original bundle may be recovered from a projective module with a group action.

There is a second way to specify the comparisons. Take many frames of the same fibre functor, indexed by positive rational numbers. The maps comparing one frame with the next can then be read as shifts of the indices. The issue is whether an action of the shifts on a projective module suffices to reconstruct the comparison between \emph{two} frames, independently of all the others. We shall prove that it does, subject to a normalization along the diagonal.

\section{Frame covers and the rings \texorpdfstring{\(B_\Q\) and \(T_\Q\)}{B and T}}\label{sec:weights}

We shall use the same pullback in two ways. A single frame gives a projective module over a ring \(B_\Q\), with an action of the group changing the frame. A family of frames gives a projective module over a larger ring \(T_\Q\), with two commuting operators. We first state the descent theorem for an arbitrary affine cover. We then construct both rings from the gerbe cocycle and write down the projective module associated with a cyclic matrix.

\subsection{The fibre products of a cover}
Fix an affine fpqc cover \(Y=\Spec B\to\cK\) as in \S\ref{sec:affineoverview}. For a finite nonempty set \(S\), write \(Y^S_{\cK}\) for the fibre product over \(\cK\) of copies of \(Y\) indexed by \(S\). It is affine by the diagonal property. Write \(T(S)\) for its coordinate ring. The projections forgetting factors are faithfully flat. For an arbitrary nonempty set \(S\), put
\[
  T(S)=\varinjlim_{\varnothing\ne S_0\subset S,\ S_0\ {\rm finite}}T(S_0),
       \qquad Y^S_{\cK}=\Spec T(S).
\]
We take as index set the multiplicative group of positive rational numbers, and write
\[
          \Lambda=\Q_{>0}^{\times},\qquad T=T(\Lambda).
\]
Multiplication of the indices by \(a\in\Lambda\) induces a ring automorphism \(\tau_a\) of \(T\), called the shift by \(a\). Identifying all indices gives the diagonal \(Y\to Y^\Lambda_{\cK}\) and the ring map \(\e:T\to B\). Since \(\e\tau_a=\e\), any \(\tau_a\)-semilinear automorphism \(U\) of a finite projective \(T\)-module \(M\) induces a linear automorphism of \(B\otimes_{T,\e}M\). We call \(U\) \emph{normalized} if the latter automorphism is the identity.

Use the projection to the index \(1\) to map \(Y^\Lambda_{\cK}\) to \(Y\), hence to \(\cK\). For \(W\in\I\), let \(M(W)\) be the finite projective \(T\)-module obtained by this pullback. The fibre product supplies comparisons with every other projection. Comparing the projections at \(1\) and \(a\) gives a \(\tau_a\)-semilinear automorphism \(U_a\) of \(M(W)\). Composition on triples gives \(U_aU_b=U_{ab}\), and restriction to the diagonal gives the identity.

Write \(\Proj_0^{\langle 2,3\rangle}(T)\) for the category of finite projective \(T\)-modules with commuting normalized automorphisms \(U_2,U_3\), semilinear for \(\tau_2,\tau_3\), respectively. Morphisms are all \(T\)-linear intertwiners.

\begin{theorem}[Descent by two shifts]\label{th:twoshifts}
Pullback induces a symmetric tensor equivalence
\[
            \I\ \xrightarrow{\ \sim\ }\ \Proj_0^{\langle 2,3\rangle}(T),
              \qquad W\longmapsto M(W).
\]
Each pair \(U_2,U_3\) extends uniquely to a normalized action of \(\Lambda\). A \(T\)-linear map between such objects which commutes with \(U_2\) commutes with every \(U_a\).
\end{theorem}

The proof in \S\ref{sec:shift} recovers the comparison on \(Y\times_{\cK}Y\) from the two operators. A matrix for either shift uses only finitely many indices. Outside a finite set one can compare its translates along the grid \(2^\Z 3^\Z\). The grid has one infinite component after any finite deletion. This is the reason for using two multiplicatively independent shifts. For each of the two frame covers in \S\ref{sec:frames}, a single shift admits extra objects even after normalization (Proposition~\ref{prop:ends}).

For either of the frame covers constructed below we write \(B_\Q=B\) and \(T_\Q=T\), suppressing the choice of cover. Together with equivariant descent, Theorem~\ref{th:twoshifts} gives symmetric tensor equivalences
\begin{equation}\label{eq:affineoverview}
          \Proj^G(B_\Q)\simeq\I\simeq\Proj^{\langle 2,3\rangle}_0(T_\Q).
\end{equation}
The functors out of \(\I\) on both sides are pullbacks. The one on the right includes the comparisons just described. All the arithmetic in the construction still enters through \(\cK\).

\subsection{Two affine presentations}\label{sec:frames}
Recall the equivariant bundle on the conic in Proposition~\ref{prop:marked}. Its fibres gave different cyclic descriptions of one object. We now make a simultaneous choice of bases, or frames, for a family of generators. We can choose one vector on each of a collection of lines, or a full basis in each of a collection of vector spaces. The first choice gives a formula in Laurent monomials. The second works with the matrices of the generating objects themselves.

Write \(C\) for the resulting algebra of coordinates. It is a commutative ind-algebra in \(\I\), meaning here an algebra which is a union of finite-dimensional subobjects. Over \(\Qalg\) its spectrum carries a right action of an affine group \(G\) over \(\Q\) that changes the frames. In this section \(G\) denotes this group, distinct from the cyclotomic Galois group in \S\ref{sec:cycl}.

\proofstep{Laurent variables}Recall the lattices \(P_j\) of \eqref{eq:overview} and the cocycle \(a\) of \eqref{eq:descent}. Choose a finite Galois field \(M_j\) through which both the action on \(P_j\) and \(a|_{P_j}\) factor. Put \(H_j=\Gal(M_j/\Q)\).

For a basis element \(b\) of \(P_j\) we want an invertible variable of weight \(b\) together with its translates. Introduce \(Z_{u,b}\) for each \(u\in H_j\), suppressing \(j\) in the subscript. Let \(L\) be the free abelian group on the triples \((j,u,b)\). It is the group of monomial exponents. When \(g\in\Gamma\) we use its image in \(H_j\) to form \(gu\). Set
\begin{equation}\label{eq:laurent}
 C=\Qalg[L],\qquad
 \deg Z_{u,b}=ub,\qquad
 R_g Z_{u,b}=a(g,u)(gub)\,Z_{gu,b}.
\end{equation}
Here \(ub\) denotes the translate of the weight \(b\) by \(u\). In the last formula \(a(g,u)\) is a character on \(P_j\). We evaluate it at the new weight \(gub\). The left translation changes \(u\) alone. Thus the same formula works for any integral basis, even one that Galois does not permute.

To check the rule, apply first \(R_h\), then \(R_g\). The two scalar factors are \(g(a(h,u)(hub))\) and \(a(g,hu)(ghub)\). Their product equals \(a(g,h)(ghub)\,a(gh,u)(ghub)\) by the cocycle law evaluated at \(ghub\). This gives \eqref{eq:descent} on the generators, hence on \(C\).

The frame group in this presentation is the product \(G\) of \(\Res_{M_j/\Q}\Gm\) over the pairs \((j,b)\). Its right coaction is \(Z_{u,b}\mapsto Z_{u,b}\otimes Z_{u,b}\). The second factor is the coordinate of the change of frame. It has ordinary permutation descent.

\proofstep{Matrix variables}Alternatively take a countable family of nonzero objects whose weights generate \(X\), repeating one member. For example, take the spans of the individual blocks in \eqref{eq:laurent}. We could also use the objects attached to the two patterns of \S\ref{sec:expansion}, taking a countable generating subfamily.

Choose a homogeneous basis \((w_i)\) of each member, so each \(w_i\) has a single weight. Write \(R_g w_i=\sum_l a_{li}(g)w_l\) in this basis. For each member use one square matrix \(Z=(Z_{ij})\) of variables and the algebra
\[
        \Qalg[Z_{ij},\det(Z)^{-1}],\qquad
        \deg Z_{ij}=\deg w_i,\qquad R_g Z_{ij}=\sum_l a_{li}(g)Z_{lj}.
\]
Each column thus transforms as the given basis under the lifts. Each determinant spans a stable homogeneous line, so we can invert it. For \(C\) take the tensor product of these algebras and for \(G\) the product of general linear groups acting on the right. In both presentations the split spectrum of \(C\) is \(G_{\Qalg}\), and the right coaction preserves degrees in the first factor.

\proofstep{Taking total weight zero}The lifts on \(C\) satisfy the twisted law \eqref{eq:descent}. On a product of homogeneous elements the scalar factors multiply to the character evaluated at the sum of the weights. This scalar is one when the total weight is zero. For any nonempty index set \(S\) put
\begin{equation}\label{eq:ring}
 R(S)=\bigotimes_{s\in S,\Qalg} C,\qquad
 T(S)=R(S)_0^\Gamma,\qquad B=C_0^\Gamma .
\end{equation}
The subscript \(0\) on a graded algebra means total weight zero. On the module category \(\Proj^{\langle 2,3\rangle}_0(T)\) it refers to the action on the diagonal, as in Theorem~\ref{th:twoshifts}.

The tensor product is algebraic, so each element involves only finitely many indices. A map of sets multiplies the factors in each fibre. In degree zero the lifts form an ordinary Galois action. Galois descent gives \(\Qalg\otimes_\Q T(S)=R(S)_0\). In particular these rings are domains, since the finite tensor products used to construct \(R(S)\) are localizations of polynomial rings.

For Laurent variables write \(\pi:L\to X\) for the homomorphism taking a monomial exponent to its weight. An exponent at each of finitely many indices contributes the sum of its weights. Thus
\[
       \Qalg\otimes_\Q T(S)= \Qalg\left[\ker\left(\bigoplus_{s\in S}L
                   \xrightarrow{\ \sum\pi\ }X\right)\right]
\]
with descent as in \eqref{eq:laurent}. For example, the ratio of the same variable at two indices lies in this kernel algebra. Over \(\Q\) one must still impose Galois descent.

In both constructions \(C_0\) is infinite-dimensional over \(\Qalg\). Indeed, in the Laurent case generators at a later level express the degree of any earlier variable. Dividing the earlier variable by the corresponding monomial gives a nonconstant degree-zero monomial. In the matrix case use the ratio of the two determinants of the repeated member. In either case the powers are independent. By descent \(B\) contains two elements independent together with \(1\) over \(\Qalg\) in \(C\). We will use this fact in \S\ref{sec:ends}.

For a global isocrystal \(W\) apply the same procedure to \(R(S)\otimes_{\Qalg} W\). Denote its part of weight zero fixed by Galois by \(M_S(W)\). Let \(\cD(T(\cdot))\) be the category of finite projective \(B\)-modules with a comparison over \(T(\{1,2\})\) satisfying the cocycle condition over \(T(\{1,2,3\})\), as in \S\ref{sec:affineoverview}.

The algebraic input to the passage to degree zero is Dade's theorem on strongly graded rings \cite[Theorem~2.8]{Da}, in the form recalled in \cite[Theorem~7.1.5]{CH}. For our two covers we give the inverse to multiplication explicitly. This lets us keep track of the Galois action on the resulting modules.

\begin{proposition}[Frame presentations of the gerbe]\label{prop:atlas}
The quotient stack \([\Spec B/G]\) presents the gerbe with descent \eqref{eq:descent}. The rings in \eqref{eq:ring} are the rings of its iterated fibre products. In particular
\begin{equation}\label{eq:models}
           \I\simeq\Proj^G(B)\simeq\cD(T(\cdot)),\qquad
           M_S(W)=(R(S)\otimes_{\Qalg} W)_0^\Gamma .
\end{equation}
Here \(G\)-equivariance is algebraic and the last expression gives the corresponding module over \(T(S)\) with its natural action by permutations of \(S\).
\end{proposition}

\begin{proof}
\proofstep{Undoing the passage to degree zero}Write \(R=R(S)\). The grading is strong. Explicitly, for each degree \(\lambda\) one can write \(1=\sum_i u_i v_i\) with degrees \(\lambda,-\lambda\). For a generating degree use the inverse variable in the Laurent case and the identity \(\sum_j Z_{ij}(Z^{-1})_{ji}=1\) in the matrix case. Interchanging the factors gives the negative degree, and multiplying the identities gives all sums of degrees.

Consequently \(R_\lambda\) is invertible over \(R_0\). More generally, for a graded module \(D\) the multiplication map \(R\otimes_{R_0}D_0\to D\) is an isomorphism. Its inverse sends \(x\in D_\lambda\) to \(\sum_i u_i\otimes v_i x\). Indeed \(v_i x\) has degree zero, and on an elementary tensor \(r\otimes y\) with \(r\in R_\lambda\) the factors \(v_i r\) can be moved through the tensor sign.

Apply this to \(D=R\otimes_{\Qalg} W\). Descent on its degree-zero part followed by multiplication gives
\begin{equation}\label{eq:mult}
            R\otimes_{T(S)} M_S(W)\ \xrightarrow{\ \sim\ }\ R\otimes_{\Qalg} W.
\end{equation}
This holds in ind-objects. The extension to \(R\) is faithfully flat. Indeed \(\Qalg\otimes_\Q T(S)=R_0\), and \(R\) is a direct sum of invertible \(R_0\)-modules including \(R_0\). Thus \eqref{eq:mult} proves finite projectivity and tensor compatibility by descent \cite[Tags 023T and 05B2]{Stacks}.

\proofstep{Undoing the choice of frame}For \(S=\{*\}\) the inverse on \(G\)-equivariant projectives \(N\) is
\[
                    \bigl(C\otimes_B N\bigr)^{G_{\Qalg}}.
\]
Indeed, a right-equivariant vector bundle on \(G_{\Qalg}\) is the trivial bundle on its fibre at the identity. Translation identifies that fibre with the fibre at any point, functorially in points with values in any algebra. This works also for an infinite product of groups.

The invariant space is graded and carries the lifts \eqref{eq:descent} by compatibility of the coaction. Starting from \(W\), \eqref{eq:mult} and translation invariance recover the constant copy of \(W\). Starting from \(N\), multiply the invariant sections by \(C\), then take degree zero and Galois invariants. This recovers \(N\).

\proofstep{The quotient stack}Over \(\Qalg\) the morphism \(\Spec C\to\Spec C_0\) is a \(D_X\)-torsor. The torsor identity follows from strong grading by applying the multiplication isomorphism in each degree. Since \(G_{\Qalg}\) acts simply transitively on the right of \(\Spec C\) and commutes with the band, the quotient stack \([\Spec C_0/G_{\Qalg}]\) is \(BD_X\). Its descent on representations is precisely the one just computed.

Equivalently, \(W\mapsto M_{\{*\}}(W)\) induces a morphism to the stack of fibre functors. After base change to \(\Qalg\) this is the equivalence above, hence it is an equivalence fpqc locally and globally. This identifies the presentation with the chosen Kottwitz gerbe.

\proofstep{Comparing the frames}For \(S=\{0,\ldots,n\}\) write \(Z_i\) for the full frame at the \(i\)-th index. Keep the first frame and express every other frame relative to the preceding one. This is the change of variables
\[
                 (Z_0,\ldots,Z_n)\longmapsto
                 (Z_0,Z_0^{-1}Z_1,\ldots,Z_{n-1}^{-1}Z_n).
\]
Each quotient has degree zero because the common left multipliers from the grading cancel. The same cancellation for the lifts leaves ordinary group descent. The first frame supplies \(B\), and every quotient supplies a copy of the coordinate ring of \(G\). Hence
\[
                     T(S)= B\otimes_\Q\Q[G]^{\otimes n}.
\]
Dropping an interior index multiplies adjacent quotients on points. Repetition inserts the identity. These are the structure maps of the action groupoid, proving the fibre product assertion. Under \eqref{eq:mult} the comparison between two indices becomes the identity on \(R\otimes_{\Qalg} W\). Thus the permutation action on the tensor factors gives the canonical comparisons of pullbacks, written in general form in \eqref{eq:shiftfunctor} below.
\end{proof}

For each \(a\in\Lambda\) other than \(1\) we have
\[
                            T_\Q^{\tau_a}=\Q .
\]
Indeed, a \(\Qalg\)-basis of \(C\) containing \(1\) gives each element of \(R(\Lambda)\) a least finite support. No nonempty finite support is invariant under translation by \(a\). Hence a fixed element lies in \(\Qalg\), and Galois descent puts it in \(\Q\). Proposition~\ref{prop:ends} will show why this fixed ring is insufficient for descent by a single shift.

\subsection{From the cyclic matrix to the projective module}\label{sec:frommatrix}
We can now pass directly between a cyclic presentation and the two categories of projective modules in \eqref{eq:affineoverview}. For one index \eqref{eq:models} gives a \(G\)-equivariant projective over \(B_\Q\). For the index set \(\Lambda\) it gives a projective over \(T_\Q\) with the two normalized shifts. Both calculations start with the same eigenspaces.

Let \((V,F)\) be a cyclic presentation of an object supported on \(P\), with coefficient field \(K\) of degree \(n\) over \(\Q\). Put \(W=\Qalg\otimes_K V\). To take weight zero in \eqref{eq:models}, we must pair the eigenspace \(W_\lambda\) of \(1\otimes F^n\) with the part of \(R(\Lambda)\) of weight \(-\lambda\). By \eqref{eq:recovery}, the module of Theorem~\ref{th:twoshifts} is therefore
\begin{equation}\label{eq:bridge}
 M(V,F)=
 \left(\bigoplus_{\lambda\in P}R(\Lambda)_{-\lambda}
             \otimes_{\Qalg}\ker(1\otimes F^n-u_\lambda)\right)^\Gamma .
\end{equation}
On the second factor use the corrected lifts \(R_g\) of \eqref{eq:recovery}. An element \(g\in\Gamma\) takes the summand indexed by \(\lambda\) to the one indexed by \(g\lambda\). On each summand the scalar factors in \eqref{eq:descent} cancel because the two weights add to zero. Thus the direct sum carries an ordinary semilinear action of \(\Gamma\). Both \(U_2\) and \(U_3\) act on the first factor alone. On a common cyclic presentation, a matrix intertwining two operators preserves each eigenspace label. The map on the projectives is induced by its restriction to each summand, with the identity on the coefficient ring.

\proofstep{Recovering an eigenspace}In the Laurent presentation let \(l=(l_s)\in L^{(\Lambda)}\) be a finitely supported family of exponents. Put \(m(l)=\sum_s\pi(l_s)\) and let \(Z^l=\prod_s Z^{l_s}(s)\) be the monomial with exponent \(l_s\) in position \(s\). The shift changes its exponent from \(l\) to \(\tau_a l\). The ratio of the shifted monomial to the original one has weight zero. In \(\Qalg\otimes_\Q M(V,F)\) we have, for \(a\in\Lambda\) with \(a\ne1\),
\begin{equation}\label{eq:direct}
        \{v: U_a v= Z^{\tau_a l-l}v\}
                         = Z^l\otimes W_{-m(l)}.
\end{equation}
Indeed, multiply a vector on the left of \eqref{eq:direct} by \(Z^{-l}\) in the larger space \(R(\Lambda)\otimes_{\Qalg} W\). The ratio cancels, leaving a vector fixed by \(\tau_a\). The only fixed vectors have constant coefficients by finite support. Its weight is \(-m(l)\). Conversely, multiplying such a constant vector by \(Z^l\) gives the displayed shift equation and total weight zero.

Since \(m\) is onto, \eqref{eq:direct} recovers every summand. Changing \(l\) without changing \(m(l)\) multiplies the result by a degree-zero monomial. Products of monomials add their exponents, so these identifications also respect tensor products. In this sense the shifts recover the grading even though the coefficient ring itself has weight zero.

\proofstep{Tensor products and direct summands}First put the two objects in the same presentation \((P,K,\sigma,u)\), with the same comparison cochain in \eqref{eq:recovery}. This is the transport of \S\ref{sec:recover} or \S\ref{sec:tables}. Agreement of the cyclic fields alone would leave the representatives \(u_\lambda\) undetermined.

Multiplication in \(R(\Lambda)\) induces the tensor isomorphism
\[
  M(V,F)\otimes_{T_\Q}M(V',F')
       \xrightarrow{\ \sim\ } M(V\otimes_K V',F\otimes F').
\]
Indeed on the graded spaces the map sends
\[
 (r\otimes w)\otimes(s\otimes w')\longmapsto rs\otimes(w\otimes w')
\]
for \(w\in W_\lambda\), \(w'\in W'_\mu\), \(r\) of weight \(-\lambda\) and \(s\) of weight \(-\mu\). It commutes with the Galois action and both shifts. After the faithfully flat extension \eqref{eq:mult} it is the ordinary tensor comparison over \(R(\Lambda)\). This also proves the assertion when several pairs of weights have the same sum.

In the Laurent presentation choose exponents \(l,l'\) of weights \(-\lambda,-\mu\). On tensoring the two shift equations in \eqref{eq:direct}, the factors multiply to
\[
      Z^{\tau_a l-l}Z^{\tau_a l'-l'}
            =Z^{\tau_a(l+l')-(l+l')}.
\]
This is the equation of the weight \(\lambda+\mu\). In the cyclic presentation the same identity is \(u_\lambda u_\mu=u_{\lambda+\mu}\). The two formulas express the same addition of weights. Applying the tensor isomorphism to a projector on a tensor word gives the projective module of its image. The contractions of \S\ref{sec:tables} give the induced maps between these images.

It remains to show that a projective module with the two operators actually comes from a bundle. Equation~\eqref{eq:direct} was proved for a module already obtained by pullback. The converse requires the descent argument that follows.

\section{Descent by shifts}\label{sec:shift}

We now prove Theorem~\ref{th:twoshifts}. For the rings of \S\ref{sec:weights} the problem is to recover a comparison over \(B_\Q\otimes_\Q\Q[G]\) from two operators on a \(T_\Q\)-module. We shall use only the functoriality of the rings of fibre products. In particular the proof applies to any affine fpqc cover of a stack with affine diagonal.

We prove the result for a general group of shifts and then specialize to \(\langle 2,3\rangle\) on the positive rational indices. A single shift suffices to recognize morphisms between objects which descend. Proposition~\ref{prop:criterion} gives a finite matrix criterion for descent of an object with just one shift. Corollary~\ref{cor:affine} explains how to dispense with normalization by adjoining the reindexings \(x\mapsto xp^{\ord_q x}\) for distinct primes \(p,q\). We finish the section by allowing the indices to vary continuously.

\subsection{Descent for a general set of indices}
The grid \(\Z^2\) has one end. For the Cayley graph of an infinite finitely generated group this means that, after deleting any finite set of vertices, exactly one infinite connected component remains. In the grid one can go round a square containing the deleted set. On the line \(\Z\) one cannot pass from one side of a deleted point to the other.

Only finitely many indices enter the matrix of any one shift. The infinite component will allow us to compare the matrices away from these indices. Conversely, for the presentations in \S\ref{sec:frames}, a group with more than one end gives nonsplit normalized self-extensions of the unit (Proposition~\ref{prop:ends}).

For full shifts over a finite alphabet, a continuous cocycle with discrete target is cohomologous to a homomorphism if the group has one end. Chung and Jiang \cite[Theorems~1.1--1.2]{CJ} prove this for groups containing an element of infinite order. For an infinite finitely generated group they also prove that rigidity for all full shifts requires one end. Their counterexample uses the binary shift and target \(\Z/2\). Cohen \cite[Theorem~1.2]{Coh} proves sufficiency without the order assumption. For coinduced actions and relative ends see Jiang \cite[Theorems~1.1--1.2]{Jia}.

Here the underlying module may be a projective summand, and the descent isomorphism must be defined over the double fibre product.

The proof of Theorem~\ref{th:shift} uses only the ring maps induced by maps of index sets. We state it in this generality to isolate the role of the group action.

Let \(A\) be a covariant functor from nonempty finite sets to commutative rings, for instance \(A(S)=T(S)\). Extend \(A\) to nonempty sets by filtered colimits and put \(B=A(\{*\})\). Every inclusion of nonempty sets admits a retraction. Hence \(A\) takes it to an inclusion.

An element of \(A(S)\) has \emph{support in} \(L\subset S\) if it belongs to \(A(L)\). We use the same expression for a matrix when this holds for every entry. Every matrix below has a finite support, by the colimit description.

Each index \(x\in S\) gives a map \(B\to A(S)\). For a finite projective \(B\)-module \(N\) let \(N_x\) denote its base change along this map. The descent problem is to compare these copies of \(N\) using only the two indices involved. Accordingly let \(\cD(A)\) be the category of such modules \(N\) with an isomorphism
\[
             \theta_{xy}:N_y\longrightarrow N_x
                \quad\text{over }A(\{x,y\})
\]
satisfying \(\theta_{xy}\theta_{yz}=\theta_{xz}\) over \(A(\{x,y,z\})\). Subscripts denote substitution along the corresponding maps of sets. For example, identifying all three indices makes \(\theta_{xx}\) both invertible and idempotent, so \(\theta_{xx}=1\). Morphisms in \(\cD(A)\) commute with \(\theta\).

Let a group \(D\) act on \(S\). Write \(\Proj^D(A(S))\) for the category of finite projective modules with a semilinear \(D\)-action. A subscript \(0\) denotes the full subcategory on which the induced action after \(A(S)\to B\) is trivial.

To allow a nontrivial action on the diagonal, we also use the category \(\Rep_D(\cD(A))\). Its objects are pairs \((N,\theta)\) as above together with a homomorphism \(\rho:D\to\Aut_{\cD(A)}(N,\theta)\). Fix \(s\in S\). There is a tensor functor
\begin{equation}\label{eq:shiftfunctor}
  (N,\theta,\rho)\longmapsto
     \left(N_s,\ U_g=\theta_{s,gs}\rho_g(gs)\,g\right)
     \quad (g\in D).
\end{equation}
Here \(g\) first transports the scalars, taking \(N_s\) to \(N_{gs}\) over \(A(S)\). The automorphism \(\rho_g\) acts there and \(\theta_{s,gs}\) brings the result back to \(N_s\).

For a product \(gh\) the two comparisons compose as \(\theta_{s,gs}\theta_{gs,ghs}=\theta_{s,ghs}\). Since \(\rho_g\) commutes with the comparisons, this gives the group law. The maps \(\theta\) also identify the functors for different choices of \(s\). On the diagonal the action reduces to \(\rho\).

\begin{theorem}[Descent for a group with one end]\label{th:shift}
Suppose that an infinite finitely generated group \(D\) acts freely on \(S\). If \(D\) has one end, \eqref{eq:shiftfunctor} is an equivalence
\[
          \Rep_D(\cD(A))\ \simeq\ \Proj^D(A(S)).
\]
It restricts to an equivalence \(\cD(A)\simeq\Proj^D_0(A(S))\).
For the latter functor, full faithfulness holds on restriction to any infinite subgroup of \(D\), without an assumption on ends.
\end{theorem}

For an fpqc cover \(Y\to\mathcal X\) by an affine scheme of a stack with affine diagonal, take \(A(S)\) to be the ring of the \(S\)-fold fibre product, first for \(S\) finite. Then \(\theta\) is precisely an fpqc descent datum and \(\cD(A)\simeq\VB(\mathcal X)\) by faithfully flat descent. For the reduction to descent on schemes see \S\ref{sec:affineoverview} and \cite[Tags 023T and 05B2]{Stacks}. The theorem requires no finiteness assumption on \(Y\). It applies in particular to the action groupoid of an affine group acting on an affine scheme.

\subsection{A comparison with the diagonal}
To recover \(\theta\) we compare the given module with its restriction to the diagonal. Make this comparison twice, using two different copies of the diagonal module. The composite from one copy to the other will be the desired \(\theta\). The end condition enters only in constructing the first comparison.

Represent \(M\in\Proj^D(A(S))\) by an idempotent \(E\) of size \(d\), so that \(M=\im E\). Write the action as \(A_g g\). First \(g\) acts on the entries of a column, then \(A_g\) takes \(\im(gE)\) to \(\im E\). Extend this last matrix by zero on the complementary summand, so \(A_g=EA_g(gE)\). In particular
\[
           A_1=E,\qquad A_{gh}=A_g\,gA_h .
\]
We use the same convention for inverses of maps between summands. We call the indices of \(S\) the ordinary letters. Adjoin a new letter \(y\) fixed by \(D\). Substitution of \(y\) for every ordinary letter sends \(E,A_g\) to matrices denoted \(E(y),D_g(y)\). Under this substitution the group law becomes \(D_{gh}(y)=D_g(y)D_h(y)\). Thus the \(D_g\) give a representation on \(N=\im E(*)\) over \(B\). Any further new letters will also be fixed by \(D\).

\begin{lemma}\label{lem:comparison}
Let \(D\) be any infinite group acting freely on \(S\). An object \(M\) as above belongs to the essential image of \eqref{eq:shiftfunctor} if and only if there is an isomorphism
\[
 P_y:\im E(y)\xrightarrow{\ \sim\ }\im E
          \quad\text{over } A(S\amalg\{y\})
\]
such that
\begin{equation}\label{eq:comparison}
           A_g\,gP_y=P_y D_g(y),\qquad P_y(y)=E(y).
\end{equation}
Here \(P_y(y)\) denotes substitution of \(y\) for all the ordinary letters. This comparison is unique and functorial.
\end{lemma}

\begin{proof}
\proofstep{Eliminating the ordinary letters}Let \(J\) be a nonempty finite set of extra letters and \(L\) a matrix over \(A(S\amalg J)\). Suppose that for every \(g\) we can write \(L=B_g(gL)C_g\) with \(B_g,C_g\) over \(A(J)\). We claim that \(L\) itself is defined over \(A(J)\).

Choose \(g\) moving a finite ordinary support of \(L\) off itself. Such \(g\) exists since each pair of letters rules out at most one element of the infinite group \(D\). Retract the translated support to one of the new letters, fixing the original support and \(J\). This substitution fixes the left side and puts the right side over \(A(J)\).

\proofstep{Recovering descent}For a model \eqref{eq:shiftfunctor} take \(P_y=\theta_{s,y}\). Conjugating by any module isomorphism on the target and its inverse on the diagonal transports this solution. Conversely, given \(P_y\), introduce a second new letter \(z\) and put
\[
                     \theta_{yz}=P_y^{-1}P_z .
\]
Using \eqref{eq:comparison} twice gives \(D_g(y)\,g\theta_{yz}=\theta_{yz}D_g(z)\). By the preceding observation \(\theta_{yz}\) belongs to \(A(\{y,z\})\). Thus \(g\theta_{yz}=\theta_{yz}\), and the same identity now says that \(D_g\) commutes with descent.

The cocycle law follows by inserting \(P_z P_z^{-1}=E\). In \eqref{eq:comparison} substitute \(gs\) for \(y\). This turns \(gP_y\) into \(gP_s\), giving
\[
                    A_g\,gP_s=P_{gs}D_g(gs)
                                =P_s\theta_{s,gs}D_g(gs).
\]
Thus \(P_s\) identifies \eqref{eq:shiftfunctor} with \(M\).

\proofstep{Maps and uniqueness}For an intertwiner \(f\) and two comparisons use the same argument with one extra letter. The matrix \((P'_y)^{-1}fP_y\) depends only on \(y\). Substitution of \(y\) for all ordinary letters therefore leaves it unchanged and gives \(f(y)\). Taking the identity for \(f\) proves uniqueness.

Now use this formula for \(y\) and \(z\). It gives \(\theta'_{yz} f(z)=f(y)\theta_{yz}\). Thus the diagonal of \(f\) respects descent and reconstructs \(f\), proving full faithfulness on the image. For normalized models all \(D_g\) are identities, so the argument needs only an infinite subgroup acting freely. Uniqueness also gives compatibility with tensor products.
\end{proof}

\subsection{Construction over a group with one end}
Cohen \cite[Propositions~4.3--4.4 and Theorem~4.5]{Coh} first compares configurations that differ from a constant configuration in finitely many places. A uniform bound on the coordinates then gives a continuous comparison everywhere. Here substitution of a single letter outside a finite set plays the same role. The bound will give a matrix over the original ring, with entries involving only finitely many indices.

Fix a finite symmetric generating set of \(D\) and use edges \(g\longleftrightarrow gt\) for generators \(t\). Removing finitely many vertices of a connected, locally finite graph leaves only finitely many components. Since the graph has one end, exactly one of these components is infinite. Its complement is finite.

We shall leave a finite set \(F\) of ordinary letters unchanged and send the rest to \(y\). After removing the diagonal action the resulting matrix will be constant on the infinite component of a suitable complement in \(D\). This gives a comparison for each \(F\). We must bound its support independently of \(F\) to obtain a matrix over the original ring.

\begin{proof}[Proof of Theorem~\ref{th:shift}]
\proofstep{Keeping finitely many letters}Choose a finite \(L\subset S\) supporting \(E\) and every \(A_t\) for \(t\) a generator. For finite \(F\subset S\), including \(F=\varnothing\), denote by \(r_F\) the substitution retaining \(F\) and sending all remaining ordinary letters to \(y\). The set
\[
              K_F=\{g\in D:gL\cap F\ne\varnothing\}
\]
is finite by freeness. Outside \(K_F\) the substitution sends \(gE\) to \(E(y)\). Hence we can form the isomorphism
\[
       P_{F,g}=r_F(A_g)D_g(y)^{-1}:\im E(y)\longrightarrow\im r_F(E).
\]
Suppose \(g\notin K_F\) and \(gt\notin K_F\). Along this edge we have \(r_F(gA_t)=D_t(y)\). This factor cancels the last step of the diagonal representation, giving \(P_{F,gt}=P_{F,g}\). Thus on the cofinite component there is a common value \(P_F\). For \(F'\subset F\) one has \(r_{F'}P_F=P_{F'}\), by choosing \(g\) in both cofinite components.

\proofstep{A uniform bound on the support}We claim that the \(P_F\) all have support in a fixed finite set of ordinary letters together with \(y\). For all but finitely many \(x\in S\) we can reach the cofinite component without ever using \(x\). To see this, first note that \(K_{\{x\}}\) is empty outside the finitely many orbits meeting \(L\). On each orbit meeting \(L\) fix \(x_0\) in that orbit. Write \(x=h x_0\), with \(h\) unique by freeness. We have
\[
           K_{\{x\}}=h K_{\{x_0\}} .
\]
Let \(C_0\) be the infinite component of the complement of \(K_{\{x_0\}}\). Left multiplication by \(h\) preserves the right-generator edges. Hence the infinite component for \(x\) is \(h C_0\). It fails to contain \(1\) precisely when \(h^{-1}\in D\setminus C_0\). This excludes finitely many \(x\) on each of finitely many orbits. Take \(J\) to be the union of all exceptions with \(L\). This set is independent of \(F\).

Take \(x\in F\setminus J\). Choose \(g\) in the cofinite components for \(F\), \(F\setminus\{x\}\) and \(\{x\}\) simultaneously. The last component also contains \(1\). Join \(1\) to \(g\) in it by a path \(g_0=1,\ g_i=g_{i-1}t_i,\ g_d=g\). Repeated use of the cocycle identity gives
\[
               A_g=E\prod_{i=1}^{d}g_{i-1}A_{t_i}
\]
in path order. The \(i\)-th factor is supported in \(g_{i-1}L\). None of these sets contains \(x\), since the path avoids \(K_{\{x\}}\). Also \(E\) is supported in \(L\subset J\). Therefore \(r_F(A_g)=r_{F\setminus\{x\}}(A_g)\) over the larger ring.

Multiply by \(D_g(y)^{-1}\). Our choice of \(g\) gives \(P_F=P_{F\setminus\{x\}}\). Removing the finitely many letters outside \(J\) one at a time proves the claim. In particular \(P_F=P_J\) whenever \(F\supset J\).

\proofstep{The comparison}Put \(P_y=P_J\). Its diagonal is the identity by construction. Given \(g\in D\), choose \(F\) containing \(J\), \(gJ\) and a support of \(A_g\). Then \(F\) and \(g^{-1}F\) both contain \(J\). For \(h\) outside a finite set we have
\[
 \begin{aligned}
 P_y&=r_F(A_{gh})D_{gh}(y)^{-1}\\
    &=A_g\,g\bigl(r_{g^{-1}F}(A_h)D_h(y)^{-1}\bigr)D_g(y)^{-1}\\
    &=A_g\,gP_y D_g(y)^{-1}.
 \end{aligned}
\]
In the second line we used \(r_F g=g r_{g^{-1}F}\). In the first and last lines \(gh\) and \(h\) lie in the required cofinite components for \(F\) and \(g^{-1}F\), respectively. We have proved \eqref{eq:comparison}. Lemma~\ref{lem:comparison} now gives the equivalence and the assertion about maps.
\end{proof}

\subsection{The two shifts and the determination of morphisms}\label{sec:directcomparison}
\begin{proof}[Proof of Theorem~\ref{th:twoshifts}]
Suppose that an abelian group \(L\) acts freely on \(S\) and contains a subgroup \(D\simeq\Z^2\). The grid has one end, so any normalized \(D\)-action comes from a pair \((N,\theta)\). Formula \eqref{eq:shiftfunctor} with trivial \(\rho\) extends it to \(L\).

Given two extensions and \(g\in L\), the linear automorphism \(U'_gU_g^{-1}\) commutes with \(D\) and is trivial on the diagonal. Full faithfulness for \(D\) makes it the identity. The same argument applies to two normalized lifts of a permutation normalizing \(L\) once the action of \(L\) is fixed. Indeed their quotient commutes with \(L\).

Take \(L=S=\Lambda\) with the free action by multiplication. Unique factorization identifies \(D=\langle 2,3\rangle\) with \(\Z^2\). Commutativity of \(U_2,U_3\) defines the action of \(D\), and normalization on the generators implies normalization on \(D\). By fpqc descent the pair \((N,\theta)\) is a bundle \(W\) on \(\cK\). Choosing \(s=1\) in \eqref{eq:shiftfunctor} gives precisely \(M(W)\) with its pullback action. The last assertion of Theorem~\ref{th:shift} applied to the infinite cyclic subgroup \(\langle 2\rangle\) identifies the maps. Each is the pullback of a map on \(\cK\), so intertwines all the \(U_a\).
\end{proof}

\proofstep{Recovering the comparison directly from two shifts}Let \(u,v\) generate \(D\simeq\Z^2\). Retain the notation of Lemma~\ref{lem:comparison}, and let \(L_0\) be a finite support of \(E,A_u\). Put \(F=\langle u\rangle L_0\). There is some \(n>0\) with \(F\cap v^n L_0=\varnothing\). Indeed, for each pair of letters of \(L_0\) at most one element of \(D\) takes the first to the second, so only finitely many exponents are excluded.

Collapse \(S\setminus F\) to \(y\). This substitution commutes with \(u\). Applying it to
\[
             A_u\,uA_{v^n}=A_{v^n}\,v^n A_u
\]
preserves \(A_u\) and sends \(v^n A_u\) to \(D_u(y)=E(y)\) in the normalized case. Hence \(P_y=r_F(A_{v^n})\) satisfies \eqref{eq:comparison} for \(u\). The disjointness ensures that it carries the diagonal summand isomorphically to \(\im E\). Lemma~\ref{lem:comparison} for the cyclic subgroup recovers \(\theta\). The given \(v\)-action and the action determined by \(\theta\) now agree by full faithfulness for \(\langle u\rangle\).

\proofstep{Starting with one shift}Without \(v\) we have no such comparison to hand. We can nevertheless determine in advance the finite set of letters on which it could depend. This gives a candidate for \(P_y\) and leaves one equation to check. Here \(r_F\) again keeps the letters of \(F\) and sends the others to \(y\).

\begin{proposition}\label{prop:criterion}
Let the infinite cyclic group generated by \(u\) act freely on \(S\). Write \(L u\) for a normalized semilinear automorphism of \(\im E\). Choose a finite support of \(E,L,L^{-1}\). Enlarge it to a finite set \(F\) by filling the intervals between its first and last points on each \(u\)-orbit that it meets. Choose \(n>0\) such that \(F\cap u^nF=\varnothing\). Put
\[
                 P_y=r_F\bigl(L\,u(L)\cdots u^{n-1}(L)\bigr).
\]
The object comes from \(\cD(A)\) with trivial cyclic representation if and only if \(L\,u(P_y)=P_y\).
\end{proposition}

\begin{proof}
Disjointness makes the displayed matrix an isomorphism from the diagonal summand to \(\im E\). Its diagonal is the identity. Hence the equation suffices by Lemma~\ref{lem:comparison}.

Conversely, suppose the object descends, and let \(Q_y\) be its unique comparison. In the presence of \(y\) the least ordinary support \(I\) of \(Q_y\) exists. Indeed the retractions fixing \(y\) satisfy \(r_F r_{F'}=r_{F\cap F'}\), so we can intersect all supports inside any one finite support. The two equalities \(Q_y=L\,u(Q_y)\) and \(u(Q_y)=L^{-1}Q_y\) imply
\[
                   I\subset F\cup u I,\qquad u I\subset F\cup I .
\]
On each orbit meeting \(I\), the first inclusion puts the first point of \(I\) in \(F\). The second puts the successor of its last point in \(F\). Since we filled the intervals, \(I\subset F\). The inverse of \(Q_y\) is supported there too, by applying \(r_F\) to the inverse identities.

Iterate the comparison equation \(n\) times. The product inside \(r_F\) is \(Q_y u^n(Q_y^{-1})\). Retraction leaves the first factor unchanged and makes the second the identity on the diagonal summand. Thus \(P_y=Q_y\).
\end{proof}

\subsection{Sharpness of the end condition}\label{sec:ends}
A normalized single shift need not satisfy this last equation. In fact, a finite cut separating two infinite components produces a nonsplit extension for any of the rings constructed in \S\ref{sec:frames}. The construction uses the finite differences of a function constant on each side of the cut, as in the cohomological argument of Chung and Jiang \cite[Remark~5.2]{CJ}. We choose the coefficients so that the cocycle also vanishes on the diagonal.

Suppose \(A(S)\) embeds, compatibly with reindexing, in \(\bigotimes_{s\in S,k} C\) for a field \(k\) of characteristic zero and a commutative \(k\)-algebra \(C\). Suppose there are \(b,c\in B\) such that \(1,b,c\) are linearly independent in \(C\). We use \(b_i,c_i\) for their copies at the index \(i\).

\begin{proposition}[Self-extensions of the unit]\label{prop:ends}
If \(D\) is finitely generated, has more than one end and acts freely on a nonempty \(S\), then \(\Proj_0^D(A(S))\) contains a nonsplit extension of the unit by itself.
\end{proposition}
\begin{proof}
Fix an orbit and identify it with \(D\). We need a function \(f:D\to\{0,1\}\) which is nonconstant off every finite set but for which \(f-gf\) has finite support for each \(g\). Here \(gf(i)=f(g^{-1}i)\).

Take the indicator of one infinite component after a finite cut in the Cayley graph with edges given by \emph{left} multiplication. Inversion identifies this graph with the right-generator graph, so such a cut exists. Its boundary is finite. For a generator \(a\), a nonzero value of \(f(i)-f(a^{-1}i)\) crosses that boundary along one left edge. For a word in the generators, telescope into finitely many translates of those differences.

Choose \(t\ne1\) and put
\[
   z_g=\sum_{i\in D}(f(i)-f(g^{-1}i))\,b_i(c_i-c_{it}).
\]
The summands move by left translation. Thus \(z_{gh}=z_g+g z_h\), and \(z_g\) vanishes on the diagonal since \(c_i\) and \(c_{it}\) then agree. The matrices \(\smat{1}{z_g}{0}{1}\) give a normalized action, with the first coordinate as subobject and the second as quotient.

A splitting would give \(z_g=w-gw\) for a single \(w\in A(S)\). Extend \(1,b,c\) to a basis of \(C\). In the tensor basis project onto the coefficients of \(b_i c_{it}\), indexed by \(i\in D\). This projection is \(D\)-equivariant and takes values in finitely supported functions. Even when \(t^2=1\), interchanging the two indices gives a different basis vector since \(b\) and \(c\) are distinct.

The projection sends \(z_g\) to \(gf-f\). Thus the sum of \(f\) and the projection of \(w\) is invariant under left translation, hence constant. This contradicts the choice of \(f\).
\end{proof}

For the Kottwitz gerbe the unit is simple and the category is semisimple (\S\ref{sec:gerbeclass}). In particular the middle object of this extension cannot arise from descent. For \(D=\Z\) and \(f=1_{\Z_{\ge0}}\), the generator has upper right entry \(b_0(c_0-c_1)\).

\subsection{Removing normalization}
Normalization removed the representation on the diagonal. A larger group of reindexings can force that representation to be trivial. Return to \(\Lambda=\Q_{>0}^{\times}\), and write \(\ord_q x\) for the exponent of \(q\) in \(x\). Let \(\cA\) be the group of permutations of \(\Lambda\) generated by translations and the maps
\[
                   e_{pq}(x)=x p^{\ord_q x}\qquad(p\ne q).
\]
In the prime factorization coordinates \(\Lambda\simeq\bigoplus_p\Z\), the maps \(e_{pq}\) act by elementary matrices.

\begin{corollary}\label{cor:affine}
For every \(A\) as in Theorem~\ref{th:shift} there is an equivalence \(\cD(A)\simeq\Proj^{\cA}(A(\Lambda))\) with no condition on the action on the diagonal.
\end{corollary}
\begin{proof}
\proofstep{Over a field}We show that every linear representation of \(\cA\) of finite degree over a field is trivial. Take infinitely many disjoint triples of primes. The elementary subgroup on each triple is perfect by the commutator relation \([e_{ij},e_{jk}]=e_{ik}\) for distinct indices. The subgroups commute pairwise. They are conjugate by signed permutations of finite support and determinant one, which are products of elementary matrices.

A nontrivial image of any one would therefore give infinitely many pairwise commuting nonabelian subgroups. The centralizers of their successive unions in the matrix algebra would form a strictly decreasing chain of vector spaces. Indeed the next subgroup centralizes all the preceding ones but does not centralize itself. This is impossible in finite dimension. Thus all \(e_{pq}\) act trivially by conjugacy. Their commutators with translations by \(q\) give the translations by \(p\).

\proofstep{Over the ring on the diagonal}Extend the diagonal action by the identity on a projective complement. Reduction modulo any prime ideal of \(B\) and passage to the fraction field make the action trivial. Hence all entries of the differences from the identity are nilpotent. For a fixed triple the differences for its finitely many elementary generators therefore generate a nilpotent ideal \(J\).

The image of the triple lies in the nilpotent group \(1+\Mat_d(J)\), since commutators add the orders in the \(J\)-adic filtration. A perfect subgroup of a nilpotent group is trivial. Again the commutators with translations finish the argument.

\proofstep{Descent}Every descent datum gives an action of \(\cA\) by \eqref{eq:shiftfunctor}. Conversely, by the preceding argument an action is normalized. Its restriction to translations descends by Theorem~\ref{th:shift} for the subgroup \(\langle 2,3\rangle\) and the uniqueness of extension. Since the translation group is normal, the same uniqueness argument identifies the entire action.

For an intertwiner \(f\) of translations and \(g\in\cA\), the map \(U'_g fU_g^{-1}\) is again such an intertwiner and has the same diagonal as \(f\). Full faithfulness gives equality.
\end{proof}

\subsection{Frame presentations over number fields}\label{sec:fieldframes}

The indexing group in Theorem~\ref{th:twoshifts} has served only to recover descent. In particular it need not change with the field of coefficients.

\begin{corollary}[Frame presentations over number fields]\label{cor:fieldframes}
For a number field \(L\) put \(B_L=L\otimes_\Q B_\Q\),
\(T_L=L\otimes_\Q T_\Q\) and \(G_L=G\times_\Q L\). Extend the shifts and the diagonal by \(L\)-linearity. For either frame cover there are \(L\)-linear symmetric tensor equivalences
\[
       \Proj^{G_L}(B_L)\ \simeq\ \operatorname{Isoc}_L\
                   \simeq\ \Proj^{\langle2,3\rangle}_0(T_L).
\]
The assertion on morphisms and the uniqueness of extension in Theorem~\ref{th:twoshifts} hold over \(L\).
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:coefficients} to \eqref{eq:affineoverview}. On each side an \(L\)-action is an action by endomorphisms in the indicated category. In particular it commutes with the changes of frame or with both shifts.

For \(A=B_\Q\) or \(T_\Q\), write \(A_L=L\otimes_\Q A\). A finite projective \(A_L\)-module is finite projective over \(A\). Conversely, let \(M\) be finite projective over \(A\) with an \(L\)-action. Let \(\sum_i x_i\otimes y_i\in L\otimes_\Q L\) be the idempotent of the factor given by multiplication. It exists since \(L/\Q\) is separable. The map
\[
        M\longrightarrow A_L\otimes_A M,\qquad
        m\longmapsto\sum_i(x_i\otimes 1)\otimes y_i m
\]
is an \(A_L\)-linear section of multiplication. Thus \(M\) is finite projective over \(A_L\). The same idempotent gives tensor product over \(A_L\) from tensor product over \(A\).

An algebraic \(G\)-action commuting with \(L\) is exactly a \(G_L\)-action, as follows by extending the coaction. The diagonal condition is unchanged since \(B_L\otimes_{T_L}M=B_\Q\otimes_{T_\Q}M\) canonically. Each scalar in \(L\) intertwines the two shifts and hence their entire extension. This also proves the assertion on maps.
\end{proof}

The local normalization still varies with \(L\) as in \eqref{eq:baseweight}. The equivalences here use the same two shifts for every \(L\). They do not identify a shift by a rational prime with the several local Frobenius operators above it.

\subsection{Real indices}\label{sec:realindices}
So far the indices have served only to compare frames. For a continuous change of scale we need a topology on the ring of the fibre product. Put \(S=\R_{>0}^{\times}\) and write its elements additively using the logarithm. We want every frame to move continuously under translation, but we want to distinguish different values on the diagonal.

To compare two elements of \(T(\R)\), round their indices to integers on successively finer grids. Average the discrepancy over the position of each grid. This gives the following metric.

For \(n\ge1\) and \(0\le x<1\) write \(j_{n,x}\) for the substitution \(s\mapsto\lfloor ns+x\rfloor\) into \(\Z\) and also for the induced map of rings. On \(T(\R)\) put
\[
 d(f,f')=\sum_{n\ge1}2^{-n}\int_0^1
        1_{\{j_{n,x}f\ne j_{n,x}f'\}}\,dx .
\]
For unequal elements a sufficiently fine grid separates all letters in the combined support. The substitution is then injective on the corresponding subring since an injection of nonempty sets admits a retraction. This proves positivity. The triangle inequality and continuity of addition and multiplication follow by taking unions of the sets of disagreement.

Translating the indices of both arguments rotates \(x\) modulo one and translates the integer indices. Hence the metric is translation invariant. Moving a single letter by \(t\) costs at most \(\min(1,n|t|)\) in the \(n\)-th summand before weighting. Finite support and the summability of the coefficients give continuity of the orbit maps.

The diagonal quotient behaves differently. If \(\e(f)\ne\e(f')\), applying the diagonal after \(j_{n,x}\) still distinguishes the images for every \(n,x\). Thus \(d(f,f')=1\) and the diagonal quotient is discrete. This allows continuity to take the place of normalization.

\begin{corollary}\label{cor:continuous}
For every dense additive subgroup \(\Delta\subset\R\), restriction induces an equivalence
\[
            \I\ \simeq\ \Proj^{\Delta,\mathrm{cont}}(T(\R)).
\]
Here continuity is that of orbit maps for the topology induced by a split embedding in a finite free module.
\end{corollary}
\begin{proof}
The module topology is independent of the splitting because matrix maps are continuous. By continuity on finitely many projective generators and discreteness on the diagonal, the kernel of the diagonal action is open in \(\Delta\). Every interval about zero in \(\Delta\) generates \(\Delta\). Indeed, for any element, subdivide the segment from zero to it and approximate the division points by elements of \(\Delta\) so that successive differences lie in the interval. The whole action is therefore normalized.

Conversely, the action attached to a descent datum is continuous by \eqref{eq:shiftfunctor} and the estimate for moving a letter.

To prove descent for a normalized action, fix \(u\ne0\) in \(\Delta\). Let \(F\) be the union of the \(u\Z\)-orbits meeting the finite support of \(E,A_u\). There exists \(v\in\Delta\) moving that support off \(F\). Indeed, \(\Delta/u\Z\) is infinite by density, and each pair of letters rules out at most one class.

The direct construction for two generators in \S\ref{sec:directcomparison} now applies using \(v\) in place of \(v^n\). It needs only commutation and disjointness, so \(u\) and \(v\) need not be independent. Uniqueness for the infinite cyclic subgroup generated by \(u\) recovers the given action on all of \(\Delta\) and proves full faithfulness.
\end{proof}

\section{Frobenius and specialization at finite primes}\label{sec:spec}

The two shifts recover descent on the Kottwitz gerbe. They do not specify a place. We now compare \(T_\Q\) with the local coefficient fields. A homomorphism to a coefficient field determines a fibre. An identity relating a shift to Frobenius equips this fibre with a semilinear operator. It remains to identify the resulting tensor functor.

We first treat the rational labels, for which valuations give a natural rule for the shifts. We then compare this rule with the logarithmic translation suggested by the norm coordinate in Scholze's lectures. The two rules give the same return at \(p\) on the chosen orbit. We shall prove that no continuous specialization equivariant for real translation can satisfy the full rational valuation rule.

\subsection{Simultaneous specializations}
At a prime \(p\) we can require that the single shift by \(p\) act as Frobenius, or that every shift by \(a\) act as the power of Frobenius given by \(\ord_p a\). Both conditions leave the slope map to be determined.

Recall that \(\Lambda=\Q_{>0}^{\times}\), that \(T=T(\Lambda)\), and that \(B\) is the ring for one index. The map \(\e:T\to B\) identifies all indices. Write \(M(W)=M_\Lambda(W)\) for the module in \eqref{eq:models}.

At a finite prime \(p\) put \(l_p=\unr\), with Witt Frobenius \(\vphi_p\), and write \(\cL_p\) for Kottwitz's localization. The map \(a\mapsto p^{\ord_p a}\) on indices induces a ring map \(r_p:T\to T_p^{\mathrm{sh}}\), where \(T_p^{\mathrm{sh}}=T(p^\Z)\). It keeps the positions \(p^j\) and identifies all others with one of them.

\begin{theorem}[Specialization of the shifts]\label{th:specialize}
For the countable presentations of \S\ref{sec:frames} there exist homomorphisms \(\psi_p:T\to\unr\), integral at almost all \(p\) on each element of \(T\), such that
\begin{equation}\label{eq:locintro}
 \psi_p\tau_a=\vphi_p^{\ord_p a}\psi_p,\qquad
 \mathcal L_p(W)\simeq
 \bigl(\unr\otimes_{T,\psi_p} M(W),\,\vphi_p\otimes U_p\bigr)
\end{equation}
for every \(a\in\Lambda\) and \(W\in\I\). The isomorphisms are tensor natural. The maps can be chosen with \(\ker\psi_p=\ker r_p\) at all primes.

If the first equality is required only for \(a=p\), all the maps can instead be chosen injective, with the same specialization and integrality properties.
\end{theorem}

Proposition~\ref{prop:factor} shows that the first equality for all \(a\) forces every such \(\psi_p\) to factor through \(r_p\). Thus the asserted kernels are the smallest possible.

To see why a kernel occurs, put a nonconstant \(b\in B\) in position \(a\) and denote the result by \(b_a\). The full valuation rule kills \((b_2-b_1)(b_3-b_1)\) at every prime. Indeed at least one of \(2,3\) has valuation zero there. We will see that this product is nonzero in \(T\).

The full rule thus determines a quotient of the ring. As the point of this quotient varies, one obtains every \(\Q\)-linear symmetric tensor functor to \(p\)-adic isocrystals up to isomorphism (Theorem~\ref{th:orbits}). Proposition~\ref{prop:slopes} describes their possible slope maps. Our construction will separate the choice of a functor from the choice of frames for it.

At infinity the square of a conjugate-linear operator records only the parity of the grade. There we recover the integer grading by varying the comparison.

\subsection{Specialization at a frame}
For \(S=\Lambda\) or \(p^\Z\) use the module \(M_S\) from \eqref{eq:models}. Recall from \S\ref{sec:local} that \(\omega_v\) gives the underlying \(l_v\)-space of \(\cL_v\), with \(\vphi_v\)-semilinear automorphism \(\Phi_v\). At infinity \(l_\infty=\C\) and \(\vphi_\infty\) is complex conjugation. Extend \(\omega_v\) to ind-objects and put \(C_v=\omega_v(C)\).

First we need points of the algebra \(C_v\). Each block of the frame algebra becomes a polynomial algebra localized by one nonzero polynomial. Indeed, before localization the block is the symmetric algebra on the span of its variables. The product of the Laurent variables, or the determinant, spans an invertible subobject of that symmetric algebra. Applying the tensor functor preserves these constructions. Since \(l_v\) is infinite, each block has \(l_v\)-points. We may choose the points of different blocks independently.

The choice at one index then determines the choices on its orbit. Fix a shift \(h\) acting freely with infinite orbits on \(S\). Choose a point \(e_s:C_v\to l_v\) at one representative of each orbit and extend in both directions by
\begin{equation}\label{eq:point}
                e_{hs}=\vphi_v e_s\Phi_v^{-1}.
\end{equation}
The right side is \(l_v\)-linear since the two scalar twists cancel. Tensoring these evaluations gives \(e:\omega_v(R(S))\to l_v\) with \(e\tau_h\Phi_v=\vphi_v e\).

To evaluate elements and sections we use the tensor unit \(\one\). An element of \(T(S)\) is a morphism \(\one\to R(S)\). Applying \(\omega_v\) and evaluating gives a ring map \(\psi:T(S)\to l_v\) with \(\psi\tau_h=\vphi_v\psi\). Evaluating a section of \(M_S(W)\) in the same way gives a tensor natural isomorphism
\begin{equation}\label{eq:fibres}
 \eta_e:l_v\otimes_{T(S),\psi} M_S(W)\xrightarrow{\ \sim\ }\omega_v(W),
     \qquad
 \eta_e(\vphi_v\otimes U_h)=\Phi_v\eta_e .
\end{equation}
Indeed, for \(m:\one\to R(S)\otimes W\) its image is \((e\otimes1)\omega_v(m)(1)\). The operator identity follows from \eqref{eq:point}. For invertibility apply \(\omega_v\) to \eqref{eq:mult} and base change along \(e\).

\proofstep{The grade at infinity}Take \(h=2\) on \(\Lambda\). For any \(z>0\), scale each \(e_s\) by \(z^m\) on the component of grade \(m\). This preserves \eqref{eq:point} since \(z\) is real and the operator preserves the grading. The new list \(e(z)\) gives the same \(\psi\), since the elements of \(T\) have grade zero.

In \eqref{eq:fibres} a component of grade \(m\) of \(\omega_\infty(W)\) pairs with coefficients of grade \(-m\). Thus \(\eta_e^{-1}\eta_{e(z)}\) acts by \(z^{-m}\) on the corresponding component of the fibre. For any one \(z\ne1\) these eigenvalues are pairwise distinct. This second comparison recovers the full integer grading.

\proofstep{The valuation rule at \(p\)}Take \(h=p\) and \(S=p^\Z\). Precompose \(\psi\) with \(r_p\). The identity \eqref{eq:fibres} still holds for \(M(W)\), since base change along any map of nonempty index sets sends \(M_S(W)\) to the corresponding module by \eqref{eq:mult}. In this case all shifts act through the valuation on the base ring.

Conversely, the valuation rule forces the frames at two indices of the same valuation to agree. Their difference is an automorphism of a fibre functor. To prove that it is trivial we need the vanishing result of \S\ref{sec:coherence} for the whole band.

\begin{proposition}\label{prop:factor}
Any homomorphism \(\psi_p:T\to l_p\) satisfying the shift identity in \eqref{eq:locintro} satisfies
\[
           \psi_p=\psi_p i_p r_p ,
\]
where \(i_p:T_p^{\mathrm{sh}}\to T\) is induced by inclusion.
\end{proposition}
\begin{proof}
\proofstep{On the fibres}Specialization gives a fibre functor \(\omega\) over \(l_p\) with an isomorphism \(\vphi_p^*\omega\simeq\omega\) induced by \(U_p\). Its tensor automorphism group over \(l_p\) is canonically \(D_X\) after scalar extension. Indeed this holds locally for the gerbe of fibre functors, and changing the trivialization conjugates the band by an element of the band. Such conjugation is trivial since the band is commutative.

Consequently the displayed isomorphism acts on tensor automorphisms by scalar Frobenius. The commuting automorphisms form
\[
             D_X(l_p)^{\vphi_p}=D_X(\Q_p)=1
\]
by Lemma~\ref{lem:aut}. If \(\ord_p a=0\), the maps \(1\otimes U_a\) are linear on the fibre and commute with \(\vphi_p\otimes U_p\). They are therefore identities.

\proofstep{From fibres to coefficients}For each finite subobject \(W\subset C\), insertion in slot \(s\) gives a morphism \(W\to R(\Lambda)\). By duality it is an element \(j_s\) of \(M(W^\vee)\). Its translate \(j_{as}\) has the same image on the fibre for \(\ord_p a=0\). In particular \(j_s\) and \(j_{p^{\ord_p s}}\) have equal images.

Take \(f\in T\), supported in a finite set \(S_0\) of distinct slots. Choose finite subobjects \(W_s\subset C\) such that \(f\) lies in the image of \(\bigotimes_{s\in S_0}W_s\to R(\Lambda)\). This map is injective, so \(f\) lifts to a morphism \(\one\to\bigotimes_s W_s\).

Contracting the lift against the tensor of the \(j_s\) gives \(f\). Replacing each \(j_s\) by \(j_{p^{\ord_p s}}\) gives \(i_pr_pf\). If two positions now coincide, the contraction multiplies their contributions in that slot. The equality after specialization follows by tensor compatibility.
\end{proof}

\subsection{The kernel and the control of denominators}
We have proved the forced factorization. It remains to avoid any additional kernel while controlling denominators as \(p\) varies. We treat these conditions in this order because the first can be achieved inside any prescribed open balls. This leaves us free to use the balls for the integrality condition.

An open ball in the space of points of a block is taken in coordinates on its polynomial generators. We can always shrink the ball so that the denominator and its inverse are bounded throughout it.

\begin{lemma}\label{lem:dense}
Let \(S=\Lambda\) or \(p^\Z\). Prescribe a nonempty open ball in every block for each initial point of \eqref{eq:point}, with \(v=h=p\). The resulting evaluations separate the elements of \(l_p\otimes_\Q T(S)\). One evaluation can be chosen injective on \(T(S)\).
\end{lemma}
\begin{proof}
For distinct integers \(j_1,\ldots,j_r\) the tuples
\[
                (\vphi_p^{j_1}x,\ldots,\vphi_p^{j_r}x)
\]
for \(x\) in any open ball in \(l_p\) are Zariski dense over \(l_p\). Indeed, the automorphisms are distinct and linearly independent as functions. Choose \(r\) arguments giving an invertible evaluation matrix. Scale them by a common power of \(p\) so that all integral linear combinations lie in a prescribed ball about zero. The resulting tuples contain the image of \(\Z^r\) under an invertible linear map. This image is Zariski dense by interpolation. Translation proves the assertion for any ball.

On the span of the generators of each block, \(\Phi_p\) is invertible semilinear. Thus at finitely many distinct positions \(p^j s\) in one orbit, the values of the generators come from tuples of the indicated form by invertible linear changes, one at each position. Different blocks and different orbits vary independently. The density conclusion therefore holds in the joint space of values even if we shrink the initial open balls.

The algebra \(l_p\otimes_\Q T(S)\) embeds in \(\omega_p(R(S))\), since \(\omega_p\) preserves the inclusion of the sum of trivial subobjects. After clearing denominators a nonzero element becomes a nonzero polynomial in finitely many of the indicated positions. Its nonvanishing is open and dense in the initial coordinates. This proves separation.

For a single injective evaluation on \(T(S)\), choose a closed ball of positive radius inside each given ball. These balls are also open. Their countable product is completely metrizable. The ring \(T(S)\) is countable by \eqref{eq:ring}, so the Baire category theorem applies to all of its nonzero elements at once. The countability assertion here concerns \(T(S)\) before extension of scalars.
\end{proof}

We now control the denominators of the recurrence. Write \(W_p=W(\overline{\F}_p)\) for the ring of Witt vectors, the ring of integers of \(l_p\).

\begin{lemma}\label{lem:good}
For a fixed finite set of blocks and all but finitely many primes, one can take split coordinates in which \(\Phi_p^{\pm1}\) preserve the algebra over \(W_p=W(\overline{\F}_p)\) generated by the variables and the inverted products or determinants.
\end{lemma}
\begin{proof}
Choose one \(P_j\) containing the weights of the given blocks. Choose a finite Galois field \(M\) defining these blocks, their lifts, the action on \(P_j\) and the cocycle there. Exclude primes ramified in \(M\), the finite primes in the support of \(P_j\), primes at which a lift matrix or its inverse is nonintegral, and primes at which a cocycle coordinate fails to be a unit. These exclusions are finite by taking a basis of \(P_j\) and the finite list of lift matrices.

The remaining completions \(M_w\) lie in \(l_p\). For \(H=\Gal(M_w/\Q_p)\) we have
\[
        H^2(H,\Hom(P_j,\cO_{M_w}^\times))=0 .
\]
Indeed, as an \(H\)-set the chosen basis is a union of orbits \(H/U\). For each orbit Shapiro \cite[II, Proposition~1.11]{Mil} gives \(H^2(U,\cO_{M_w}^\times)\). Since \(U\) is cyclic, this is the group of units of \(M_w^U\) modulo norms of units of \(M_w\) \cite[II, Proposition~3.4]{Mil}. The extension \(M_w/M_w^U\) is unramified, so the norm on units is surjective \cite[III, Proposition~1.2]{Mil}.

At such a prime the local values of \(P_j\) vanish. The vanishing of the cohomology group allows us to trivialize the restricted cocycle by a cochain with unit coordinates. We may therefore compute the local functor using the trivial local cocycle and this correcting cochain.

In the split variables the operator is the lift of arithmetic Frobenius corrected by these units, with \(\vphi_p\) on the scalars. Its matrix and inverse are integral. The inverted line transforms by a unit, by the same assertion for the operator and its inverse. The tensor comparison on \(\I(P_j)\) transports this calculation to \(\cL_p\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:specialize}]
\proofstep{Simultaneous choices}Fix split generators of each block over \(\Qalg\) once and for all, and order the blocks and the primes. For every initial segment of the blocks choose the finite data of Lemma~\ref{lem:good} in these generators. Enlarge each exceptional set to include the preceding ones.

At the \(n\)-th prime take the largest segment of length at most \(n\) for which the prime is good, allowing length zero. This length tends to infinity. Indeed a specified length \(d\) works as soon as \(n\ge d\) and \(p_n\) is outside the fixed finite exceptional set for \(d\).

For those blocks take initial points congruent to the identity matrix or to the tuple of ones modulo \(p\) in the split coordinates. For the other blocks take any sufficiently small balls. Use the same ball for a given block on every orbit.

\proofstep{Integrality of a fixed element}An element \(f\in T\) involves finitely many blocks, eventually all in the good segment. Express \(f\) in the fixed split generators and the inverses of the indicated products or determinants in its slots. This uses finitely many algebraic coefficients. Enlarge the field for this fixed segment to contain them and exclude their denominators.

For a larger good segment, restrict its split comparison to the old one and compare after extension to a common splitting field. Two such tensor identifications differ by a point of the band. It acts trivially on \(f\), since the total degree is zero. Hence the same expression computes its value in the good coordinates.

On every initial ball for a good block, the coordinates are integral and the inverted polynomial is a unit. The recurrence \eqref{eq:point} preserves this property in both directions. Indeed both \(\Phi_p\) and \(\Phi_p^{-1}\) preserve the integral algebra by Lemma~\ref{lem:good}, and \(\vphi_p^{\pm1}\) preserve \(W_p\). Thus every slot evaluates integrally. This proves integrality for the given \(f\) outside a finite set independent of the choices in the balls.

\proofstep{Kernels}For \(S=\Lambda\), Lemma~\ref{lem:dense} gives the last assertion of Theorem~\ref{th:specialize}. For \(S=p^\Z\) the same lemma gives an injection of \(T_p^{\mathrm{sh}}\) into \(l_p\). Precomposing with \(r_p\) gives \eqref{eq:locintro} with precisely the asserted kernel. Necessity follows from Proposition~\ref{prop:factor}.

\end{proof}

\begin{corollary}[The simultaneous image]\label{cor:joint}
Suppose \(\ker\psi_p=\ker r_p\) for every \(p\). Identify \(\psi_p(T)\) with \(T_p^{\mathrm{sh}}\) by \(r_p\). The image of \(T\) in \(\prod_p\unr\) consists of the tuples with common diagonal \(b\in B\) and equal to the insertion of \(b\) at \(1\) for almost every \(p\).
\end{corollary}
\begin{proof}
For distinct primes \(p,q\), the map \(r_q i_p\) is the diagonal followed by insertion at \(1\). Every \(f\in T\) has \(r_p f\) equal to its diagonal at \(1\) whenever \(p\) divides none of the numerators or denominators in its support.

Conversely, if the \(f_p\) have common diagonal \(b\in B\) and eventually equal \(b\) at \(1\), the element
\[
                        b_1+\sum_p i_p(f_p-b_1)
\]
is a finite sum. Applying \(r_q\) kills each correction except the one for \(p=q\). The result is \(f_q\), proving the image assertion.
\end{proof}

This also explains the common kernel in the example following Theorem~\ref{th:specialize}. For a nonconstant \(b\in B\) the factors \(b_2-b_1\) and \(b_3-b_1\) are nonzero by independence of the split tensor factors. Their product is nonzero since \(T\) is a domain, and belongs to every \(\ker r_p\).

\subsection{Local tensor functors and changes of frame}\label{sec:orbits}

The preceding proof constructs many points realizing \(\cL_p\). We now fix an arbitrary tensor functor to local isocrystals and describe the entire set of points realizing it. We keep the conventions of \S\ref{sec:coherence}.

For \(S=\Lambda\) or \(p^\Z\) let \(\mathcal P_p(S)\) be the set of points with the prescribed return and \(\mathcal G_p(S)\) the group of changes of frame respecting it. Thus
\[
 \mathcal P_p(S)=\{\psi:T(S)\to l_p:\psi\tau_p=\vphi_p\psi\},\qquad
 \mathcal G_p(S)=\{(g_s)\in G(l_p)^S:g_{ps}=\vphi_p(g_s)\}.
\]
The right action in each factor gives an action of \(\mathcal G_p(S)\) on \(\mathcal P_p(S)\).

\begin{theorem}[Specializations and local tensor functors]\label{th:orbits}
The action is free. The assignment
\begin{equation}\label{eq:classify}
 \psi\ \longmapsto\
     \bigl[W\longmapsto
     (l_p\otimes_{T(S),\psi} M_S(W),\vphi_p\otimes U_p)\bigr]
\end{equation}
induces a bijection from the orbit set to the tensor isomorphism classes of \(\Q\)-linear strong symmetric tensor functors from \(\I\) to \(p\)-adic isocrystals. Every orbit contains a point injective on \(T(S)\).
\end{theorem}

\begin{proof}
\proofstep{The frames of a functor}Denote the functor in \eqref{eq:classify} by \(F_\psi\). Let \(F\) be a tensor functor to \(p\)-adic isocrystals with underlying functor \(\omega\) to \(l_p\)-spaces and operator \(\Phi\). This is a fibre functor. Indeed it is exact by semisimplicity, and faithful since a nonzero object has nonzero categorical dimension.

We first keep track of the comparison itself. Pairs consisting of \(\psi\) and a tensor isomorphism \(F_\psi\simeq F\) correspond to lists
\begin{equation}\label{eq:list}
            e_s:\omega(C)\longrightarrow l_p,\qquad
                         e_{ps}=\vphi_p e_s\Phi^{-1}.
\end{equation}
Given a list, tensor the maps \(e_s\) over all slots, giving \(e:\omega(R(S))\to l_p\). For \(f:\one\to R(S)\) put \(\psi(f)=e(\omega(f)(1))\). The recurrence gives \(e\tau_p\Phi=\vphi_p e\), so \(\psi\in\mathcal P_p(S)\). On \(m:\one\to R(S)\otimes V\) use the value \((e\otimes1)\omega(m)(1)\). This is tensor natural and intertwines the operators by the recurrence. It is an isomorphism after scalar extension along \(\psi\), since it is the base change along \(e\) of \(\omega\) applied to \eqref{eq:mult}.

Conversely, apply the given tensor isomorphism to the insertion maps \(j_s\) of Proposition~\ref{prop:factor}. As the finite subobjects \(W\subset C\) increase, their images give compatible functionals on \(\omega(W)\). Naturality with respect to the unit and the products \(W\otimes W'\to C\) makes them algebra maps on the union. Applying the operator identity to \(j_s\) gives \eqref{eq:list}.

To see that these operations are inverse, write any tensor in \(M_S(V)\) as a contraction of the insertions with a morphism \(\one\to(\bigotimes_s W_s)\otimes V\) over finitely many distinct slots. This recovers the original isomorphism on \(V\) and, by taking \(V=\one\), the point itself. Evaluating an insertion at a list returns the corresponding member of the list.

\proofstep{Changing the frames}The spectrum of \(\omega(C)\) is a right \(G_{l_p}\)-torsor. Indeed the torsor identity for \(C\) is a morphism of ind-objects and an isomorphism over \(\Qalg\), hence remains one under \(\omega\).

Each block is still the localization of a polynomial ring by a nonzero polynomial. The functor \(\omega\) carries the generating space to a finite-dimensional space, commutes with symmetric powers and takes the inverted line injectively into the corresponding symmetric power. Since \(l_p\) is infinite, each block has a point. Choose these independently for each orbit representative. The shift has infinite free orbits, so \eqref{eq:list} extends the choices uniquely in both directions.

For fixed \(F\) these lists form a nonempty principal homogeneous space under \(\mathcal G_p(S)\). Indeed for two lists there is a unique \(g_s\) at each index with \(e'_s=e_s g_s\), and
\[
  \vphi_p e'_s\Phi^{-1}=e_{ps}\vphi_p(g_s),\qquad
  \psi_{e'}=(\psi_e\otimes\operatorname{ev}_g)\rho,
\]
where \(\rho\) is the right coaction on \(T(S)\) in the separate factors. Hence the recurrence for \(e'\) is exactly the defining condition on \(g\).

\proofstep{Forgetting the comparison}For fixed \(\psi\) and \(F\) any two comparisons differ by a tensor automorphism of \(\omega\) commuting with \(\Phi\). The band description in Proposition~\ref{prop:factor} identifies this group with \(D_X(l_p)^{\vphi_p}=D_X(\Q_p)=1\). Thus the lists map bijectively to the points giving \(F\) up to isomorphism. The preceding formula makes this bijection equivariant, proving freeness and the orbit description.

\proofstep{Injective representatives}The operator \(\Phi\) preserves the linear span of the generators of each block, since that span comes from a finite subobject. Thus the coordinate tuples on a given orbit at finitely many distinct positions come from distinct iterates of \(\vphi_p\) by invertible linear changes. Also \(l_p\otimes_\Q T(S)\to\omega(R(S))\) is injective by exactness on trivial subobjects.

These are precisely the two inputs in Lemma~\ref{lem:dense}. For every nonzero \(f\in T(S)\), clearing denominators gives a nonzero polynomial, so the tuples on which \(f\) survives form an open dense set. Intersect these countably many sets in the product of closed balls inside the initial point domains. Any resulting list gives an injective representative in the orbit of \(F\).
\end{proof}

For \(S=p^\Z\), Proposition~\ref{prop:factor} identifies these points with the points satisfying the full valuation rule on \(T\). The change of frame is then determined at a single index.

Combining the result with \S\ref{sec:possiblevalues} describes the choices in a specialization in order. The functional \(m\) of \eqref{eq:slopes} specifies the map on weights. For this fixed map the possible tensor functors up to isomorphism form a torsor under \(L(\Q_p)\). For each such class the points form one free orbit of \(\mathcal G_p(S)\). In particular, even an injective point satisfying the single return need not give Kottwitz's slopes. With the full valuation rule the same assertion holds for a point injective on the forced quotient.

\subsection{Relations among the shifts}
We can now vary the relations between the shifts while keeping the local functor fixed. Let \(\psi:T\to l_p\) satisfy \(\psi\tau_p=\vphi_p\psi\). Its stabilizer under shifts is \(H_\psi=\{a\in\Lambda:\psi\tau_a=\psi\}\). For an integer \(n\), the identity \(\psi\tau_a=\vphi_p^n\psi\) holds if and only if \(ap^{-n}\in H_\psi\). Hence a single subgroup records all such relations.

\begin{corollary}\label{cor:return}
The subgroups \(H_\psi\) are exactly the subgroups \(H\subset\Lambda\) with \(H\cap p^\Z=\{1\}\). Every such \(\psi\) factors through \(T(\Lambda/H_\psi)\). For each \(H\) the point can be chosen to realize \(\cL_p\) and to induce an injection \(T(\Lambda/H)\hookrightarrow l_p\). If the exponent \(a\mapsto n\) is defined everywhere and is continuous for the \(p\)-adic topology on \(\Lambda\) and the discrete topology on \(\Z\), then it is \(\ord_p\).
\end{corollary}
\begin{proof}
A nonzero period \(n\) of \(\vphi_p\) on the image would put the point in the unramified extension of degree \(|n|\). Restricting to \(B\) would give a fibre functor there, contrary to Corollary~\ref{cor:points}.

Explicitly, choose the simple of value \(1/b\) at \(p\) and \(-1/b\) at another finite prime with \(b>|n|\). Its endomorphism algebra has degree \(b\) and local invariant \(-1/b\). A fibre functor would split this algebra, since its action on the fibre gives a unital map between central simple algebras of the same dimension. But the restricted invariant is \(-|n|/b\) modulo \(\Z\), which is nonzero.

Factorization follows as in Proposition~\ref{prop:factor} by choosing representatives of the cosets of \(H_\psi\). The insertions at two indices in the same coset have identical specializations. Conversely \(p\) acts freely on \(\Lambda/H\) whenever \(H\cap p^\Z=\{1\}\). Both \eqref{eq:fibres} and Lemma~\ref{lem:dense} apply to this countable set. Precompose the injection with the quotient map. No nonidentity element of \(\Lambda/H\) fixes all single-slot functions, so the stabilizer is exactly \(H\).

Finally the exponent, if defined everywhere, is a homomorphism by nonperiodicity and takes \(p\) to \(1\). Its kernel on the \(p\)-adic units contains a congruence subgroup by continuity, so its image there is finite and hence zero. Writing \(a\) as a unit times \(p^{\ord_p a}\) gives the result.
\end{proof}

\subsection{A shift-stable integral form at all primes}
Theorem~\ref{th:specialize} controls denominators separately for each element. We now construct one integral form that works at every prime and for all shifts at once.

By a shift-stable integral form we mean a shift-stable subring \(\mathcal T\subset T\) with \(\Q\otimes_\Z\mathcal T=T\). To make the return a lift of Frobenius, we must make the difference between the return and the \(p\)-th power divisible by \(p\). Accordingly let \(A_p\) be the smallest subring of \(l_p\otimes_\Q T\) containing \(W_p\otimes_\Z\mathcal T\) and closed under
\[
       \delta(x)=\frac{\Phi(x)-x^p}{p},\qquad \Phi=\vphi_p\otimes\tau_p .
\]
Put \(R_p=A_p/pA_p\). The maps \(\Phi^{\pm1}\) preserve the initial ring and commute with \(\delta\), so \(\Phi\) is an automorphism of \(A_p\). Its reduction is Frobenius. Thus \(R_p\) is perfect, meaning that its Frobenius is bijective. Write \(W(R_p)\) for its ring of \(p\)-typical Witt vectors.

For a perfect \(p\)-complete \(\delta\)-ring, reduction modulo \(p\) and Witt vectors are inverse constructions \cite[Corollary~2.31]{BS}. We make no completeness assumption on \(A_p\). We use the adjunction before completion and prove separation by evaluating at points.

This argument alone does not ensure that \(R_p\) is nonzero. We shall use the family of points to keep the closure under \(\delta\) from inverting \(p\).

\begin{corollary}\label{cor:integral}
There exists a single such \(\mathcal T\) for which \(A_p\) is \(p\)-adically separated, \(R_p\ne0\), and the natural Frobenius-equivariant map
\[
                   l_p\otimes_\Q T\longrightarrow W(R_p)[1/p]
\]
is injective for every \(p\). The two families of specializations in Theorem~\ref{th:specialize} can be chosen to factor through this map after extending coefficients.
\end{corollary}
\begin{proof}
\proofstep{A ring defined by the evaluations}Use all the lists in the balls chosen in the proof of Theorem~\ref{th:specialize} for \(S=\Lambda\), with representatives of \(p^\Z\)-orbits of valuation zero. Denote the resulting family of points by \(\mathcal E_p\). This includes the points obtained by taking the same initial frame on every orbit. Define
\[
 \mathcal T=\{f\in T:\psi(\tau_a f)\in W_p
       \text{ for every }p,\ \psi\in\mathcal E_p,\ a\in\Lambda\}.
\]
This is shift-stable by construction. For a fixed \(p\) and \(f\), valuations of these translates have a uniform lower bound. Indeed the common power of \(p\) in \(a\) only applies an isometry to the answer. The remaining shift permutes the representatives, leaving the finitely many exponents in \eqref{eq:point} unchanged. The generators and the inverted denominators at these exponents are bounded on their balls, uniformly in the representative.

At almost all primes one may take zero as the bound by Lemma~\ref{lem:good}. Clearing the finitely many remaining denominators shows that a single nonzero integer multiple of \(f\) lies in \(\mathcal T\).

\proofstep{Separation and the Witt map}Each evaluation, extended by scalars, sends the initial ring into \(W_p\) and intertwines \(\Phi\) with Witt Frobenius. As \(W_p\) is closed under the corresponding \(\delta\), the evaluation sends all of \(A_p\) into \(W_p\).

An element of \(\bigcap_{n\ge1}p^n A_p\) therefore maps to zero under every such evaluation. These evaluations jointly separate by Lemma~\ref{lem:dense}, which gives separatedness. Reduction gives unital maps \(R_p\to\overline{\F}_p\), so \(R_p\ne0\).

The adjunction for Witt vectors \cite[Remark~2.7, p.~14]{BS} lifts \(A_p\to R_p\) to a \(\delta\)-map \(A_p\to W(R_p)\). Composing it with each induced map to \(W_p\) recovers the original evaluation by the same adjunction. Now \(A_p[1/p]=l_p\otimes_\Q T\). Invert \(p\) and use separation again to prove injectivity and the asserted factorizations.
\end{proof}

The hypotheses on the evaluations matter. This construction embeds the chosen rational algebra in a Witt ring after inverting \(p\). It uses the chosen families of frames and selects no canonical lattice in a local isocrystal.

Indeed, a change of frame can destroy the factorization while leaving the local functor unchanged. In the matrix presentation take a nonzero integer multiple \(f\in\mathcal T\) of the ratio of the two determinants of the repeated member, at index \(1\). Change the first frame by a matrix of arbitrarily negative determinant valuation and extend by \eqref{eq:point}. This is a change in the orbit of Theorem~\ref{th:orbits}. It gives a value \(c=\psi(f)\) of negative valuation.

Then \(c^{-1}\in pW_p\), so \(1-c^{-1}f\) is a unit in \(W(R_p)\), being in \(1+pW(R_p)\). The extended evaluation kills it. Hence this evaluation cannot factor through the indicated Witt ring after inverting \(p\). The arithmetic of an integral form can depend on choices which are invisible on the rational category.

\subsection{The period in the norm coordinate}\label{sec:period}
The local construction so far has used only the rational indices. For the continuous action of \S\ref{sec:realindices} the role of \(p\) is different. We use the local models in Scholze's MPIM lectures to fix the coordinate. The draft is marked as unproofread \cite[p.~5]{JT}. The arguments here use the elementary norm calculation below and the sign convention proved in Lemma~\ref{lem:signlocal}.

Following \cite[Definition~3.6 and p.~26]{JT}, consider a nontrivial multiplicative norm \(v\) on a perfect field of characteristic \(p\). For \(t>0\) we have
\[
             v^t(a)=v(a)^t,\qquad v(a^p)=v(a)^p .
\]
Distinct \(t\) give distinct norms \(v^t\). In the coordinate \(x=\log_p t\), pullback by Frobenius translates by one. The quotient by Frobenius therefore has period one. With \(q=p^f\), the quotient by \(q\)-power Frobenius has period \(f\) and return \(a\mapsto a^q\).

The analogy with orbits of closed points occurs already in Connes \cite[p.~8]{Con}. Connes and Consani identify the orbit of the subgroup \(\Z[1/p]\) on the scaling site with \(\R_+^\times/p^\Z\) \cite[Lemma~5.1(i)]{CCs}. For the Tate curve they write \textquotedblleft The first factor of this decomposition is the periodic orbit \(C_p=\R_+^\times/p^\Z\)\textquotedblright\ \cite[Theorem~5, p.~27]{CC}. The logarithm identifies this quotient with \(\R/(\log p)\Z\), the same period as for rescaling the norm modulo Frobenius \cite[p.~26]{JT}.

\subsection{The local return at a prime}\label{sec:return}

We model the return by recording values on one period and extending them by Frobenius. This uses only the coefficient field and its operator. Recall that \(l_p=\unr\) and that \(\vphi_p\) denotes Witt Frobenius on \(l_p\). Let \(\cA_p\) be the ring of right-continuous step functions
\[
   f:\R\longrightarrow l_p,\qquad f(x+1)=\vphi_p f(x),
\]
with finitely many steps on compact intervals. Write \(T_hf(x)=f(x+h)\), with \(h\) in the \(x\)-coordinate. Give the ring the metric
\[
          \int_0^1\min\{1,|f(x)-f'(x)|_p\}\,dx .
\]
Right continuity makes this a metric. The topology is convergence in measure on a period. Addition is continuous. For multiplication one can bound the two fixed limiting functions on that period and discard the sets on which either difference exceeds a prescribed threshold. Translation acts isometrically since Frobenius is isometric. It acts continuously since a small change of argument affects only small intervals about the finitely many jumps.

In the next proposition, continuity means continuity of each orbit map into the projective module with its direct summand topology. Evaluation at zero is algebraic. It is discontinuous for the measure topology, as one sees from characteristic functions of shrinking intervals starting at zero, extended with period one. This matters because the natural change of basis is defined by evaluating at zero.

\begin{proposition}[The local category at a return]\label{prop:return}
Evaluation at zero with the return \(T_1\) gives a symmetric tensor equivalence
\[
         \Proj^{\R,\mathrm{cont}}(\cA_p)
                           \simeq\operatorname{Isoc}_{\Q_p}.
\]
\end{proposition}
\begin{proof}
\proofstep{The candidate change of basis}The rank of a projective module with a semilinear action is the same at all evaluations, by transitivity. For a presenting idempotent choose bases of its images on the finitely many half-open intervals on which it is constant in \([0,1)\). Extend by Frobenius. This gives a free basis and its coordinate maps over \(\cA_p\).

In this basis write the action as \(A_h(x)T_h\). Put \(P(x)=A_x(0)\) and \(B=P(1)\). The group law \(A_{h+k}(x)=A_h(x)A_k(x+h)\), together with the return condition on each matrix, gives
\[
          P(x+h)=P(x)A_h(x),\qquad P(x+1)=B\vphi_p(P(x)).
\]

\proofstep{The step function giving the change of basis}The map \(h\mapsto A_h\) is continuous in measure by applying the action to the basis vectors. For \(n\ge1\) consider the set of \(h\) for which \(A_h\) is constant on \([0,1/n)\). This set is closed. Indeed a limit in measure of constants on that interval is constant almost everywhere there, hence everywhere by right continuity.

These closed sets cover \(\R\). By Baire's theorem one contains an open interval \(J\). On \(J\), \(P(h)\) is continuous since convergence in measure of constants on a fixed interval is convergence of their values. As \(l_p\) is totally disconnected, \(P\) is constant on \(J\).

Fix \(h_0\in J\). For all sufficiently small \(x\ge0\), both \(h_0+x\in J\) and \(A_{h_0}(x)=A_{h_0}(0)\). Hence
\[
           P(h_0)=P(x+h_0)=P(x)A_{h_0}(x)=P(x)P(h_0).
\]
Thus \(P(x)=I\) on some \([0,\epsilon)\). For every \(h\), the group law now gives \(P(h+x)=A_h(x)\) there. Subdivide a compact interval into finitely many pieces of length less than \(\epsilon\). On each piece this identifies \(P\) with a translate of a right-continuous step function, proving the required regularity.

\proofstep{The inverse functor}Multiplication by \(P\) identifies the module with step sections satisfying \(u(x+1)=B\vphi_p(u(x))\). In these coordinates the action is ordinary translation, since \(P(x)A_h(x)=P(x+h)\). This is a continuous change of basis by boundedness of \(P\) and its inverse on compact intervals.

Conversely, for any \(B\in\GL_r(l_p)\) these sections give a continuous equivariant projective. Use a constant basis on \([0,1)\) extended by the indicated rule. Evaluation at zero with \(T_1\) recovers the operator \(B\vphi_p\). In these coordinates an equivariant morphism is multiplication by a translation-invariant matrix. It is therefore constant and intertwines the two returns. Pointwise tensor product gives the assertion on tensor structures.
\end{proof}

\subsection{Base change from the global frame cover}\label{sec:basechange}
To compare the logarithmic coordinates at different primes we refine the metric of \S\ref{sec:realindices}. For \(a>0\) put \(j_{a,x}(s)=\lfloor as+x\rfloor\) and use the same letter for the induced ring map. Set
\[
 d_*(f,f')=d(f,f')+\sum_{p\ \mathrm{prime}}2^{-p}
        \int_0^1 1_{\{j_{1/\log p,x} f\ne j_{1/\log p,x} f'\}}\,dx .
\]
The estimates of \S\ref{sec:realindices} apply at each frequency. Summability gives continuity of translation and the diagonal quotient remains discrete. Thus Corollary~\ref{cor:continuous} holds for \(d_*\) as well.

Choose \(e_p:T(p^\Z)\to l_p\) in the orbit realizing the prescribed tensor comparison with \(\cL_p\) in \eqref{eq:fibres}, as in Theorem~\ref{th:specialize}. Equivariance at \(p\) alone would leave this orbit undetermined. Define
\begin{equation}\label{eq:kappa}
  \kappa_p:T(\R)\longrightarrow\cA_p,\qquad
  \kappa_p(f)(x)= e_p\bigl(T(r_{x,p})f\bigr),\qquad
     r_{x,p}(s)=p^{\lfloor x+s/\log p\rfloor}.
\end{equation}
Here \(s\) denotes the logarithm of a global label.

\begin{corollary}[Specialization along a logarithmic orbit]\label{cor:logorbit}
For the metric \(d_*\), the map \(\kappa_p\) is a continuous ring homomorphism intertwining translation by \(\log t\) with translation by \(\log_p t\). On extending scalars by \(\kappa_p\), the equivalence of Corollary~\ref{cor:continuous} for \(\Delta=\R\) followed by that of Proposition~\ref{prop:return} induces \(\cL_p\) up to tensor isomorphism.
\end{corollary}

\begin{proof}
Finite support gives the step condition and \(e_p\tau_p=\vphi_p e_p\) gives the return condition. Each substitution is a ring map. Shifting \(s\) by \(\log t\) translates \(x\) by \(\log_p t\). On a period, two inputs give the same output wherever their substitutions at the added frequency agree. The measure of the set of disagreement is therefore at most \(2^p d_*(f,f')\).

On the scalar extension the action for a local displacement \(h\) is \(T_h\) on the first factor and the global translation by \(h\log p\) on the second. The intertwining relation makes it well defined. Its continuity follows on elementary tensors from continuity of both actions and of \(\kappa_p\), and hence on finite sums.

At zero the composite of \(\kappa_p\) with the inclusion of labels \(p^\Z\) and evaluation is \(e_p\), since \(r_{0,p}(n\log p)=p^n\). The module attached to an object is obtained by extension from these labels by \eqref{eq:models} and \eqref{eq:mult}. Hence its return is the one in \eqref{eq:fibres}.
\end{proof}

In particular, a global translation by \(\log t\) makes an integral return in the \(p\)-coordinate precisely when \(t\in p^\Z\). This is a statement about the coordinate. An individual evaluation may have additional symmetries.

For example, the labels \(2,3,6\) translate the \(p\)-coordinate by \(\log_p2,\log_p3,\log_p2+\log_p3\), respectively. Only the first gives an integral return at \(2\) and only the second at \(3\). A transcendental positive \(t\) gives no integral return anywhere.

The grid and the valuation of a rational index have different continuity properties. The label \(4\) has \(3\)-adic valuation zero, whereas \(r_{0,3}(\log4)=3\). The positive rationals of \(p\)-adic valuation zero are dense in the positive reals. Indeed one can approximate any positive number by fractions with large denominator prime to \(p\) and move the numerator by at most one to avoid multiples of \(p\).

In fact the incompatibility holds already at the point \(x=0\). Suppose a continuous unital homomorphism \(\alpha:T(\R)\to\cA_p\) intertwines the real translations as in Corollary~\ref{cor:logorbit}. Suppose also that on the rational labels the evaluation of \(\alpha\) at zero is invariant under every shift by \(a\in\Lambda\) with \(\ord_p(a)=0\). For \(f\in T(\Lambda)\), applying this to \(\tau_b f\) for \(b\in\Lambda\) gives
\[
  \alpha(\tau_a f)(\log_p b)=\alpha(f)(\log_p b).
\]
Here we embed the rational labels by the logarithm. Right continuity and density give equality of the two sections. Hence \(\alpha(f)\) is invariant under a dense subgroup of translations, and therefore constant. The return condition puts its value in \(\Q_p\). Restriction to one index would give \(B\to\Q_p\), contrary to Corollary~\ref{cor:points}. In particular the rational valuation rule cannot extend to this continuous action.

\subsection{Specializations with the prescribed slopes}\label{sec:meaning}
\proofstep{The operator on the fibre}A period of length \(\log p\) tells us when to compare two fibres. We still need the comparison itself. Write \(\vphi_p\) for Witt Frobenius. On a rank-one \(p\)-adic space the operators \(\vphi_p\) and \(p^a\vphi_p\), \(a\in\Z\), have the same semilinearity. Their slopes are \(0\) and \(a\). Changing the slope of a global line at this prime alone violates the mass law as soon as \(a\ne0\).

One might expect tensor functoriality to remove this ambiguity. Proposition~\ref{prop:slopes} describes exactly what it removes. If we ask for a tensor functor on the entire category, the changes on different weights all have to come from one functional \(m\) in \eqref{eq:slopes}. But we can take any such functional at one prime \(p\) and the standard functors elsewhere. Every object still has nonzero slopes at only finitely many places.

For example, take \(m\) to be evaluation of the invariant function at one geometric infinite place. On the line with weight \(1_p-1_\infty\), the grade is constantly \(-2\). The slope at \(p\) therefore becomes \(1-2=-1\).

Theorem~\ref{th:orbits} realizes each of these functors by a specialization of the same ring of shifted frames. The ambiguity has a precise description in terms of the local comparison group \(L(\Q_p)\) of \S\ref{sec:limone}.

\begin{corollary}[Specializations with the prescribed slopes]\label{cor:standardorbit}
Fix a finite prime \(p\) and either countable frame cover of \S\ref{sec:frames}. Consider the action of \(\mathcal G_p(\Lambda)\) on the points \(\psi:T_\Q\to l_p\) with \(\psi\tau_p=\vphi_p\psi\), as in \S\ref{sec:orbits}. The orbits for which the specializations of \(M(Y_H)\) satisfy \eqref{eq:onebound} along a cofinal sequence are classified by \(L(\Q_p)\), with the orbit of \(\cL_p\) as origin.
\end{corollary}

\begin{proof}
By Theorem~\ref{th:twoshifts} the point gives a functor on the entire category, using the unique extension of the two shifts to obtain \(U_p\). Theorem~\ref{th:orbits} identifies orbits with tensor isomorphism classes of such functors. Theorem~\ref{th:detect} identifies the indicated classes with those inducing the standard map on weights. Proposition~\ref{prop:classify} identifies these classes with \(L(\Q_p)\).
\end{proof}

The continuous return of Corollary~\ref{cor:logorbit} and the rational shift rule of \eqref{eq:locintro} give two ways to realize the origin. Logarithmic translation specifies a period, whereas the rule \(a\mapsto\ord_p(a)\) forces a quotient of the coefficient ring. In either description the choice of specialization determines the functor.

For a single place the two vanishing conditions of \S\ref{sec:vanish} on the quaternion objects imply \eqref{eq:onebound}. For all places together Corollary~\ref{cor:measure} uses the two families of degree-four algebras. It requires the determinants of the individual labelled \(E_w\)-factors, finite support and the minimum height condition. Either criterion gives the prescribed values in its range. Even after the local functors have been specified up to isomorphism, Theorem~\ref{th:glue} gives a global ambiguity containing \(\widehat{\Z}/\Z\).

\proofstep{Recovering the maps}Correct values leave two further questions. For a fixed local target we must still compare the functors, as in Proposition~\ref{prop:classify}. In the other direction, to compute global maps from local images we would need to recover the geometric weight labels that localization has forgotten.

Appendix~\ref{sec:equalcolumns} gives two rank-four simples with identical local images everywhere and no nonzero global map between them. The construction of \S\ref{sec:realizing} retains the labels throughout. It evaluates a global map by the actions of the labelled algebras and by contractions before taking any local image. Proposition~\ref{prop:finitebundles} describes the bundles needed for these operations.

\subsection{The geometric realization problem}\label{sec:outlook}
The preceding distinctions give two concrete questions for a proposed construction of absolute shtukas. We explain them with reference to two Hexagon preprints and the guide to the arithmetic tensor curve in the OpenAI repository. We use these dated texts as proposals. No result depends on them. Our deductions below concern our own construction.

\proofstep{The coefficients at a return}The guide \cite[p.~2]{OAI} distinguishes the motion of the positions from the group action, writing \textquotedblleft On the presheaf \(Y\) of positions, time translation commutes with the action of a compact group\textquotedblright. Le Blanc's model \cite[Theorem~1.1, p.~3]{LB} is an inverse limit of big Witt rings with commuting actions. In that model \(U_s=\eta(s)^{-1}\psi_s\), where \(\psi_s\) is the power operator. The theorem concerns \textquotedblleft the coordinate ring of the fixed scheme of \(U_s\)\textquotedblright\ for \(s>1\).

For the ring \(T=T_\Q\) in \eqref{eq:affineoverview}, a return to a position can act nontrivially on its coefficients. Let \(\tau_p\) be the shift by \(p\) and \(\psi_p:T\to\unr\) a specialization as in \eqref{eq:locintro}. The identity \(\psi_p\tau_p=\vphi_p\psi_p\) gives a semilinear point over \(\unr\).

If in addition \(\psi_p\tau_p=\psi_p\), then every element of the image is fixed by \(\vphi_p\). Hence \(\psi_p\) takes values in \(\Q_p\). The vector bundles \(M(W)\) of \S\ref{sec:weights} would give a tensor functor on the ordinary scheme \(\Spec T\) with a \(\Q_p\)-point, contrary to Corollary~\ref{cor:points}. At \(2\) it already contradicts \(x^2+y^2=-1\) on the quaternion conic. We draw no conclusion about Le Blanc's fixed scheme.

\proofstep{The image of cohomology}Kadiwar's stated starting point is \textquotedblleft For a smooth proper scheme over an integer open we give a single diagram of integral cohomology complexes\textquotedblright\ \cite[abstract]{Kad}. For each prime \(\ell\), the corresponding column gives integral \'{e}tale cohomology away from \(\ell\) in the derived category. At each good prime \(p\) the diagonal gives the crystalline complex with Frobenius. The filtered realization is algebraic de Rham cohomology with its Hodge filtration \cite[Theorem~1.1(1)--(3)]{Kad}.

For the rational question in the reverse direction, \S\ref{sec:reconstructav} starts with an arbitrary cyclic presentation. Under the weight and support hypotheses of Theorem~\ref{th:abelian} the relation with complex conjugation determines whether the presentation corresponds to an abelian variety up to isogeny. It also recovers the multiplicities. A slope polygon alone cannot decide this.

The construction does not choose an integral lattice at a bad prime. Appendix~\ref{sec:examples} gives two integral forms of the same rational presentation with different behaviour at \(2\). Thus the passage from a rational object to integral cohomology requires further data.

The problem of constructing the space in Expectation~9.6 remains. In an ordinary scheme the preceding calculation separates the existence of splitting bundles, the gluing of their line classes and the comparison of their frames. We do not know a geometric analogue of \eqref{eq:pic} on the proposed local charts. Nor have we constructed the charts or a theory of modifications. The sections with a return in \S\ref{sec:return} come from suspending a field automorphism and leave the analytic structure open.

\clearpage
\appendix
\makeatletter
\def\toclevel@appendix{0}
\def\toclevel@section{0}
\def\toclevel@subsection{1}
\makeatother
\section{Arithmetic of the cyclic and frame presentations}\label{sec:examples}

A cyclic presentation retains three kinds of data that can disappear under comparison. Passing to the rational category forgets the integral form. Restricting the weight lattice can make distinct global descent classes locally indistinguishable. Even for a fixed global class, localization collects different weights into one slope space.

We first compute integral forms for the frame covers of \S\ref{sec:frames} and the elliptic curve of \S\ref{sec:elliptic}. The projectors for the tensor square of \S\ref{sec:four} give a second instance of the dependence on a lattice. Next we compute the ambiguity of descent on an augmentation lattice. Finally we give two families with the same local images, first among simple objects and then among the objects of \S\ref{sec:ordinary}.

\subsection{Integral forms from the valuations of monomials}\label{sec:valuations}
First consider one Laurent presentation over a finite Galois splitting field \(K\). Write \(N\) for the lattice of exponents of total weight zero and \(Z^n\) for its monomials. The rational ring is \(K[N]^{\Gal(K/\Q)}\) with the action of \eqref{eq:laurent} on weight zero. Fix a prime \(p\).

Suppose a rational specialization to \(l_p\) is given. Choose an embedding of \(K\) in \(\overline{\Q}_p\) and extend scalars to evaluate \(K[N]\) in \(l_p K\). We write \(v_p\) for the valuation there, normalized by \(v_p(p)=1\), and \(\nu(n)\) for the valuation of the image of \(Z^n\). This is an additive function on \(N\).

\proofstep{The coefficientwise integral form}Suppose the Galois action preserves \(\cO_K[N]\) and its monomials up to units. Then the specialization is integral on the invariant subring of \(\cO_K[N]\) if and only if \(\nu=0\). Sufficiency follows term by term. For necessity, each monomial and its inverse satisfy monic orbit polynomials with integral invariant coefficients. Thus both values are integral, and each is a unit.

\proofstep{Adjusting the coefficients}More generally, for a given rational point keep the invariant sums \(\sum_n c_n Z^n\) for which
\begin{equation}\label{eq:valuationform}
                 c_n\in\cO_K,\qquad v_p(c_n)+\nu(n)\ge0
                       \quad\text{for every }n .
\end{equation}
We use \(v_p(0)=+\infty\). Additivity of \(\nu\) and the valuation inequality prove closure under multiplication and addition. Each term evaluates integrally. If the shifts permute the monomials and preserve \(\nu\), the form is shift-stable. It agrees with the coefficientwise integral form after inverting \(p\), since a sufficiently high power of \(p\) clears the finitely many inequalities for any given sum.

This construction depends on a point. It gives a sufficient divisibility condition on each term separately and does not use possible cancellations. The following calculation shows why the adjustment can be necessary.

\subsection{The quaternion of discriminant two}
Return to the object of \S\ref{sec:elliptic}. Its weight \(\lambda\) takes the values \(1/2,-1/2\) at \(2,\infty\) and zero elsewhere. For \(P=\Z\lambda\) take \(K=\Q(i)\) with conjugation \(\sigma\) and \(u_\lambda=-2\). Since \(2=N_{K/\Q}(1+i)\), the cyclic algebra \((K/\Q,\sigma,-2)\) is Hamilton's algebra. Solving the intertwining equation gives the following operator and its commutant.
\[
           F=\smat{0}{-2}{1}{0}\sigma,\qquad
           \End(S_\lambda)=
              \left\{\smat{a}{-2\bar b}{b}{\bar a}:a,b\in K\right\}.
\]
This simple object has slope \(1/2\) at \(2\), slope zero at every odd prime and real grade \(-1\). Its tensor square is four copies of the line of weight \(2\lambda\). Dividing \(F\) by \(1+i\) changes the square to \(-1\), since \(F\) conjugates the denominator on its second application. This square records only the parity of the real grade. We retain the full grading separately in the descent calculation.

The choice \(K=\Q(i)\) gives a second affine chart. Its projective completion has the same quaternion class as the conic of \S\ref{sec:elliptic}. Here the removed point of degree two is defined over \(\Q(i)\). In that section it was defined over \(\Q(\sqrt{-2})\).

\proofstep{The frame variables}At a single index the Laurent frame has variables \(X,Y\) of weight \(\lambda\), with lift \(\sigma(X)=Y,\ \sigma(Y)=-X\). If \(z=X/Y\), then \(\sigma(z)=-z^{-1}\). The invariants \(x=(z-z^{-1})/2\) and \(y=i(z+z^{-1})/2\) satisfy \(x^2+y^2=-1\). They generate the invariant ring because \(z=x-iy\) and \(z^{-1}=-x-iy\) after extension to \(K\).

At each index \(s\in\Lambda\) write \(X_s,Y_s\) for the corresponding pair. The weight of a monomial is the sum of all its exponents times \(\lambda\). Thus \(N\) is the lattice of finitely supported exponent lists of total sum zero. Write \(T^\lambda=K[N]^\sigma\) for the ring at this stage.

Choose a basis \(w_1,w_2\) with corrected lift \(w_1\mapsto-w_2,\ w_2\mapsto w_1\). The lift interchanges \(X_1^{-1}w_1\) and \(-Y_1^{-1}w_2\). Thus the two invariant vectors
\[
    m_1=X_1^{-1}w_1-Y_1^{-1}w_2,\qquad
    m_2=i(X_1^{-1}w_1+Y_1^{-1}w_2)
\]
give a basis over \(T^\lambda\) by descent. For \(a\in\Lambda\) put \(D=X_1/X_a,\ D'=Y_1/Y_a\). The shift multiplies the two interchanged vectors by \(D,D'\), respectively. In the invariant basis the matrix of \(U_a\) is
\begin{equation}\label{eq:rotation}
 \begin{pmatrix}\eta&-\zeta\\ \zeta&\eta\end{pmatrix},
      \qquad  \eta=(D+D')/2,\qquad \zeta=i(D'-D)/2 .
\end{equation}
Its determinant is \(DD'\). In the next two calculations we assign values to \(X_s,Y_s\) to evaluate the ratios. Only monomials of total degree zero are elements of \(K[N]\).

\proofstep{At \(3\)}Take all \(X_s\) equal to a primitive eighth root \(z_0\in W_3\) and all \(Y_s=1\). Then \(\vphi_3(z_0)=z_0^3=-1/z_0\) and \(\vphi_3(i)=-i\). Thus on degree zero Frobenius acts as the indicated lift. The invariants take values in \(\Q_3\), and all monomials have valuation zero. Both ratios \(D,D'\) are \(1\), so \eqref{eq:rotation} gives the trivial rank-two isocrystal.

\proofstep{At \(2\)}First require each coefficient of the Laurent polynomial to lie in \(\Z[i]\). For this integral form there is no map
\[
             T^\lambda\cap\Z[i][N]\longrightarrow W_2
                \quad\text{intertwining }\tau_2\text{ with }\vphi_2 .
\]
Indeed such a map extends rationally and then, by scalar extension, to \(K[N]\to l_2(i)\). By \S\ref{sec:valuations}, every monomial has unit value. The orbit polynomials here are quadratic since conjugation interchanges the variables up to signs.

Write a bar for conjugation over \(l_2\) and \(\phi\) for the extension of \(\vphi_2\) fixing \(i\). Denote the values of \(X_1/Y_1\) and \(X_2/X_1\) by \(z\) and \(a\). Conjugation sends the first ratio to its negative inverse and the second to \(Y_2/Y_1\). Since the shift sends \(X_1/Y_1\) to \(X_2/Y_2\), we have
\[
                   z\bar z=-1,\qquad \phi(z)/z=a/\bar a .
\]
The integers of \(l_2(i)\) are \(W_2[i]\) by Eisenstein applied to \(1+i\). Conjugation is trivial modulo \(2\). Since \(a\) is a unit, the second equality gives \(\phi(z)=z\bmod 2\). Write \(z=c+di\). Both coefficients reduce to \(\F_2\), the fixed field of Frobenius on the residue field of \(W_2\). Their squares are \(0\) or \(1\bmod4\). No sum of two such squares is \(-1\bmod4\), contradicting \(c^2+d^2=-1\).

\proofstep{Computing the required divisibility}We construct a rational specialization to \(l_2\), calculate its monomial valuations in \(l_2(i)\), and apply \eqref{eq:valuationform}. Let \(\omega\in W_2\) be a primitive cube root of unity and set
\[
 u=\omega-\omega^2,\quad z=\omega+i\omega^2,\quad
 A=(-1+iu)/2,\quad A'=\bar A .
\]
Since \(\omega^2+\omega+1=0\) and \(\phi(\omega)=\omega^2\), we have \(u^2=-3,\ \phi(u)=-u,\ z\bar z=-1\) and
\[
                  AA'=-1/2,\qquad A/A'=\phi(z)/z=-2+iu.
\]
At \(s\in\Lambda\) with \(j=\ord_2 s\), set \(X_s=a_j,\ Y_s=b_j\), where
\[
       a_0=z,\quad b_0=1,\quad
       a_{j+1}=\phi^j(A)a_j,\quad b_{j+1}=\phi^j(A')b_j .
\]
The initial values satisfy \(\bar a_0=\bar z b_0\) and \(\bar b_0=-\bar z a_0\). Conjugating the recurrence then gives \(\bar a_j=\bar z b_j,\ \bar b_j=-\bar z a_j\) for every \(j\). Thus conjugation agrees with the prescribed lift up to a common factor \(\bar z\), which cancels in total degree zero.

Likewise \(A/A'=\phi(z)/z\) gives \(a_1/\phi(a_0)=b_1/\phi(b_0)=A'\). Each quotient is unchanged on passing to the next index by the recurrence. Hence \(a_{j+1}/\phi(a_j)=b_{j+1}/\phi(b_j)=A'\) for every \(j\in\Z\), and \(\tau_2\) induces \(\vphi_2\).

Conjugation preserves valuations and \(AA'=-1/2\), so both \(A\) and \(A'\) have valuation \(-1/2\). The initial values have valuation zero. Thus both coordinates at \(s\) have valuation \(-j/2\).

For \(n\in N\) denote the exponents of \(X_s,Y_s\) by \(n_{X,s},n_{Y,s}\). Thus \(\nu(n)=-\tfrac12\sum_s(\ord_2 s)(n_{X,s}+n_{Y,s})\). In \(\Z[i]\) half-integral valuations occur, for instance \(v_2(1+i)=1/2\). To state a sufficient condition using powers of the rational prime \(2\) alone, round the required exponent up. Take the coefficient of this monomial in
\[
   2^{\,\max(0,\lceil \sum_s(\ord_2 s)(n_{X,s}+n_{Y,s})/2\rceil)}\Z[i].
\]
This implies \eqref{eq:valuationform}. The exponent is subadditive and shift invariant because \(n\) has sum zero. The resulting subring admits an integral point at \(2\) and agrees with the first form after inverting \(2\).

To read off the operator, substitute \(a=2\) in \eqref{eq:rotation}. We obtain \(D=A^{-1}=1+iu,\ D'=(A')^{-1}=1-iu\), so
\[
       \Phi_2=\smat{1}{-u}{u}{1}\vphi_2,\qquad
       \smat{1}{-u}{u}{1}\smat{1}{u}{-u}{1}=-2I .
\]
Thus \(\Phi_2^2=-2\vphi_2^2\), giving the required slope \(1/2\). The two integral forms have the same rational presentation, yet only the second admits the indicated integral specialization at \(2\).

\subsection{The integral endomorphisms of the curve in characteristic two}\label{sec:fullorder}
Let \(C\) be the curve \(y^2+y=x^3\) over \(\F_2\) of \S\ref{sec:elliptic}. Write \(\pi\) for its Frobenius and \(r(x,y)=(\omega x,y)\) for the automorphism given by a primitive cube root of unity \(\omega\in\F_4\). Recall the identification with Hamilton's algebra in which \(d=1+2r\) maps to \(i+j+k_0\) and \(\pi\) to \(j-i\), with \(k_0=ij\). Over a finite extension where all endomorphisms are defined, Waterhouse \cite[Theorem~4.2(1), pp.~538--539]{Wat} gives maximality for a supersingular elliptic curve. We determine the order under this particular identification.

We claim that \(A=\Z[r,\pi]\) has index three in \(\End_{\overline{\F}_2}(C)\) and that
\begin{equation}\label{eq:integral}
        1,\quad r,\quad\pi,\quad h=\frac{d-(2+r)\pi}{3}
\end{equation}
is a basis of the full order.

\proofstep{Divisibility}To check divisibility by three, work on the group \(C[3]\) of points killed by \([3]\). There \(\pi^2=1\), so the image of \(1+\pi\) lies in \(C(\F_2)\). The three points of \(C(\F_2)\) are fixed by \(r\). Modulo three the numerator in \eqref{eq:integral} equals \((1-r)(1+\pi)\), so it kills \(C[3]\). Since \([3]\) is separable, an endomorphism killing this kernel factors through \([3]\). This gives \(h\).

\proofstep{The extra endomorphism}On the cubic the generator \(h\) is
\begin{equation}\label{eq:hcubic}
             h(x,y)=(x+\omega^2,\,y+\omega x+\omega^2).
\end{equation}
Indeed, write \(u\) for the displayed map. Substitution and homogenization give a projective automorphism of \(C\) fixing the origin, with \(u^2=[-1]\). Since \((1-r)(2+r)=3\) and \((1-r)d=-3r^2\), it suffices to check
\[
             (1-r)u=-r^2-\pi .
\]
For the generic point \(P=(x,y)\), put \(X=x+\omega^2\) and \(Q=u(P)\). The chords through \(Q,-rQ\) and through \(r^2P,\pi P\) have slopes \(\omega/X\) and \(x^2/X\), respectively. 

For two points with first coordinates \(x_1,x_2\) and chord slope \(s\), the third intersection has first coordinate \(s^2+x_1+x_2\). The two chords therefore give
\[
       Q-rQ=-(r^2P+\pi P)
       =\left(\omega^2 X+\frac{\omega^2}{X^2},\
                         y+\omega X+\frac{1}{X^3}\right).
\]
Here the first chord requires negation of its third intersection and the second requires none. The identity on the generic point extends over \(C\). Multiplying on the left by \(2+r\) gives \(3u=d-(2+r)\pi\), proving \eqref{eq:hcubic}.

\proofstep{The full order}It remains to show that adjoining \(h\) exhausts the integral endomorphisms. On the basis \(1,r,\pi,r\pi\) of \(A\) the matrix of the reduced trace of products has blocks
\[
             \begin{pmatrix}2&-1\\-1&-1\end{pmatrix},\qquad
             \begin{pmatrix}-4&2\\2&-4\end{pmatrix}.
\]
Its determinant is \(-36\). The endomorphism ring is an order by finite generation, so reduced traces and norms there are integral. The square of its index over \(A\) divides \(36\). To rule out an even index suppose
\[
                  x=(a+br+(c+er)\pi)/2
\]
is integral in this order, with \(a,b,c,e\in\Z\). The traces of \(x,rx\) are \((2a-b)/2\) and \((-a-b)/2\), so \(a,b\) are even. The norm forces \(c^2-ce+e^2\equiv0\bmod 2\), so \(c,e\) are even as well. Hence the quotient has no element of order two. Replacing \(r\pi\) by \(h\) divides the covolume by three, which proves the assertion.

With the sign chosen above, \(h\) maps to \(i\). Together with \(j-i\) and \(r=(i+j+k_0-1)/2\) it gives the Hurwitz order. The opposite sign for \(\pi\) would send \(h\) to \((-i+2j+2k_0)/3\), outside that order.

Both \((d\pm(2+r)\pi)/3\) have reduced norm one. The plus sign nevertheless fails to give an endomorphism of this curve. Its sum with \(h\) would be \(2d/3\), of reduced norm \(4/3\). The norm alone cannot recognize the integral endomorphisms. A rational column does not fix an integral lattice in the split algebra.

\subsection{Projectors and integral lattices in a tensor square}\label{sec:rankfourdetail}

We give the matrices for \S\ref{sec:four}. The projectors realize the decomposition predicted by the character and determine the effect of interchanging two factors. The local operators illustrate the change of scalars at a ramified place.

\subsubsection*{Two conjugate parameters}
Recall the notation of \S\ref{sec:four}. We use \(H=\Q(i)\) with \(w_\pm=(2\pm i)\) above \(5\), and
\[
 b_\pm=1_{w_\pm}-\tfrac12 1_{17},\qquad
 K=\Q(\sqrt{-3}),\qquad \sigma(\sqrt{-3})=-\sqrt{-3}.
\]
The prime \(5\) is inert in \(K\). Thus the primes separating the parameters here need not split completely as in Lemma~\ref{lem:sep}. With normalized valuations we have
\[
 u_\pm=17(2\pm i)^2=51\pm68i,\qquad
 \begin{pmatrix}
  \ord_{w_+}u_+&\ord_{w_+}u_-\\
  \ord_{w_-}u_+&\ord_{w_-}u_-
 \end{pmatrix}=
 \begin{pmatrix}2&0\\0&2\end{pmatrix}.
\]
For instance, the two valuations of \(u_+^a u_-^b\) are \(2a,2b\). We can therefore read off the weight \(a b_+ + b b_-\) from the eigenvalue.

To write a single matrix over \(K\), regard \(HK\) as a \(K\)-space with basis \(1,i\). Multiplication by \(i\) has matrix \(I=\smat{0}{-1}{1}{0}\). Let \(\mathcal I\) act by \(I\) on both pairs of coordinates. Expanding the quadratic companion matrix with parameter \(u_+\) in this basis gives, on \(K^4\),
\begin{equation}\label{eq:rankfour}
 B=\begin{pmatrix}
  0&0&51&-68\\0&0&68&51\\1&0&0&0\\0&1&0&0
 \end{pmatrix},\qquad F=B\sigma,\qquad
 F^2=51+68\mathcal I,\quad\mathcal I=\operatorname{diag}(I,I).
\end{equation}
The characteristic polynomial of \(F^2\) is \((T^2-102T+7225)^2\). Over \(HK\), the projectors \((1\mp i\mathcal I)/2\) select its \(u_\pm\)-eigenspaces. In particular neither eigenvalue lies in the field of the matrix.

To compute the endomorphism algebra, observe that every intertwiner commutes with \(F^2\), hence with \(\mathcal I\). It is therefore \(HK\)-linear on \((HK)^2\). Extend \(\sigma\) by fixing \(i\). In the \(+\) embedding the intertwiner sends the first basis vector to some column \((a,b)^t\). Since \(F\) takes the first basis vector to the second, the image of the second must be \(F\bigl((a,b)^t\bigr)\). Thus
\[
 \End(S_{b_+})=
 \left\{\begin{pmatrix}a&u_+\sigma(b)\\ b&\sigma(a)\end{pmatrix}
                     : a,b\in HK\right\}.
\]
Conversely, \(F^2=u_+\) on this column, so the second intertwining equation follows from the first. The invariant at either place over \(17\) makes this quaternion algebra a division algebra. The rank-four object \(S_{b_+}\) is therefore simple.

\subsubsection*{Splitting its square}
The character \eqref{eq:char} predicts the decomposition before we choose any projectors. For the object \(V\) of \eqref{eq:rankfour} one has
\[
  \operatorname{ch}(V)^2=(2e^{b_+}+2e^{b_-})^2
       =4e^{2b_+}+4e^{2b_-}+8e^{b_++b_-}.
\]
The two doubled weights are conjugate and have index one. The mixed weight is rationally fixed and has index one. Thus there are four copies of a rank-two simple and eight copies of a line. To obtain the maps exhibiting this decomposition we return to the linear operator.

The two embeddings of \(H\) in a pair of tensor factors either agree or differ. Accordingly \(\mathcal I\otimes\mathcal I\) acts by \(-1\) or \(+1\), and \((1\mp\mathcal I\otimes\mathcal I)/2\) project onto the two summands. Regard each summand as a space over \(HK\) by the first factor.

Write \(u=u_+\). For the second parameter take \(v=u\) on the first summand and \(v=u_-\) on the second. The square of \(F\otimes F\) acts by \(uv\). By semilinearity the square of \(c^{-1}(F\otimes F)\) is \(uv/(c\sigma(c))\). Thus the condition for an involution is \(c\sigma(c)=uv\). Here we can use a \(\sigma\)-fixed square root. Take \(c=u\) in the first case and \(c=85\) in the second, since \(u_+u_-=17^2\cdot 5^2\).

Let \(e_1,e_2\) be the \(HK\)-basis of the original column. Write \(e_{jk}\) for the projection of \(e_j\otimes e_k\) to the chosen summand. These four projections form a basis over \(HK\). The vectors
\begin{align*}
 e_{11}+c^{-1}e_{22},&\qquad \sqrt{-3}(e_{11}-c^{-1}e_{22}),\\
 e_{12}+(v/c)e_{21},&\qquad \sqrt{-3}(e_{12}-(v/c)e_{21})
\end{align*}
are fixed by \(c^{-1}(F\otimes F)\). Indeed \(F\otimes F\) sends \(e_{11}\) to \(e_{22}\) and \(e_{22}\) to \(c^2e_{11}\). On the other pair we have \(e_{12}\mapsto v e_{21}\) and \(e_{21}\mapsto u e_{12}\). The differences in the second column acquire a minus sign, cancelled by conjugation of \(\sqrt{-3}\). Both changes of basis are invertible.

For equal embeddings each of the four vectors gives a copy of the rank-two object with operator \(u\sigma\), of square \(u^2\). For opposite embeddings the scalar \(85\) is rational. Expanding each of the four vectors again by \(1,i\) gives eight lines over \(K\). Writing \(L_\nu\) for the line of weight \(\nu\), we have obtained
\[
                 S_{b_+}^{\otimes2}
       \simeq S_{2b_+}^{\oplus4}\oplus L_{b_++b_-}^{\oplus8}.
\]
The right side has rank \(4\cdot2+8=16\). The projectors and columns specify an isomorphism, in addition to the multiplicities of \eqref{eq:product}. In particular
\[
  \dim_\Q\End(S_{b_+})=8,\qquad
  \dim_\Q\End(S_{b_+}^{\otimes2})=4^2\cdot 2+8^2=96 .
\]
This calculation also accounts for the permutations in Proposition~\ref{prop:diagrams}. Endomorphisms acting in the two factors separately span only \(8^2=64\) dimensions. Over a splitting field they preserve the two orders of the opposite embeddings. Both give the weight \(b_++b_-\). The transposition interchanges the two four-dimensional spaces, supplying, together with the separate actions, the missing \(2\cdot4^2=32\) dimensions.

\subsubsection*{The local operators}
We now recover the difference between the two weights at \(5\). At an unramified prime we write \(\vphi_p\) for arithmetic Frobenius as in \eqref{eq:localcomp}. Equalities for powers of a semilinear operator below are on the indicated finite field extension. After extension to \(\breve{\Q}_p\) the corresponding power of scalar Frobenius also acts.

\proofstep{The split places of \(H\) over \(5\) and \(17\)}At both primes \(K\) gives the unramified quadratic extension. Splitting \(H\) gives the two matrices \(B_\pm=\smat{0}{u_\pm}{1}{0}\). At \(5\) choose \(i\equiv-2\pmod5\), so that \(2+i\) vanishes in the residue field. The prescribed slopes \(s_+,s_-\) are \(1,0\). To obtain these slopes put
\[
  \rho=\sqrt{17/3}\sqrt{-3},\qquad
  \Phi_\pm=\frac{5^{s_\pm}}{(2\pm i)\rho}\,B_\pm\vphi_5,\qquad
  (s_+,s_-)=(1,0).
\]
Here \(17/3\equiv4\bmod5\), so the first square root lies in \(\Q_5\), and \(\rho\sigma(\rho)=17\). Squaring \(\Phi_\pm\) multiplies \(u_\pm\) by the norm of the scalar in front of \(B_\pm\). Its denominator contributes precisely \(17(2\pm i)^2=u_\pm\), giving \(\Phi_\pm^2=5^{2s_\pm}\).

At \(17\) take instead
\[
  \Phi_\pm=\frac{1}{17(2\pm i)}B_\pm\vphi_{17},\qquad
              \Phi_\pm^2=17^{-1}
\]
on the quadratic model. Dividing by \(17\) before squaring lowers the valuation of the square by two. Both slopes are \(-1/2\), although the uncorrected parameter has valuation \(+1\).

\proofstep{Ramification at \(3\)}The completion of \(K\) at \(3\) does not embed in \(\breve{\Q}_3\). We first descend to \(\Q_3\) and only then extend scalars. In \eqref{eq:rankfour} put \(D=2+\mathcal I\), \(R=\mathcal I\sqrt{-17}\), with \(\sqrt{-17}\in\Q_3\) by reduction modulo \(3\). Then \(R^2=17\), \(B^2=17D^2\) and \(B\) commutes with \(DR\). Since \(\sigma\) fixes \(D,R,B\), the semilinear operator \((DR)^{-1}B\sigma\) is an involution.

In block coordinates \((x,y)\), its fixed vectors satisfy \(x=(2+I)I\sqrt{-17}\,\sigma(y)\). Taking the standard basis vectors for \(y\) and their multiples by \(\sqrt{-3}\) gives the four columns
\[
             \binom{(2+I)I\sqrt{-17}}{\one_2},
         \qquad
           \sqrt{-3}\binom{-(2+I)I\sqrt{-17}}{\one_2} ,
\]
where \(\one_2\) denotes the identity matrix. Extending this fixed \(\Q_3\)-space with scalar Frobenius gives four zero slopes.

\proofstep{The remaining places}At infinity replace \(R\) by \(\sqrt{17}\) and use complex conjugation. The resulting \(J\) exchanges the two embeddings of \(H\), has square one, and has grade zero.

At any other prime inert in \(K\) choose a unit of norm \(17\) in the unramified quadratic field, divide \(B\) by its product with \(D\) and take the corresponding Frobenius. At a split prime of \(K\) choose a projection \(K\otimes_\Q\Q_p\to\Q_p\) and take the resulting rank-four space over \(\breve{\Q}_p\) with scalar Frobenius.

All these operators commute with the rational endomorphism table. By \S\ref{sec:tablelocal} this suffices to determine the tensor comparison on the whole lattice. In particular the corrections on the tensor square are the products of the corrections on its two factors.

\proofstep{Integral lattices}Two integral features disappear in the rational comparison. First, at \(3\) the matrix of the four fixed columns has determinant
\[
      (2\sqrt{-3})^2\det((2+I)I\sqrt{-17})=(-12)(-85)=1020 .
\]
Modulo \(\sqrt{-3}\) this matrix has rank two. Since \(1020\) has valuation two for the uniformizer \(\sqrt{-3}\), the cokernel over the ramified integer ring has length two.

Second, at \(5\) let \(M\) be the lattice in the displayed plus basis. The scalar in front of \(B_+\) is a unit and \(u_+\) has valuation two. Thus the elementary divisors of \(\Phi_+ M\) in \(M\) have exponents \(0,2\), so \(5M\not\subset\Phi_+ M\). Replacing \(e_1\) by \(5e_1\) moves one power of \(5\) from the second column to the first. The exponents in the lattice generated by \(5e_1,e_2\) are \(1,1\). The isocrystal does not select either lattice.

\subsection{Restriction to an augmentation lattice}\label{sec:biquad}
The preceding calculation varied the integral coefficients with the rational object held fixed. There is also a choice at the level of rational descent. In Lemma~\ref{lem:perm} we introduced an auxiliary prime to obtain a permutation basis. This made the cyclic parameters easier to choose. It also removed a possible ambiguity. We now compute the set of global classes on the smaller lattice with prescribed localizations.

We start from Iakovenko's group \(B_{H,\Sigma}\) and the maps before Lemma~10.2 of \cite[(10.7)--(10.9), pp.~29--31]{Thesis}. See also \cite[\S10.2, (10.7)--(10.9)]{Iak}. We keep the local kernels when the set of places is arbitrary, and specify the point selected by Tate's class. Compare \cite[Lemma~4.2 and Proposition~4.3]{Ger} for a related prescription of local classes for tori.

Return to \eqref{eq:perm}. Let \(H/\Q\) be Galois of degree \(h\) and \(\Sigma\) a nonempty finite set of rational places. The augmentation lattice \(P_0\subset P\) is the kernel of the sum of coefficients in the basis \(b_w\). On this kernel the terms at the auxiliary prime cancel. Write \(\alpha_{P_0}\) for the class induced by \(\alpha_P\).

There are two integers to compute. The first, \(g\), measures which sums of local corrections are allowed by reciprocity. The second, \(d^*\), measures which of these sums give the same global class.

For each \(v\in\Sigma\) choose a place \(w_v\) above it and let \(E_v\) be the fixed field of its decomposition group in \(H\). Put \(m_v=[E_v:\Q]=h/d_{w_v}\). We will need both these global degrees and the local degrees of the \(E_v\). For each rational place \(u\) set
\[
  \ell_{v,z}=[(E_v)_z:\Q_u]\quad (z\mid u),\qquad
  d_u^*=\gcd_{v\in \Sigma,\ z\mid u}\ell_{v,z},\qquad
  d^*=\lcm_u d_u^*,\qquad g=\gcd_{v\in \Sigma}m_v .
\]
Each \(d_u^*\) divides \(g\) since the local degrees for each \(E_v\) sum to \(m_v\). The least common multiple defining \(d^*\) is a finite calculation. Treat infinity and the ramified primes separately. Elsewhere the degrees are the cycle lengths of Frobenius on the coset spaces \(\Gal(H/\Q)/\Gal(H/E_v)\). Run through the conjugacy classes of \(\Gal(H/\Q)\), all of which occur by Chebotarev \cite[Theorem~8.31]{ANT}.

\begin{proposition}[Fibres of localization]\label{prop:count}
The classes in \(H^2(\Q,D_{P_0})\) having the same localization at every place as \(\alpha_{P_0}\) are parametrized by
\begin{equation}\label{eq:choice}
              \left(-\frac1h+\frac1g\Z\right)\Big/\frac1{d^*}\Z .
\end{equation}
In particular there are \(g/d^*\) such classes. The parameter of \(\alpha_{P_0}\) is \(-1/h\).
\end{proposition}
\begin{proof}
\proofstep{The allowed sums}Dualizing the coefficient sum gives \(1\to\Gm\to D_P\to D_{P_0}\to1\), with diagonal first map. Since \(H^3(\Q,\Gm)=0\) \cite[I, Corollary~4.21]{ADT}, every class lifts to a tuple of Brauer classes \(B_v\) over \(E_v\).

Write \(z_v=w_v|_{E_v}\). It has local degree one over \(v\) and a unique extension to \(H\), by the definition of the decomposition field. Locally two lifts have the same image precisely when their difference comes from the diagonal. Restriction from \(\Q_u\) to \((E_v)_z\) multiplies the invariant by \(\ell_{v,z}\). By \eqref{eq:inv} the possible tuples therefore have invariants
\[
 \inv_z B_v=\frac{1_{\{z=z_v\}}}{d_{w_v}}+\ell_{v,z}c_u \pmod{\Z},
              \qquad z\mid u,
\]
subject to the sum formula over each \(E_v\), by exactness in \eqref{eq:ABHN}. Here \(c_u\in\Br(\Q_u)\subset\Q/\Z\) may be taken to have finite support. For the Tate lift \(c_q=-1/h\) at the auxiliary split prime and the rest vanish.

Put \(c=\sum_u c_u\). The sum of the distinguished terms for \(E_v\) is \(1/d_{w_v}=m_v/h\). The corrections sum to \(m_v c\). Hence reciprocity over \(E_v\) says \(m_v(1/h+c)=0\) in \(\Q/\Z\). These equations for all \(v\) are equivalent to \(g(1/h+c)=0\). This gives the numerator of \eqref{eq:choice}. All such totals occur by concentrating the correction at \(q\).

\proofstep{Identifying two allowed sums}At \(u\) one may add to \(c_u\) any class killed by every \(\ell_{v,z}\) for \(z\mid u\). This local kernel has order \(d_u^*\), including at infinity where the local degrees are one or two. The subgroup generated by all local kernels has order \(d^*\). Thus the same tuple allows changes of the total by \((\frac1{d^*}\Z)/\Z\).

Two tuples have the same image precisely when their difference is a global diagonal class. Necessity of equality of their totals modulo the local kernels follows from reciprocity over \(\Q\). Conversely, given such equality, adjust the diagonal differences by elements of the local kernels until they have sum zero. They now come from a rational Brauer class by \eqref{eq:ABHN}. Injectivity of localization on each \(\Br(E_v)\) proves equality in the quotient.
\end{proof}

In this notation \(B_{H,\Sigma}\) is the common kernel in \(\Q/\Z\) of multiplication by the \(m_v\), of order \(g\). Translating by the Tate parameter gives the allowed totals. One still has to divide by the subgroup of order \(d^*\) coming from the local kernels.

We can now see the effect of condition (K1) in \cite[\S4.2]{Iak}, the third of Kaletha's Conditions~3.3.1 \cite[p.~26]{Kal}. In our notation, for every \(w\in V_H\) there must be a \(w'\) over some \(v\in\Sigma\) with
\[
       \mathrm{Stab}_{\Gal(H/\Q)}(w)=\mathrm{Stab}_{\Gal(H/\Q)}(w').
\]
If \(w\mid u\), the subgroup on the left therefore fixes a coset of \(\Gal(H/E_v)\), since the latter is conjugate to the subgroup on the right. This gives a place of \(E_v\) of degree one over \(\Q_u\). Thus \(d_u^*=1\) for every \(u\), and \(d^*=1\).

\proofstep{Changing the field}If \(H\subset H'\) and \(\Sigma\subset \Sigma'\), transfer sends the upstairs parameter \(c'\) to \([H':H]c'\) in \eqref{eq:choice}. To see this, choose a common auxiliary prime split in \(H'\). Replacing a split prime in the lift changes the auxiliary terms by a rational diagonal class of sum zero.

The transfer of \(b_w\) is \(\sum_{w'\mid w}[H'_{w'}:H_w]\, b'_{w'}\), whose coefficients sum to \([H':H]\). Hence the induced map on the diagonal tori is the \([H':H]\)-power map. In particular it takes \(-1/[H':\Q]\) to \(-1/h\).

Locally it sends the kernel of order \(d_u^{*\prime}\) into the kernel of order \(d_u^*\). In \(\Q/\Z\) the image of the generator \(1/d_u^{*\prime}\) is \([H':H]/d_u^{*\prime}\). Multiplication by \(d_u^*\) kills it. Thus \(d_u^{*\prime}\mid[H':H]d_u^*\) for every \(u\), and taking the lcm gives \(d^{*\prime}\mid[H':H]d^*\). This proves independence of representatives.

\subsection{Counting the classes with fixed local restrictions}
The two integers need not play the same role. Take \(H=\Q(\sqrt{13},\sqrt{17},\sqrt{53})\) and \(\Sigma=\{13,17,53\}\). We compute \(g=4\), but the local kernels will identify the four allowed totals in pairs.

At \(13\) the other two radicands have square roots \(2,1\), at \(17\) they have roots \(8,6\), and at \(53\) they have roots \(15,21\), in order of increasing radicand. The three decomposition groups are the three coordinate subgroups of \((\Z/2)^3\). Thus each \(m_v\) is four. All other finite primes are unramified, so every local degree in every \(E_v\) divides two.

At \(5\) the radicands reduce to \(3,2,3\), all nonsquares. Frobenius changes all three signs and acts without fixed points on each of the three coset spaces. Thus \(d_5^*=d^*=2\). Proposition~\ref{prop:count} gives \(4/2=2\) classes. The parameters are \(-1/8\) and \(1/8\) modulo \(\tfrac12\Z\).

\subsection{Two global descent classes over a biquadratic field}\label{sec:biquadcalc}
We next follow a difference of global classes into the transformation of one frame monomial. Take \(H=\Q(\sqrt{13},\sqrt{17})\) and \(\Sigma=\{5,13,17,\infty\}\). The finite primes in \(\Sigma\) have local degrees two. At \(5\) both radicands are nonsquares, while \(17\equiv 2^2\bmod 13\) and \(13\equiv8^2\bmod 17\). Thus
\[
 (E_5,E_{13},E_{17},E_\infty)
   =(\Q(\sqrt{221}),\Q(\sqrt{17}),\Q(\sqrt{13}),H).
\]
The three finite primes contribute two places each, and infinity contributes four. Hence there are ten places over \(\Sigma\), so \(\operatorname{rank}P_0=9\). We use \(43\) as auxiliary prime. It splits completely, as \(20^2\equiv13\) and \(19^2\equiv17\bmod43\).

Every decomposition group is cyclic. Indeed this holds away from the discriminant by unramifiedness and at \(13,17\) by the computations above. Every cyclic subgroup of \(\Gal(H/\Q)\simeq(\Z/2)^2\) fixes one of the three quadratic subfields. Thus at every rational place one of these fields has local degree one.

Consequently \(d^*=1\) and \(g=\gcd(2,2,2,4)=2\). The two classes in \eqref{eq:choice} have parameters \(-1/4\) and \(1/4\). Extension with the prescribed local classes on \(P\) singles out \(-1/4\). Indeed, on \(P\) the local classes determine the entire tuple by injectivity of localization for the four Brauer groups.

\proofstep{The difference of the classes}Let \(a\in\Gal(H/\Q)\) negate \(\sqrt{13}\) alone. For \(g\) in this group put \(i(g)=1\) if \(g\) negates \(\sqrt{13}\) and \(0\) otherwise. Write \(n_{13}(b)\) for the sum of the coefficients of \(b\in P\) over \(13\). The cocycle
\[
              c_5(g,h)(b)=5^{i(g)i(h)n_{13}(b)}
\]
on \(P\) has just one nonzero Shapiro component, the restriction of \((13,5)\) to \(E_{13}\). Indeed, \(n_{13}\) vanishes on the other basis orbits, and \(5^{i(g)i(h)}\) is the carry cocycle of \(\Q(\sqrt{13})/\Q\) with parameter \(5\).

The rational quaternion \((13,5)\) ramifies precisely at \(5\) and \(13\). At \(5\) use the odd valuation of \(5\) in the unramified quadratic norm criterion. At \(13\), \(5\) is a nonsquare unit. The other finite places give unit norms, including at \(2\) since \(13\equiv5\bmod8\), and the algebra splits over \(\R\).

Restriction to \(E_{13}\) leaves the two invariants at \(13\) and kills the one at \(5\). On the other hand, changing the parameter from \(-1/4\) to \(1/4\) adds \(1/2\) at each place above the split prime \(43\) in every field. The difference of the tuples, less the class of \(c_5\), is therefore diagonal from the rational class ramified at \(13,43\). Indeed, at \(13\) the other three fields have even local degree. On \(P_0\) the diagonal disappears and the difference is exactly \(c_5\).

Both classes on \(P_0\) split over \(H\). In fact after restriction the distinguished finite invariants vanish and the common corrections at the four places over \(43\) come from a single diagonal class over \(H\). Hence we can use cocycles over \(H/\Q\) by Hilbert 90 and inflation-restriction. 

\proofstep{The effect on a monomial}Use \eqref{eq:laurent} on \(P_0\) with an integral basis containing \(b=[w_{13}]-[w_\infty]\), for a place above \(13\) and a real place. Extend \(Z_{g,b}\) multiplicatively in the second argument. At one index there are \(4\cdot9=36\) variables. The degree map is onto, since the variables with \(g=1\) give the basis. Its kernel has rank \(36-9=27\). At two indices the total degree map has kernel of rank \(72-9=63\). In the split ring the monomial
\[
                     Z_{a,b}(1)\, Z_{1,ab}(2)^{-1}
\]
has degree zero, since both variables have weight \(ab\). Under \(a\) their new weights are both \(b\). With the split coordinates fixed, replacing the cocycle by its product with \(c_5\) multiplies the transform of this monomial by \(c_5(a,a)(b)c_5(a,1)(b)^{-1}=5\). This uses \(i(a)=n_{13}(b)=1\) and \(i(1)=0\).

\subsection{Different simple objects with the same localizations}\label{sec:equalcolumns}
Fix the Kottwitz class on \(X\). Distinct simples with the same centre can give equal columns in \eqref{eq:locallifts}.

Let \(H/\Q\) be totally real and Galois of degree \(h\ge3\). Fix a real embedding \(w\). For each other embedding \(w'\) the weight \(1_w-1_{w'}\) has mass zero and index one. An automorphism carrying one such weight to another fixes \(w\), hence acts trivially on \(H\). Thus the \(h-1\) orbits are disjoint, each of size \(h\).

All the corresponding simples localize to \(h\) copies of the unit at each finite prime. At infinity each sign visits each embedding once, giving grades \(2,-2\) and \(h-2\) copies of \(0\). The local objects therefore agree everywhere.

For \(H=\Q(\sqrt{13},\sqrt{17})\) as in \S\ref{sec:biquad}, list the signs of \((\sqrt{13},\sqrt{17})\) as \(++,+-,-+,--\). In this order take
\[
               \lambda=(1,-1,0,0),\qquad \mu=(1,0,-1,0),
\]
zero at the finite places. The two nonzero positions differ in the second sign for \(\lambda\) and in the first for \(\mu\). Thus \(S_\lambda\) and \(S_\mu\) have rank four and zero global Hom.

Locally the grades at infinity are \(2,-2,0,0\) with real structures. Adding the cokernel dimension in \eqref{eq:hom} gives local Hom dimensions \(4^2=16\) at each finite prime and \(1^2+1^2+2^2=6\) at infinity.

Equivalently, the multiplicity of the unit in \(S_\lambda^\vee\otimes S_\mu\) is zero globally and positive at every place. In the split Hom space a matrix entry can be nonzero globally only between equal weights. Locally it suffices that their values agree at that place.

\subsection{Four lifts of the ordinary local data at eleven}\label{sec:fourmatrices}
In \S\ref{sec:ordinary} we classified the rank-four objects with slopes \(0,0,1,1\) at \(11\), grade \(-1\) at infinity and slope zero elsewhere, with weights factoring through \(H=\Q(\sqrt{-2},\sqrt5)\). We now realize the four possibilities in a single cyclic presentation. The change in the tensor multiplicities will be visible without choosing any identifications at the completions.

The field \(H\) describes the orbits of weights. The matrices will have entries in \(K=\Q(i)\), with \(\sigma\) complex conjugation on \(K\). They are linearly disjoint, since none of the three quadratic subfields of \(H\) equals \(K\).

\proofstep{The parameters}Write \(\alpha^2=-2\), \(\beta^2=5\) and put \(\theta=(1+\beta)/2\). Let \(E_1,E_2,E_3\) be generated by \(\alpha,\alpha\beta,\beta\), respectively. A single element \(s=1+\alpha\theta\) of \(\cO_H\) gives the parameters for the three columns. Indeed, put \(z_j=\Nm_{H/E_j}(s)\). Multiplying \(s\) by its three conjugates in turn, and using \(\theta^2=\theta+1\), gives
\[
             (z_1,z_2,z_3)=(3+\alpha,-1+\alpha\beta,4+\beta).
\]
Each has norm \(11\) to \(\Q\). Hence \(w=(s)\) is a prime above \(11\). For each \(x=gw\) above \(11\) put \(s_x=g(s)\). The element \(g\) of \(\Gal(H/\Q)\) is unique.

Let \(1_x\) denote the indicator of the places over \(x\). Take the lattice with permutation basis
\[
            b_x=1_x-\tfrac14 1_2\quad(x\mid 11),\qquad
            \eta=\tfrac12(1_2-1_\infty).
\]
Each \(1_x\) has mass \(1/4\). Thus the displayed weights have mass zero, and their values above \(11\) and at infinity prove independence. There is only one place of \(H\) above \(2\). In fact \(X^2-X-1\) gives the unramified quadratic extension at \(2\), over which \(X^2+2\) is Eisenstein. So the local degree four clears the denominator of \(b_x\) at \(2\).

The stabilizer field of \(b_x\) is \(H\). All its invariants in \eqref{eq:basisnorm} vanish. We may therefore take
\[
                  u_{b_x}=s_x^2,\qquad u_\eta=-2.
\]
The first parameter is a norm from \(HK/H\). The second gives the quaternion algebra ramified at \(2\) and infinity. These choices are equivariant. Valuations above \(11\) separate the four exponents of the \(s_x^2\), and the valuation at \(2\) recovers the last exponent. Thus \(u\) is injective.

Choose the pair containing \(w\) in each orbit. Its weight and parameter are
\[
 \lambda_j=\eta+\sum_{g\in\Gal(H/E_j)} b_{gw},
 \qquad u_{\lambda_j}=-2z_j^2 .
\]
In particular \(\lambda_j\) vanishes at \(2\), although \(u_{\lambda_j}\) has valuation one there. This is precisely where the weight labels enter localization. Further, \(\delta_{11}=2\eta+\sum_{x\mid 11}b_x\) has parameter \(4\cdot 11^2\), so the line \(L_{11}\) has operator \(22\sigma\).

\proofstep{The simple objects}Put \((a_1,a_2,a_3)=(-2,-10,5)\) and take the square roots in the order fixed above. Let \(R_j\) represent multiplication on \(E_j\) in the basis \(1,\sqrt{a_j}\), and let \(T\) represent a square root of \(-2\). Explicitly,
\[
 R_j(x+y\sqrt{a_j})=\smat{x}{a_j y}{y}{x},\qquad T=\smat{0}{-2}{1}{0}.
\]
For \(S_{\lambda_j}\) take \(F_j=B_j\sigma\), where
\[
 B_1=R_1(\alpha z_1),\qquad B_2=\tfrac{1+2i}{5}R_2(\alpha\beta z_2),
 \qquad B_3=R_3(z_3)\otimes T .
\]
Indeed, the scalar in \(B_2\) has norm \(1/5\) and \(T^2=-2I_2\). Hence
\[
 B_j\overline{B_j}=-2R_j(z_j^2)\quad(j=1,2),\qquad
 B_3\overline{B_3}=-2R_3(z_3^2)\otimes I_2.
\]
The two eigenvalues in column \(j\) are the conjugates of \(u_{\lambda_j}\), each with multiplicity equal to the index \(1,1,2\), respectively. This proves simplicity. The four solutions, denoted by \(V_1,\ldots,V_4\) in the preceding order, thus have matrices
\[
       B_1\oplus B_1,\qquad B_1\oplus B_2,\qquad B_2\oplus B_2,\qquad B_3.
\]

\proofstep{The pairings}Write \(J=\smat{0}{1}{-1}{0}\). Alternating forms with values in \(L_{11}\) on the three simple objects are given by
\[
 P_1=J,\qquad P_2=(1-2i)J,\qquad P_3=\operatorname{diag}(1,-5)\otimes J .
\]
To verify \(B_j^{\mathsf t}P_j B_j=22\overline{P_j}\), use the identity \(B^{\mathsf t}JB=(\det B)J\) in dimension two. The determinants of \(B_1,B_2,T\) are \(22,\ 22(1+2i)/(1-2i),\ 2\). For \(P_3\) use also that multiplication by \(z_3\) multiplies the norm form \(x^2-5y^2\) by \(11\).

All three forms are perfect. On \(R_j(E_j)\) for \(j=1,2\), the adjoint is the adjugate and hence quadratic conjugation. On an orthogonal sum of copies it is conjugate transpose. Thus \(\Tr(aa^*)\) is twice the sum of the norms of the entries of the endomorphism \(a\), separately on each isotypic summand. This gives positivity on the three products. For \(P_3\) the adjoint takes \(R_3(\beta)\otimes I_2\) to its negative, giving the trace \(-20\) of \S\ref{sec:ordinary}.

\proofstep{The tensor multiplicities}The pairings give \(V_s^\vee\otimes L_{11}\simeq V_s\). Thus the multiplicity of \(L_{11}\) in \(V_r\otimes V_s\) equals \(\dim_\Q\Hom(V_r,V_s)\). The three simple endomorphism algebras have dimensions \(2,2,8\), by their centres and indices. For multiplicity vectors \(n,m\) we get \(2n_1m_1+2n_2m_2+8n_3m_3\), also obtained by counting complementary weights in \eqref{eq:product}. Hence
\[
 \bigl(\dim_\Q\Hom(V_r,V_s)\bigr)_{r,s=1}^4 =
 \begin{pmatrix}
 8&4&0&0\\4&4&4&0\\0&4&8&0\\0&0&0&8
 \end{pmatrix}.
\]
Adding the cokernel dimension in \eqref{eq:hom} to each entry gives the local dimensions \(2^2+2^2=8\) at \(11\) and \(4^2=16\) at each other place. The same local data thus lose both the global tensor multiplicities and the obstruction to positivity. For these four objects the action of the centre distinguishes the cases.

\section*{Acknowledgements and preparation of the manuscript}\label{sec:credits}
The problem and the choice of local tests owe their origin to Peter Scholze's ICM article and his MPIM lectures on shtukas over \(\Spec\Z\). Sergei Iakovenko's work supplies the description by twisted Galois descent, the cyclotomic splitting results and the prime-selection theorem. His dissertation identifies the difficulty of making the descent explicit. The arithmetic input throughout is Tate's canonical class in Kottwitz's construction. These attributions concern the mathematical sources and imply no review of the present arguments by their authors.

Jiadong Han proposed the investigation and directed the research. He asked how to compute tensor products from simple blocks, which choices the quaternion example forces, and how the local models constrain a proposed global construction. He insisted on separating the problem of linear algebra from that of absolute shtukas. Work with Anthropic Claude Code on the frame algebras, the continuous action, integral specialization and the arithmetic examples preceded the present synthesis. OpenAI Codex developed the cyclic and tensor calculations, the comparison arguments and their applications, and prepared the manuscript. Separate Codex readers, Claude Opus and Claude Fable checked parts of the arguments and recomputed examples. These automated checks give no human endorsement. The literature searches, computations and reviews used AI tools.

\noindent\textit{Primarily AI-generated. Human understanding: no parts.}

\end{document}